\documentclass[a4paper,oneside,reqno]{amsart}

\usepackage[OT2,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[osf,sc]{mathpazo}
\usepackage{eucal}

\normalfont

\usepackage{fullpage}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{enumitem}
\usepackage{comment}
\usepackage{booktabs}

\hypersetup{
	colorlinks=true,
	linktocpage=true,
	pdfstartpage=1,
	pdfstartview=FitV 0,
	breaklinks=true,
	pdfpagemode=UseNone,
	pageanchor=true,
	plainpages=false,
	bookmarksnumbered,
	bookmarksopen=true,
	bookmarksopenlevel=1,
	hypertexnames=false,
	pdfhighlight=/O,
	urlcolor=BrickRed,
	linkcolor=RoyalBlue,
	citecolor=ForestGreen
}

\usepackage{graphicx}
\usepackage{float}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{calc,decorations.markings}

\usepackage[textsize=footnotesize]{todonotes}
\presetkeys{todonotes}{color=Apricot}{}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools,thmtools} 
\usepackage{bm,braket,stmaryrd,dsfont,mathrsfs,esint}
\usepackage[scr=dutchcal]{mathalfa}
\numberwithin{equation}{section}

\usepackage[english]{varioref}
\usepackage[noabbrev,capitalise]{cleveref}
\AddToHook{cmd/appendix/before}{\crefalias{section}{appendix}}

\crefname{lemma}{Lemma}{Lemmata}
\Crefname{lemma}{Lemma}{Lemmata}

\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}

\crefname{introthm}{Theorem}{Theorems}
\Crefname{introthm}{Theorem}{Theorems}

\DeclareMathOperator*{\Res}{Res}
\DeclareMathOperator{\divisor}{div}
\DeclareMathOperator{\supp}{supp}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\R}{\mathbb{R}}

\let\C\relax\newcommand{\C}{\mathbb{C}}

\newcommand{\hb}{\hbar}
\newcommand{\Ahat}{\widehat{A}}
\newcommand{\cO}{\mathcal O}
\newcommand{\bw}{\boldsymbol w}

\makeatletter
\def\section{\@startsection{section}{2}%
  \z@{\linespacing\@plus.7\linespacing}{.3\linespacing}%
  {\centering \Large \scshape}}
\makeatother

\makeatletter
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.7\linespacing}{.3\linespacing}%
  {\normalfont\bfseries}}
\makeatother

\makeatletter
\def\subsubsection{\@startsection{subsubsection}{2}%
  \z@{\linespacing\@plus.7\linespacing}{.3\linespacing}%
  {\normalfont\itshape}}
\makeatother

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{.5em}{-.5em}{\normalfont\bfseries}}
\makeatother

\usepackage{setspace}

\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@ifempty{#4}{\@tempdima\csname r@tocindent\number#1\endcsname\relax}{\@tempdima#4\relax}%
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    {\normalfont\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill}%
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss{\normalfont #1}}
\def\l@section{\@tocline{1}{3pt plus1pt}{0pt}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{1.2em}{2.6em}{}}
\renewcommand{\tocsubsection}[3]{\@ifnotempty{#2}{\makebox[2.6em][l]{#2.}}#3}
\def\l@subsubsection{\@tocline{3}{0pt}{2.4em}{}{}}
\makeatother

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{introthm}{Theorem}

\newtheorem{introconj}[introthm]{Conjecture}

\date{}

\begin{document}

\title[The Borot--Eynard Conjecture for Twist and Odd Double Twist Knots]{The Borot--Eynard Conjecture for Twist\\ and Odd Double Twist Knots}

\author{Vincent Bouchard}
\address{Department of Mathematical and Statistical Sciences, University of Alberta, University Commons 5-140
Edmonton, Alberta, Canada T6G 2N8.}
\email{vincent.bouchard@ualberta.ca}

\author{Nitin K.~Chidambaram}
\address{Departamento de Matem\'aticas Fundamentales, UNED, Calle de Juan del Rosal, 28040 Madrid, Spain}
\email{nitin.chidambaram@mat.uned.es}

\author{Alexander Hock}
\address{University of Geneva, Switzerland.}
\email{Alexander.Hock@unige.ch}

\author{Sergey Shadrin}
\address{University of Amsterdam, The Netherlands.}
\email{S.Shadrin@uva.nl}

\begin{abstract}
Borot and Eynard conjectured that the $q$-difference equation of the coloured Jones polynomials of a knot annihilates the
non-perturbative topological-recursion wave function of its A-polynomial curve $C$. We make this conjecture precise for hyperbolic knots under stated hypotheses, and
we prove it, in this form, for two infinite families of two-bridge knots. The central tool is a quotient theorem, which holds for any compact Riemann surface with
functions $x,y$ and an involution $\iota$ such that $\iota^*x=x^{-1}$ and $\iota^*y=y^{-1}$, and for a quotient $C'=C/\iota$ of any genus.
Under genericity assumptions on the ramification, non-perturbative topological recursion on $C$, at a theta characteristic lifted from
$C'$, pushes forward to non-perturbative topological recursion on $C'$ with $c=x+x^{-1}$ and $y'=\log y/(x-x^{-1})$. The proof rests on a
uniqueness theorem for determinantal solutions of the loop equations, and it extends to Bessel vertices at double poles of $c$. For knots,
$\iota$ is the Weyl involution and $C'$ is birational to the geometric component of the $\mathrm{PSL}_2(\C)$ character variety. We define a base divisor $D_K$ on $C'$ from the adjoint Reidemeister
torsion, which also fixes the theta characteristic, and state the conjecture on $C'$; by the quotient theorem it is equivalent to the
statement on $C$. We then prove the conjecture for the hyperbolic twist knots $K_p=J(2,2p)$, $p\ne0,1$, and for the double twist knots
$K(2,p)=J(3,2p)$, $p\ne0,\pm1$ ($6_2$, $7_3$, $8_2$, \dots), which we call odd double twist knots. For both families the character variety is rational and is the critical curve of a multiple sum for the
coloured Jones polynomial (Masbaum; Lovejoy--Osburn), and we show that the formal saddle-point expansion of this sum is the genus-zero
wave function. For $K(2,p)$ this needs Bessel vertices at the double poles of $c$, and a Bessel normal form for the saddle-point expansion
at these points. The identification of the base divisor with $D_K$ uses a finite exact computation. All statements concern formal
series in $\hb$; the asymptotic expansion of the coloured Jones polynomials themselves is not addressed.
\end{abstract}

\maketitle

\begingroup
\singlespacing\small\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

\subsection{The Borot--Eynard conjecture}

Let $K$ be a knot and let $J_n(K;q)$ be its coloured Jones polynomial, normalised so that it equals $1$ for the unknot. The sequence
$n\mapsto J_n$ is $q$-holonomic \cite{GarLe}: it satisfies a linear $q$-difference equation $\Ahat J=b$, where $\Ahat$ is a polynomial in
$q$, $x=q^n$ and the shift $n\mapsto n+1$. The AJ conjecture of Garoufalidis \cite{Garoufalidis-AJ} identifies the classical limit of
the minimal homogeneous recurrence, up to a meridional factor, with the A-polynomial of $K$ \cite{CCGLS}, defined using the
one-dimensional part of the closure of the peripheral eigenvalue image. L\^e proved this for a large class of two-bridge knots \cite{Le}, and
L\^e and Tran for all two-bridge knots whose character variety has two irreducible components \cite{LeTran}; the knots of this paper
are among them (\cref{rem:AJ}).

Topological recursion (TR) \cite{EO} attaches to a plane curve a family of multidifferentials $\omega_{g,n}$, and from them a WKB series in
$\hb$, the \emph{wave function} of the curve. Gukov and Su{\l}kowski \cite{GukovSulkowski} proposed that the wave function of the
A-polynomial curve is annihilated by a quantisation of the A-polynomial. Borot and Eynard \cite{BE} made this precise: the quantisation is
the recurrence $\Ahat$. When the curve has positive genus, as it does for the knots treated here, the perturbative wave function must be
replaced by a \emph{non-perturbative} one, an average of perturbative wave functions over shifts by the periods, weighted by theta
functions. Borot and Eynard checked their conjecture \cite[Conj.~5.5]{BE} for the figure-eight knot $4_1$ through the first three orders in
$\hb$. Dimofte, Gukov, Lenells and Zagier \cite{DGLZ}, and Gukov and Su{\l}kowski, checked related statements for $4_1$ to finite order.
Alexandrov, Bychkov, Dunin-Barkowski, Kazarian and Shadrin \cite{ABDKS-np} proved that the non-perturbative system of Borot and Eynard is
KP integrable and satisfies the loop equations, and gave a determinantal formula for it. In previous work \cite{HockShadrin}, two of us used this to
prove the conjecture for $4_1$ to all orders in $\hb$, by passing to the quotient by the Weyl involution. The present paper extends
that approach to infinite families of knots and to Weyl quotients of any genus.

As stated in \cite{BE}, the conjecture leaves some of its data free. The wave function depends on a base point and a theta characteristic,
and its term of order $\hb^0$ is not determined. For the knot $5_2$ no choice of a single base point works (\cref{prop:nobase}). So
the statement proved here is not \cite[Conj.~5.5]{BE} with a choice of its free data, but a modification of it: the base point is
replaced by a divisor with weights in $\frac12\Z$, some of which are negative from $6_1$ on. The first
purpose of this paper is a formulation that fixes all the data in terms of the knot. The second purpose is a proof for an infinite family
of knots, the twist knots $K_p=J(2,2p)$, and for a second one, the double twist knots $K(2,p)=J(3,2p)$ with $p\ne0,\pm1$, which we call
odd double twist knots.

The conjecture in question, \cite[Conj.~5.5]{BE}, says that $\Ahat$ annihilates the wave function, a formal series in $\hb$. Borot and
Eynard also conjecture that this series is the asymptotic expansion of the coloured Jones polynomials themselves as $n\to\infty$ with
$q^n$ fixed \cite[Conj.~5.6]{BE}. We do not address this second conjecture. The formal saddle-point expansions used below are defined
sheet by sheet, at one critical point of the summand; they do not say which critical points contribute to the sum, along which
integration cycle, or for which values of $u$.

\subsection{Weyl quotients}

The A-polynomial curve is invariant under the \emph{Weyl involution} $\iota\colon(x,y)\mapsto(x^{-1},y^{-1})$, with $x=M^2$ and $y=L$. For the
geometric component of a hyperbolic knot, its quotient $C'=C/\iota$ is birational to the geometric $\mathrm{PSL}_2(\C)$ character curve
(\cref{sec:BE-setting}), with $c=x+x^{-1}$ the trace of the square of the meridian. For the families below $C'$ occurs as the critical
curve of the cyclotomic multisums. Our first result reduces non-perturbative TR on $C$ to TR on $C'$.

Let $C$ be a compact Riemann surface with meromorphic functions $x,y$ and an involution $\iota$ with $\iota^*x=x^{-1}$, $\iota^*y=y^{-1}$.
Put $C'=C/\iota$, $c=x+x^{-1}$ and $y'=\log y/(x-x^{-1})$. Since $y'\,dc=\log y\,d\log x$, the spectral curve $(C',c,y')$ pulls back to
$(C,\log x,\log y)$.

\begin{introthm}[quotient theorem, \cref{thm:quot,thm:q-twisted,thm:bessel}]\label{thm:introA}
Assume \textup{(H1)--(H3)} of \cref{sec:q-setting}, in particular simple zeros of $d\log x$ and $dc$ away from $x=\pm1$ and $c=\pm2$,
respectively. Let $\chi'$ be a theta characteristic of $C'$ with $\theta'[\chi'](0)\ne0$, and let $W_+$
be the set of points of $C$ over $x=1$. Then $L_\chi=\pi^*L_{\chi'}\otimes\cO(W_+)$ is an even theta characteristic of $C$ with
$\theta[\chi](0)\ne0$, and the non-perturbative kernels satisfy
\[
	\mathsf K_\chi(z,w)=\Upsilon(z,w)\,\mathsf K'_{\chi'}(\pi z,\pi w),\qquad
	\Upsilon(z,w)^2=\frac{(x_zx_w-1)^2}{(x_z^2-1)(x_w^2-1)},
\]
to all orders in $\hb$. Hence $\frac12\pi_*\omega^{\rm np}_n(C;\chi)=\omega'^{\rm np}_n(C';\chi')$ for all $n\ge1$. The same holds for a flat
twist of the characteristic pulled back from $C'$ under the nonvanishing hypothesis of \cref{thm:q-twisted}, and for Bessel vertices under the hypotheses of \cref{thm:bessel}.
\end{introthm}

When $C'$ has genus zero, the right-hand side is ordinary TR on $\mathbb P^1$. The main new ingredient is a uniqueness theorem
(\cref{thm:U}): on any curve, a kernel with a given leading term, single-valued corrections and the loop equations with at most three
spectators is unique. The quotient theorem does not use any knot theory.

\subsection{A precise conjecture}

For a hyperbolic knot $K$ let $T_\mu$ be the adjoint Reidemeister torsion with respect to the meridian \cite{Porti}, a rational function on $C'$. We
define the \emph{base divisor} of $K$ as
\[
	D_K=\tfrac12\divisor(T_\mu)-\tfrac12\divisor(dc),
\]
a divisor with half-integer weights and degree $1-g(C')$ (\cref{def:DK}). It is the divisor determined by the one-loop invariant.
When $g(C')\ge1$ we complete it to $D_K+E$ with $E$ effective of degree $g(C')$ in general position. For fixed paths the
torsion then singles out a unique theta characteristic $\chi'_{K,E}$ (\cref{prop:centre}). This leads to the following conjecture, stated in
\cref{conj:BE} with the precise hypotheses.

\begin{introconj}[Borot--Eynard, precise form]\label{conj:introB}
Let $\psi'_{\chi',D}$ be the non-perturbative TR wave function of $(C',c,y')$ with base divisor $D=D_K+E$ and characteristic
$\chi'=\chi'_{K,E}$, with Bessel vertices at the double poles of $c$. Then $\Ahat\,(\psi'_{\chi',D}\circ\pi)=0$ to all orders in $\hb$.
\end{introconj}

For $g(C')=0$ it is a statement about TR on $\mathbb P^1$. Under the hypotheses of \cref{thm:reduction}, by the quotient theorem, it is equivalent to the corresponding statement for the
non-perturbative wave function of Borot and Eynard on $C$, with the lifted characteristic and the lifted base divisor (\cref{thm:reduction}).
With a single base point, the formula of Borot and Eynard on $C$ is the non-perturbative kernel of $C'$ (\cref{rem:133}).

\subsection{Twist knots}

The twist knots $K_p$, $p\in\Z\setminus\{0,1\}$, form the simplest infinite family of hyperbolic knots: $K_{-1}=4_1$, $K_2=5_2$, $K_{-2}=6_1$, $K_3=7_2$,
$K_{-3}=8_1$, $K_4=9_2$. Their character varieties are rational, $C'_p=\mathbb P^1_\varsigma$, and they are the critical curves of
Masbaum's cyclotomic double sum. On $C'_p$ the function $c$ has degree $d=2p-1$ for $p\ge2$ and $2|p|$ for $p\le-1$. Let
\[
	D_p=\tfrac12(c)_\infty-\tfrac{d-2}2[o_\infty],
\]
where $o_\infty=\{\varsigma=\infty\}$.

\begin{introthm}[\cref{thm:tw-main,thm:Apoly,thm:twist-BE,prop:tw-torsion}]\label{thm:introC}
Let $p\in\Z\setminus\{0,1\}$.
\begin{enumerate}
\item The formal saddle-point expansion of Masbaum's double sum is $C(\hb)\,\psi_{D_p}$, where $\psi_{D_p}$ is the genus-zero TR wave
function of $C'_p$ with base divisor $D_p$ and $C(\hb)$ is a constant.
\item Every $q$-difference operator that annihilates this saddle-point expansion annihilates $\psi_{D_p}$ and the non-perturbative wave
function $\mathcal J_{D_p}$ of the A-polynomial curve $C_p$, which has genus $d-1$. This applies to an explicit operator of order $3|p|-1$
with $P'_pJ(K_p)=b_p$, to telescoping operators as in \cref{thm:B1gen}, and to the minimal recurrence of $J_n(K_p)$, by the AJ conjecture,
which is a theorem for these knots \cite{Le,LeTran}.
\item The adjoint torsion is $T_\mu=\pm\frac12c'(\varsigma)\mathsf N_{p-1}\mathsf M_p$ on $C'_p$. Hence $D_p=D_{K_p}$, and \cref{conj:introB}
holds for $K_p$.
\end{enumerate}
\end{introthm}

The hypotheses of the quotient theorem hold for every $p$ (\cref{thm:tw-ram}): the ramification of $c$ is simple because
$c=\varsigma+1/F$ with $F$ a polynomial with real simple zeros, and no branch value is $\pm2$ by a reduction modulo $2$. For $4_1$ the divisor $D_{-1}$ gives the same stable terms as Borot and Eynard's base point at a branch point
(\cref{rem:41-base}). For $5_2$ no single base point works (\cref{prop:nobase}).

\subsection{Odd double twist knots}

The double twist knots have cyclotomic triple-sum formulas, due to Lovejoy and Osburn \cite{LO1,LO2} after Lauridsen \cite{Lauridsen} and
Walsh \cite{Walsh}. We treat the odd family $K(2,p)$, $p\in\Z\setminus\{0,\pm1\}$, with $K(2,2)=6_2$, $K(2,-2)=7_3$ and $K(2,3)=8_2$. Their
character varieties are again rational, $C'=\mathbb P^1_s$, and they are the critical curves of the Lovejoy--Osburn triple sum. The function
$Z$ is the same as for the twist knots, and $c$ is obtained by applying twice the affine map that produces the twist-knot curve; it has degree
$d=3p-1$ for $p\ge2$ and $3|p|$ for $p\le-2$, and double poles at the $|p|-1$ zeros of $\mathsf M_p$. Let
\[
	D_{(2,p)}=\sum_{\mathsf M_p(s_0)=0}[s_0]+\tfrac12[s=2]+\big(\tfrac32-|p|\big)[s=\infty].
\]

\begin{introthm}[\cref{thm:dt-main,thm:dt-BE,prop:dt-torsion}]\label{thm:introD}
Let $p\in\Z\setminus\{0,\pm1\}$ and $K=K(2,p)$.
\begin{enumerate}
\item The formal saddle-point expansion of the Lovejoy--Osburn triple sum, without its prefactor $q^{p(1-N^2)}$, is $C(\hb)\,\psi_{(2,p)}$,
where $\psi_{(2,p)}$ is the genus-zero TR wave function of $C'$ with Bessel vertices at the double poles of $c$ and base divisor $D_{(2,p)}$.
\item Every $q$-difference operator that annihilates this expansion annihilates $\psi_{(2,p)}$. After conjugation by the prefactor it
annihilates the non-perturbative wave function of the A-polynomial curve $C$, which has genus $d-1$. This applies to an explicit operator
$P'_{(2,p)}$ (of order $14$ for $6_2$ and $18$ for $7_3$) and to telescoping operators as in \cref{thm:B1gen}, and by the AJ
conjecture, which is a theorem for these knots \cite{LeTran}, the minimal recurrence of $J_N(K)$ annihilates this wave function.
\item The adjoint torsion is $T_\mu=\pm\frac12c'(s)(s-2)\mathsf M_p^2$ on $C'$. Hence $D_{(2,p)}=D_K$, and \cref{conj:introB} holds for $K$.
\end{enumerate}
\end{introthm}

As for the twist knots, the hypotheses of the quotient theorem hold for every $p$; simple ramification is proved by an exact
elimination, together with an exact finite computation for $|p|<50$ (\cref{thm:dt-simple}). The new feature is at the double poles
of $c$. Two sheets of $C$ meet there with the same leading behaviour, and the wave function needs Bessel (BGW) vertices there, without which
the saddle-point expansion already differs from TR at order $\hb$. On the saddle side we do not use the recurrence at these points: taking
the two inner saddle expansions first, the outer sum gives a second-order equation with regular coefficients for each pair of sheets
separately (\cref{lem:dt-local}). Both sides then have the same Bessel normal form, which determines the principal parts order by order
(\cref{thm:bb}).

\subsection{Outline}

\Cref{sec:quot} proves the quotient theorem in any genus, without reference to knots. \Cref{sec:BE} defines the base divisor of a knot,
states the Borot--Eynard conjecture on the character variety, and proves that it is equivalent to the statement on the A-polynomial curve.
\Cref{sec:twist} proves the conjecture for twist knots. We first construct the curves and check the hypotheses of the quotient
theorem. We then prove the statement on the character variety, by comparing the saddle-point expansion of Masbaum's sum with TR, and
transfer it to the A-polynomial curve. \Cref{sec:dt} treats the odd double twist knots $K(2,p)$ and proves the conjecture for all of them. \Cref{app:checks} lists the computer
checks.

\subsection{Conventions}

Our $\hb$ is twice that of Borot and Eynard, $\hb=2\hb_{\rm BE}$, so that $q=e^{\hb}$. We write $x=q^n=e^u$, $c=x+x^{-1}$ and
$\widehat E=e^{\hb\partial_u}$, so that $\widehat E$ acts by $x\mapsto qx$. A \emph{formal} series is a series in $\hb$ whose coefficients
are functions on a curve, with no claim of convergence or of asymptotic meaning. We write $\exp\big(\sum_{k\ge0}\hb^{k-1}S_k\big)$ for a WKB
series, $S^{\rm sad}_k$ for the coefficients of a formal saddle-point expansion, and $j^D_\chi$ for the coefficients of a TR wave function with
base divisor $D$. A \emph{sheet} of $c$ over a generic value is one of the points of $C'$ over it.

\subsection{AI disclosure}

The results and proofs in this paper were obtained through back and forth interactions with the AI models Claude Opus 5.5 and Fable 5.2
(Anthropic). The paper was drafted in the same way. It was also refereed, reviewed and improved by Claude Opus 5.5, Fable 5.2
(Anthropic), GPT-6.2 Astra and GPT-6.3 Astra (OpenAI).

\section{The quotient theorem}\label{sec:quot}

In this section $C$ is a compact Riemann surface with two meromorphic functions $x,y$ and an involution $\iota$ that inverts both. We
show that non-perturbative topological recursion on $C$, at a suitable theta characteristic, is the pull-back of non-perturbative
topological recursion on the quotient $C'=C/\iota$, for the functions $c=x+x^{-1}$ and $y'=\log y/(x-x^{-1})$. The quotient $C'$ may have
any genus. Nothing in this section refers to knots. In \cref{sec:BE} the involution will be the Weyl involution of an A-polynomial
curve, and $C'$ will be the character variety.

We work with the determinantal description of non-perturbative TR due to Alexandrov, Bychkov, Dunin-Barkowski, Kazarian and Shadrin
\cite{ABDKS-np} (ABDKS below): the non-perturbative correlators are connected determinants of a kernel $\mathsf K$, and they satisfy the
loop equations. The theorem is a lifting formula $\mathsf K_\chi=\Upsilon\cdot\pi^*\mathsf K'_{\chi'}$. We prove it by showing that both
sides satisfy a list of properties that determine a kernel uniquely (\cref{thm:U}). The uniqueness theorem holds on any curve and does not
involve $\iota$: a kernel is determined by its leading term $S_\chi$ (a Szeg\H o kernel with $h^0(L_\chi)=0$), the single-valuedness of its
corrections, and the loop equations with at most three spectators.

\Cref{sec:q-setting} sets up the curve and the hypotheses and states the theorem. \Cref{sec:np} recalls the ABDKS kernel and proves that its
corrections are single valued (\cref{lem:K1}). \Cref{sec:char} constructs the lifted characteristic and computes the leading term.
\Cref{sec:q-LE} proves the loop equations with separated spectators, and \cref{sec:U} the uniqueness theorem. \Cref{sec:lift} shows that the
lifted kernel satisfies the loop equations, and \cref{sec:q-proof} proves the theorem. \Cref{sec:q-twisted} treats a general theta parameter,
and \cref{sec:bessel} adds Bessel vertices at double poles of $c$.

\subsection{Setting and statement}\label{sec:q-setting}

\subsubsection{The curve and the involution}
We assume:
\begin{enumerate}
\item[(H1)] $C$ is a compact connected Riemann surface, $x$ and $y$ are nonconstant meromorphic functions on $C$, and $\iota$ is a
holomorphic involution of $C$ such that $\iota^*x=x^{-1}$ and $\iota^*y=y^{-1}$.
\end{enumerate}
Let $\pi\colon C\to C'\coloneqq C/\iota$, and write $g=g(C)$, $g'=g(C')$; the genus $g'$ is arbitrary. The TR data of $C$ are
\[
	X=\log x,\qquad Y=\log y,\qquad \omega_{0,1}=Y\,dX .
\]
Let $R$ be the set of zeros of $dX=dx/x$. These are the ramification points of $x$ away from $x=0,\infty$, the key points of TR in the
sense of ABDKS. The function $Y$ enters only through its germs at the points of $R$. Put
\[
	c\coloneqq x+x^{-1},\qquad y'\coloneqq\frac{Y}{x-x^{-1}} ,
\]
both $\iota$-invariant (once $Y$ is chosen odd, see below), hence functions, or germs, on $C'$. We further assume:
\begin{enumerate}
\item[(H2)] the points of $R$ are simple zeros of $dX$, none lies over $x=\pm1$, and at each of them $y\ne0,\infty$ and $dy\ne0$;
\item[(H3)] the zeros of $dc$ on $C'$ are simple, $c\ne\pm2$ at each of them, and the germ $y'$ is holomorphic there with $dy'\ne0$.
\end{enumerate}

\subsubsection{Consequences}\label{sec:conseq}
Let $d=\deg c$ on $C'$. Since $c\circ\pi=x+x^{-1}$ has degree $2\deg x$ and $\pi$ has degree $2$, $\deg x=d$.

\emph{Fixed points.} A fixed point of $\iota$ has $x=x^{-1}$, so it lies over $x=\pm1$. Conversely, let $P$ lie over $x=\pm1$. Then
$c(\pi P)=\pm2$, so $\pi P$ is not a zero of $dc$ by (H3), and $c\mp2$ has a simple zero at $\pi P$. On $C$, $c\mp2=(x\mp1)^2/x$ vanishes
to even order at $P$; if $\pi$ were unramified at $P$ this order would be $1$. So $P$ is a fixed point, and $x\mp1$ has a simple zero at
$P$. Hence the fixed points of $\iota$ are the $2d$ points over $x=\pm1$. Write
\[
	W_\pm\coloneqq\text{the $d$ points over $x=\pm1$},\qquad W=W_++W_-,\qquad B_\pm=\pi(W_\pm),
\]
so $B_\pm$ are the simple zeros of $c\mp2$. By Riemann--Hurwitz, $2g-2=2(2g'-2)+2d$, that is,
\begin{equation}\label{eq:genus}
	g=2g'+d-1 .
\end{equation}

\emph{Key points.} No point of $R$ is fixed by $\iota$, by (H2), so $\pi$ is a local isomorphism near $R$. As $dc=(x-x^{-1})\,dX$ and
$x\ne\pm1$ on $R$, the map $\pi$ sends $R$ two to one onto the zeros of $dc$; conversely $dX=0$ at both preimages of a zero of $dc$, because
$x\ne\pm1$ there by (H3).

\emph{The germs of $Y$.} At one point of each pair $\{\tilde a,\iota\tilde a\}\subset R$ we fix a branch of $\log y$, and at the other we
take minus its pull-back by $\iota$. Then $\iota^*Y=-Y$, and since $\iota^*dX=-dX$, $\iota^*\omega_{0,1}=\omega_{0,1}$. The germ $y'$
descends to $C'$, and
\begin{equation}\label{eq:y'}
	y'\,dc=Y\,dX,\qquad \pi^*(y'\,dc)=\omega_{0,1},
\end{equation}
because $dc=(1-x^{-2})\,dx=(x-x^{-1})\,dX$. So $(C',c,y')$ is a spectral curve with key points the zeros of $dc$, in the standard setup
by (H3).

\emph{Fibres.} Let $x_0\notin\{0,\pm1,\infty\}$. The $x$-fibre over $x_0$ has $d$ points (with multiplicity), and $\iota$ maps it to the
fibre over $x_0^{-1}$, which is disjoint from it. So $\pi$ is injective on $x$-fibres, and maps the $x$-fibre over $x_0$ onto the $c$-fibre
over $x_0+x_0^{-1}$.

\subsubsection{Divisors}
We use four facts.
\begin{enumerate}
\item[(D1)] $\divisor(x\mp1)=W_\pm-(x)_\infty$. In particular $W_+\sim W_-\sim(x)_\infty$, and $2W_+\sim W$.
\item[(D2)] $K_C\cong\pi^*K_{C'}\otimes\cO(W)$: a pulled-back differential acquires a simple zero at each ramification point of $\pi$.
\item[(D3)] $s\coloneqq x-x^{-1}=(x-1)(x+1)/x$ is odd under $\iota$, and $\divisor s=W-\pi^*(c)_\infty$, because $(x)_\infty+(x)_0=\pi^*(c)_\infty$.
\item[(D4)] $\divisor(c-2)=B_+-(c)_\infty$ on $C'$.
\end{enumerate}

\subsubsection{Statement}
For a theta characteristic $\chi$ of a curve we write $L_\chi$ for its line bundle, $L_\chi^{\otimes2}\cong K$. The non-perturbative
kernel $\mathsf K_\chi$ and correlators $\omega^{\rm np}_n$ at a characteristic $\chi$ with $\theta[\chi](0)\ne0$ are defined in
\S\ref{sec:np}; on $C'$ we use the same objects for the data $(C',c,y')$, marked with a prime.

\begin{theorem}[quotient theorem]\label{thm:quot}
Assume \textup{(H1)--(H3)}. Let $\chi'$ be a theta characteristic of $C'$ with $\theta'[\chi'](0)\neq0$. Then:
\begin{enumerate}
\item $L_\chi\coloneqq\pi^*L_{\chi'}\otimes\cO(W_+)$ is a theta characteristic of $C$. It is even, and $\theta[\chi](0)\ne0$.
\item \emph{(lifting formula)} To all orders in $\hb$,
\[
	\mathsf K_\chi(z,w)=\Upsilon(z,w)\,\mathsf K'_{\chi'}(\pi z,\pi w),\qquad
	\Upsilon(z,w)^2=\frac{(x_zx_w-1)^2}{(x_z^2-1)(x_w^2-1)},
\]
where $x_z=x(z)$ and the branch of $\Upsilon$ is fixed in Definition~\ref{def:Ups}.
\item \emph{(quotient identity)} For all $n\ge1$, $\frac12\pi_*\omega^{\rm np}_n(C;\chi)=\omega'^{\rm np}_n(C';\chi')$ as formal series in
$\hb$, where $\frac12\pi_*$ is half the sum over the $2^n$ lifts of the $n$ arguments.
\end{enumerate}
\end{theorem}

In general $\omega^{\rm np}_n$ need not have a topological expansion \cite[\S3.1]{ABDKS-np}. Part (3) holds coefficient by coefficient
in $\hb^k$, including $k=-1$ for $n=1$ in the convention of \eqref{eq:np1}. When $g'=0$, $L_{\chi'}=\cO(-1)$, the theta
function of $C'$ is trivial, and $\omega'^{\rm np}_n$ are the ordinary correlators of TR on $C'\cong\mathbb P^1$.

\subsection{The non-perturbative kernel}\label{sec:np}

\subsubsection{Theta functions}\label{sec:theta}
Fix a symplectic basis $(\mathfrak A_j,\mathfrak B_j)$ of $H_1(C,\Z)$, the normalised holomorphic differentials $\eta_j$, the period
matrix $T$, the Abel map $A$ and the prime form $E$ \cite{Fay,ACGH}. The Bergman kernel $B$ is normalised on the $\mathfrak A$-cycles. We use:
\begin{itemize}
\item \emph{Riemann's theorem.} For a theta characteristic $\chi$, the order of vanishing of $\theta[\chi]$ at $0$ is $h^0(L_\chi)$, and
$h^0(L_\chi)\bmod2$ is the parity of $\chi$. So $\theta[\chi](0)\ne0$ if and only if $h^0(L_\chi)=0$, and then $\chi$ is even.
\item \emph{Szeg\H o kernel.} If $h^0(L_\chi)=0$,
\[
	S_\chi(z,w)=\frac{\theta[\chi]\big(A(w)-A(z)\big)}{\theta[\chi](0)\,E(z,w)}
\]
is the unique meromorphic section of $L_\chi\boxtimes L_\chi$ with a simple pole on the diagonal with residue $1$ and no other pole
(uniqueness: the difference of two such is in $H^0(L_\chi)\otimes H^0(L_\chi)=0$). It is antisymmetric, and in any local coordinate
$S_\chi(z,w)=\sqrt{dz\,dw}/(z-w)\,(1+O((z-w)^2))$.
\item \emph{Change of characteristic.} For $\chi=(\mu,\nu)$ and $\delta=(\mu,\nu')$ with the same first component,
$\theta[\chi](v)=\theta[\delta](v+\nu-\nu')$ by termwise comparison. If $\mu\ne0$ one may choose $\delta$ odd.
\end{itemize}

\subsubsection{The ABDKS kernel}\label{sec:ABDKS}
Let $(C,X,Y)$ be in the standard setup: $dX$ meromorphic with simple zeros $R$, and germs $Y$ at $R$ with $dY\ne0$. TR produces correlators
$\omega^{(g)}_m$, $2g-2+m>0$, normalised on the $\mathfrak A$-cycles, with poles only at $R$ and zero residues. Put
$\omega_m=\sum_{2g-2+m>0}\hb^{2g-2+m}\omega^{(g)}_m$.
Let $\Theta^*=\theta[\delta]$ be a theta function and $\bw\in\C^g$ with $\Theta^*(\bw)\ne0$.
In genus zero set $\Theta^*=1$ and omit all period derivatives. The ABDKS kernel \cite[Def.~3.1 with
$n=1$, and \S3.4 for the choice of characteristic]{ABDKS-np}, which goes back to Borot--Eynard \cite{BE}, is
\begin{equation}\label{eq:K}
	\mathsf K(z^+,z^-)=\frac{e^{\hb^{-1}\int_{z^-}^{z^+}\omega_{0,1}}}{E(z^+,z^-)}\cdot
	\frac{\exp\big(\sum_{m\ge1}\frac1{m!}\,\omega_m[\mathcal D,\dots,\mathcal D]\big)\,\Theta^*\big(\bw+A(z^+)-A(z^-)\big)}
	{\exp\big(\sum_{m\ge1}\frac1{m!}\,\omega_m[\mathcal D_0,\dots,\mathcal D_0]\big)\,\Theta^*(\bw)} .
\end{equation}
Here $\mathcal D_0=\frac1{2\pi i}\sum_j\oint_{\mathfrak B_j}\cdot\;\partial_{\bw_j}$ and $\mathcal D=\mathcal D_0+\int_{z^-}^{z^+}$: each argument of
$\omega_m$ is either integrated over a $\mathfrak B$-cycle together with the corresponding derivative in $\bw$, or integrated from $z^-$ to
$z^+$. The non-perturbative correlators are the connected determinants
\begin{equation}\label{eq:det}
\begin{gathered}
	\omega^{\rm np}_n(z_1,\dots,z_n)=\det{}^\circ\big\|\mathsf K(z_i,z_j)\big\|_{i,j=1}^n\quad(n\ge2),\\
	\omega^{\rm np}_1(z)=\lim_{w\to z}\Big(\mathsf K(z,w)-\frac{\sqrt{dX(z)\,dX(w)}}{X(z)-X(w)}\Big),
\end{gathered}
\end{equation}
where $\det^\circ$ is the sum over the cyclic permutations with a single cycle, each weighted by its sign and by the product of kernel values
along the cycle. For $n\ge2$ the identification with the non-perturbative correlators of ABDKS follows from their
determinantal formula \cite[\S3.4]{ABDKS-np}. For $n=1$ we retain the classical term, which is excluded in
\cite[Lemma~3.2 and Rem.~3.3]{ABDKS-np}.

\begin{definition}[kernel at a characteristic]\label{def:Kchi}
Let $\chi$ be a characteristic with $\theta[\chi](0)\ne0$. Take $\Theta^*=\theta[\chi]$ and $\bw=0$ in \eqref{eq:K} to obtain
$\mathsf K_\chi$. Equivalently, one can take $\Theta^*=\theta[\delta]$ and $\bw=\nu-\nu'$ as in \S\ref{sec:theta}.
Its correlators are $\omega^{\rm np}_n(C;\chi)$.
\end{definition}

Locally we read $\int_w^z\omega_{0,1}$ as $F(z)-F(w)$ for a primitive $F$. When only germs are given, identities of kernels
are understood after removal of this common exponential, and the classical one-form is compared on the given germs.
In closed cycles of length at least two the exponentials cancel. Near the diagonal the kernel is
$e^{\hb^{-1}(F(z)-F(w))}\big(\sqrt{dz\,dw}/(z-w)+O(1)\big)$, so the limit in \eqref{eq:det} gives
\begin{equation}\label{eq:np1}
	\omega^{\rm np}_1=\hb^{-1}\omega_{0,1}+O(\hb^0) .
\end{equation}
So $\omega^{\rm np}_1$ contains the classical term, and a generating function built from the $\omega^{\rm np}_m$, $m\ge1$, needs no separate
factor $e^{\hb^{-1}\int\omega_{0,1}}$.

\subsubsection{Single-valuedness of the corrections}

\begin{lemma}[the corrections of the ABDKS kernel]\label{lem:K1}
Write
\[
	\mathsf K=e^{\hb^{-1}\int_{z^-}^{z^+}\omega_{0,1}}\Big(S_{\bw}(z^+,z^-)+\sum_{m\ge1}\hb^m\mathsf K_m(z^+,z^-)\Big),\quad
	S_{\bw}(z^+,z^-)=\frac{\Theta^*(\bw+A(z^+)-A(z^-))}{E(z^+,z^-)\,\Theta^*(\bw)} .
\]
Then $f_m\coloneqq\mathsf K_m/S_{\bw}$ is a single-valued meromorphic function on $C\times C$. It vanishes on the diagonal, and its poles lie
on $(R\times C)\cup(C\times R)$ and on the zero divisor of $S_{\bw}$, along which $\mathsf K_m=S_{\bw}f_m$ is regular. In particular, for
$\mathsf K_\chi$ we have $S_{\bw}=S_\chi$ (since $\theta[\delta](v+\nu-\nu')=\theta[\chi](v)$ and $\theta[\chi]$ is even), and each $\mathsf K_m$
is a meromorphic section of $L_\chi\boxtimes L_\chi$, regular on the diagonal, with poles only on $(R\times C)\cup(C\times R)$.
\end{lemma}

\begin{proof}
Dividing \eqref{eq:K} by $e^{\hb^{-1}\int\omega_{0,1}}S_{\bw}$ gives
\[
	1+\sum_m\hb^mf_m=\frac{\exp\big(\sum\frac1{m!}\omega_m[\mathcal D,\dots]\big)\Theta^*(v)}{\Theta^*(v)}
	\cdot\frac{\Theta^*(\bw)}{\exp\big(\sum\frac1{m!}\omega_m[\mathcal D_0,\dots]\big)\Theta^*(\bw)},
\]
where $v=\bw+A(z^+)-A(z^-)$.
\emph{Monodromy.} Move $z^+$ around a cycle; $z^-$ is similar. Around $\mathfrak A_j$, $v$ shifts by a lattice vector, which multiplies
$\Theta^*(v)$ by a constant sign, and $\int_{z^-}^{z^+}\omega_m$ shifts by $\oint_{\mathfrak A_j}\omega_m=0$. Around $\mathfrak B_j$,
$\Theta^*(v)$ becomes $\kappa_je^{-2\pi iv_j}\Theta^*(v)$ with a constant $\kappa_j$. Commuting $\partial_{\bw}$ through $e^{-2\pi i\bw_j}$
replaces $\partial_{\bw_j}$ by $\partial_{\bw_j}-2\pi i$, that is, $\mathcal D_0$ by $\mathcal D_0-\oint_{\mathfrak B_j}$, while
$\int_{z^-}^{z^+}$ becomes $\int_{z^-}^{z^+}+\oint_{\mathfrak B_j}$. So $\mathcal D$ is unchanged, and the numerator of the first fraction
acquires exactly the factor $\kappa_je^{-2\pi iv_j}$ of its denominator. The second fraction does not depend on $z^\pm$. Hence every $f_m$
is single valued.

\emph{Poles and diagonal.} The integrals $\int_{z^-}^{z^+}\omega^{(g)}_m$ have poles only when $z^\pm\in R$, so the numerator of the first
fraction is holomorphic off $(R\times C)\cup(C\times R)$. Therefore the poles of $f_m$ lie there and along the zeros of $\Theta^*(v)$, and
$S_{\bw}f_m$ is regular along the latter. At $z^+=z^-$, $\int_{z^-}^{z^+}=0$, so $\mathcal D=\mathcal D_0$ and the quotient is $1$; it is
holomorphic near the diagonal off $R$, so $f_m=O(z^+-z^-)$ and $\mathsf K_m=S_{\bw}f_m$ is regular on the diagonal.
\end{proof}

\subsubsection{Loop equations}\label{sec:LEdef}
For $\tilde a\in R$, a point $z$ near $\tilde a$ and a formal parameter $u$, let $z'$ run over the two points of the $X$-fibre of $z$ near
$\tilde a$, and put $z'^\pm\coloneqq e^{\pm\frac{u\hb}2\partial_X}z'$, the points on the sheet of $z'$ with $X(z'^\pm)=X(z')\pm\frac{u\hb}2$. A
\emph{fibre sum at $\tilde a$} is a sum over the two points $z'$.

\begin{definition}[loop equations]\label{def:LE}
A kernel $\mathsf K$ satisfies the \emph{loop equations} at $\tilde a\in R$ with $n$ spectators if, for generic
$z_1,\dots,z_n$ away from $R$ and the local fibre over $X(\tilde a)$, every coefficient of $u^k$ of
\begin{equation}\label{eq:LE}
	\sum_{z'}\det{}^\circ\big\|\mathsf K(z'^+,z'^-;z_1,\dots,z_n)\big\|
\end{equation}
is holomorphic in $X(z)$ at $X(\tilde a)$. Here the matrix has rows $(z'^+,z_1,\dots,z_n)$ and columns $(z'^-,z_1,\dots,z_n)$, and $u$-coefficients
are taken after pull-back and Taylor expansion along the sheet (for $n=0$ the expression is a Laurent series in $u$).
We express the resulting one-form in units of $dX$, and the identities are meromorphic in the spectators.
In a coordinate $\zeta$ with $X-X(\tilde a)=\zeta^2$ the derivation along the sheet is
$\partial_X=(2\zeta)^{-1}\partial_\zeta$. The fibre sum of the two meromorphic coefficients is a Laurent series in $\zeta^2$,
and the condition is that it has no polar part.
\end{definition}

This formulation follows from \cite[Thm.~3.7 and \S3.4]{ABDKS-np}. Taking the connected part of the determinant
selects the single cycles. Specialising the spectator shifts to zero and multiplying by $e^{uY}$ cancels the
normalisation of the remaining shifted pair in \cite[Lemma~3.2]{ABDKS-np}. The resulting coefficients belong to
$\Xi_{\tilde a}$, i.e.\ in $D=f(\zeta)\,d\zeta$ the polar part of $f$ is even (the polar part of $D$ is
\emph{anti-invariant}). This is equivalent to holomorphy of the fibre sum. For $n=0$ the coefficient of $u^{-1}$
is $dX/\hb$ on each sheet and causes no pole in $X$. The argument in \cite[\S4.2]{ABDKS-np} applies for any
characteristic: the theta derivatives occur only as coefficients in operations on spectator variables.

The following elementary lemma is used repeatedly.

\begin{lemma}[holomorphy from fibre sums]\label{lem:fibre}
Let $\tilde a\in R$ with $dY\ne0$ at $\tilde a$, and let $D$ be a meromorphic differential near $\tilde a$ with poles at most at $\tilde a$. If
the fibre sums at $\tilde a$ of $D$ and of $YD$ are holomorphic in $X$ at $X(\tilde a)$, then $D$ is holomorphic at $\tilde a$.
\end{lemma}

\begin{proof}
Write $D=f(\zeta)\,d\zeta$ with $X-X(\tilde a)=\zeta^2$, so that the deck involution is $\zeta\mapsto-\zeta$ and $dX=2\zeta\,d\zeta$. The fibre
sum of $D$ is $\frac{f(\zeta)-f(-\zeta)}{2\zeta}\,dX$, which is holomorphic in $X$ exactly when the odd part of $f$ is holomorphic. So the
polar part of $f$ is even, $\sum_{K\ge1}\alpha_K\zeta^{-2K}$. In the same way the odd part of $Yf$ is holomorphic. Write
$Y=Y_0+Y_1\zeta+Y_2\zeta^2+\cdots$ with $Y_1\ne0$. If some $\alpha_K\ne0$, let $K_{\max}$ be the largest; the coefficient of $\zeta^{1-2K_{\max}}$ in
the odd part of $Yf$ is $Y_1\alpha_{K_{\max}}\ne0$, a contradiction.
\end{proof}

\subsubsection{Logarithms in \texorpdfstring{$y'$}{y'}}\label{sec:logs}
On $C'$ the germ $y'$ is only defined near the zeros of $dc$, and $dy'$ is not a global meromorphic differential. The results of ABDKS
nevertheless apply to $(C',c,y')$. Fix $N\ge1$. By Riemann--Roch there is a meromorphic function $\hat y$ on $C'$ whose $N$-jet at each
zero of $dc$ equals that of $y'$, with poles only at an auxiliary point that is not a zero of $dc$. For $N$ large $(C',c,\hat y)$ is in the
standard setup, and its correlators $\omega'^{(g)}_m$, $2g-2+m>0$ (hence also their $\mathfrak B$-periods), agree with those of $y'$ for
$2g-2+m$ below a bound tending to infinity with $N$, since TR uses only finite jets of $y'$ at the key points. The kernel \eqref{eq:K} at a
given order in $\hb$, with its exponential factor removed, involves finitely many correlators, so Lemma~\ref{lem:K1} and the determinantal
formula transfer to $y'$. In the loop equations the exponential factor enters through
$\hb^{-1}\int_{z'^-}^{z'^+}y'dc=uy'+\sum_{r\ge1}\frac{(u\hb)^{2r}u}{2^{2r}(2r+1)!}\partial_c^{2r}y'$, and replacing $y'$ by $\hat y$ changes a given
coefficient of $u^k\hb^m$ by terms vanishing at the key point to an order that tends to infinity with $N$. So the loop equations transfer as
well. The same applies to $(C,X,Y)$, where $Y=\log y$ is also multivalued.

\subsection{The lifted characteristic and the leading term}\label{sec:char}

\begin{lemma}\label{lem:h0}
For every line bundle $M$ on $C'$, $h^0\big(C,\pi^*M\otimes\cO(W_+)\big)=2\,h^0(C',M)$.
\end{lemma}

\begin{proof}
The involution acts on $H^0(C,\pi^*M(W_+))$, because $\pi^*M$ and $W_+$ are $\iota$-invariant, and a section splits into an even and an odd
part, each satisfying the same bound on its divisor. An even meromorphic section is $\pi^*\mu$ and an odd one is $s\,\pi^*\mu$, with $\mu$ a
meromorphic section of $M$ and $s$ as in (D3). At $P\in W$, $\pi^*\mu$ has order $2\operatorname{ord}_{\pi P}\mu$ and $s$ has a simple zero.
\begin{itemize}
\item \emph{Even part.} We need $\pi^*\divisor\mu+W_+\ge0$. At $P\in W_+$ this is $2\operatorname{ord}\mu+1\ge0$, i.e.\
$\operatorname{ord}\mu\ge0$. So $\mu\in H^0(C',M)$.
\item \emph{Odd part.} We need $\divisor s+\pi^*\divisor\mu+W_+\ge0$. At $P\in W_+$: $2\operatorname{ord}\mu+2\ge0$; at $P\in W_-$:
$2\operatorname{ord}\mu+1\ge0$; at a pole of $c$, where $\pi$ is unramified: $\operatorname{ord}\mu\ge\operatorname{ord}(c)_\infty$; elsewhere
$\operatorname{ord}\mu\ge0$. So $\mu\in H^0\big(C',M(B_+-(c)_\infty)\big)$, and $B_+-(c)_\infty$ is principal by (D4).
\end{itemize}
Each part is isomorphic to $H^0(C',M)$.
\end{proof}

\begin{proposition}[the lifted characteristic]\label{prop:char}
Let $\chi'$ be a theta characteristic of $C'$ and $L_\chi=\pi^*L_{\chi'}(W_+)$. Then $L_\chi^{\otimes2}\cong K_C$, $h^0(L_\chi)=2h^0(L_{\chi'})$,
and $\chi'\mapsto\chi$ is injective. In particular $\chi$ is even, and $\theta[\chi](0)\ne0$ if and only if $\theta'[\chi'](0)\ne0$.
\end{proposition}

\begin{proof}
$L_\chi^{\otimes2}=\pi^*K_{C'}(2W_+)\cong\pi^*K_{C'}(W)\cong K_C$ by (D1), (D2). The dimension is Lemma~\ref{lem:h0}, and parity and
non-vanishing follow from Riemann's theorem. For injectivity, if $M\in\operatorname{Pic}^0(C')$ and $\pi^*M$ is trivial,
Lemma~\ref{lem:h0} applied to $M$ and $\cO_{C'}$ gives $h^0(M)=1$. Thus $M$ is trivial.
\end{proof}

So $2^{2g'}$ of the $2^{2g}$ characteristics of $C$ are lifts, and an odd $\chi'$ lifts to an even $\chi$ whose theta constant vanishes.
From now on $\theta'[\chi'](0)\ne0$. For $Z\in C'$ let $E_Z$ be the divisor of zeros of $S'_{\chi'}(Z,\cdot)$; it is effective of degree
$g'$, and $\cO(E_Z)\cong L_{\chi'}(Z)$ because $h^0(L_{\chi'}(Z))=1$. For $z\in C$ let $\{z,\tilde w_1,\dots,\tilde w_{d-1}\}$ be its $x$-fibre.

\begin{proposition}[the leading term]\label{prop:h0}
For $z$ outside a finite set, the divisor of $S_\chi(z,\cdot)$ is $\iota\tilde w_1+\dots+\iota\tilde w_{d-1}+\pi^*E_{\pi z}-z$. Moreover,
\[
	S_\chi(z,w)^2=\frac{(x_zx_w-1)^2}{(x_z^2-1)(x_w^2-1)}\;S'_{\chi'}(\pi z,\pi w)^2 .
\]
\end{proposition}

\begin{proof}
Put $D'_z=\sum_i\iota\tilde w_i+\pi^*E_{\pi z}$, effective of degree $(d-1)+2g'=g$. The divisor $\iota z+\sum_i\iota\tilde w_i$ is the $x$-fibre over
$x_z^{-1}$, so it is linearly equivalent to $(x)_\infty\sim W_+$ (D1); moreover $z+\iota z=\pi^*(\pi z)$ and $E_{\pi z}-\pi z\sim L_{\chi'}$. Hence
$D'_z-z\sim W_+-\pi^*(\pi z)+\pi^*E_{\pi z}\sim W_++\pi^*L_{\chi'}=L_\chi$. Since $h^0(L_\chi)=0$, $h^0(L_\chi(z))\le1$; the nonzero section
$S_\chi(z,\cdot)$ shows that it is $1$, and its divisor is the unique effective divisor in $|L_\chi(z)|$, namely $D'_z$.

For the identity, compare divisors in $w$. The function $(x_zx_w-1)^2/(x_w^2-1)$ has divisor $2\iota z+2\sum_i\iota\tilde w_i-W$: the
numerator vanishes doubly on the fibre over $x_z^{-1}$ and has double poles at $(x)_\infty$, and $(x_w^2-1)^{-1}$ has simple poles at $W$ and
double zeros at $(x)_\infty$. The differential $\pi^*\big(S'_{\chi'}(\pi z,\cdot)^2\big)$ has divisor $\pi^*(2E_{\pi z}-2\pi z)+W$ by (D2). The
product has divisor $2D'_z-2z$, the divisor of $S_\chi(z,\cdot)^2$. Two meromorphic differentials with the same divisor are proportional.
Near $w=z$, $\pi$ is a local isomorphism and the rational factor tends to $1$, so both have the double pole $dz\,dw/(z-w)^2$ with coefficient
$1$, and the constant is $1$. The identity holds for $z$ in a dense open set, hence for all $z$.
\end{proof}

\begin{definition}[the lifting factor]\label{def:Ups}
$\Upsilon(z,w)\coloneqq S_\chi(z,w)/S'_{\chi'}(\pi z,\pi w)$.
\end{definition}

By Proposition~\ref{prop:h0}, $\Upsilon$ is, locally on $C\times C$, a branch of $(x_zx_w-1)\big/\sqrt{(x_z^2-1)(x_w^2-1)}$. It has the
following properties.
\begin{enumerate}
\item[(Y1)] $\Upsilon$ is symmetric, $\Upsilon(z,z)=1$, and $\Upsilon(z,w)=1+O((z-w)^2)$ near the diagonal off $W$. Indeed, $S_\chi$ and $S'_{\chi'}$
are antisymmetric with residue $1$ and $\pi$ is a local isomorphism off $W$; a symmetric function equal to $1$ on the diagonal has no linear term.
\item[(Y2)] Since $c_a-c_b=(x_a-x_b)(x_ax_b-1)/(x_ax_b)$, locally
\begin{equation}\label{eq:Ups-c}
	\frac{\Upsilon(a,b)}{c_a-c_b}=\frac{\upsilon(a)\,\upsilon(b)}{x_a-x_b},\qquad \upsilon(a)^2=\frac{x_a^2}{x_a^2-1},
\end{equation}
with branches of $\upsilon$ determined, up to a common sign, by the branch of $\Upsilon$.
\item[(Y3)] \emph{Rational normalisation.} Put $\widehat\Upsilon(a,b)\coloneqq\dfrac{x_ax_b-1}{(x_a+1)(x_b-1)}$. Substituting $x\mapsto x^{-1}$,
\begin{equation}\label{eq:Ups-rat}
	\widehat\Upsilon(\iota a,\iota b)=\widehat\Upsilon(a,b),\qquad\widehat\Upsilon(\iota a,b)=\widehat\Upsilon(a,\iota b)=\frac{x_b-x_a}{(x_a+1)(x_b-1)} .
\end{equation}
\item[(Y4)] \emph{Cycle products.} For points $a_1,\dots,a_n$ ($n\ge2$, indices mod $n$),
\[
	\prod_i\Upsilon(a_i,a_{i+1})=\prod_i\widehat\Upsilon(a_i,a_{i+1}) .
\]
Indeed, $\prod_iS_\chi(a_i,a_{i+1})$ and $\prod_iS'_{\chi'}(\pi a_i,\pi a_{i+1})$ are single-valued meromorphic $n$-differentials on $C^n$ (each
point occurs in two factors, and $L^{\otimes2}=K$), so their ratio $\prod_i\Upsilon(a_i,a_{i+1})$ is a single-valued meromorphic function on
$C^n$. Its square equals $\prod_i\widehat\Upsilon(a_i,a_{i+1})^2$, because $\widehat\Upsilon(a,b)^2=\Upsilon(a,b)^2h(a)/h(b)$ with
$h=(x-1)/(x+1)$ and the factors of $h$ cancel around the cycle. On the connected space $C^n$ the ratio is therefore $\pm\prod\widehat\Upsilon$
with a constant sign; when all points come together off $W$ both sides tend to $1$, so the sign is $+$.
\end{enumerate}
For $x_z\notin\{0,\pm1,\infty\}$ and $w=\iota z$, $x_zx_w-1=0$, so $\Upsilon(z,\iota z)=0$; this cancels the pole of $S'_{\chi'}(\pi z,\pi w)$ there.

\subsection{Loop equations with separated spectators}\label{sec:q-LE}

In the loop equations every cycle of the connected determinant passes through the summed point once, entering it through a factor
$\mathsf K(z'^+,z_i)$ and leaving it through a factor $\mathsf K(z_l,z'^-)$. We show that the two-factor fibre sums are regular separately.

\begin{definition}[two-factor fibre sums]\label{def:twofactor}
For points $a,b$ and $z$ near $\tilde a\in R$,
\[
	\mathcal F(b,a;z,u)\coloneqq\sum_{z'}\mathsf K(z'^+,b)\,\mathsf K(a,z'^-),\qquad
	\mathcal F=e^{\hb^{-1}\int_b^a\omega_{0,1}}\,\widetilde{\mathcal F}(b,a;z,u).
\]
\end{definition}

\begin{theorem}[loop equations with separated spectators]\label{thm:LEstar}
Let $\mathsf K(z,w)=e^{\hb^{-1}\int_w^z\omega_{0,1}}\big(\mathsf K_0(z,w)+\sum_{m\ge1}\hb^m\mathsf K_m(z,w)\big)$ be a kernel on a curve with key points
$R$, where $\mathsf K_0$ has a simple pole on the diagonal with residue $1$, the $\mathsf K_m$, $m\ge1$, are regular on the diagonal, and all
other poles of the $\mathsf K_m$, $m\ge0$, lie where an argument is in $R$. Let $\tilde a\in R$, and assume the loop equations at $\tilde a$
with $n\le3$ spectators. Then for generic $a,b$ away from $R$ and not over $X(\tilde a)$ and all $k$, the coefficient of $u^k$ of $\widetilde{\mathcal F}(b,a;z,u)$ is
holomorphic in $X(z)$ at $X(\tilde a)$.
\end{theorem}

\begin{proof}
\emph{Step 1: polar parts.} Fix a coordinate $\zeta$ at $\tilde a$ with $X=X(\tilde a)+\zeta^2$. The exponential factors in each summand of
$\mathcal F$ multiply to $e^{\hb^{-1}\int_{z'^-}^{z'^+}\omega_{0,1}}e^{\hb^{-1}\int_b^a\omega_{0,1}}$, and the first is
$\exp\big(uY+\frac{u^3\hb^2}{24}\partial_X^2Y+\cdots\big)$, a series in $u$ and $\hb$ whose coefficients are polynomials in the
derivatives $\partial_X^jY$. On the sheet they are meromorphic near $\tilde a$, with a pole at $\tilde a$ in general: since
$\partial_X=\frac1{2\zeta}\partial_\zeta$, already $\partial_X^2Y$ has a pole of order three when $dY\ne0$. So every coefficient of
$\widetilde{\mathcal F}(b,a;z,u)$ in $u$ and $\hb$ is the fibre sum of a function meromorphic in $\zeta$, a Laurent series in $\zeta^2$.
Let $\mathfrak p(b,a)$ be the polar part of $\widetilde{\mathcal F}(b,a;z,u)$ at $\zeta=0$, a series in $u,\hb$ with coefficients in
$\zeta^{-2}\C[\zeta^{-2}]$. We show $\mathfrak p\equiv0$. In each cycle of \eqref{eq:LE} the factors
not containing the summed point are constant in $z$. Write $\mathsf K_{ij}=\mathsf K(z_i,z_j)$ and $\widetilde{\mathsf K}_{ij}$ for the same
without exponential factor. For $n=1$ with spectator $a$ the connected determinant is $-\mathsf K(z'^+,a)\mathsf K(a,z'^-)$, so
\begin{equation}\label{eq:LE1}
	\mathfrak p(a,a)=0 .
\end{equation}
For $n=2$ the two $3$-cycles have sign $+1$ and equal exponential factors, so
\begin{equation}\label{eq:LE2}
	\mathfrak p(z_1,z_2)\widetilde{\mathsf K}_{12}+\mathfrak p(z_2,z_1)\widetilde{\mathsf K}_{21}=0 .
\end{equation}
For $n=3$ the six $4$-cycles $\mathsf K(z'^+,z_i)\mathsf K_{il}\mathsf K_{lm}\mathsf K(z_m,z'^-)$ have sign $-1$, and
\begin{equation}\label{eq:LE3}
	\sum_{(i,l,m)}\mathfrak p(z_i,z_m)\widetilde{\mathsf K}_{il}\widetilde{\mathsf K}_{lm}=0,
\end{equation}
summed over the orderings of $\{1,2,3\}$.

\emph{Step 2: a cocycle.} Drop the tildes. Using \eqref{eq:LE2} to express $\mathfrak p(z_2,z_1)$, $\mathfrak p(z_3,z_1)$, $\mathfrak p(z_3,z_2)$
in \eqref{eq:LE3}, and putting $\Delta=\mathsf K_{12}\mathsf K_{23}\mathsf K_{31}-\mathsf K_{13}\mathsf K_{32}\mathsf K_{21}$, a direct computation gives
\[
	\Delta\Big(-\frac{\mathfrak p(z_1,z_2)}{\mathsf K_{21}}+\frac{\mathfrak p(z_1,z_3)}{\mathsf K_{31}}-\frac{\mathfrak p(z_2,z_3)}{\mathsf K_{32}}\Big)=0 .
\]
Near the triple diagonal $\mathsf K_0$ behaves like a Cauchy kernel, so the $\hb^0$ part of $\Delta$ has leading singularity
$2/((z_1-z_2)(z_2-z_3)(z_3-z_1))$; hence $\Delta$ is invertible over the field of meromorphic germs in the spectators, as a series in $\hb$ and the bracket vanishes. With
$\tau(b,a)\coloneqq\mathfrak p(b,a)/\widetilde{\mathsf K}(a,b)$ this says $\tau(z_1,z_3)=\tau(z_1,z_2)+\tau(z_2,z_3)$, and \eqref{eq:LE2} says
$\tau(z_2,z_1)=-\tau(z_1,z_2)$. Fixing $z_0$ and $\nu(b)\coloneqq\tau(b,z_0)$, we get $\tau(b,a)=\nu(b)-\nu(a)$, that is,
\begin{equation}\label{eq:cob}
	\mathfrak p(b,a)=\big(\nu(b)-\nu(a)\big)\widetilde{\mathsf K}(a,b).
\end{equation}

\emph{Step 3: continuity.} Fix $a_0$ not over $X(\tilde a)$ and not in $R$, and $z_0$ with $\mathsf K_0(z_0,\cdot)$ nonzero near $a_0$. For $z$
in a punctured neighbourhood of $\tilde a$, $\widetilde{\mathcal F}(b,a;z,u)$ is holomorphic in $(b,a)$ near $(a_0,a_0)$ (its singularities in
these variables are at $b=z'^+$, $a=z'^-$ and at $R$), and its Laurent coefficients in $\zeta$ are contour integrals, so $\mathfrak p$ is
holomorphic near $(a_0,a_0)$, and so is $\nu(b)=\mathfrak p(b,z_0)/\widetilde{\mathsf K}(z_0,b)$. By \eqref{eq:LE1}, $\mathfrak p(b,a)\to0$ as
$(b,a)\to(a_0,a_0)$. On the other hand $\widetilde{\mathsf K}(a,b)=\sqrt{da\,db}/(a-b)+O(1)$, the pole coming from $\mathsf K_0$ alone, so the
right side of \eqref{eq:cob} tends to $-\nu'(a_0)\,da_0$. Hence $\nu'\equiv0$ at every order and for every Laurent coefficient, $\nu$ is
constant, and $\mathfrak p\equiv0$.
\end{proof}

\subsection{Uniqueness}\label{sec:U}

\begin{theorem}[uniqueness]\label{thm:U}
Let $C$ be a compact Riemann surface with a meromorphic differential $dX$ whose zeros $R$ are simple, and germs $Y$ at $R$ with $dY\ne0$.
Let $\chi$ be a theta characteristic with $h^0(L_\chi)=0$. Let $\mathsf K^1,\mathsf K^2$ be kernels such that, for $i=1,2$:
\begin{enumerate}
\item[(U2)] $\mathsf K^i(z,w)=e^{\hb^{-1}\int_w^z\omega_{0,1}}\big(S_\chi(z,w)+\sum_{m\ge1}\hb^m\mathsf K^i_m(z,w)\big)$, each $\mathsf K^i_m$ a meromorphic
section of $L_\chi\boxtimes L_\chi$, regular on the diagonal, with poles only on $(R\times C)\cup(C\times R)$;
\item[(U3)] $\mathsf K^i$ satisfies the loop equations at every point of $R$ with $0\le n\le3$ spectators.
\end{enumerate}
Then $\mathsf K^1=\mathsf K^2$.
\end{theorem}

\begin{proof}
Induction on $m$: assume $\mathsf K^1_{m'}=\mathsf K^2_{m'}$ for $m'<m$, and put $\delta=\mathsf K^1_m-\mathsf K^2_m$, $S=S_\chi$.

\emph{Step 1: the diagonal.} $\delta(z,z)$ is a holomorphic differential on $C$. Off $R$ this is (U2). At $\tilde a\in R$, consider the loop
equation without spectators. The difference of the two kernels at $(z'^+,z'^-)$ is
$e^{uY+O(u^3\hb^2)}\sum_{m'\ge m}\hb^{m'}\delta_{m'}(z'^+,z'^-)$, with $\delta_{m'}(z'^+,z'^-)=\delta_{m'}(z',z')+O(u\hb)$ since $\delta_{m'}$ is
regular on the diagonal. Its coefficients of $u^0\hb^m$ and $u^1\hb^m$ are $\delta(z,z)$ and $Y\delta(z,z)$ (the term from the shift involves
$\delta_{m-1}=0$). Both have holomorphic fibre sums, so $\delta(z,z)$ is holomorphic at $\tilde a$ by Lemma~\ref{lem:fibre}.

\emph{Step 2: separated spectators.} Let $\tilde a\in R$ and generic $a,b$ away from $R$ and not over $X(\tilde a)$, and put
\[
	P_{ab}(z)\coloneqq\delta(z,b)\,S(a,z)+S(z,b)\,\delta(a,z).
\]
Both kernels satisfy the hypotheses of Theorem~\ref{thm:LEstar}, so for each of them every $[u^k]\widetilde{\mathcal F}(b,a;z,u)$ is holomorphic
at $X(\tilde a)$. In the difference at order $\hb^m$, every term involving a shift $z'^\pm$ (which brings a power of $\hb$ with each power of
$u$) or the $O(u^3\hb^2)$ part of the exponential involves $\delta_{m'}$ with $m'<m$ and cancels. So the difference at order $\hb^m$ is
$\sum_{z'}e^{uY(z')}P_{ab}(z')$. Its coefficients of $u^0$ and $u^1$ show that $P_{ab}$ and $YP_{ab}$ have holomorphic fibre sums, and
$P_{ab}$ is holomorphic at $\tilde a$ by Lemma~\ref{lem:fibre}.

\emph{Step 3: principal parts.} Put $\tau\coloneqq\delta/S$, a meromorphic function on $C\times C$. Then
$P_{ab}(z)=S(z,b)S(a,z)\big(\tau(z,b)+\tau(a,z)\big)$. For generic $a,b$ the factor $S(z,b)S(a,z)$ is holomorphic and nonzero near
$z=\tilde a$, so $\tau(z,b)+\tau(a,z)$ is holomorphic at $z=\tilde a$. Hence the principal part of $\tau(\cdot,b)$ at $\tilde a$ is a polynomial
$\rho_{\tilde a}$ in $\zeta^{-1}$ without constant term, independent of $b$, and that of $\tau(a,\cdot)$ is $-\rho_{\tilde a}$, independent of $a$.
This generic statement suffices to determine the principal parts along the two divisors. We do not specialise it
at zeros of $S$. Instead, near $(\tilde a,\tilde a)$ we work on a polydisc where $S$ has no zeros.

\emph{Step 4: $\rho_{\tilde a}=0$.} On a small polydisc $U\times U$ around $(\tilde a,\tilde a)$, $S$ has no zeros, since $(z-w)S(z,w)$ is
holomorphic there and equals $1$ on the diagonal. So the poles of $\tau$ in $U\times U$ lie on $\{\tilde a\}\times U$ and $U\times\{\tilde a\}$.
By Step~3, $\varphi(z,w)\coloneqq\tau(z,w)-\rho_{\tilde a}(z)+\rho_{\tilde a}(w)$ has no pole along either line, so it is holomorphic on
$U\times U$ minus $(\tilde a,\tilde a)$, hence on $U\times U$ by Hartogs. On the diagonal $\tau=0$, since $\delta$ is finite and $S$ has a
pole; so $\varphi$ vanishes on the diagonal and $\varphi S$ is holomorphic near $(\tilde a,\tilde a)$. Since $(\rho(z)-\rho(w))S(z,w)\to d\rho(z)$
on the diagonal,
\[
	\delta(z,z)=d\rho_{\tilde a}(z)+(\text{holomorphic at }\tilde a).
\]
By Step~1 the left side is holomorphic, so $d\rho_{\tilde a}$ is holomorphic at $\tilde a$, and $\rho_{\tilde a}=0$.

\emph{Step 5: conclusion.} By Steps~3--4, $\delta=\tau S$ has no pole along $\{\tilde a\}\times C$ or $C\times\{\tilde a\}$; it is regular on the
diagonal by (U2), and these are its only possible polar divisors. So $\delta$ is a holomorphic section of $L_\chi\boxtimes L_\chi$ off finitely
many points, hence everywhere by Hartogs. By the K\"unneth formula $H^0(C\times C,L_\chi\boxtimes L_\chi)=H^0(L_\chi)\otimes H^0(L_\chi)=0$, so
$\delta=0$.
\end{proof}

\begin{remark}[sharpness]\label{rem:sharp}
The following variations illustrate which conditions in the proof exclude changes of the kernel.
Here $\delta$ is the first-order change after removal of the classical exponential.
\begin{itemize}
\item \emph{Gauge transformations} $\mathsf K\mapsto e^{\hb(\nu(z)-\nu(w))}\mathsf K$, $\nu$ meromorphic with poles only at $R$:
$\delta=(\nu(z)-\nu(w))S$ passes Step~2, but changes $\omega^{\rm np}_1$ by $\hb\,d\nu$. Step~1 excludes it unless $\nu$ is constant.
\item \emph{An $\hb$-dependent theta parameter} $\bw=\bw_0+\hb\boldsymbol c$: ABDKS kernels satisfy the loop equations for every $\bw$, so
$\delta=\boldsymbol c\cdot\partial_{\bw}S_{\bw}$ is allowed by Steps~1--4. It has additive monodromy along the $\mathfrak B$-cycles, and the
single-valuedness in (U2), used in Step~5, excludes it.
\item \emph{Second-kind differentials.} Multiply by $e^{\hb\int_w^z\eta}$ for a nonzero second-kind differential $\eta$ with
poles only at $R$ and vanishing $\mathfrak A$-periods. Shifting $\bw$ by $\frac{\hb}{2\pi i}\oint_{\mathfrak B}\eta$
cancels the extra multipliers. Now $\delta(z,z)$ differs from $\eta$ by a holomorphic differential, contradicting Step~1.
\end{itemize}
\end{remark}

\begin{corollary}[basis independence]\label{cor:basis}
Let $(C,X,Y)$ be in the standard setup and $\chi$ a characteristic with $\theta[\chi](0)\ne0$. The kernel $\mathsf K_\chi$ of
Definition~\ref{def:Kchi}, built from any symplectic basis, does not depend on the basis.
\end{corollary}

\begin{proof}
For each basis, $\mathsf K_\chi$ satisfies (U2) by Lemma~\ref{lem:K1} and (U3) by \cite[Thm.~3.7]{ABDKS-np}; $S_\chi$, $R$ and $Y$ are
intrinsic. Apply Theorem~\ref{thm:U}.
\end{proof}

This is a modular-covariance statement for non-perturbative TR at a fixed nonsingular even characteristic, in line with the background
independence of Eynard and Mari\~no. It gives a cheap independent test of Theorem~\ref{thm:U}, not yet carried out: in genus one at order
$\hb$, compare $\omega^{\rm np}_1$ computed in the bases $(\mathfrak A,\mathfrak B)$ and $(\mathfrak B,-\mathfrak A)$.

\subsection{The lifted system}\label{sec:lift}

\begin{definition}[lifted kernel]\label{def:cand}
$\mathsf K^{\rm c}(z,w)\coloneqq\Upsilon(z,w)\,\mathsf K'_{\chi'}(\pi z,\pi w)=S_\chi(z,w)\cdot\pi^*\big(\mathsf K'_{\chi'}/S'_{\chi'}\big)(z,w)$.
\end{definition}

\begin{lemma}[(U2) for the lifted kernel]\label{lem:U2c}
$\mathsf K^{\rm c}$ satisfies \textup{(U2)} on $C$.
\end{lemma}

\begin{proof}
By \eqref{eq:y'} the exponential factors of $\mathsf K^{\rm c}$ and of $\mathsf K'_{\chi'}(\pi\cdot,\pi\cdot)$ agree with that of (U2), and the
leading term is $\Upsilon S'_{\chi'}=S_\chi$. By Lemma~\ref{lem:K1} on $C'$ (with \S\ref{sec:logs}), $\mathsf K'_m/S'_{\chi'}$ is a meromorphic
function on $C'\times C'$, so $\mathsf K^{\rm c}_m/S_\chi=\pi^*(\mathsf K'_m/S'_{\chi'})$ is a meromorphic function on $C\times C$, and
$\mathsf K^{\rm c}_m$ is a meromorphic section of $L_\chi\boxtimes L_\chi$. Its poles: those of $\mathsf K'_m/S'_{\chi'}$ lie over the zeros of
$dc$, that is on $R$, and along the zero divisor of $S'_{\chi'}$, where $S_\chi$ vanishes by Proposition~\ref{prop:h0}, so $\mathsf K^{\rm c}_m$
is regular there. On the diagonal, $\mathsf K'_m/S'_{\chi'}$ vanishes and is holomorphic off the key points (Lemma~\ref{lem:K1}), and the
diagonal $\Delta$ of $C$ maps into the diagonal of $C'$; so $\mathsf K^{\rm c}_m/S_\chi$ vanishes on $\Delta$ and $\mathsf K^{\rm c}_m$ is
regular there.
\end{proof}

\begin{lemma}[loop equations for the lifted kernel]\label{lem:L}
Assume \textup{(H1)--(H3)}. $\mathsf K^{\rm c}$ satisfies the loop equations at every point of $R$, for every number of spectators.
\end{lemma}

\begin{proof}
\emph{Step 1: prefactors constant on fibres.} For $a,b\in C$ put $\mathcal N(a,b)\coloneqq(c_a-c_b)\,\mathsf K'_{\chi'}(\pi a,\pi b)$, which is
regular on the diagonal. By \eqref{eq:Ups-c}, locally,
\[
	\mathsf K^{\rm c}(a,b)=\frac{\upsilon(a)\,\upsilon(b)}{x_a-x_b}\,\mathcal N(a,b).
\]
Fix $\tilde a\in R$ and generic spectators $z_1,\dots,z_n$ with $x_i\notin\{0,\pm1,\infty,x(\tilde a),x(\tilde a)^{-1}\}$.
All identities below are meromorphic in the spectators after removal of the common exponential.
Each monomial of \eqref{eq:LE} for $\mathsf K^{\rm c}$ is a cycle
consisting of a factor $\mathsf K^{\rm c}(z'^+,z_i)$, a path from $z_i$ to $z_l$ through the remaining spectators (independent of $z$), and a
factor $\mathsf K^{\rm c}(z_l,z'^-)$; for $n=0$ it is $\mathsf K^{\rm c}(z'^+,z'^-)$. Write $x^\pm=x\,e^{\pm u\hb/2}$ for the values of $x$ at
$z'^\pm$. The two factors containing the summed point are
\[
	\frac{\upsilon(z'^+)\upsilon(z_i)}{x^+-x_i}\,\mathcal N(z'^+,z_i)\cdot\frac{\upsilon(z_l)\upsilon(z'^-)}{x_l-x^-}\,\mathcal N(z_l,z'^-),
\]
and for $n=0$ the monomial is $\upsilon(z'^+)\upsilon(z'^-)\mathcal N(z'^+,z'^-)/(x^+-x^-)$, with $x^+-x^-=2x\sinh(u\hb/2)$. Near $\tilde a$,
$\upsilon$ is a holomorphic function of $x$ alone, because $x(\tilde a)\ne\pm1$ by (H2); so $\upsilon(z'^+)\upsilon(z'^-)$ is the same on both
sheets of the fibre sum and is a series in $u$ with coefficients holomorphic in $X$. So are $(x^\pm-x_i)^{-1}$, as the spectators are not over
$x(\tilde a)$, and $(x^+-x^-)^{-1}$ is a Laurent series in $u$ of the same kind. Hence the fibre sum of each monomial is such a prefactor times
\begin{equation}\label{eq:Nsum}
	\sum_{z'}\mathcal N(z'^+,z_i)\,\mathcal N(z_l,z'^-)\qquad\text{or, for $n=0$,}\qquad\sum_{z'}\mathcal N(z'^+,z'^-),
\end{equation}
and it suffices to show that the coefficients of $u^k$ of \eqref{eq:Nsum} are holomorphic at $X(\tilde a)$.

\emph{Step 2: the loop equations of $C'$ in terms of $\mathcal N$.} Let $\bar a=\pi(\tilde a)$, a zero of $dc$. For $c$ near $c(\bar a)$ and a
formal parameter $v$, let $Q$ run over the two points of $C'$ over $c$ near $\bar a$, $Q^\pm\coloneqq e^{\pm\frac{v\hb}2\partial_c}Q$, and
\[
	\mathcal G(c,v)\coloneqq\sum_Q\mathcal N(Q^+,Z_i)\,\mathcal N(Z_l,Q^-)\quad\text{or}\quad\sum_Q\mathcal N(Q^+,Q^-)
	=\sum_{k}v^k\,\mathcal G_k(c),
\]
with $\mathcal N(Q,Q')=(c(Q)-c(Q'))\mathsf K'_{\chi'}(Q,Q')$ on $C'$ and $Z_i=\pi z_i$, $Z_l=\pi z_l$. On each sheet,
\[
	\mathcal N(Q^+,Z_i)\,\mathcal N(Z_l,Q^-)=\Big(c+\tfrac{v\hb}2-c_i\Big)\Big(c_l-c+\tfrac{v\hb}2\Big)\,\mathsf K'(Q^+,Z_i)\,\mathsf K'(Z_l,Q^-),
\]
and $\mathcal N(Q^+,Q^-)=v\hb\,\mathsf K'(Q^+,Q^-)$. The prefactor is the same on both sheets, polynomial in $v$ with coefficients holomorphic
in $c$, and invertible at $v=0$ when $c_i,c_l\ne c(\bar a)$. So the $\mathcal G_k$ are holomorphic at $c(\bar a)$ if and only if the
coefficients of $v^k$ of the fibre sums of $\mathsf K'(Q^+,Z_i)\mathsf K'(Z_l,Q^-)$, respectively of $v\hb\mathsf K'(Q^+,Q^-)$, are. For $n=0$
this is the loop equation of $\mathsf K'_{\chi'}$ without spectators, multiplied by $v\hb$. For $n\ge1$ it is Theorem~\ref{thm:LEstar} for
$\mathsf K'_{\chi'}$ at $\bar a$. Its hypotheses hold: $\mathsf K'_{\chi'}$ satisfies the loop equations \cite[Thm.~3.7]{ABDKS-np} (with
\S\ref{sec:logs}; $dy'\ne0$ by (H3)), its leading term $S'_{\chi'}$ has a simple pole with residue $1$ on the diagonal and no other pole, and
its corrections are regular on the diagonal with poles only over the key points (Lemma~\ref{lem:K1}). The vanishing
of the polar coefficients thus extends meromorphically in the spectators.

\emph{Step 3: from shifts in $X$ to shifts in $c$.} The points $\pi(z'^\pm)$ lie over $c^\pm=c(X\pm u\hb/2)$, regarding $c$ as a function of
$X$. Taylor expansion gives $c^\pm=\bar c\pm\varepsilon$ with $\bar c=c+\frac{u^2\hb^2}8c''(X)+O(u^4)$ and $\varepsilon=\frac{u\hb}2c'(X)+O(u^3)$.
Put $v(u)=2\varepsilon/\hb=u\,c'(X)(1+O(u^2\hb^2))$. Then $\pi(z'^\pm)=e^{\pm\frac{v\hb}2\partial_c}\bar Q$ with $\bar Q$ over $\bar c$ on the sheet of
$\pi(z')$. Write $\mathcal G$ for its scalar coefficient in units of $dc$ as in \cref{def:LE}.
In \eqref{eq:Nsum}, pulling back the half-differentials at the two endpoints gives the factor
$\sqrt{c'(X+u\hb/2)c'(X-u\hb/2)}$ in units of $dX$ in place of $dc$ (choose the branch $c'(X)$ at $u=0$).
This factor is holomorphic and common to both sheets. It multiplies the scalar series
\[
	\mathcal G\big(\bar c(u),v(u)\big)=\sum_kv(u)^k\sum_{j\ge0}\frac{(\bar c(u)-c)^j}{j!}\,\mathcal G_k^{(j)}(c).
\]
Since $v=O(u)$ and $\bar c-c=O(u^2)$, the coefficient of $u^K$ is a polynomial in finitely many $\mathcal G_k^{(j)}(c)$ and Taylor coefficients of
$c(X)$, all holomorphic at $X(\tilde a)$ by Step~2. This proves the loop equations for $\mathsf K^{\rm c}$.
\end{proof}

\subsection{Proof of the quotient theorem}\label{sec:q-proof}

\emph{Part (1)} is Proposition~\ref{prop:char}.

\emph{Part (2).} $\mathsf K_\chi$ satisfies (U2) by Lemma~\ref{lem:K1} and (U3) by \cite[Thm.~3.7]{ABDKS-np} (with \S\ref{sec:logs}).
$\mathsf K^{\rm c}$ satisfies (U2) by Lemma~\ref{lem:U2c} and (U3) by Lemma~\ref{lem:L}. Theorem~\ref{thm:U} gives $\mathsf K_\chi=\mathsf K^{\rm c}$.

\emph{Part (3), $n\ge2$.} Since $\det^\circ$ is a sum over cycles with a sign depending only on the length, it suffices to show, for points
$z_1,\dots,z_n$ and indices mod $n$,
\begin{equation}\label{eq:cycle}
	\frac12\sum_{e\in\{1,\iota\}^n}\prod_i\mathsf K_\chi\big(e_iz_i,e_{i+1}z_{i+1}\big)=\prod_i\mathsf K'_{\chi'}(\pi z_i,\pi z_{i+1}).
\end{equation}
By the lifting formula and $\pi\circ\iota=\pi$, each term on the left is $\prod_i\Upsilon(e_iz_i,e_{i+1}z_{i+1})$ times the right side, and by
(Y4) this product equals $\prod_i\widehat\Upsilon(e_iz_i,e_{i+1}z_{i+1})$. By \eqref{eq:Ups-rat}, $\widehat\Upsilon(e_iz_i,e_{i+1}z_{i+1})$ depends on
$e$ only through $\epsilon_i=e_ie_{i+1}\in\{\pm1\}$ (identifying $\iota$ with $-1$). Write $\widehat\Upsilon_+(a,b)=\widehat\Upsilon(a,b)$ and
$\widehat\Upsilon_-(a,b)=\widehat\Upsilon(a,\iota b)$. The map $e\mapsto\epsilon$ is two to one onto $\{\epsilon:\prod\epsilon_i=1\}$, so
\[
	\sum_e\prod_i\widehat\Upsilon(e_iz_i,e_{i+1}z_{i+1})=\sum_\epsilon\Big(1+\prod_i\epsilon_i\Big)\prod_i\widehat\Upsilon_{\epsilon_i}
	=\prod_i\big(\widehat\Upsilon_++\widehat\Upsilon_-\big)+\prod_i\big(\widehat\Upsilon_+-\widehat\Upsilon_-\big).
\]
Now $\widehat\Upsilon_+(a,b)+\widehat\Upsilon_-(a,b)=\frac{(x_ax_b-1)+(x_b-x_a)}{(x_a+1)(x_b-1)}=1$ and
$\widehat\Upsilon_+(a,b)-\widehat\Upsilon_-(a,b)=\frac{(x_a-1)(x_b+1)}{(x_a+1)(x_b-1)}=h(a)/h(b)$ with $h=(x-1)/(x+1)$. Around the cycle both
products are $1$, the sum is $2$, and \eqref{eq:cycle} follows.

\emph{Part (3), $n=1$.} By (Y1), $\Upsilon=1+O((z-w)^2)$ near the diagonal, and $\pi$ is a local isomorphism there (off $W$). The subtracted
singular parts $\sqrt{dX\,dX}/(X-X)$ and $\sqrt{dc\,dc}/(c-c)$ in \eqref{eq:det} have no constant term on the diagonal, so the regularised
diagonal values of $\mathsf K_\chi$ and $\pi^*\mathsf K'_{\chi'}$ agree: $\omega^{\rm np}_1=\pi^*\omega'^{\rm np}_1$ off $W$, hence everywhere. This is
$\iota$-invariant, so $\frac12\pi_*\omega^{\rm np}_1=\omega'^{\rm np}_1$.

All identities hold as formal series in $\hb$, hence coefficient by coefficient. \qed

\begin{corollary}\label{cor:zero}
Under \textup{(H1)--(H3)} and $\theta'[\chi'](0)\ne0$, the correlators $\omega^{\rm np}_n(C;\chi)$ are invariant under simultaneous application of $\iota$. For $z$ outside a
finite set ($z\notin R$, $x_z\notin\{0,\pm1,\infty\}$, $x$-fibre of $z$ of $d$ distinct points), $\mathsf K_\chi(z,\iota\tilde w)=0$ to all orders, for every point
$\tilde w\ne z$ of the $x$-fibre of $z$.
\end{corollary}

\begin{proof}
Invariance: around every cycle the factors $\Upsilon$ multiply to $\prod\widehat\Upsilon$, which is $\iota$-invariant by \eqref{eq:Ups-rat},
the factors $\mathsf K'$ depend only on the $\pi z_i$, and $\omega^{\rm np}_1=\pi^*\omega'^{\rm np}_1$. Vanishing: $\Upsilon(z,\iota\tilde w)$ contains
$x_zx_{\tilde w}^{-1}-1=0$, while $\mathsf K'(\pi z,\pi\tilde w)$ is finite.
\end{proof}

\subsection{General theta parameter}\label{sec:q-twisted}

We specify the flat multipliers to be used in comparing kernels. With $\Theta^*=\theta[\chi]$ and parameter $\bw$,
the Szeg\H o kernel $S_{\bw}$ of \cref{lem:K1} is a section of
$(L_\chi\otimes F)\boxtimes(L_\chi\otimes F^{-1})$, where $F$ has multipliers $1$ on $\mathfrak A_j$ and
$e^{-2\pi i\bw_j}$ on $\mathfrak B_j$. A pull-back need not have trivial $\mathfrak A$-multipliers in the chosen basis.
To allow any flat line bundle $F$, take in \eqref{eq:K}
\[
   \Theta^*(v)=e^{\boldsymbol b^{\mathsf T}v}\theta[\chi](v),\qquad
   F(\mathfrak A_j)=e^{b_j},\qquad F(\mathfrak B_j)=e^{(T\boldsymbol b)_j-2\pi i\bw_j}.
\]
Here $F(\gamma)$ denotes its multiplier around $\gamma$. The theta transformation law gives these multipliers
in the first variable relative to $L_\chi$, and the reciprocal ones in the second. In particular every character
is obtained by choosing logarithms of its multipliers. The exponential is included \emph{inside} the period
derivatives of \eqref{eq:K}. This is the modification of the theta function allowed in \cite[\S3.4]{ABDKS-np}.
The loop equations still hold by the argument of \cite[\S4.2]{ABDKS-np}, as in \S\ref{sec:LEdef}.

By Riemann's theorem and Serre duality, $\Theta^*(\bw)\ne0$ if and only if
$h^0(L_\chi\otimes F)=h^0(L_\chi\otimes F^{-1})=0$. In that case the leading term $S_F$ is determined by its bundle
and its simple diagonal pole of residue $1$. The monodromy proof of \cref{lem:K1} is unchanged, since the extra
multipliers are constant. All corrections are sections of the same bundle, regular on the diagonal, with poles
only on $(R\times C)\cup(C\times R)$. We denote this kernel by $\mathsf K_{\chi,F}$, using flat frames in
the shifted arguments and the regularised diagonal. The uniqueness argument below shows independence of the choices
of logarithms and basis for fixed flat multipliers.

\begin{theorem}[twisted version]\label{thm:q-twisted}
Assume \textup{(H1)--(H3)}. Let $\chi'$ be a theta characteristic and $F'$ a flat line bundle on $C'$ with $h^0(L_{\chi'}\otimes F')=0$.
Put $L_\chi=\pi^*L_{\chi'}(W_+)$ and $F=\pi^*F'$. Then $h^0(L_\chi\otimes F)=0$, and with $\mathsf K_{\chi,F}$, $\mathsf K'_{\chi',F'}$ the kernels
\eqref{eq:K} at the corresponding parameters,
\[
	\mathsf K_{\chi,F}(z,w)=\Upsilon(z,w)\,\mathsf K'_{\chi',F'}(\pi z,\pi w),\qquad\tfrac12\pi_*\omega^{\rm np}_n(C;\chi,F)=\omega'^{\rm np}_n(C';\chi',F')
\]
as formal series in $\hb$, for all $n\ge1$.
\end{theorem}

\begin{proof}[Proof (the changes)]
\emph{Characteristic.} Lemma~\ref{lem:h0} with $M=L_{\chi'}\otimes F'$, using the pulled-back $\iota$-linearisation of $\pi^*F'$, gives
$h^0(L_\chi\otimes F)=2h^0(L_{\chi'}\otimes F')=0$.

\emph{Leading term.} In general $S_F$ need not be antisymmetric: $S_F(w,z)=-S_{F^{-1}}(z,w)$. As a function of its second argument, $S_F(z,\cdot)$ is a
section of $L_\chi\otimes F^{-1}(z)$, and $h^0(L_\chi\otimes F^{-1}(z))=1$. Its divisor is $\sum_i\iota\tilde w_i+\pi^*E^{F'}_{\pi z}-z$, with
$E^{F'}_Z$ the zeros of $S'_{F'}(Z,\cdot)$, $E^{F'}_Z\sim L_{\chi'}\otimes F'^{-1}(Z)$, by the argument of Proposition~\ref{prop:h0}.
Thus $S_F^2$ and $\Upsilon^2\pi^*((S'_{F'})^2)$ are sections in the second variable of
$K_C\otimes F^{-2}(2z)$ with the same divisor and the same leading coefficient at $z$, hence equal.
Here the lifting factor only involves the cover: its square is the rational expression of \cref{prop:h0}, and its sign
is fixed near the diagonal by (Y1). Equivalently, one can define it using any nonsingular even characteristic
on $C'$ and its lift, since the quotient of the half-form bundles is determined by $W_+$.
In compatible flat frames the ratio $S_F/\pi^*S'_{F'}$ equals $1$ on the diagonal off $W$ and thus agrees with
$\Upsilon$ by continuation. In particular (Y1)--(Y4) hold.

\emph{Uniqueness.} Theorem~\ref{thm:U} holds for kernels with leading term $S_F$ and corrections in $(L_\chi\otimes F)\boxtimes(L_\chi\otimes F^{-1})$.
Theorem~\ref{thm:LEstar} does not use antisymmetry. In Step~4, $S_F$ has an $O(1)$ term on the diagonal; this is harmless, since only
$(\rho(z)-\rho(w))S_F\to d\rho$ and the holomorphy of $\varphi S_F$ are used. Step~5 uses
$H^0(L_\chi\otimes F)\otimes H^0(L_\chi\otimes F^{-1})=0$.

\emph{Lifted system and quotient identity.} Lemmas~\ref{lem:U2c} and~\ref{lem:L} and the cycle sum are unchanged. For $n=1$ the $O(1)$ term of
$S_F$ contributes to $\omega^{\rm np}_1$, but since $\Upsilon=1+O((z-w)^2)$ the regularised diagonal values of $\mathsf K_{\chi,F}$ and
$\pi^*\mathsf K'_{\chi',F'}$ still agree.
\end{proof}

The twists with trivial $\mathfrak A$-multipliers downstairs give a $g'$-dimensional family. Allowing all flat
multipliers downstairs gives a $2g'$-dimensional family, in each case away from the theta divisor.

\subsection{Bessel vertices at double poles of \texorpdfstring{$c$}{c}}\label{sec:bessel}

In the applications to knots, the topological recursion that matches the saddle-point expansion of the coloured Jones polynomial can have,
besides the zeros of $dc$, vertices at double poles of $c$ (\cref{sec:dt}). This subsection extends Theorems~\ref{thm:quot} and~\ref{thm:q-twisted} to such vertices. We use a deformation that splits
the double pole and apply the theorems for $t\ne0$.

\subsubsection{Setting}
Let $P$ be a double pole of $c$ on $C'$, $\rho$ a coordinate at $P$ with $c=\rho^{-2}$, and $\sigma_P\colon\rho\mapsto-\rho$ the local deck
involution of $c$. Let $\omega'_{0,1}=y'\,dc$ be given as a germ at $P$, possibly multivalued, such that its odd part
\[
	\omega^-_P\coloneqq\tfrac12\big(\omega'_{0,1}-\sigma_P^*\omega'_{0,1}\big)=f(\rho)\,d\rho,\qquad f \text{ even},
\]
is single valued and holomorphic at $P$ with $f(0)\ne0$. (For an A-polynomial, $\log y=-k\log x+R(\rho)$ at an ideal point; the first term is a
function of $c$, hence $\sigma_P$-even, and $\omega^-_P=\frac12(R(\rho)-R(-\rho))\,dX$.) In the coordinate $\xi=1/c=\rho^2$, $\omega'_{0,1}$ has an
odd part $\sim f(0)\,d\rho$, that is, $y'_\xi\coloneqq\omega'_{0,1}/d\xi$ has odd part $f(0)/(2\rho)+\cdots$. This is the irregular point of type
$(r,s)=(2,-1)$ (Br\'ezin--Gross--Witten).

\begin{enumerate}
\item[(HB)] $P_B$ is a finite set of double poles of $c$, and at each $P\in P_B$ the germ $\omega'_{0,1}$ is as above.
\end{enumerate}

\emph{Topological recursion with Bessel vertices.} On $C'$ the key points are $R'\cup P_B$, $R'$ the zeros of $dc$. At $P\in P_B$ the recursion
kernel is the usual one,
\[
	K_P(z_0,z)=\frac{\int_{\sigma_Pz}^{z}B(\cdot,z_0)}{4\,\omega^-_P(z)}
	=\frac{\int_{\sigma_Pz}^{z}B(\cdot,z_0)}{2\big(\omega'_{0,1}(z)-\sigma_P^*\omega'_{0,1}(z)\big)}\,,
\]
and the residue at $P$ is taken exactly as at a zero of $dc$; this is the kernel $K_a$ of \cref{sec:TR}. For instance, in the local
model $\omega^-_P=\lambda\,d\rho$, $B=d\rho_1d\rho_2/(\rho_1-\rho_2)^2$, we have
$\int_{-\rho}^{\rho}B(\cdot,\rho_0)=2\rho\,d\rho_0/(\rho_0^2-\rho^2)$ and $B(\rho,-\rho)=-d\rho^2/(4\rho^2)$, and the recursion gives
\[
	\omega'^{(1)}_1(\rho_0)=\Res_{\rho\to0}K_P(\rho_0,\rho)\,B(\rho,-\rho)=-\frac{d\rho_0}{8\lambda\,\rho_0^2} .
\] The correlators are normalised on the $\mathfrak A$-cycles and have poles only
at the key points. On $C$, $\pi^{-1}(P)=\{Q,\iota Q\}$ and $\pi$ is a local isomorphism there, since $c\ne\pm2$ near $P$; $x$ has a double pole at
one of the two points and a double zero at the other, $dX$ has a simple pole, the deck involution of $x$ near $Q$ is the lift of $\sigma_P$,
and $\omega_{0,1}=\pi^*\omega'_{0,1}$. The key points on $C$ are $R\cup\pi^{-1}(P_B)$, with the same kernel. The ABDKS kernel \eqref{eq:K} and the
correlators $\omega^{\rm np}_n$ are defined by the same formulas from these correlators. We refer to them as the theories \emph{with Bessel
vertices}.

\begin{enumerate}
\item[(HD)] For $q$ a pole of $c$ of order $m_q$, put $D_u\coloneqq(c)_0-\sum_{q\notin P_B,\ m_q\ge2}m_q\,q$. No point of $P_B$ is a base point of
the complete linear system $|D_u|$.
\end{enumerate}

Since $\deg D_u\ge2|P_B|$, (HD) holds whenever $\deg D_u\ge2g'$; in particular it holds for $g'=0$, and whenever all poles of $c$ outside $P_B$
are simple and $d\ge2g'$. (HD) is only used to build the deformation on the fixed curve $C'$; a gluing argument would remove it.

\begin{theorem}[quotient theorem with Bessel vertices]\label{thm:bessel}
Assume \textup{(H1)--(H3)}, \textup{(HB)}, \textup{(HD)}. Then Theorems~\ref{thm:quot} and~\ref{thm:q-twisted} hold for the theories with Bessel
vertices on $C'$ at $P_B$ and on $C$ at $\pi^{-1}(P_B)$, with the same characteristic $L_\chi=\pi^*L_{\chi'}(W_+)$ and the same factor $\Upsilon$.
\end{theorem}

The proof uses Theorems~\ref{thm:quot} and~\ref{thm:q-twisted} as given. Their proofs involve $y$ only through the germs of $Y$ at $R$
(\cref{sec:conseq,sec:logs}): the loop equations, Lemma~\ref{lem:L} and the leading term use the germs together with the global
data $(C,x,\iota,B)$. So the theorems hold for data $(C,x,\iota)$ with odd germs $Y$ at $R$ satisfying (H2) and (H3), which is the form used
below.

\begin{proof}
\emph{Step 1: the deformation of $c$.} By (HD) the subspaces $L(D_u-P)$, $P\in P_B$, are proper in $L(D_u)$, so there is $u\in L(D_u)$
with $u(P)\ne0$ for all $P\in P_B$. Put
\[
	c_t\coloneqq\frac{c}{1+t\,u\,c},\qquad \xi_t\coloneqq\frac1{c_t}=\frac1c+t\,u .
\]
The function $uc$ is holomorphic at every zero of $c$, because $u\in L((c)_0-\cdots)$, and at every pole $q\notin P_B$ of order $m_q\ge2$,
because $u$ vanishes there to order at least $m_q$. Hence, for $|t|$ small:
\begin{itemize}
\item Away from the poles of $c$, $c_t=c\,(1+tuc)^{-1}\to c$ uniformly with all derivatives. Near a zero of $c$ the order of the zero is
kept.
\item Near a pole $q\notin P_B$ with $m_q\ge2$, $\xi_t=\xi(1+tuc)$ keeps the zero of order $m_q$. Near a simple pole, $\xi_t=\xi+tu$
has nonzero derivative, so $c_t$ has a nearby simple pole and no critical point.
\item Near $P\in P_B$, on a fixed disc $U_P$, $\xi_t=\rho^2+tu$ with $u(P)\ne0$ has exactly one critical point $a_t$, which is simple and tends to
$P$. Here $c_t$ has two simple poles and $c_t(a_t)=1/\xi_t(a_t)\sim(t\,u(P))^{-1}$.
\end{itemize}
So for $0<|t|$ small, $\deg c_t=d$, the zeros of $dc_t$ are $R'_t\cup\{a_t\}_{P\in P_B}$, all simple, with $R'_t$ depending analytically on $t$, and $c_t\ne\pm2$
there. The zeros of $c_t\mp2$ are simple and depend analytically on $t$, since they are simple at $t=0$ (\S\ref{sec:conseq}) and lie away from
$U_P$. So $C_t\coloneqq\{x+x^{-1}=c_t\}$, the double cover of $C'$ branched at these zeros, is an analytic family of compact Riemann surfaces of
genus $2g'+d-1$, with involution $\iota_t$ and quotient $C'$. The curve $C'$, its Bergman kernel and its theta functions do not depend on $t$.

\emph{Step 2: the germs at $a_t$.} By the Morse lemma with parameters there are coordinates $\zeta_t$ on $U_P$, analytic in $t$, with
$\xi_t=\xi_t(a_t)+\zeta_t^2$ and $\zeta_0=\rho$; the deck involution of $c_t$ on $U_P$ is $\sigma_t\colon\zeta_t\mapsto-\zeta_t$. Put
\[
	\Delta_t\coloneqq\frac{2f(\zeta_t)\,\zeta_t^2}{\zeta_t^2-t}\,d\zeta_t ,\qquad y'_t\coloneqq\frac{\Delta_t}{2\,dc_t}=-\frac{f(\zeta_t)\,\zeta_t\,\xi_t^2}{2(\zeta_t^2-t)}
	\quad\text{on }U_P .
\]
$\Delta_t$ is $\sigma_t$-odd, holomorphic on $U_P$ except for simple poles at $\zeta_t=\pm\sqrt t$, and its only zero is a double zero at $a_t$.
As $t\to0$, $\Delta_t\to2f(\rho)\,d\rho=2\omega^-_P$ uniformly on $\{r_1\le|\rho|\le r_2\}\subset U_P$. The germ $y'_t$ at $a_t$ is holomorphic, with
$dy'_t(a_t)=\tfrac12 f(0)\,\xi_t(a_t)^2\,t^{-1}d\zeta_t\ne0$. At $R'_t$ keep the germs of $y'$, which depend analytically on $t$ and keep $dy'\ne0$.
So $(C',c_t,y'_t)$ satisfies (H3). On $C_t$, $Y_t=y'_t\,(x-x^{-1})$ at the two lifts of $a_t$. These lifts do not lie over $x=\pm1$, and
$dY_t=(x-x^{-1})\,dy'_t\ne0$ there because $dx=0$ at a zero of $dc_t$. At the points of $R_t$ near $R$, (H2) persists by continuity. So
Theorems~\ref{thm:quot} and~\ref{thm:q-twisted} hold for $(C_t,C',c_t,y'_t)$ for $0<|t|<t_0$.

\emph{Step 3: convergence on $C'$.} We show by induction on $2g-2+n$ that the stable correlators $\omega'^{(g)}_n(t)$ converge to those with
Bessel vertices, uniformly on compact subsets of $(C'\setminus(R'\cup P_B))^n$. The recursion is a sum of residues at the key points. At a
point of $R'_t$ all data are analytic in $t$, and the residue is an integral over a fixed small circle. Shrink $U_P$ so that it avoids the external points and $f$ does not vanish. At $a_t$ the integrand is
\[
	\frac{\int_{\sigma_tz}^{z}B(\cdot,z_0)}{2\,\Delta_t(z)}\Big(\omega'^{(g-1)}_{n+1}(z,\sigma_tz,\dots)+\sum\omega'\,\omega'\Big),
\]
with $\Delta_t=\omega'_{0,1,t}-\sigma_t^*\omega'_{0,1,t}$. On $U_P\setminus\{a_t\}$ it is holomorphic: $\Delta_t$ has no zero there, its
poles are zeros of the kernel, and by induction the lower correlators have poles only at key points. So the residue at $a_t$ equals the
integral over the fixed circle $|\rho|=r$. On that circle every ingredient converges uniformly, by Step 2 and the induction hypothesis,
to the corresponding ingredient at $t=0$. That limit integral is the residue at $P$ with the kernel $K_P$. The $\mathfrak A$-normalisation is
automatic, since $B$ is fixed.

\emph{Step 4: convergence on $C$.} The family $C_t$ is analytic. Fix symplectic bases varying continuously in $t$, with cycles avoiding
$\pi^{-1}(\bigcup U_P)$ and the branch points. The Bergman kernels, period matrices, theta functions, Abel maps and prime forms of $C_t$
are then analytic in $t$. Over $U_P$, $\pi_t$ is a trivial double cover, and on each sheet the data $(X_t,Y_t,\sigma)$ are the lifts of
$(c_t,y'_t,\sigma_t)$. The argument of Step 3, with $B_t$ analytic in $t$, gives convergence of $\omega^{(g)}_n(C_t)$ to the correlators of $C$
with Bessel vertices at $\pi^{-1}(P_B)$.

\emph{Step 5: the limit.} Remove the common classical exponential from the lifting formula. By \S\ref{sec:ABDKS},
each coefficient of the remaining kernels is a finite expression in stable correlators, their $\mathfrak B$-periods,
integrals along paths avoiding the key points, theta derivatives and the prime form. Choose paths varying continuously
and staying away from the limiting key points. Steps 3 and 4 give coefficientwise convergence off the key points
and the diagonal. On $C'$ the characteristic $\chi'$ and flat bundle $F'$ are fixed. In the continuous bases on $C_t$
the half-characteristic of $\pi_t^*L_{\chi'}(W_{+,t})$ and the multipliers of $\pi_t^*F'$ are locally constant.
The theta denominator has nonzero constant term at $t=0$ by \cref{lem:h0} applied to $L_{\chi'}\otimes F'$,
including the untwisted case. Since $\Upsilon_t\to\Upsilon_0$, the lifting formula and the identities for closed
cycles pass to the limit. The regularised diagonal follows as in \S\ref{sec:q-proof}. Finally restore the common
classical exponential on compatible germs, using $\omega_{0,1}=\pi^*\omega'_{0,1}$ at $t=0$.
\end{proof}

\begin{remark}[which vertex]\label{rem:whichvertex}
The theorem concerns the residue of the CEO kernel at the double pole, the BGW vertex. A limit of Airy vertices produces it only for the
right deformation, and this was tested in an exact local model on $\mathbb P^1_\rho$ (\cref{app:checks}): $c=\rho^{-2}$,
$\omega'_{0,1}=-(2+\frac23\rho)\,d\rho$ up to an even part, correlators $\omega_{0,3},\omega_{1,1},\omega_{0,4},\omega_{1,2},\omega_{2,1},\omega_{0,5},\omega_{1,3}$
at fixed rational points.
\begin{itemize}
\item \emph{Two simple poles, BGW form kept in $1/c$.} Here $c_t=1/(\rho^2+t(1+\rho))$, with $y'_tc_t^2$ fixed, or with its pole moved, or
with $\omega'_{0,1}$ fixed. All three converge to the residue at $P$, linearly in $t$.
\item \emph{Two simple poles, $y'$ fixed.} This diverges ($\omega_{1,1}\sim t^{-2}$). The odd part of $y'_t$ at $a_t$ is $O(t^2)$, and the
kernel acquires poles in $U_P$ away from $a_t$.
\item \emph{A pole of order four,} $c_t=\rho^{-2}+t\rho^{-4}$, with two Airy points at $\rho=\pm\sqrt{-2t}$. This converges in genus $0$, but to a
different limit in genus $\ge1$; for example $\omega_{1,1}$ is shifted by $-\frac14$ at $\rho=\frac23$.
\end{itemize}
In the degenerate and irregular topological recursion of \cite{ABDKS-degen}, the first family has no special point besides $a_t$ in the coordinate $1/c$, where $P$
is of type $(2,-1)$. This is consistent with their continuity theorem: its limit is the BGW residue. For the knots $7_5$ and $6_2$ the BGW residue
is the vertex that matches the saddle-point expansion at a double pole of $c$ (for $7_5$ this is part of \cite[Thm.~B]{note75}, see
\cref{sec:BE-status}; for the odd double twist knots this is \cref{thm:bb}).
\end{remark}

\subsection{Remarks}\label{sec:q-remarks}

\begin{enumerate}[leftmargin=*]
\item \emph{Choice of characteristic.} When $g'=0$ the characteristic is forced. When $g'\ge1$ there is one quotient identity for each
$\chi'$ with $\theta'[\chi'](0)\ne0$ (for $g'=1$, the three even characteristics), and \cref{thm:q-twisted} extends this to the flat
twists pulled back from $C'$. For odd $\chi'$ the untwisted kernel is undefined, but a twist with
$h^0(L_{\chi'}\otimes F')=0$ is allowed.
\item \emph{Genus zero.} For $g'=0$ the proof does not use the action of $\iota$ on holomorphic differentials, the hyperelliptic
model of $C$, or $\iota$-invariance of the kernel as a hypothesis; $\iota$-invariance of the correlators is a consequence
(\cref{cor:zero}). \Cref{thm:LEstar} is used twice, in Step~2 of the proof of \cref{thm:U} and in \cref{lem:L}.
\item \emph{What is used.} From \cite{ABDKS-np}: the definition \eqref{eq:K}, the determinantal formula, and the loop equations. From the
theory of curves: Riemann's theorem, Szeg\H o kernels, Riemann--Hurwitz and Riemann--Roch, K\"unneth and Hartogs \cite{Fay,ACGH}.
\item \emph{Tests.} For the genus-two curve of the knot $5_2$ ($g'=0$) the quotient identity was tested numerically before the proof was
found (\cref{app:checks}). There is no numerical test with $g'\ge1$ yet. The leading-term identity (\cref{prop:h0}) could be tested on any
explicit double cover with $g'=1$, and \cref{cor:basis} on any curve of genus one.
\end{enumerate}

\section{The Borot--Eynard conjecture}\label{sec:BE}

In this section we formulate the conjecture of Borot and Eynard for hyperbolic knots under the hypotheses of \cref{conj:BE}. We define a base divisor on the character
variety from the adjoint torsion, show that it fixes the theta characteristic of the wave function, state the conjecture on the
character variety, and prove, using the quotient theorem, that it is equivalent to a statement on the A-polynomial curve.

\subsection{Setting}\label{sec:BE-setting}

\paragraph{The recurrence.} Let $K$ be a hyperbolic knot and $J_n(K;q)$ its coloured Jones polynomial, normalised to $1$ on the
unknot. We write $q=e^\hb$, $x=q^n=e^u$, and $\widehat E\colon x\mapsto qx$. By \cite{GarLe} there is an operator
$\Ahat=\sum_ja_j(q,x)\widehat E^{\,j}$ with $\Ahat J=b$, $b\in\Q(q,x)$ (possibly zero). We use identities outside a finite set of integral colours as in \cref{rem:AJ}. Its \emph{symbol} $\sigma(\Ahat)(x,y)$ is the leading term of the coefficients at
$q=1$, a polynomial in $y$ with coefficients in $\Q(x)$ (\cref{def:symbol}).

\paragraph{The curve and the Weyl quotient.} Let $X_0$ be the geometric component of the $\mathrm{SL}_2(\C)$ character variety of the
knot group, with meridian $\mu$ and longitude $\lambda$. For a representation $\rho$ with character in $X_0$, let $M$ and $L$ be the
eigenvalues of $\rho(\mu)$ and $\rho(\lambda)$ on a common eigenvector. The pairs $(M,L)$ trace a component of the A-polynomial curve
\cite{CCGLS}, and $C$ denotes the smooth projective model of its image in the coordinates
\[
	x=M^2,\qquad y=L .
\]
We assume that the defining polynomial $A_C$ of $C$ divides $\sigma(\Ahat)$ exactly once. When the AJ conjecture
\cite{Garoufalidis-AJ} holds for $K$, this is the case for the minimal recurrence. The \emph{Weyl involution}
$\iota\colon(x,y)\mapsto(x^{-1},y^{-1})$, which exchanges the two eigenvectors, preserves $C$. Put
\[
	C'=C/\iota,\qquad \pi\colon C\to C',\qquad g'=g(C'),\qquad c=x+x^{-1}=\operatorname{tr}\rho(\mu^2),\qquad y'=\frac{\log y}{x-x^{-1}} .
\]
Two symmetries are divided out in passing from the pairs $(M,L)$ to $C'$. The first is $\iota$: characters do not distinguish the two
eigenvectors. The second is the sign of $M$. Let $\epsilon$ be the character of the knot group with values in $\{\pm1\}$ and
$\epsilon(\mu)=-1$. The representation $\epsilon\rho$ has the eigenvalues $(-M,L)$, because $\lambda$ is a product of commutators, and
$x=M^2$ does not distinguish $\rho$ from $\epsilon\rho$. So the map $X_0\to C'$ factors through the image $\overline X_0$ of $X_0$ in the
character variety of representations into $\mathrm{PSL}_2(\C)$, which is the quotient of $X_0$ by $\epsilon$ when $\epsilon$ preserves
$X_0$. The map $\overline X_0\to C'$ is birational: by \cite{Dunfield}, already the restriction of characters from $\overline X_0$ to
the boundary torus, which remembers only $(M^2,L^2)$ up to $\iota$, is birational onto its image. This is the sense in which we call
$C'$ the character variety of $K$. The map $X_0\to C'$ has degree two if $\epsilon$ preserves $X_0$, and degree one otherwise. For the
two-bridge knots of \cref{sec:twist,sec:dt} all of this is explicit. The points of $C'$ parametrise Riley's representations, with the
coordinates $c$ and $z$ (\cref{prop:tw-Apoly,prop:dt-Apoly}), and the characters in $\mathrm{SL}_2(\C)$ form the double cover $m^2=c+2$
of $C'$, where $m=M+M^{-1}=\operatorname{tr}\rho(\mu)$. This cover is irreducible because $c+2$ has simple zeros
(\cref{lem:tw-pm2,lem:dt-pm2}). So there $\epsilon$ preserves $X_0$, and $X_0\to C'$ has degree two. The
points of $C'$ over $c=\infty$ are its \emph{ideal points} in the sense of Culler and Shalen \cite{CullerShalen}, each with a boundary
slope. Since $y'\,dc=\log y\,du$, the triple $(C',c,y')$ is a spectral curve whose data pull back to those of $C$. We write $d=\deg c$ on
$C'$.

\paragraph{The adjoint torsion.}\label{sec:torsion} Let $T_\mu$ be the non-acyclic Reidemeister torsion of the knot exterior, twisted by the
adjoint representation $\mathrm{Ad}\circ\rho$, with respect to the meridian \cite{Porti}. It is a rational function on $C'$, defined up to
sign. For the two-bridge presentations $\langle a,b\mid r\rangle$ below, at a generic regular character, it can be computed as follows.
\begin{itemize}
\item Wada's invariant \cite{Wada} of $\mathrm{Ad}\circ\rho\otimes(a,b\mapsto t)$ is
$\Delta(t)=\det\Phi(\partial r/\partial a)/\det\Phi(b-1)$.
\item By Yamaguchi \cite{Yamaguchi}, $\Delta$ has a simple zero at $t=1$, and $T_\lambda=-\lim_{t\to1}\Delta(t)/(t-1)$ is the torsion
with respect to the longitude.
\item By Porti's change of curve, $T_\mu=T_\lambda\big/\tfrac{\partial\log L}{\partial\log M}$.
\end{itemize}
This is the torsion in the one-loop conjecture of Dimofte and Garoufalidis \cite{DG}. It appears in the vanishing identity
$\sum_{\rho\,:\,M\text{ fixed}}1/T_\mu(\rho)=0$ conjectured by Gang, Kim and Yoon \cite{GKY}.

\subsection{The base divisor}\label{sec:DK}

\begin{definition}[the base divisor of a knot]\label{def:DK}
The \emph{base divisor} of $K$ is the divisor on $C'$
\[
	D_K=\tfrac12\,\divisor(T_\mu)-\tfrac12\,\divisor(dc).
\]
Equivalently, $\divisor(dc/T_\mu)=-2D_K$. The local square roots $\sqrt{dc/T_\mu}$ have orders given by $-D_K$ and can have sign monodromy.
\end{definition}

The definition uses only the character variety and the meridian; it involves no recurrence and no state sum. Since $dc/T_\mu$ is a
meromorphic differential, $-2D_K=\divisor(dc/T_\mu)$ is a canonical divisor of $C'$. In particular
\[
	\deg D_K=1-g',
\]
and the weights of $D_K$ lie in $\frac12\Z$. When some weight is not an integer, $D_K$ is not a divisor in the usual sense and does not
define a line bundle: a square root of $\cO(-2D_K)\cong K_{C'}$ has to be chosen. This choice reappears below as the theta
characteristic of the wave function (\cref{prop:centre}).

\begin{conjecture}[one loop]\label{conj:oneloop}
Let $\psi=\exp(\sum_{k\ge0}\hb^{k-1}S_k)$ be a formal WKB solution of $\Ahat\psi=0$ on a sheet of $C$, with $\partial_uS_0=\log y$. Then
\[
	e^{-2S_1}=\mathrm{const}\cdot(c-2)\,T_\mu .
\]
We also expect this formula for the formal saddle-point expansion of any multisum formula for $J_n(K)$ (cyclotomic, or an R-matrix state sum)
on a regular critical branch mapping onto $C$.
\end{conjecture}

This extension follows from the recurrence statement for any saddle-point expansion shown to solve $\Ahat\psi=0$ with this
leading exponent. Dominance of the map from a critical curve alone does not give the annihilation statement.

The factor $c-2=(M-M^{-1})^2$ comes from normalising $J_n$ to $1$ on the unknot. \Cref{prop:centre} below shows that, in every genus,
\cref{conj:oneloop} is exactly the statement that the $\hb^0$ term of the non-perturbative wave function with base divisor $D_K$
(completed by $E$ when $g'\ge1$) is that of the recurrence.

\begin{conjecture}[support]\label{conj:support}
$D_K$ is supported on the ideal points of $C'$. Equivalently, on the affine part of $C'$, $T_\mu$ vanishes exactly at the ramification
points of $c$, to the same order as $dc$, and has no poles.
\end{conjecture}

\paragraph{Evidence.} For the two families and the cyclotomic sums of \cref{sec:twist,sec:dt}, \cref{conj:oneloop,conj:support} hold: the
torsion is computed in closed form from explicit Riley representations and determines the one-loop term of the cyclotomic sum
(\cref{prop:tw-torsion,prop:dt-torsion}). For the knot $7_5$, whose Weyl quotient has genus one, both conjectures hold for the formal
saddle-point expansion of an R-matrix state sum in seven variables \cite{note75}. There $e^{-2S_1}=\pm2(c-2)T_\mu$ exactly, with $T_\mu$
computed from Yoon's formula \cite[Thm.~1.1]{Yoon}, and the divisor
$D_K=\frac12[P_+]+\frac12[P_-]-\frac12[P_{2u}]-\frac12[P_{\infty u}]$, of degree $0=1-g'$, is supported on four ideal points. The identity
was first found numerically, to $2\cdot10^{-26}$ at $63$ points. 

\begin{remark}[a recipe from the Newton polygon]\label{rem:newton}
For twist knots it is important to specify the equation and the coordinate. Put $z=\varsigma-2$,
$F=\mathsf N_{p-1}\mathsf M_p$ and $\phi(x,z)=(x^2-(z+2)x+1)F(z+2)-x$. This is an equation of $C_p$ by \cref{prop:tw-curve}.
On it $x^{-1}\partial_z\phi=-F c'(\varsigma)$, so \cref{prop:tw-torsion} gives $T_\mu=\pm\frac12 M^{-2}\partial_z\phi$. Thus, on $C_p$,
\[
	\frac{dc}{T_\mu}=\pm2\,(x^2-1)\,z\cdot\operatorname{Res}\frac{\frac{dx}x\wedge\frac{dz}z}{\phi}.
\]
Since $F(2)=-p\ne0$, the Newton polygon has vertices $(0,0),(2,0),(2,d-1),(1,d),(0,d-1)$. At its boundary the face roots
are simple: $F$ has simple roots, $c(2)=2-1/p\ne\pm2$, and the two sloping edges have length one. Thus toric adjunction
\cite{Khovanskii} gives, for the primitive inward normal $n_e$ and minimum support value $h_e$, the order
\[
	\min\big(\langle n_e,(2,1)\rangle,\langle n_e,(0,1)\rangle\big)-h_e-1.
\]
At $z=0$ this is zero, at $x=0,\infty$ with $z$ finite it is $-1$, and over $z=\infty$ it is $d-3$. These give the weights
of $D_p$ in \cref{eq:tw-D} since $\pi$ is unramified at the ideal points. The formula for $\partial_z\phi$ depends on this model.
For the Riley coordinate $\operatorname{tr}\rho(ab^{-1})-2$, a general torsion formula is given in \cite[Thm.~1.1]{Yoon}; for $7_5$ it
gives $T_\mu$ in closed form \cite{note75}.
\end{remark}

One might guess that the torsion relative to the boundary slope $\gamma_0$ of an ideal point is finite and nonzero there. By Porti's
formula this would give the weight $1-k/2$, where $k$ is the order of the first nonconstant term of the $\gamma_0$-holonomy at a simple
pole of $c$. For the twist knots the rule with $k=1$ gives the weight $\frac12$ at the finite poles of $c$. At $o_\infty$ the actual
weight is $\frac{3-d}2$, different from $\frac12$ for $d>2$.

\subsection{Non-perturbative wave function with a base divisor}\label{sec:npwave}
We work on $C'$ with the data $(C',c,y')$ and assume that $(C',c,y')$ satisfies \textup{(H3)} of \cref{sec:q-setting}: the zeros of
$dc$ on $C'$ are simple, $c\ne\pm2$ at each of them, and the germ $y'$ is holomorphic there with $dy'\ne0$. This is the standard setup of
TR on $C'$; the logarithm in $y'$ is harmless (\cref{sec:logs}). We also allow \emph{Bessel vertices}: a set $P_B$ of double poles of $c$
satisfying \textup{(HB)} of \cref{sec:bessel}, at which the recursion kernel has the residue of Br\'ezin--Gross--Witten type. Unless
stated otherwise, $P_B$ is the set of all double poles of $c$.

Fix a symplectic basis $(\mathfrak A_j,\mathfrak B_j)$ of $H_1(C',\Z)$, the normalised holomorphic differentials, the period matrix $T$,
the Abel map $A$ with some base point, the prime form $E$ and the Bergman kernel $B=d_1d_2\log E$, normalised on the $\mathfrak A$-cycles
\cite{Fay}. Let $U\subset C'$ be the simply connected domain obtained by cutting along the basis. Every integral below runs along a path in
$U$; we call $U$ the \emph{path system}. TR on $(C',c,y')$, with key points the zeros of $dc$ and the points of $P_B$, gives correlators
$\omega'^{(g)}_m$, $2g-2+m>0$, normalised on the $\mathfrak A$-cycles, and we put $\omega'_m=\sum_{2g-2+m>0}\hb^{2g-2+m}\omega'^{(g)}_m$ as in
\cite[(42)]{ABDKS-np}. For a theta characteristic $\chi'=[a,b]$, $a,b\in\{0,\frac12\}^{g'}$, write
$\theta[\chi'](v)=\sum_{n\in\Z^{g'}+a}e^{i\pi n\cdot Tn+2\pi in\cdot(v+b)}$.

\begin{definition}[non-perturbative wave function with base divisor]\label{def:psi}
Let $D=\sum_iw_i[o_i]$ be a divisor with weights in $\frac12\Z$ and $\sum_iw_i=1$, with $o_i\in U$ not zeros of $dc$. Write
$\int_D^p=\sum_iw_i\int_{o_i}^p$ and $A(D)=\sum_iw_iA(o_i)$, along paths in $U$. Fix compatible local branches for the classical primitive as in \cref{sec:ABDKS}. At a generic $p\in U$ put
\[
\begin{multlined}
	\psi'_{\chi',D}(p)=\frac{e^{\hb^{-1}\int_D^p y'dc}}{\sqrt{c(p)-2}}\cdot\frac{\prod_iE(p,o_i)^{-w_i}}{\sqrt{dc(p)}}\\
	\cdot\exp\Big(\sum_{m\ge1}\frac1{m!}\,\omega'_m\big[\mathcal D_0+{\textstyle\int_D^p},\dots,\mathcal D_0+{\textstyle\int_D^p}\big]\Big)\,
	\theta[\chi'](v)\Big|_{v=A(p)-A(D)},
\end{multlined}
\]
where $\mathcal D_0=\frac1{2\pi i}\sum_j\big(\oint_{\mathfrak B_j}\cdot\big)\,\partial_{v_j}$: each argument of $\omega'_m$ is either
integrated from $D$ to $p$, or integrated over a $\mathfrak B$-cycle together with a derivative of the theta function. The factor
$\prod_iE(p,o_i)^{-w_i}/\sqrt{dc(p)}$ is a function of $p$, the ratio of two half-forms. The wave function is defined up to a constant
factor (a series in $\hb$), and the following regularisations are understood:
\begin{itemize}
\item if $o_i$ is a pole of $c$ or a singularity of $y'$, the divergent constant of $\int_{o_i}^py'dc$ is removed;
\item if $o_i\in P_B$, the correlators have poles at $o_i$, and $\int_{o_i}^p$ is the Hadamard finite part at $o_i$ in a coordinate
$\rho$ with $c=\rho^{-2}$.
\end{itemize}
\end{definition}

The finite part in the second item does not depend on the choice of $\rho$ among the coordinates $\rho f(\rho^2)$, $f(0)\ne0$: at a Bessel
vertex the primitives of the correlators have principal parts with only odd powers of $\rho$, and an odd Laurent polynomial in $\rho$ has
no constant term in any such coordinate.

Expanding the theta series, $\psi'_{\chi',D}$ is the sum over $n\in\Z^{g'}+a$ of $e^{i\pi n\cdot Tn+2\pi in\cdot(v+b)}$ times the
perturbative wave function whose legs $\int_D^p$ are shifted to $\int_D^p+n\cdot\oint_{\mathfrak B}$. Some remarks on the definition:
\begin{enumerate}[leftmargin=*]
\item \emph{Relation with ABDKS.} Up to the factors $(c-2)^{-1/2}$ and $dc(p)^{-1/2}$, $\psi'_{\chi',D}$ is the numerator of
\cite[(43)]{ABDKS-np} for $n=1$, with $\Theta^*(w+\cdot)=\theta[\chi'](\cdot)$ and the path $[z^-,z^+]$ replaced by the weighted chain
$\Gamma_p=\sum_iw_i[o_i,p]$. For $D=[q]$ it is the numerator of the kernel $\mathsf K'_{\chi'}(p,q)$ of \cref{sec:ABDKS}. The denominator of
(43) does not depend on $p$ and is omitted. As a result the definition makes sense also when $\theta[\chi'](0)=0$.
\item \emph{No $\hb^{-1}$ in the theta argument.} Borot and Eynard shift the theta argument by $\frac1{2\pi i\hb}\oint_{\mathfrak B}\omega_{0,1}$
\cite[Rem.~3.15]{ABDKS-np}. We do not, as in \cite{ABDKS-np}: then $e^{-\hb^{-1}S_0}\psi'$ is a formal power series in $\hb$.
\end{enumerate}

\begin{remark}[genus zero]\label{rem:psi-g0}
For $g'=0$ there is no theta function, $\mathcal D_0=0$, and $E(p,o)=(z_p-z_o)/\sqrt{dz_p\,dz_o}$ in a coordinate $z$ on $C'\cong\mathbb P^1$.
Then
\[
	\psi'_{D}=\exp\Big(\hb^{-1}S_0+s_1-\tfrac12\log(c-2)+\sum_{\chi\ge1}\hb^\chi j^D_\chi\Big),\qquad
	e^{s_1}=\frac{\prod_i(z-z_i)^{-w_i}}{\sqrt{dc/dz}},
\]
with $j^D_\chi=\sum_{2g-2+n=\chi}\frac1{n!}\int_D^p\!\cdots\!\int_D^p\omega'_{g,n}$. If $D$ is supported over infinity, this is the wave
function of \cref{def:psiD} with the factor $(c-2)^{-1/2}$ added. For finite base values the convention of \cref{def:psiD} includes
the additional factor $\prod_{c(o_i)\ne\infty}(c-c(o_i))^{w_i}$ (\cref{lem:psihat}). In the convention above,
$e^{2s_1}dc=\prod_i(z-z_i)^{-2w_i}dz$ has divisor $-2D$.
\end{remark}

\begin{lemma}[generating function of the non-perturbative correlators]\label{lem:gen}
If $\theta[\chi'](0)\ne0$, let $\omega'^{\rm np}_m$ be the non-perturbative correlators of $(C',c,y')$ at $\chi'$ (\cref{def:Kchi}). Then,
as formal series in $\hb$ and up to a constant factor,
\[
	\psi'_{\chi',D}(p)=\frac1{\sqrt{c(p)-2}}\,
	\exp\Big(\sum_{m\ge1}\frac1{m!}\big\langle\omega'^{\rm np}_m,\Gamma_p^{\otimes m}\big\rangle_{\rm reg}\Big).
\]
Here $\langle\eta,\Gamma_p^{\otimes m}\rangle$ is the integral of $\eta$ with every argument on $\Gamma_p$. By \eqref{eq:np1} the term
$m=1$ contains $\hb^{-1}\int_D^py'dc$, which is the classical factor of \cref{def:psi}; it is regularised as there. Only the $\hb^0$ part of
$\omega'^{\rm np}_2$ has a diagonal singularity, a double pole without residue. Its double integral is defined by moving the
two paths apart, and by taking the Hadamard finite part at the corners: in the coordinate $c$ at $(p,p)$, and in any fixed coordinate at
$(o_i,o_j)$. At Bessel endpoints take the finite parts of \cref{def:psi} in every stable leg.

When $g'\ge1$ the sum over $m$ has infinitely many terms at every order in $\hb$, and it is understood as follows. Let
$\eta_1,\dots,\eta_{g'}$ be the normalised holomorphic differentials, so that $\oint_{\mathfrak B_j}B=2\pi i\,\eta_j$, and put
$v_j=\langle\eta_j,\Gamma_p\rangle$; then $v=A(p)-A(D)$. The chain $\Gamma_p$ enters the right-hand side through $v$ and through its
pairings with $B$ and with the correlators $\omega'^{(g)}_n$, $2g-2+n>0$. Keep these pairings fixed and regard $v$ as a variable. Then
every coefficient of the exponent in $\hb$ is a power series in $v$. For instance, apart from the term
$\frac12\langle B,\Gamma_p^{\otimes2}\rangle_{\rm reg}$, the part of order $\hb^0$ is
$\sum_{m\ge1}\frac1{m!}\left.(v\cdot\partial_w)^m\log\theta[\chi'](w)\right|_{w=0}$, the Taylor series of $\log\big(\theta[\chi'](v)/\theta[\chi'](0)\big)$
at $v=0$, which converges only as far as the nearest zero of the theta function. The lemma states that the exponential of the series
is, coefficient by coefficient in $\hb$, the Taylor series at $v=0$ of the corresponding coefficient of $\psi'_{\chi',D}$. By
\cref{def:psi} that coefficient is a finite combination of derivatives of $\theta[\chi']$ at $v$, an entire function of $v$, and the
right-hand side is defined as its value at $v=A(p)-A(D)$.
\end{lemma}

\begin{proof}
For a single base point use \cite[(48)]{ABDKS-np} with $n=1$. In our convention \eqref{eq:np1} the term $m=1$ also gives
the classical factor $e^{\hb^{-1}\int\omega_{0,1}}$. To pass to $\Gamma_p$, expand the logarithm of the numerator in (43) after
replacing the integration functional by $\lambda\Gamma_p$, and the Abel shift by $\lambda v$. Its constant term is the logarithm
of the denominator. The coefficient of $\lambda^m$ is the connected $m$-linear coefficient evaluated on $\Gamma_p^{\otimes m}$,
divided by $m!$, by the same Taylor expansion as in \cite[Lemma~3.2]{ABDKS-np}. This treats the classical term as above and
excludes the bare $B$ term. It remains to insert $\exp(\frac12\langle B,\Gamma_p^{\otimes2}\rangle_{\rm reg})$ in place of
$1/E(z^+,z^-)$. Since $B=d_1d_2\log E$ and
$\sum_iw_i=1$,
\[
	\tfrac12\langle B,\Gamma_p^{\otimes2}\rangle_{\rm reg}=\tfrac12\log E(p,p)_{\rm reg}-\sum_iw_i\log E(p,o_i)+\mathrm{const},
\]
and $E(p,p')=(c(p)-c(p'))/\sqrt{dc(p)\,dc(p')}\,(1+O(p-p'))$ gives $E(p,p)_{\rm reg}=1/dc(p)$ for the finite part in $c$. So the
prefactor is $\prod_iE(p,o_i)^{-w_i}/\sqrt{dc(p)}$ up to a constant. The term $m=2$ of (48) is
$\frac12\langle\omega'^{\rm np}_2-B,\Gamma_p^{\otimes2}\rangle$, and together with the prefactor it gives
$\frac12\langle\omega'^{\rm np}_2,\Gamma_p^{\otimes2}\rangle_{\rm reg}$.
\end{proof}

\subsection{The characteristic is fixed by the torsion}\label{sec:centre}
When $g'\ge1$, $\deg D_K=1-g'\ne1$, so $D_K$ alone is not a base divisor. We complete it to
\[
	D=D_K+E,\qquad E\ \text{effective of degree }g',
\]
and choose $E$ in general position: $h^0(\cO(E))=1$, and $\supp E$ is disjoint from $\supp D_K$ and from the zeros of $dc$. We may take $E$ away from the poles of $c$ as well.
\Cref{def:psi} requires that no base point is a zero of $dc$. For the points of $D_K$ this is a condition on the knot: by
\cref{def:DK}, a zero of $dc$ lies outside $\supp D_K$ if and only if $T_\mu$ vanishes there to the same order as $dc$. We assume this
from now on. It is part of \cref{conj:support}, and it holds for the two families of this paper
(\cref{prop:tw-torsion,prop:dt-torsion}). The leading
term of $\psi'_{\chi',D}$ is
\[
	\big[e^{-\hb^{-1}S_0}\psi'_{\chi',D}\big]_{\hb^0}=\frac{\sigma_{\chi',D}(p)}{\sqrt{(c(p)-2)\,dc(p)}},\qquad
	\sigma_{\chi',D}(p)\coloneqq\theta[\chi']\big(A(p)-A(D)\big)\prod_iE(p,o_i)^{-w_i},
\]
because $\omega'_m$ has no $\hb^0$ part for $m\ge1$ and $\mathcal D_0$ brings no power of $\hb$.

\begin{proposition}[the centred characteristic]\label{prop:centre}
Let $g'\ge1$, fix the path system $U$, and let $D=D_K+E$ with $E$ in general position.
\begin{enumerate}
\item For every $\chi'$ for which the theta factor does not vanish identically, $\sigma_{\chi',D}^2$ is a single-valued meromorphic
differential on $C'$ with divisor $2F-2D$, where $F$ is the divisor of zeros of $p\mapsto\theta[\chi'](A(p)-A(D))$.
\item There is exactly one characteristic $\chi'=\chi'_{K,E}$ for which $F=E$.
\item For $\chi'=\chi'_{K,E}$, $\sigma_{\chi',D}^2=\mathrm{const}\cdot dc/T_\mu$. Hence
\[
	\big[e^{-\hb^{-1}S_0}\psi'_{\chi'_{K,E},D}\big]_{\hb^0}^{-2}=\mathrm{const}\cdot(c-2)\,T_\mu ,
\]
and \cref{conj:oneloop} says exactly that this $\hb^0$ term is the one of every WKB solution of $\Ahat$.
\end{enumerate}
For $g'=0$, part (3) holds with $\sigma_D=\prod_i(z-z_i)^{-w_i}\sqrt{dz}$, by \cref{def:DK}.
\end{proposition}

\begin{proof}
(1) The theta function satisfies
\[
	\theta[a,b](v+e_j)=e^{2\pi ia_j}\theta[a,b](v),\qquad \theta[a,b](v+Te_j)=e^{-i\pi T_{jj}-2\pi i(v_j+b_j)}\theta[a,b](v),
\]
along $\mathfrak A_j$ and $\mathfrak B_j$ respectively. Squaring removes $e^{2\pi ia_j}$ and $e^{-2\pi ib_j}$. The prime form
$E(p,o)$ is a $-\frac12$-form in $p$ whose multipliers are signs $\varepsilon_j$ along $\mathfrak A_j$ and
$\varepsilon'_je^{-i\pi T_{jj}-2\pi i(A_j(p)-A_j(o))}$ along $\mathfrak B_j$, the signs not depending on $o$ \cite[Ch.~II]{Fay}. The
exponents $-2w_i$ are integers with sum $-2$, so $\prod_iE(p,o_i)^{-2w_i}$ is a $1$-form whose sign multipliers cancel and whose
$\mathfrak B_j$-multiplier is $e^{2\pi iT_{jj}+4\pi iA_j(p)-4\pi iA_j(D)}$. This cancels the multiplier
$e^{-2\pi iT_{jj}-4\pi i(A_j(p)-A_j(D))}$ of $\theta[\chi'](A(p)-A(D))^2$. Around $o_i$ the exponent $-2w_i$ is an integer. So
$\sigma^2_{\chi',D}$ is single valued, and its divisor is $2F-2D$ since $E(p,o_i)$ has a simple zero at $p=o_i$.

(2) Changing $\chi'$ by a half-period multiplies $\theta[\chi'](v)$ by a nowhere vanishing exponential and shifts its argument by the
corresponding element $h\in\frac12\Lambda/\Lambda$, $\Lambda$ the period lattice, and this is a bijection
\cite[Ch.~II]{Mumford}. By Riemann's theorem, if $\theta(A(p)-e)\not\equiv0$ its zero divisor $F_e$ is effective of degree $g'$ with
$A(F_{e+h})\equiv A(F_e)+h$ whenever both divisors are defined. For generic $E$ no translate vanishes identically.
For such $E$, (1) shows that $2F-2D$ is canonical for each of them, as is $2E-2D=-2D_K$. Hence $2(A(F)-A(E))\in\Lambda$. The $2^{2g'}$ values
$A(F)-A(E)$ are therefore the $2^{2g'}$ half-periods, each once, and exactly one characteristic has $A(F)\equiv A(E)$. Then $F$ and $E$ are
linearly equivalent, and $F=E$ because $h^0(\cO(E))=1$. The argument extends to any nonspecial $E$ as above. Indeed the translate giving
$F=E$ is determined by $A(D)-A(E)=A(D_K)$ and the Riemann constant, independently of $E$. By Riemann vanishing the corresponding
factor vanishes at $p$ exactly when $h^0(\cO(E-p))>0$. Thus it is not identically zero, and its divisor is $E$ by Abel's theorem.

(3) For $\chi'=\chi'_{K,E}$, $\sigma^2$ has divisor $2E-2D=-2D_K=\divisor(dc/T_\mu)$. Two meromorphic differentials with the same divisor
on a compact curve are proportional.
\end{proof}

So the leading term of the wave function is not put in by hand: the torsion fixes the characteristic, and with it the $\hb^0$ term.
Conversely, \cref{def:DK} recovers the unique difference $D-F=D_K$ whenever the leading term matches \cref{conj:oneloop}.

\begin{remark}[the path system]\label{rem:paths}
The characteristic $\chi'_{K,E}$ depends on $U$. If the path to $o_i$ is changed by a cycle $\gamma$, then $A(D)$ changes by $w_i\gamma$.
If $w_i\in\frac12+\Z$, then $\chi'_{K,E}$ changes by the half-period $\frac12\gamma$.
\begin{itemize}
\item If $D_K$ has a point of weight in $\frac12+\Z$, every characteristic is $\chi'_{K,E}$ for some path system.
\item If all weights of $D_K$ are integers, then $\sigma_{\chi',D}$ is a meromorphic section of $L_{\chi'}$ with divisor $F-D$, as for the
Szeg\H o kernel ($D=[q]$). So $\chi'_{K,E}$ is the characteristic with $L_{\chi'}\cong\cO(-D_K)$, independent of $U$ and of $E$. It is
nonsingular if and only if $h^0(\cO(-D_K))=0$.
\end{itemize}
The wave function itself should not depend on $U$ or on $E$ (up to a constant): \cref{conj:BE} implies this (see after it). Re-indexing the
theta sum for the $\mathfrak B$-part of the path change, and using quasi-periodicity for the $\mathfrak A$-part, suggests a direct proof, which we have not written out.
\end{remark}

\subsection{The conjecture}\label{sec:BE-conj}

\begin{conjecture}[Borot--Eynard, precise form]\label{conj:BE}
Let $K$ be a hyperbolic knot whose Weyl quotient satisfies \textup{(H3)}. Assume that no zero of $dc$ lies in the support of $D_K$, that
every ideal point of $C'$ is a pole of $c$ of order at most two, and that the double poles satisfy \textup{(HB)}. Let $\Ahat$ be a recurrence of $J_n(K)$ whose symbol contains $A_C$ exactly once,
and assume that at every ideal point of $C'$ that is a simple pole of $c$ the coefficients $S_k$, $k\ge2$, of the formal WKB solutions of
$\Ahat$ are regular. Let $E$ be an effective
divisor of degree $g'$ in general position, $U$ a path system, and $\chi'=\chi'_{K,E}$ (no characteristic if $g'=0$). Let $\psi'_{\chi',D_K+E}$
be the wave function of \cref{def:psi}, with Bessel vertices at the double poles of $c$. Then
\[
	\Ahat\,\big(\psi'_{\chi',D_K+E}\circ\pi\big)=0
\]
to all orders in $\hb$, on every sheet of $x$ on $C$.
\end{conjecture}

Here $\psi'\circ\pi$ is regarded on a sheet of $x$ as a function of $x$; since $\iota$ exchanges $x$ and $x^{-1}$, $\pi$ is injective on $x$-fibres away from $x=\pm1$
(\cref{sec:conseq}). Two consequences:
\begin{itemize}
\item \emph{Independence.} On a sheet where $y$ is a simple root of $\sigma(\Ahat)(x,\cdot)$, a formal WKB solution with a given $S_0$ is
unique up to a constant factor (\cref{lem:wkb}). So the conjecture implies that $\psi'_{\chi'_{K,E},D_K+E}$ does not depend on $E$ or on
the path system, up to such a factor.
\item \emph{One loop.} The transport equation determining $S_1$ gives \cref{conj:oneloop}, by \cref{prop:centre}.
\end{itemize}
For $g'=0$ it reads $\Ahat\psi'_{D_K}=0$, a statement about topological recursion on $\mathbb P^1$.

The regularity assumption at the simple poles of $c$ is necessary for the conclusion: choose $E$ disjoint from the poles. At such a point the theta factor is nonzero by \cref{prop:centre} and the stable
correlators are regular. After the leading factor is removed the wave is a unit with regular coefficients, so the terms of
$\log\psi'$ beyond order $\hb^0$ are regular there. It is a condition on $\Ahat$ near $x=\infty$ (or $x=0$), and it holds when the
ideal points over a given value of $x$ form \emph{ordinary blocks} of $\Ahat$ (\cref{def:block,lem:reg-inf}); this is the case for twist
knots, where several ideal points share the same leading behaviour $y\sim x^2$ (\cref{prop:T2prime}).

\begin{remark}[Bessel vertices and degenerate ideal points]\label{rem:bessel-BE}
A double pole of $c$ is not a zero of $dc$, so (H3) can hold and plain TR is defined there. It is not the theory that matches the
recurrence. For the odd double twist knots of \cref{sec:dt}, all double poles of $c$ are ideal points at which $\omega'_{0,1}$ has a
nonzero odd part, and the saddle-point expansion agrees with TR only when the Bessel vertex is included (\cref{sec:dt-62}). The regularity assumption at the
simple poles excludes another degeneration, which occurs for the knot $7_5$: a pair of ideal points that are simple poles of $c$, with
coinciding leading behaviour $y\sim\xi x^s$, at which the saddle-point expansion has poles (a Bessel-type behaviour). For $7_5$ the
companion note \cite{note75} gives a rule for the two corresponding vertices. Let $\Delta$ be the difference of the classical actions on
the two sheets of $x$ through $P_+$ and $P_-$. Each of $P_\pm$ is a vertex of Bessel type for the involution of its own disc that
negates $\Delta$, corrected order by order in $\hb$; the correction, and the finite parts of the legs at $P_\pm$, are read off from the
lower orders of the wave function itself. With this rule the conclusion of \cref{conj:BE} holds for $7_5$, and without it the conclusion
fails (\cref{sec:BE-status}). The rule is defined recursively; it is not a residue formula of ordinary TR, and we do not know a version of
it for other knots.
\end{remark}

\subsection{The form on the A-polynomial curve}\label{sec:onC}
Borot and Eynard state their conjecture on $C$, with the data $(C,\log x,\log y)$ and a characteristic of $C$. The quotient theorem turns
\cref{conj:BE} into such a statement. In addition to (H3) on $C'$ we need (H1) and (H2) of \cref{sec:q-setting} on $C$. Then $C$ has genus
$2g'+d-1$, the fixed points of $\iota$ are the $2d$ points over $x=\pm1$, and $W_+$ denotes the $d$ points over $x=1$ (\cref{sec:conseq}).
For a characteristic $\chi'$ of $C'$, the \emph{lifted characteristic} $\chi$ of $C$ is defined by $L_\chi=\pi^*L_{\chi'}\otimes\cO(W_+)$. It
is even, and $\theta[\chi](0)\ne0$ if and only if $\theta'[\chi'](0)\ne0$ (\cref{prop:char}). For $g'=0$ it is the characteristic that
separates the Weierstrass points over $x=1$ from those over $x=-1$.

\begin{definition}[the knot wave function on $C$]\label{def:J}
Assume \textup{(H1)--(H3)} and $\theta'[\chi'](0)\ne0$, with $\chi'=\chi'_{K,E}$ for $g'\ge1$, and \textup{(HD)} of \cref{sec:bessel} if
$P_B\ne\emptyset$. Let $\chi$ be the lifted characteristic, and use Bessel vertices on $C$ at $\pi^{-1}(P_B)$. Let $p$ be generic with $\pi p\in U$.
Let $\gamma_i$ be the path in $U$ from $o_i$ to $\pi p$, and $\tilde\gamma_i$ its lift to $C$ ending at $p$, taking the path off the branch locus except possibly at its initial point. Let $\tilde I_p$ be the
functional $\eta\mapsto\sum_iw_i\big(\int_{\tilde\gamma_i}\eta+\int_{\iota\tilde\gamma_i}\eta\big)$ on differentials of $C$, applied leg by
leg. Put
\[
	\mathcal J_K(p)=\frac1{\sqrt{c(p)-2}}\,\exp\Big(\frac12\sum_{m\ge1}\frac1{m!}\,
	\big\langle\omega^{\rm np}_m(C;\chi),\tilde I_p^{\otimes m}\big\rangle_{\rm reg}\Big),
\]
with $\omega^{\rm np}_m(C;\chi)$ the non-perturbative correlators of $(C,\log x,\log y)$ at $\chi$. For the sum over $m$ first multiply every leg by a common parameter $\lambda$. Exponentiate at $\lambda=0$ and continue
the coefficients after removing the classical exponential to $\lambda=1$ along this line. The proof of \cref{thm:reduction}
below justifies this prescription by descent. The classical term is contained in
the term $m=1$: by \eqref{eq:np1}, $\omega^{\rm np}_1(C;\chi)=\hb^{-1}\log y\,d\log x+O(\hb^0)$, and since $\log y\,d\log x$ is
$\iota$-invariant, $\frac12\langle\log y\,d\log x,\tilde I_p\rangle=\int_D^{\pi p}y'dc=S_0(\pi p)$. The regularisation is that of
\cref{lem:gen}, in the coordinate $c$ at the corners $(p,p)$ and $(\iota p,\iota p)$, and that of \cref{def:psi} at base points in
$\pi^{-1}(P_B)$.
\end{definition}

The mixed corners $(p,\iota p)$ need no regularisation: $S_\chi(z,\iota z)$ is finite, because the factor $\Upsilon(z,\iota z)=0$
cancels the pole of $S'_{\chi'}(\pi z,\pi z)$ (\cref{sec:char}).

\begin{theorem}[reduction to the character variety]\label{thm:reduction}
Assume \textup{(H1)--(H3)}, $\theta'[\chi'](0)\ne0$, and \textup{(HB)}, \textup{(HD)} if $P_B\ne\emptyset$. Then
$\mathcal J_K=\mathrm{const}\cdot\psi'_{\chi',D}\circ\pi$. Hence, on every sheet of $x$, $\Ahat\mathcal J_K=0$ if and only if
$\Ahat(\psi'_{\chi',D}\circ\pi)=0$.
\end{theorem}

\begin{proof}
By the quotient theorem (\cref{thm:quot}, and \cref{thm:bessel} if $P_B\ne\emptyset$),
$\frac12\pi_*\omega^{\rm np}_m(C;\chi)=\omega'^{\rm np}_m(C';\chi')$ for every $m\ge1$, as formal series in $\hb$, where $\pi_*$ sums over the
$2^m$ lifts of the arguments. The legs $\tilde I_p$ run over both lifts of the chain $\Gamma_{\pi p}$. Since
$\varphi+\iota^*\varphi=\pi^*\pi_*\varphi$ for a differential $\varphi$, we have
$\langle\eta,\tilde I_p^{\otimes m}\rangle=\langle\pi_*\eta,\Gamma_{\pi p}^{\otimes m}\rangle$ for every $m$-differential $\eta$ on $C$. So
$\frac12\langle\omega^{\rm np}_m(C;\chi),\tilde I_p^{\otimes m}\rangle=\langle\omega'^{\rm np}_m,\Gamma_{\pi p}^{\otimes m}\rangle$.
This holds for the regularised integrals as well, by three facts:
\begin{itemize}
\item the singular corners lie at $(p,p)$, $(\iota p,\iota p)$ and at the base points;
\item at the moving corners and at the ideal points $\pi$ is a local isomorphism. If a fixed base point is a branch value of $\pi$,
first displace it and take the finite part after summing the lifts. Any change in the fixed corner constant is independent of $p$;
\item the coordinate $c$, and at a Bessel vertex the coordinate $\rho$ with $c=\rho^{-2}$, is the same on both sides.
\end{itemize}
These identities hold coefficientwise in $\lambda$, with $\Gamma_{\pi p}$ multiplied by $\lambda$ downstairs. By the proof of
\cref{lem:gen}, after exponentiation and removal of the classical term, each coefficient in $\hb$ downstairs is entire in
$\lambda$: it is an exponential of a quadratic polynomial times a finite sum of theta derivatives at $\lambda v$ with
polynomial coefficients. This gives the continuation required in \cref{def:J}, and evaluation at $\lambda=1$ proves the claim.
\end{proof}

\begin{corollary}\label{cor:onC}
Under the hypotheses of \cref{thm:reduction} with $\chi'=\chi'_{K,E}$, \cref{conj:BE} is equivalent to $\Ahat\mathcal J_K=0$: the
Borot--Eynard conjecture on the A-polynomial curve, with base divisor lifted from $D_K+E$ and the characteristic lifted from
$\chi'_{K,E}$. If $D_K$ has a weight in $\frac12+\Z$, a path system with $\theta'[\chi'_{K,E}](0)\ne0$ exists, by \cref{rem:paths} and since
the even theta constants of a curve do not all vanish \cite{Igusa}.
\end{corollary}

The quotient theorem also lifts flat twists pulled back from $C'$ (\cref{thm:q-twisted}), which is not needed here: $\chi'_{K,E}$ is a
half-period.

\begin{remark}[a single base point: Borot and Eynard's formula]\label{rem:133}
For $D=[o]$ with a generic lift $\tilde o$, before the scalar normalisation described below, \cref{def:J} is proportional to the square root of $\Omega^{{\rm np},\bullet}_2(p,\iota p;\tilde o,\iota\tilde o)$
\cite[(43),(48)]{ABDKS-np}. The quantity under the square root corresponds to the $2|2$ wave function
$\psi^{[2|2]}(p,\tilde o;\iota p,\iota\tilde o)$ of \cite[(133)]{BE} in our conventions, and by
\cite[(58)]{ABDKS-np} it is the determinant of the $2\times2$ matrix of kernel values. The lifting formula
$\mathsf K_\chi=\Upsilon\cdot\pi^*\mathsf K'_{\chi'}$ (\cref{thm:quot}(2)) evaluates it directly. All four entries carry the same factor
$\mathsf K'_{\chi'}(\pi p,o)$, so
\[
	\det\begin{pmatrix}\mathsf K_\chi(p,\tilde o)&\mathsf K_\chi(p,\iota\tilde o)\\ \mathsf K_\chi(\iota p,\tilde o)&\mathsf K_\chi(\iota p,\iota\tilde o)\end{pmatrix}
	=\rho\cdot\mathsf K'_{\chi'}(\pi p,o)^2,\qquad \rho=\Upsilon(p,\tilde o)\Upsilon(\iota p,\iota\tilde o)-\Upsilon(p,\iota\tilde o)\Upsilon(\iota p,\tilde o).
\]
Put $R=\Upsilon(p,\tilde o)\Upsilon(\iota p,\iota\tilde o)/(\Upsilon(p,\iota\tilde o)\Upsilon(\iota p,\tilde o))$ and multiply its numerator and
denominator by $\Upsilon(\tilde o,\iota p)\Upsilon(\iota\tilde o,p)$. Then $R$ becomes a quotient of cycle products, which are rational by
(Y3), (Y4) of \cref{sec:char}. With $x=x(p)$ and $t=x(\tilde o)$ one finds $R=(xt-1)^2/(x-t)^2$. Squaring the formula for $\Upsilon$ gives
$\Upsilon(p,\iota\tilde o)\Upsilon(\iota p,\tilde o)=\pm(x-t)^2/((x^2-1)(t^2-1))$. So $\rho=\Upsilon(p,\iota\tilde o)\Upsilon(\iota p,\tilde o)(R-1)$
equals
\[
	\pm\frac{(x-t)^2}{(x^2-1)(t^2-1)}\cdot\frac{(xt-1)^2-(x-t)^2}{(x-t)^2}=\pm1,
\]
with a constant sign. Hence $\psi^{[2|2]}(p,\tilde o;\iota p,\iota\tilde o)^{1/2}=\mathrm{const}\cdot\mathsf K'_{\chi'}(\pi p,o)$ in any genus: Borot and
Eynard's wave function on $C$ with one base point is the non-perturbative kernel of the character variety. The kernel is a half-form in
each variable. To compare it with the wave function $\psi'_{\chi',[o]}$ of \cref{def:psi}, and with the coloured Jones polynomial
normalised to $1$ on the unknot, one divides by $\sqrt{dc(\pi p)}$, drops the constant half-form at $o$, and multiplies by the scalar
$(c(\pi p)-2)^{-1/2}$. The divisor $D_K+E$ need not be a point. For $4_1$ a single branch point nevertheless gives
the same stable terms (\cref{rem:41-base}), whereas for $5_2$ no single point does (\cref{prop:nobase}).
\end{remark}

\subsection{Status}\label{sec:BE-status}
The Weyl quotient has genus zero for the knots $4_1$, $5_2$, $6_1$, $6_2$, $7_2$, $7_3$, $7_4$, $7_7$, $8_1$, $8_2$, $8_5$ and $9_2$, and
genus one for $6_3$, $7_5$, $8_3$, $8_4$; it has genus two for $7_6$ and three for $8_6$. These genera were computed from Culler's A-polynomials
\cite{Culler}, with $C'$ described by $c$ and $(y-y^{-1})/(x-x^{-1})$. For the amphichiral knots $6_3$ and $8_3$ one must not use
$y+y^{-1}$: the pair $(c,y+y^{-1})$ is also invariant under the amphichirality symmetry $(x,y)\mapsto(x,y^{-1})$, so it describes the
quotient of $C$ by the Klein four-group generated by $\iota$ and this symmetry.
\begin{itemize}
\item \emph{Twist knots} ($g'=0$). \Cref{conj:BE} holds (\cref{thm:twist-BE}); the base divisor is $D_{K_p}$ by \cref{prop:tw-torsion}.
\item \emph{Odd double twist knots $K(2,p)$} ($g'=0$, Bessel vertices). \Cref{conj:BE} holds for every $p$ (\cref{thm:dt-BE}); the base divisor is
$D_K$ by \cref{prop:dt-torsion}.
\item \emph{The knot $7_5$} ($g'=1$). Here $C'$ is isomorphic to the modular curve $X_1(11)$, the hypotheses (H2) and (H3) hold, and
the double pole of $c$ satisfies (HB). The knot violates one hypothesis of \cref{conj:BE}: at the pair $P_\pm$ of \cref{rem:bessel-BE} the
coefficients $S_k$, $k\ge2$, have poles. The companion note \cite{note75} proves the following. Take the data of \cref{conj:BE} with
$E=[o]$, so the base divisor is $D_K+[o]$ and the theta factor vanishes exactly at $o$ (\cref{prop:centre}), keep the Bessel vertex at
the double pole of $c$, and add the two vertices at $P_\pm$ by the rule of \cref{rem:bessel-BE}. Then the resulting wave function agrees, to all orders
in $\hb$, with the formal saddle-point expansion of an R-matrix state sum in seven variables, and every recurrence of $J_n(7_5)$ whose
coefficients are rational in $q$ and $x$ annihilates its pull-back, on every sheet of $x$ on $C$. Recurrences are transferred to the
state sum by inserted skeins and L\^e's basis of the skein module \cite{Le}. Without the vertices at $P_\pm$ the conclusion fails: if
the symbol of $\Ahat$ contains $A_C$ exactly once, no wave function of ordinary TR on $C'$, for any base divisor and any theta function,
with or without the Bessel vertex, is annihilated by $\Ahat$. For the data above without the pair, the coefficient of order $\hb$
differs from the saddle-point expansion by a function with simple poles at $P_\pm$ and at $o$. The form on $C$ of \cref{sec:onC} is
open for $7_5$. According to \cite{note75}, the theta function above corresponds to $L_{\chi'}\otimes F'\cong\cO$ in
\cref{thm:q-twisted}, the one case that theorem excludes, since $h^0(\cO)=1$; and the vertices at the preimages of $P_\pm$ on $C$ have
not been defined.
\end{itemize}

\section{Twist knots}\label{sec:twist}

In this section we prove \cref{conj:BE} for the twist knots, in the form of \cref{thm:introC}. We use the convention of Masbaum
\cite{Masbaum} and of Garoufalidis and Sun \cite{GarSun} for the twist knots $K_p$, $p\in\Z$, in which $K_{-1}=4_1$, $K_2=5_2$, $K_{-2}=6_1$,
$K_3=7_2$, $K_{-3}=8_1$ and $K_4=9_2$; the knot $K_0$ is the unknot and $K_1$ the trefoil. The hyperbolic twist knots are those with
$p\notin\{0,1\}$. As two-bridge knots, $K_p=b(4p-1,2p-1)$ for $p\ge2$ and $K_p=b(4|p|+1,2|p|+1)$ for $p\le-1$ (up to mirror image).

The section is organised as follows. The first four subsections construct the curves. \Cref{sec:tw-setting} recalls Masbaum's formula
and fixes conventions for $q$-difference operators and for topological recursion with a base divisor. \Cref{sec:formal} defines the
formal saddle-point expansion of Masbaum's double sum. \Cref{sec:curve} shows that its critical curve is the rational curve
$C'_p=\mathbb P^1_\varsigma$ with
\[
	Z=\frac{\mathsf N_p}{\mathsf N_{p-1}},\qquad c=\varsigma+\frac1{\mathsf N_{p-1}\mathsf M_p},
\]
for explicit Chebyshev-type polynomials $\mathsf N_j$, $\mathsf M_p$, and that its double cover $x+x^{-1}=c$ is the curve $C_p$ traced by
$(x,y)$, the non-abelian component of the A-polynomial curve (\cref{prop:tw-Apoly}). \Cref{sec:ram} shows that the ramification of $c$
is simple and avoids the values $c=\pm2$ for every $p$, and \cref{sec:tw-H} deduces that $C_p$ satisfies the hypotheses (H1)--(H3) of the quotient theorem, and compares the base
divisor $D_p$ selected by the saddle-point expansion with the torsion divisor $D_{K_p}$ of \cref{def:DK}.

The next four subsections prove the conjecture. \Cref{sec:rec} shows that telescoping recurrences annihilate
the saddle-point expansion and constructs an explicit recurrence $P'_p$ for every $p$. \Cref{sec:inf} proves regularity of WKB solutions at
the ideal points, and \cref{sec:branch} at the branch values. \Cref{sec:tw-proof} assembles the Liouville argument, which shows that the
saddle-point expansion is the genus-zero wave function with base divisor $D_p$ (\cref{thm:tw-main}), and transfers the result to the
A-polynomial curve $C_p$ by the quotient theorem (\cref{thm:twist-BE}). Finally \cref{sec:Apoly} writes the wave function on $C_p$ in Borot
and Eynard's form (\cref{thm:Apoly}), shows that for $5_2$ no single base point works, and lists examples.

The proof on $C'_p$ compares the genus-zero wave function $\psi_{D_p}$ with the formal saddle expansion $\Psi_{\rm sad}$ of Masbaum's sum.
\Cref{fig:strategy} shows the objects involved. The comparison is by induction on the order in $\hb$. Let
$\Delta=j^{D_p}_{k-1}-S^{\rm sad}_k$ be the first coefficient in which the two sides could differ; it is a rational function on
$\mathbb P^1_\varsigma$, and the Liouville argument needs the following local statements.
\begin{enumerate}[leftmargin=*]
\item \emph{Zeros of $dc$.} Near a branch value both sides are annihilated, on the sheets that meet there, by monic $q$-difference
operators whose coefficients are regular at the branch value (\cref{prop:tw-branch}). The difference of the two operators bounds
$\partial_u\Delta$ by a simple pole in the square-root coordinate, whereas a pole of $\Delta$ would give $\partial_u\Delta$ a pole of
order at least three (\cref{lem:first-diff}).
\item \emph{Ideal points.} The coefficients $S^{\rm sad}_k$, $k\ge2$, are regular at the poles of $c$, because the sheets over
$x=\infty$ form ordinary blocks of $P'_p$ (\cref{lem:reg-inf,prop:slope0,prop:T2prime}). The coefficients $j^{D_p}_\chi$ are regular
there because the poles of $c$ are not zeros of $dc$.
\item \emph{The remaining points.} Outside an explicit finite set the Wick expansion of the saddle-point integral is regular. At the
points of this set that are neither zeros of $dc$ nor poles of $c$, regularity follows from \cref{lem:Z0} where $Z=0$, and from the WKB
recursion of $P'_p$ where $\varsigma=\pm2$.
\end{enumerate}
So $\Delta$ has no poles, and it is constant.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners,align=center,inner sep=6pt,minimum height=1.3cm,text width=3.6cm},
  lab/.style={font=\scriptsize,align=center}]
\node[box] (np) at (0,0) {non-perturbative\\ wave function $\mathcal J_{D_p}$\\ on $C_p$ (genus $d-1$)};
\node[box] (g0) at (5.75,0) {genus-zero\\ wave function $\psi_{D_p}$\\ on $C'_p=\mathbb P^1_\varsigma$};
\node[box] (sad) at (11.5,0) {formal saddle\\ expansion $\Psi_{\rm sad}$\\ of Masbaum's sum};
\node[box,text width=2.6cm,minimum height=.9cm] (A) at (11.5,2.6) {operator $P'_p$};
\draw[->,thick] (np) -- node[lab,above]{quotient\\ theorem} node[lab,below]{\cref{thm:quot}} (g0);
\draw[<->,thick] (g0) -- node[lab,above]{Liouville} node[lab,below]{regularity} (sad);
\draw[->,thick] (A) -- node[lab,right]{annihilates\\ (telescoping)} (sad);
\draw[->,thick,dashed] (A) to[bend right=12] node[lab,above left]{\cref{thm:tw-main,thm:Apoly}} (np);
\end{tikzpicture}
\caption{The structure of the proof for twist knots.}
\label{fig:strategy}
\end{figure}

\emph{The saddle side.} The summand of Masbaum's sum has a formal counterpart that satisfies the same first-order difference
equations in $k$, $m$ and $n$. A formal Laplace lemma in several variables (\cref{lem:fl}) then shows that every telescoping
recurrence of the summand annihilates $\Psi_{\rm sad}$ (\cref{thm:B1gen}). The inner sum over $m$ satisfies a recurrence of order $|p|$ in
closed form (\cref{prop:inner}), and the outer telescoping step is automatic (\cref{prop:outer}). The result is an operator $P'_p$ of order
$3|p|-1$ whose symbol is the equation of $C_p$ times a power of $xy+1$ (\cref{cor:P-all,lem:shape}).

\emph{The Liouville argument.} By induction on $k$ we show that $\Delta=j^{D_p}_{k-1}-S^{\rm sad}_k$, a rational function on
$\mathbb P^1_\varsigma$, has no poles; then it is constant. The possible poles are of three kinds.
\begin{itemize}
\item \emph{Branch points.} Near a branch value of $c$ we compare the monic $q$-difference operator that annihilates the series
$\psi_{D_p}$ on the sheets that meet there with the one that annihilates the series $\Psi_{\rm sad}$ on the same sheets. If both operators
have regular coefficients, their first difference shows that $\Delta$ is regular (\cref{lem:first-diff}). The TR side is regular by a
quantum-curve theorem (\cref{thm:qc0}), proved from KP integrability of genus-zero TR \cite{ABDKS-rational} and the loop equations
\cite{ABDKS-np}, extending the argument of \cite[\S5.3]{HockShadrin}. On the saddle side the operator is a right factor of $P'_p$, split
off by a Hensel-type factorisation (\cref{lem:hensel}); this needs only that $Z\ne0$ at the ramification points
(\cref{prop:tw-branch}).
\item \emph{Ideal points.} At the poles of $c$ several sheets of $C_p$ share the same leading behaviour $y\sim\xi x^s$. We introduce
\emph{ordinary blocks} of an operator at $x=\infty$ (\cref{def:block}), and show that WKB solutions are regular at ordinary blocks
(\cref{lem:reg-inf}) and that the blocks of $P'_p$ are ordinary for every $p$ (\cref{prop:slope0,prop:T2prime}).
\item \emph{Other points.} At the zeros of $\mathsf N_p$ the saddle coefficients are regular by a change of variables (\cref{lem:Z0}).
At $\varsigma=\pm2$ (when these are not ramification points) the WKB recursion of $P'_p$ is regular, and everywhere else the Wick
expansion is.
\end{itemize}

\subsection{Setting and conventions}\label{sec:tw-setting}
This subsection fixes the objects used throughout \cref{sec:twist}. We recall Masbaum's formula for the coloured Jones polynomial of a twist
knot and the shift ratios of its summand, fix conventions for $q$-difference operators and formal WKB series, recall how the Weyl
quotient of a curve is described by the functions $c$ and $Z$, and define topological recursion on a rational curve together with
the wave function attached to a base divisor.

\subsubsection{Masbaum's formula}\label{sec:masbaum}
Fix $p\in\Z$. We put $x=q^n$, $c=x+x^{-1}$ and
\[
	t_k(x)=\prod_{j=1}^k\big(c-q^j-q^{-j}\big).
\]
In the conventions of Garoufalidis and Sun \cite[eqs.~(3)--(5)]{GarSun} for Masbaum's cyclotomic formula \cite{Masbaum}, the
normalised coloured Jones polynomial of $K_p$ is
\begin{equation}\label{eq:masbaum}
\begin{gathered}
	J_n=\sum_{k\ge0}t_k(x)\,h_k,\qquad h_k=\sum_{m=0}^ks(k,m),\\
	s(k,m)=(-1)^{k+m+1}q^{\frac{k(k+3)}2+pm(m+1)+\frac{m(m-1)}2}\,\frac{(q^{2m+1}-1)\,(q;q)_k}{(q;q)_{k+m+1}(q;q)_{k-m}} .
\end{gathered}
\end{equation}
Here $1/(q;q)_N=0$ for $N<0$, so the summand vanishes for $m>k$. The sum over $k$ is finite, because $t_k(q^n)=0$ for $k\ge n$. For
$p=-1$ one finds $h_k=1$, and \eqref{eq:masbaum} becomes Habiro's formula for $4_1$ \cite{Habiro}. The summand is symmetric under
$m\mapsto-1-m$:
\[
	s(k,-1-m)=s(k,m).
\]
Indeed, the exponent $pm(m+1)$ is invariant, $\frac{m(m-1)}2$ increases by $2m+1$, the sign changes by $(-1)^{-2m-1}=-1$, the factor
$q^{2m+1}-1$ becomes $q^{-2m-1}-1=-q^{-2m-1}(q^{2m+1}-1)$, and the two Pochhammer symbols in the denominator are exchanged; the three
scalar factors $q^{2m+1}$, $-1$ and $-q^{-2m-1}$ multiply to $1$.

We write $X=q^k$ and $W=q^m$. The shift ratios of the summand are
\begin{equation}\label{eq:tw-ratios}
	\frac{s(k+1,m)}{s(k,m)}=\frac{-q^2X(1-qX)}{(1-q^2XW)(1-qX/W)},\qquad
	\frac{s(k,m+1)}{s(k,m)}=\frac{-q^{2p}W^{2p+1}(q^3W^2-1)(1-X/W)}{(qW^2-1)(1-q^2XW)} .
\end{equation}
For instance, in the second ratio the power of $q$ increases by $p\big((m+1)(m+2)-m(m+1)\big)+\frac{(m+1)m-m(m-1)}2=(2p+1)m+2p$, the
factor $q^{2m+1}-1$ becomes $q^{2m+3}-1$, and the two Pochhammer symbols in the denominator give $1-q^{k+m+2}$ and $(1-q^{k-m})^{-1}$.
The ratios of the outer factor are
\begin{equation}\label{eq:rj}
	\frac{t_k(x)}{t_{k-1}(x)}=c-X-X^{-1},\qquad
	r_j(x,X)\coloneqq\frac{t_k(q^jx)}{t_k(x)}=\frac{x-1}{q^jx-1}\cdot\frac{\prod_{l=1}^j(q^lxX-1)}{\prod_{l=0}^{j-1}(q^lx-X)} .
\end{equation}
The second formula follows from $c-q^l-q^{-l}=(x-q^l)(x-q^{-l})/x$: in the quotient $t_k(q^jx)/t_k(x)$ the two products
$\prod_{l=1}^k(q^jx-q^{\pm l})/(x-q^{\pm l})$ telescope to quotients of $j$ factors each, and collecting the powers of $q$ and of $X$ gives
\eqref{eq:rj}. We extend $t_k(x)$ to negative $k$ by the first relation of \eqref{eq:rj}, with $t_0=1$; for instance
\[
	t_{-1}=\frac1{c-2},\qquad t_{-2}=\frac1{(c-2)(c-q-q^{-1})}.
\]
All shift ratios of $t_k(x)s(k,m)$ in $k$, $m$ and $n$ are rational functions of $q$, $x$, $X$ and $W$.

\subsubsection{Difference operators, symbols and WKB series}\label{sec:ops}
We write $\Q(q,x)\langle\widehat E\rangle$ for the ring of operators $\sum_ja_j(q,x)\widehat E^{\,j}$ with $\widehat E\,a(q,x)=a(q,qx)\,
\widehat E$. With $q=e^\hb$ and $x=e^u$, such an operator acts on formal series in $\hb$ whose coefficients are functions of $u$, by
$(\widehat E\psi)(u)=\psi(u+\hb)$, re-expanded in $\hb$. We need the leading term of an operator at $q=1$.

\begin{definition}[symbol]\label{def:symbol}
Let $Q=\sum_j\varrho_j(q,x)\widehat E^{\,j}\ne0$ with $\varrho_j\in\Q(q,x)$, and let $m$ be the least order of vanishing at $q=1$
among the $\varrho_j$. The \emph{symbol} of $Q$ is
\[
	\sigma(Q)=\sum_j\big[(q-1)^{-m}\varrho_j\big]_{q=1}\,y^j\in\Q(x)[y].
\]
\end{definition}

The symbol is nonzero by the choice of $m$, and it is multiplicative: $\sigma(QP)=\sigma(Q)\sigma(P)$. Indeed,
$\varrho_i\widehat E^{\,i}\cdot\varrho'_j\widehat E^{\,j}=\varrho_i(q,x)\varrho'_j(q,q^ix)\widehat E^{\,i+j}$, and $\varrho'_j(q,q^ix)$ has the same
order of vanishing at $q=1$ as $\varrho'_j(q,x)$, with the same leading coefficient. So the leading coefficients multiply as
polynomials in $y$, and the product is nonzero because $\Q(x)[y]$ is a domain.

\begin{definition}[WKB series]\label{def:WKB}
A \emph{formal WKB series} on an open set $U$ is a series $\psi=\exp\big(\sum_{k\ge0}\hb^{k-1}S_k\big)$ whose coefficients $S_k$ are
holomorphic functions of $u$ on $U$, $S_0$ possibly multivalued with single-valued derivative. Its \emph{leading exponent} is
$e^{\partial_uS_0}$. It is a formal solution of an operator $P$ if $P\psi=0$, that is, if $\sum_ja_j(e^\hb,e^u)\,\psi(u+j\hb)/\psi(u)$,
expanded in $\hb$, vanishes.
\end{definition}

For each $j$ the ratio $\psi(u+j\hb)/\psi(u)$ is a formal series in $\hb$ equal to $y^j(1+O(\hb))$, where $y$ is the leading exponent.
Let $\psi_1,\dots,\psi_d$ be formal WKB series on $U$ with pairwise distinct leading exponents $y_1,\dots,y_d$. Then there is a unique
monic operator
\[
	L=\widehat E^{\,d}+\sum_{l<d}c_l\,\widehat E^{\,l},
\]
whose coefficients $c_l$ are formal series in $\hb$ with holomorphic coefficients on $U$, that annihilates $\psi_1,\dots,\psi_d$. It is
given by Cramer's rule from the $d\times(d+1)$ matrix with entries $\psi_i(u+l\hb)/\psi_i(u)$, $0\le l\le d$, whose leading part is
a matrix with invertible Vandermonde minor $(y_i^{\,l})_{1\le i\le d,\,0\le l<d}$; and it is unique because the difference of two such operators has order less than
$d$ and $d$ solutions with distinct leading exponents, so it vanishes. We call $L$ the \emph{monic operator} of
$\psi_1,\dots,\psi_d$. The same construction, with $(\hb\partial_x)^l\psi_i/\psi_i$ in place of the shift ratios, gives the monic
differential operator in $\hb\partial_x$ of $d$ formal WKB series in a variable $x$.

The Liouville argument of \cref{sec:tw-proof} compares the monic operators of two families of WKB series that agree to some order
in $\hb$. The next lemma computes the first difference between the two operators.

\begin{lemma}[first difference]\label{lem:first-diff}
Let $\psi_1,\dots,\psi_m$ and $\tilde\psi_1,\dots,\tilde\psi_m$ be formal WKB series on $U$, with the same pairwise distinct leading
exponents $y_1,\dots,y_m$, and let $L$ and $\tilde L$ be their monic operators. Suppose that for some $k\ge1$
\[
	\log\tilde\psi_i-\log\psi_i=\gamma_i(\hb)+\hb^{k-1}\Delta_i+O(\hb^k)\qquad(1\le i\le m),
\]
where $\gamma_i(\hb)$ does not depend on $u$ and $\Delta_i$ is a holomorphic function on $U$. Then
$\tilde L-L=\hb^k\sum_{l<m}\alpha_l\widehat E^{\,l}+O(\hb^{k+1})$ with holomorphic functions $\alpha_l$ on $U$, and the polynomial
$\mathcal A(Y)=\sum_{l<m}\alpha_lY^l$ satisfies
\begin{equation}\label{eq:S-delta}
	\mathcal A(y_i)=-\partial_u\Delta_i\cdot y_i\prod_{l\ne i}(y_i-y_l)\qquad(1\le i\le m).
\end{equation}
\end{lemma}

\begin{proof}
Write $\tilde L=\sum_{l\le m}\tilde c_l\widehat E^{\,l}$ with $\tilde c_m=1$. The equation $\tilde L\tilde\psi_i=0$ at order $\hb^0$ says
that the monic polynomial $\tilde\sigma(Y)=\sum_l\tilde c_l|_{\hb=0}Y^l$ of degree $m$ vanishes at $y_1,\dots,y_m$, so
$\tilde\sigma(Y)=\prod_l(Y-y_l)$. By hypothesis $\psi_i=C_i(\hb)\,\tilde\psi_i\,g_i$ with $C_i$ independent of $u$ and
$g_i=\exp\big(-\hb^{k-1}\Delta_i+O(\hb^k)\big)$, so that
\[
	\frac{g_i(u+l\hb)}{g_i(u)}=1-l\,\hb^k\,\partial_u\Delta_i+O(\hb^{k+1}) .
\]
We compute $\theta_i\coloneqq\tilde L\psi_i/\psi_i$. Since $\tilde L\tilde\psi_i=0$ and $\tilde\psi_i(u+l\hb)/\tilde\psi_i(u)=y_i^{\,l}(1+O(\hb))$,
\begin{align*}
	\theta_i&=\sum_{l\le m}\tilde c_l\,\frac{\tilde\psi_i(u+l\hb)}{\tilde\psi_i(u)}\,\frac{g_i(u+l\hb)}{g_i(u)}
	=-\hb^k\,\partial_u\Delta_i\sum_{l\le m}l\,\tilde c_l|_{\hb=0}\,y_i^{\,l}+O(\hb^{k+1})\\
	&=-\hb^k\,\partial_u\Delta_i\cdot y_i\prod_{l\ne i}(y_i-y_l)+O(\hb^{k+1}),
\end{align*}
because $\sum_ll\,\tilde c_l|_{\hb=0}Y^l=Y\partial_Y\tilde\sigma(Y)$. On the other hand $L\psi_i=0$, so
$\theta_i\psi_i=(\tilde L-L)\psi_i$. Write $\tilde L-L=\sum_{l<m}d_l\widehat E^{\,l}$. Then
\[
	\sum_{l<m}d_l\,\frac{\psi_i(u+l\hb)}{\psi_i(u)}=\theta_i\qquad(1\le i\le m).
\]
The matrix of this linear system has leading term the Vandermonde matrix $(y_i^{\,l})$, which is invertible, and $\theta_i=O(\hb^k)$.
So $d_l=O(\hb^k)$, and the coefficients $\alpha_l$ of $\hb^k$ in the $d_l$ satisfy $\sum_l\alpha_ly_i^{\,l}=[\hb^k]\theta_i$, which is
\eqref{eq:S-delta}.
\end{proof}

\subsubsection{The Weyl quotient}\label{sec:weyl}
The functions $c$ and $Z$ are defined on the Weyl quotient of every A-polynomial curve. Let $C$ be a curve with functions $x,y$ that
is stable under $\iota\colon(x,y)\mapsto(x^{-1},y^{-1})$, and put
\[
	c=x+x^{-1},\qquad Z=\frac{1+xy}{x+y}.
\]
Both are $\iota$-invariant: $\iota^*Z=(1+x^{-1}y^{-1})/(x^{-1}+y^{-1})=(xy+1)/(y+x)=Z$. Solving $Z(x+y)=1+xy$ for $y$ gives
\begin{equation}\label{eq:y-Z}
	y=\frac{1-xZ}{Z-x},
\end{equation}
so $\C(C)=\C(c,Z)(x)$, and $x$ has degree at most $2$ over $\C(c,Z)$ because $x^2-cx+1=0$. Since $\C(c,Z)\subset\C(C)^\iota$ and
$\C(C)$ has degree $2$ over $\C(C)^\iota$, we get $\C(C/\iota)=\C(c,Z)$: the quotient is the curve traced by $(c,Z)$. Conversely, if
$C'$ is a curve with functions $c$ and $Z$, the double cover $x+x^{-1}=c$ of $C'$ with the function \eqref{eq:y-Z} has the Weyl involution
$x\mapsto x^{-1}$, which maps $y$ to $(1-Z/x)/(Z-1/x)=(x-Z)/(xZ-1)=y^{-1}$. We use the identity
\begin{equation}\label{eq:c-Z-x}
	c-Z-Z^{-1}=\frac{(x-Z)(xZ-1)}{xZ}
\end{equation}
repeatedly; it is checked by expanding the right-hand side.

\subsubsection{Topological recursion with a base divisor}\label{sec:TR}
We use topological recursion on a rational curve in the following form \cite{EO}.

\begin{definition}[spectral curve of genus zero]\label{def:sc}
A \emph{spectral curve of genus zero} consists of $\Sigma=\mathbb P^1_\zeta$, a meromorphic function $x\colon\Sigma\to\mathbb P^1$ of degree
$d\ge2$ whose ramification points $a_1,\dots,a_N$ are simple, a germ of holomorphic function $y$ at each $a_i$ with $dy(a_i)\ne0$, and the
Bergman kernel $\omega_{0,2}=d\zeta_1d\zeta_2/(\zeta_1-\zeta_2)^2$. We put $\omega_{0,1}=y\,dx$ near each $a_i$ and write $\sigma_a$ for the
local deck involution of $x$ at a ramification point $a$.
\end{definition}

The correlators $\omega_{g,n}$, $2g-2+n\ge1$, are defined by the recursion
\begin{multline*}
	\omega_{g,n+1}(z_0,z_{[n]})=\sum_a\Res_{z\to a}K_a(z_0,z)\Big[\omega_{g-1,n+2}(z,\sigma_az,z_{[n]})\\
	+\sideset{}{'}\sum_{h,\,I\sqcup I'=[n]}\omega_{h,|I|+1}(z,z_I)\,\omega_{g-h,|I'|+1}(\sigma_az,z_{I'})\Big],
\end{multline*}
the sum over the ramification points, with the primed sum excluding the factors $\omega_{0,1}$, and the recursion kernel
\[
	K_a(z_0,z)=\frac{\int_{\sigma_az}^z\omega_{0,2}(z_0,\cdot)}{2\big(\omega_{0,1}(z)-\omega_{0,1}(\sigma_az)\big)} .
\]
For $2g-2+n\ge1$ the $\omega_{g,n}$ are symmetric meromorphic multidifferentials on $\Sigma^n$, with poles only at the ramification points
and without residues \cite{EO}. They depend on $y$ only through its germs at the ramification points, and only through
$\omega_{0,1}(z)-\omega_{0,1}(\sigma_az)$; so they do not change if $\omega_{0,1}$ is replaced by $\omega_{0,1}+x^*\eta$ with $\eta$ a germ of
one-form on the $x$-line near $x(a)$.

\begin{definition}[wave function with a base divisor]\label{def:psiD}
A \emph{base divisor} is a formal combination $D=\sum_iw_i[o_i]$ of points of $\Sigma$ that are not ramification points, with complex
weights and $\sum_iw_i=1$. We write $\int_D^p=\sum_iw_i\int_{o_i}^p$, and for $\chi\ge1$ we put
\[
	j^D_\chi(p)=\sum_{2g-2+n=\chi}\frac1{n!}\int_D^p\!\!\cdots\!\int_D^p\omega_{g,n}.
\]
The \emph{wave function} with base divisor $D$ is
\[
	\psi_D(p)=\exp\Big(\hb^{-1}s_0(p)+s_1(p)+\sum_{\chi\ge1}\hb^\chi j^D_\chi(p)\Big),
\]
with
\[
	s_0=\int_D^p\omega_{0,1},\qquad s_1=\frac12\int_D^p\!\!\int_D^p\Big(\omega_{0,2}-\frac{dx_1\,dx_2}{(x_1-x_2)^2}\Big),
\]
where, if some $o_i$ is a pole of $x$ or a singularity of $y$, the divergent constants in $s_0$ and $s_1$ are subtracted.
\end{definition}

Since the $\omega_{g,n}$ have no residues, the $j^D_\chi$ are rational functions on $\Sigma$, with poles only at the ramification points.
For a single base point, $D=[o]$, this is the usual TR wave function.

\paragraph{The spectral curve of $K_p$.} In \cref{sec:curve} we shall see that the critical points of Masbaum's sum form the rational
curve $C'_p=\mathbb P^1_\varsigma$ with the functions $c$ and $Z$ of \eqref{eq:tw-curve}. On the double cover $C_p$ given by
$x+x^{-1}=c$ we have the function $y$ of \eqref{eq:y-Z}. We put
\begin{equation}\label{eq:yprime}
	y'=\frac{\log y}{x-x^{-1}},\qquad y'\,dc=\log y\,du,
\end{equation}
using $dc=(x-x^{-1})\,du$. By \cref{thm:tw-ram} and \cref{lem:tw-infty}(1), at every ramification point $a$ of $c$ we have $c(a)\ne\pm2$, $y$ is finite and nonzero,
and $dy\ne0$. So, once a lift $x$ of $a$ and a branch of $\log y$ are chosen, $y'$ is a holomorphic germ at $a$. It does not depend on the
lift, since $x\mapsto x^{-1}$ maps $y$ to $y^{-1}$ and $\log y$ to $-\log y$. A change of the branch of $\log y$ adds
$2\pi ik\,du=2\pi ik\,dc/(x-x^{-1})$ to $y'\,dc$, a germ pulled back from the $c$-line, which does not change the correlators. Finally
$dy'\ne0$ at $a$: there $dc=0$, so $dx=0$ on $C_p$ and $d(x-x^{-1})=0$, whence $dy'=(dy/y)/(x-x^{-1})\ne0$. So
\[
	\Big(C'_p=\mathbb P^1_\varsigma,\ c,\ y',\ \frac{d\varsigma_1\,d\varsigma_2}{(\varsigma_1-\varsigma_2)^2}\Big)
\]
is a spectral curve of genus zero in the sense of \cref{def:sc}, with $c$ in the role of $x$. We write $\omega'_{g,n}$ for its
correlators, and $j^{D}_\chi$ for the coefficients of its wave functions.

The $\hb^0$ term of the wave function with the base divisor $D_p$ of \eqref{eq:tw-D} is explicit. Its points are poles of $c$, so the
regularisation of \cref{def:psiD} is needed.

\begin{lemma}[the $(0,2)$ term of $D_p$]\label{lem:02D}
For the spectral curve of $K_p$ and $D=D_p$,
\[
	s_1=-\frac12\log\big(c'(\varsigma)\,\mathsf N_{p-1}\mathsf M_p\big)+\mathrm{const}.
\]
In particular $S_1=-\frac12\log\big(c'(\varsigma)(c-2)\mathsf N_{p-1}\mathsf M_p\big)$ differs from $s_1$ by $-\frac12\log(c-2)$ plus a
constant, a function of $c$ which is analytic at every value $c\ne2,\infty$.
\end{lemma}

\begin{proof}
Put
\[
	\mathsf E(p,p')=\log\frac{\varsigma_p-\varsigma_{p'}}{c_p-c_{p'}} .
\]
Since $\partial_{\varsigma}\partial_{\varsigma'}\log(\varsigma-\varsigma')=(\varsigma-\varsigma')^{-2}$, and similarly for $c$, the function
$\mathsf E$ is a primitive of $\omega'_{0,2}-dc_1dc_2/(c_1-c_2)^2$ in both variables. On the diagonal it takes the value
$\mathsf E(p,p)=-\log c'(\varsigma_p)$. For any four points,
\[
	\int_{o}^{p}\!\!\int_{o'}^{p'}\Big(\omega'_{0,2}-\frac{dc_1\,dc_2}{(c_1-c_2)^2}\Big)=\mathsf E(p,p')-\mathsf E(p,o')-\mathsf E(o,p')+\mathsf E(o,o') .
\]
We take $p'=p$, average over $o,o'$ in the support of $D=\sum_iw_i[o_i]$ with the weights $w_i$, and use $\sum_iw_i=1$ and the symmetry
of $\mathsf E$:
\[
	s_1=\frac12\,\mathsf E(p,p)-\sum_iw_i\,\mathsf E(p,o_i)+\mathrm{const}.
\]
Every $o_i$ is a pole of $c$. For a finite pole $\varsigma_i$, $\mathsf E(p,o_i)=\log(\varsigma-\varsigma_i)$ up to a divergent constant, and
for $o_\infty$ the function $\mathsf E(p,o_\infty)$ is a divergent constant. The finite poles are the $d-1$ zeros of
$\mathsf N_{p-1}\mathsf M_p$, simple and with weight $\frac12$, and the leading coefficient of $\mathsf N_{p-1}\mathsf M_p$ is $\pm1$
(\cref{prop:tw-curve}). Hence
$s_1=-\frac12\log c'(\varsigma)-\frac12\sum_i\log(\varsigma-\varsigma_i)+\mathrm{const}=-\frac12\log\big(c'(\varsigma)\mathsf N_{p-1}\mathsf M_p\big)+\mathrm{const}$.
The weight of $o_\infty$ does not enter, because $\mathsf E(p,o_\infty)$ is constant.
\end{proof}

\subsection{The formal saddle expansion of Masbaum's sum}\label{sec:formal}
In this subsection we define the formal counterpart of the summand of Masbaum's formula and its formal saddle-point expansion. The
summand is replaced by a formal series in $\hb$ in the variables $\kappa=k\hb$, $\mu=m\hb$ and $u=\log x$, which satisfies the same
first-order difference equations as the summand (\cref{lem:tw-shift}). Its formal Laplace expansion at a critical point is defined
through an integral over a small chain, and the formal Laplace lemma (\cref{lem:fl}) records the three properties of this expansion
that we use: it kills total derivatives, it is invariant under shifts of the integration variables by multiples of $\hb$, and it is
compatible with shifts of the parameter $u$.

\subsubsection{Formal saddle expansions in several variables}\label{sec:fl}
Masbaum's sum has two summation variables, so we need the formal Laplace method in several variables and with a parameter. The idea
is to realise the formal expansion as the asymptotic expansion of an integral over a small steepest-descent chain. The properties
of \cref{lem:fl} then follow from Stokes' theorem and the uniqueness of asymptotic expansions.

\begin{definition}[formal saddle expansion]\label{def:fl}
Let $U\subset\C$ be open, let $\Phi(z;u)$ be holomorphic near the graph of a holomorphic map $z^*\colon U\to\C^n$, and suppose that
$z^*(u)$ is a non-degenerate critical point of $\Phi(\cdot\,;u)$ for every $u\in U$. Put $\Phi^*(u)=\Phi(z^*(u);u)$. Let $\mathcal A$ be
the ring of formal power series in $\hb$ whose coefficients are holomorphic near the graph of $z^*$.

After shrinking $U$ about any chosen parameter, by the holomorphic Morse lemma with parameters there are coordinates $w=w(z;u)$ near $z^*(u)$, holomorphic in $(z,u)$, with
\[ \Phi=\Phi^*-\tfrac12\textstyle\sum_iw_i^2 . \]
Let $\Gamma_u=\{w\in\mathbb R^n:\ |w|\le\delta\}$ for a small $\delta>0$. For a function $A(z;u)$ holomorphic near the graph of $z^*$ (an
\emph{amplitude}), let $\mathcal L_u[A]\in\mathcal O(U)[[\hb]]$ be the asymptotic expansion, as $\hb\to0^+$, of
\[ I[A](u,\hb)=(2\pi\hb)^{-n/2}\int_{\Gamma_u}e^{(\Phi(z;u)-\Phi^*(u))/\hb}A(z;u)\,d^nz . \]
We extend $\mathcal L_u$ to $\mathcal A$ by $\hb$-linearity. For $T=e^{\Phi/\hb}A$ with $A\in\mathcal A$, the \emph{formal saddle
expansion} of $T$ is
\[ \mathfrak L[T]=e^{\Phi^*/\hb}\,\mathcal L_u[A]. \]
\end{definition}

The amplitude $A$ is not to be confused with the A-polynomial; the context always makes clear which is meant. By Laplace's method the
expansion exists and is explicit. In the coordinates $w$ the integral is
\[ I[A](u,\hb)=(2\pi\hb)^{-n/2}\int_{|w|\le\delta}e^{-|w|^2/2\hb}\,A\,\mathcal J\,d^nw,\qquad\mathcal J=\det\Big(\frac{\partial z}{\partial w}\Big). \]
Expanding $A\mathcal J$ in a Taylor series in $w$ and using the Gaussian moments, with an exponentially small error from the region
$|w|>\delta$, gives
\[ \mathcal L_u[A]=\sum_{k\ge0}\frac{\hb^k}{k!}\Big(\tfrac12\Delta_w\Big)^k(A\mathcal J)\Big|_{w=0}. \]
So the coefficients are holomorphic in $u$. Let $H$ be the Hessian of $\Phi$ at $z^*$. Since
\[ H=-\Big(\frac{\partial w}{\partial z}\Big)^{\mathsf T}\Big(\frac{\partial w}{\partial z}\Big)\qquad\text{at }z^*, \]
we have $\mathcal J(0)^2=\det(-H)^{-1}$, and the leading coefficient is $A(z^*)\det(-H)^{-1/2}$. In terms of the
Taylor coefficients of $\Phi$ and $A$ at $z^*$, $\mathcal L_u[A]$ is the usual sum over Wick contractions with propagator $-H^{-1}$.

The expansion does not depend on $\delta$. It depends on the Morse chart only through the orientation of $\Gamma_u$, that is, up to a
global sign. Indeed, any two such chains are homologous, up to sign, relative to the set where
$\operatorname{Re}(\Phi-\Phi^*)<-\varepsilon$ for some $\varepsilon>0$, and the integrand is a closed holomorphic $n$-form; the
integral over the boundary of the homology is exponentially small.

\begin{lemma}[formal Laplace, several variables]\label{lem:fl}
In the situation of \cref{def:fl} the following hold.
\begin{enumerate}
\item \emph{Total derivatives.} $\mathfrak L[\hb\,\partial_{z_i}(e^{\Phi/\hb}B)]=0$ for every $B\in\mathcal A$ and every $i$.
\item \emph{Shifts of the variables.} Let $v\in\C^n$ and $T=e^{\Phi/\hb}A$. The series $T(z+\hb v;u)$, re-expanded in $\hb$ at fixed
$z$, is again of the form $e^{\Phi/\hb}A'$ with $A'\in\mathcal A$, and $\mathfrak L[T(\cdot+\hb v)-T]=0$.
\item \emph{Shifts of the parameter.} Let $j\in\C$. The series $T(z;u+j\hb)$, re-expanded in $\hb$ at fixed $z$, is of the form
$e^{\Phi/\hb}A''$ with $A''\in\mathcal A$, and $\mathfrak L[T(\cdot\,;u+j\hb)]$ is the series $\mathfrak L[T]$ evaluated at $u+j\hb$ and
re-expanded in $\hb$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\mathcal L_u$ is $\hb$-linear and every statement is compatible with truncation in $\hb$, it suffices to treat amplitudes that do
not depend on $\hb$.

\emph{Step 1: total derivatives.} We have
\[ \hb\,\partial_{z_i}\big(e^{(\Phi-\Phi^*)/\hb}B\big)\,d^nz=\pm\hb\,d\big(e^{(\Phi-\Phi^*)/\hb}B\,dz_1\cdots\widehat{dz_i}\cdots dz_n\big). \]
By Stokes' theorem the integral of this form over $\Gamma_u$ is an integral over $\partial\Gamma_u$. On $\partial\Gamma_u$ we have
$|w|=\delta$ with $w$ real, hence $\Phi-\Phi^*=-\delta^2/2$. So the integral is $O(e^{-\delta^2/2\hb})$, and its asymptotic expansion is
zero. Multiplying by $e^{\Phi^*/\hb}$ gives (1).

\emph{Step 2: shifts of the variables.} Put
\[ E_v(z;u,\hb)=\frac{\Phi(z+\hb v;u)-\Phi(z;u)}\hb , \]
which is holomorphic in $\hb$ near $\hb=0$, with $E_v=v\cdot\nabla_z\Phi+O(\hb)$. Then $T(z+\hb v)=e^{\Phi/\hb}e^{E_v}A(z+\hb v)$, and
expanding $e^{E_v}A(z+\hb v)$ in $\hb$ gives the first claim. Moreover
\[ T(z+\hb v)-T(z)=\int_0^1\frac{d}{ds}T(z+s\hb v)\,ds=\hb\sum_iv_i\,\partial_{z_i}\Big(e^{\Phi/\hb}\int_0^1e^{E_{sv}}A(z+s\hb v)\,ds\Big), \]
and the integral over $s$, expanded in $\hb$, is an element of $\mathcal A$. Now apply (1).

\emph{Step 3: shifts of the parameter.} Put
\[ E(z;u,\hb)=\frac{\Phi(z;u+j\hb)-\Phi(z;u)}\hb,\qquad E^*(u,\hb)=\frac{\Phi^*(u+j\hb)-\Phi^*(u)}\hb . \]
Both are holomorphic in $\hb$ near $0$, and $T(z;u+j\hb)=e^{\Phi(z;u)/\hb}e^{E}A(z;u+j\hb)$, which gives the first claim. For the second
we compute the same integral in two ways. For $\hb>0$ small consider
\[ I[A](u+j\hb,\hb)=(2\pi\hb)^{-n/2}\int_{\Gamma_{u+j\hb}}e^{(\Phi(z;u+j\hb)-\Phi^*(u+j\hb))/\hb}A(z;u+j\hb)\,d^nz . \]
The chains $\Gamma_{u+j\hb}$ and $\Gamma_u$ are members of a continuous family. For small $\hb$ the boundaries of all members lie in the
region where the real part of the exponent is below $-\delta^2/4\hb$. Since the integrand is a closed form, we may replace
$\Gamma_{u+j\hb}$ by $\Gamma_u$ at the cost of an exponentially small error. On $\Gamma_u$ the integrand is
$e^{(\Phi(z;u)-\Phi^*(u))/\hb}\,G$ with
\[ G=e^{E-E^*}A(z;u+j\hb), \]
which is holomorphic in $(z,u,\hb)$ near $\hb=0$. Laplace's method for an amplitude that depends holomorphically on $\hb$ gives the
expansion $\mathcal L_u[G]$, with $G$ replaced by its Taylor series in $\hb$.

On the other hand, the expansion $I[A](u',\hb)\sim\mathcal L_{u'}[A]$ holds uniformly for $u'$ in a complex neighbourhood of $u$, with
holomorphic coefficients. So $I[A](u+j\hb,\hb)$ is asymptotic to $\mathcal L_u[A]$ evaluated at $u+j\hb$ and re-expanded in $\hb$. By
uniqueness of asymptotic expansions the two series agree. Multiplying by $e^{\Phi^*(u+j\hb)/\hb}=e^{\Phi^*(u)/\hb}e^{E^*}$ gives (3).
\end{proof}

\subsubsection{The formal summand}\label{sec:summand}
We first treat the outer factor $t_k(x)$. Its logarithm is a sum of values of one function at the points $j\hb$, and the
Euler--Maclaurin formula turns this sum into an integral plus local corrections. Put
\[
	g(t)=c-e^t-e^{-t},\qquad \phi(t)=\log g(t),
\]
so that $\log t_k(x)=\sum_{j=1}^k\phi(j\hb)$.

\begin{definition}[Euler--Maclaurin series]\label{def:EM}
The \emph{Euler--Maclaurin series} of $t_k(x)$ is
\[
	T_0(\kappa;u)=\exp\Big[\hb^{-1}\!\int_0^\kappa\phi(t)\,dt+\tfrac12\phi(\kappa)+\sum_{r\ge1}\hb^{2r-1}\frac{B_{2r}}{(2r)!}\,\phi^{(2r-1)}(\kappa)\Big]\,(c-2)^{-1/2},
\]
a formal series in $\hb$ whose coefficients are functions of $\kappa$ and $u$.
\end{definition}

To see that this is the right formal object, write $D=\hb\partial_\kappa$. The sum $\Sigma(\kappa)=\sum_{j=1}^k\phi(j\hb)$ at
$\kappa=k\hb$ is characterised by $\Sigma(\kappa+\hb)-\Sigma(\kappa)=\phi(\kappa+\hb)$, and the formal solution of this difference
equation is
\[
	\Sigma=(1-e^{-D})^{-1}\phi=\Big(D^{-1}+\frac12+\sum_{r\ge1}\frac{B_{2r}}{(2r)!}D^{2r-1}\Big)\phi+\mathrm{const},
\]
which is the exponent of $T_0$. The constant is fixed by the factor $(c-2)^{-1/2}$: since $\phi(0)=\log(c-2)$, the exponent at
$\kappa=0$ is $\frac12\log(c-2)$, and $T_0(0;u)=1$.

\begin{lemma}[shifts of the Euler--Maclaurin series]\label{lem:EM}
Put $X=e^\kappa$. As formal series in $\hb$,
\begin{enumerate}
\item $T_0(\kappa+\hb;u)/T_0(\kappa;u)=c-qX-q^{-1}X^{-1}$;
\item $T_0(\kappa;u+j\hb)=r_j(x,X)\,T_0(\kappa;u)$ for $j\ge0$, with $r_j$ as in \eqref{eq:rj}.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (1) is the difference equation of $\Sigma$, since $\phi(\kappa+\hb)=\log(c-qX-q^{-1}X^{-1})$. For (2) it suffices to treat $j=1$,
since $r_j(x,X)=\prod_{l=0}^{j-1}r_1(q^lx,X)$. Let $F=\log T_0$ and
\[
	\Delta(\kappa;u)=F(\kappa;u+\hb)-F(\kappa;u)-\log r_1(x,e^\kappa).
\]
Shifting $u$ by $\hb$ replaces $x$ by $qx$. By (1), applied at $x$ and at $qx$, the differences $F(\kappa+\hb;\cdot)-F(\kappa;\cdot)$ at
$u+\hb$ and at $u$ are $\log\rho_{qx}(qX)$ and $\log\rho_x(qX)$, where $\rho_x(X)=x+x^{-1}-X-X^{-1}$. On the other hand
$r_1(x,qX)/r_1(x,X)=\big(t_{k+1}(qx)/t_k(qx)\big)\big/\big(t_{k+1}(x)/t_k(x)\big)$, so the rational identity
$r_1(x,qX)/r_1(x,X)=\rho_{qx}(qX)/\rho_x(qX)$ holds. Subtracting, the three differences cancel, and $(e^{\hb\partial_\kappa}-1)\Delta=0$.
Write $\Delta=\sum_{m\ge0}\hb^m\Delta_m(\kappa)$; the coefficient of $\hb^{m+1}$ in $(e^{\hb\partial_\kappa}-1)\Delta$ is $\Delta_m'$ plus
derivatives of $\Delta_0,\dots,\Delta_{m-1}$, so by induction on $m$ every $\Delta_m$ is independent of $\kappa$. At $\kappa=0$ we have
$T_0(0;u)=1$ for all $u$ and $r_1(x,1)=1$, so $\Delta(0;u)=0$. Hence $\Delta\equiv0$, which is (2) for $j=1$.
\end{proof}

For the inner factor we need the formal logarithm of the Pochhammer symbol. Let
\[
	\lambda(z)=-\hb^{-1}\mathrm{Li}_2(e^z)+\tfrac12\log(1-e^z)+\sum_{j\ge1}\frac{B_{2j}\hb^{2j-1}}{(2j)!}\,\partial_z^{2j-1}\log(1-e^z),
\]
the formal logarithm of $(q;q)_{z/\hb}$ modulo constants. It satisfies the difference equation of $\log(q;q)_k$. To see this, put
$D=\hb\partial_z$ and $f(z)=\log(1-e^z)$. The formal identity
\[
	\frac{e^{D}}{e^{D}-1}=\frac1{1-e^{-D}}=\frac1{D}+\frac12+\sum_{j\ge1}\frac{B_{2j}}{(2j)!}\,D^{2j-1}
\]
shows that $\lambda=\frac{e^D}{e^D-1}f$, where $D^{-1}f=\hb^{-1}\int f=-\hb^{-1}\mathrm{Li}_2(e^z)$, since
$\partial_z\mathrm{Li}_2(e^z)=-\log(1-e^z)$. Applying $e^D-1$ gives $(e^D-1)\lambda=e^Df$, that is,
\begin{equation}\label{eq:lambda-shift}
	\lambda(z+\hb)-\lambda(z)=\log(1-e^{z+\hb})
\end{equation}
as formal series in $\hb$ with coefficients analytic in $z$.

\begin{definition}[formal summand]\label{def:tw-T}
Let
\begin{align*}
	\mathcal S(\kappa,\mu)&=\exp\Big[\frac{\kappa^2+(2p+1)\mu^2}{2\hb}+\frac{i\pi(\kappa+\mu)}\hb+\frac{3\kappa+(2p-1)\mu}2+\log(e^{2\mu+\hb}-1)\\
	&\qquad\qquad+\lambda(\kappa)-\lambda(\kappa+\mu+\hb)-\lambda(\kappa-\mu)\Big],\\
	\mathcal T(\kappa,\mu;u)&=T_0(\kappa;u)\,\mathcal S(\kappa,\mu).
\end{align*}
\end{definition}

Each term of $\mathcal S$ is the formal counterpart of a factor of $s(k,m)$. The power $q^{\frac{k(k+3)}2}$ becomes
$e^{\kappa^2/2\hb+3\kappa/2}$, and $q^{pm(m+1)+\frac{m(m-1)}2}=q^{\frac{(2p+1)m^2}2+\frac{(2p-1)m}2}$ becomes
$e^{(2p+1)\mu^2/2\hb+(2p-1)\mu/2}$. The sign $(-1)^{k+m}$ becomes $e^{i\pi(\kappa+\mu)/\hb}$, and the overall sign $-1$ is dropped. The
factor $q^{2m+1}-1$ becomes $e^{2\mu+\hb}-1$, and the Pochhammer symbols $(q;q)_k$, $(q;q)_{k+m+1}$ and $(q;q)_{k-m}$ become
$e^{\lambda(\kappa)}$, $e^{\lambda(\kappa+\mu+\hb)}$ and $e^{\lambda(\kappa-\mu)}$.

\begin{lemma}[shift relations]\label{lem:tw-shift}
Put $q=e^\hb$, $X=e^\kappa$, $W=e^\mu$ and $x=e^u$. As formal series in $\hb$,
\begin{enumerate}
\item $\mathcal T(\kappa+\hb,\mu;u)/\mathcal T(\kappa,\mu;u)=(c-qX-q^{-1}X^{-1})\cdot s(k+1,m)/s(k,m)$;
\item $\mathcal T(\kappa,\mu+\hb;u)/\mathcal T(\kappa,\mu;u)=s(k,m+1)/s(k,m)$;
\item $\mathcal T(\kappa,\mu;u+j\hb)/\mathcal T(\kappa,\mu;u)=r_j(x,X)$ for $j\ge0$,
\end{enumerate}
where the right-hand sides are the rational functions \eqref{eq:tw-ratios} and \eqref{eq:rj}, expanded in $\hb$. Consequently, every
identity between rational functions that holds for the shifts of $t_k(x)s(k,m)$ in $k$, $m$ and $n$ holds for the shifts of $\mathcal T$
by $\hb$ in $\kappa$, $\mu$ and $u$.
\end{lemma}

\begin{proof}
Part (3) is \cref{lem:EM}(2), since only $T_0$ depends on $u$. For (1), the factor $T_0$ contributes $c-qX-q^{-1}X^{-1}$ by
\cref{lem:EM}(1). For $\mathcal S$ we compute the change of each term of the exponent under $\kappa\mapsto\kappa+\hb$. The quadratic term
gives $\kappa+\frac\hb2$, the sign term gives $i\pi$, and the linear term gives $\frac{3\hb}2$. By \eqref{eq:lambda-shift}, the three
$\lambda$-terms give $\log(1-e^{\kappa+\hb})-\log(1-e^{\kappa+\mu+2\hb})-\log(1-e^{\kappa-\mu+\hb})$. Hence
\[
	\frac{\mathcal S(\kappa+\hb,\mu)}{\mathcal S(\kappa,\mu)}=e^{\kappa+2\hb+i\pi}\ \frac{1-e^{\kappa+\hb}}{(1-e^{\kappa+\mu+2\hb})(1-e^{\kappa-\mu+\hb})}
	=\frac{-q^2X(1-qX)}{(1-q^2XW)(1-qX/W)} ,
\]
which is the first ratio in \eqref{eq:tw-ratios}. For (2), under $\mu\mapsto\mu+\hb$ the quadratic term gives $(2p+1)\mu+\frac{(2p+1)\hb}2$,
the sign term $i\pi$, the linear term $\frac{(2p-1)\hb}2$, and the logarithm $\log(e^{2\mu+3\hb}-1)-\log(e^{2\mu+\hb}-1)$. For the
$\lambda$-terms we use \eqref{eq:lambda-shift} in the forms $\lambda(\kappa+\mu+2\hb)=\lambda(\kappa+\mu+\hb)+\log(1-e^{\kappa+\mu+2\hb})$ and
$\lambda(\kappa-\mu-\hb)=\lambda(\kappa-\mu)-\log(1-e^{\kappa-\mu})$. This gives
\[
	\frac{\mathcal S(\kappa,\mu+\hb)}{\mathcal S(\kappa,\mu)}
	=e^{(2p+1)\mu+2p\hb+i\pi}\ \frac{e^{2\mu+3\hb}-1}{e^{2\mu+\hb}-1}\ \frac{1-e^{\kappa-\mu}}{1-e^{\kappa+\mu+2\hb}}
	=\frac{-q^{2p}W^{2p+1}(q^3W^2-1)(1-X/W)}{(qW^2-1)(1-q^2XW)} ,
\]
which is the second ratio in \eqref{eq:tw-ratios}. Since $T_0$ does not depend on $\mu$, this proves (2). The last statement follows,
because an identity between shifts of $t_k(x)s(k,m)$, divided by $t_k(x)s(k,m)$, is an identity between products of the ratios in
(1)--(3).
\end{proof}

\subsubsection{Critical points and the saddle expansion}\label{sec:crit}
The \emph{phase} of $\mathcal T$ is its coefficient of $\hb^{-1}$ in $\log\mathcal T$,
\begin{multline*}
	\Phi_p(\kappa,\mu;u)=\int_0^\kappa\log(c-e^t-e^{-t})\,dt+\frac{\kappa^2+(2p+1)\mu^2}2+i\pi(\kappa+\mu)\\
	-\mathrm{Li}_2(e^\kappa)+\mathrm{Li}_2(e^{\kappa+\mu})+\mathrm{Li}_2(e^{\kappa-\mu}).
\end{multline*}
With $Z=e^\kappa$ and $W=e^\mu$ its derivatives are
\begin{align*}
	\partial_\kappa\Phi_p&=\log(c-Z-Z^{-1})+\kappa+i\pi+\log(1-Z)-\log(1-ZW)-\log(1-Z/W),\\
	\partial_\mu\Phi_p&=(2p+1)\mu+i\pi-\log(1-ZW)+\log(1-Z/W),
\end{align*}
using $\partial_z\mathrm{Li}_2(e^z)=-\log(1-e^z)$. Critical points are taken modulo the branches of the logarithms: we require
$e^{\partial_\kappa\Phi_p}=e^{\partial_\mu\Phi_p}=1$, and at such a point we replace $\Phi_p$ by $\Phi_p+2\pi i(\ell_1\kappa+\ell_2\mu)$, with
the integers $\ell_1,\ell_2$ for which the gradient vanishes. The factor $e^{2\pi i(\ell_1\kappa+\ell_2\mu)/\hb}$ is invariant under the
shifts by $\hb$, so \cref{lem:tw-shift} is not affected. After clearing denominators, the critical equations read
\begin{equation}\label{eq:tw-saddle}
	-(cZ-Z^2-1)(1-Z)=(1-ZW)(1-Z/W),\qquad W^{2p}\,(Z-W)=1-ZW .
\end{equation}

The phase depends on $u$ only through $c$, and $\partial_uc=x-x^{-1}$. So at a critical point
\[
	\partial_u\Phi_p=\int_0^\kappa\frac{x-x^{-1}}{c-e^t-e^{-t}}\,dt=\int_1^{Z}\frac{(x^2-1)\,dX}{(x-X)(xX-1)}
	=\int_1^Z\Big(\frac1{x-X}+\frac{x}{xX-1}\Big)dX=\log\frac{1-xZ}{Z-x},
\]
where we used \eqref{eq:c-Z-x} and the substitution $X=e^t$; the boundary term at $X=1$ is $\log\frac{x-1}{x-1}=0$. Hence
\begin{equation}\label{eq:y-sad}
	y\coloneqq e^{\partial_u\Phi_p}=\frac{1-xZ}{Z-x},
\end{equation}
which is the function \eqref{eq:y-Z} of the Weyl quotient.

The solutions of \eqref{eq:tw-saddle} with $Z,W\in\C^*$ and $W^2\ne1$ form a dense open subset of a smooth projective curve $\mathcal V_0$, which we parametrise in \cref{prop:tw-curve}. The saddle
expansion is defined only where the critical point is non-degenerate and the amplitude is regular.

\begin{definition}[exceptional set]\label{def:B}
Let $H$ be the Hessian of $\Phi_p$ in $(\kappa,\mu)$. The \emph{exceptional set} $\mathfrak B\subset\mathcal V_0$ is the set of points where
$\det H=0$, or $Z$ or $W$ lies in $\{0,\infty\}$, or one of
\[
	Z=1,\qquad ZW=1,\qquad Z=W,\qquad W^2=1
\]
holds, or $c\in\{\infty,Z+Z^{-1}\}$.
\end{definition}

Outside $\mathfrak B$ and $c=2$ the critical point is non-degenerate, and all coefficients of the amplitude of $\mathcal T$ are analytic at it. Indeed,
these coefficients are polynomials in the derivatives of $\log(1-e^z)$ at $z\in\{\kappa,\kappa\pm\mu\}$, of $\log(e^{2\mu}-1)$ and of
$\log(c-e^\kappa-e^{-\kappa})$, which are regular because $Z\ne1$, $ZW\ne1$, $Z\ne W$, $W^2\ne1$ and $c\ne Z+Z^{-1}$.

\begin{definition}[saddle expansion]\label{def:sad}
For $v\in\mathcal V_0\setminus\mathfrak B$ with $c\ne2$ the \emph{saddle expansion} of Masbaum's sum is $\Psi_{\rm sad}(v)=\mathfrak L[\mathcal T]$, the formal
saddle expansion of \cref{def:fl} in the variables $(\kappa,\mu)$ with parameter $u$, at the critical point $(\log Z,\log W)$. We write
\[
	\Psi_{\rm sad}=\exp\Big(\hb^{-1}S_0+\sum_{k\ge1}\hb^{k-1}S^{\rm sad}_k\Big),\qquad S_0=\Phi_p^*,\quad \partial_uS_0=\log y .
\]
\end{definition}

By the Wick expansion, each $S^{\rm sad}_k$, $k\ge2$, and $e^{2S^{\rm sad}_1}$ are rational functions of $(c,Z,W)$ with rational
coefficients, regular on $\mathcal V_0\setminus\mathfrak B$, except for the factor $(c-2)^{-1}$ of $e^{2S^{\rm sad}_1}$, which comes from
$T_0$. Different normalisations of $\mathcal T$, such as the constants dropped in $\lambda$, change $\Psi_{\rm sad}$ by a factor that
depends on $\hb$ but not on $u$. In \cref{sec:curve} we show that these coefficients are rational functions on the Weyl quotient
$C'_p=\mathbb P^1_\varsigma$.

\subsection{The critical curve}\label{sec:curve}
We now solve the critical equations \eqref{eq:tw-saddle} and show that the critical curve is rational for every $p$, with an explicit
parametrisation by Chebyshev-type polynomials (\cref{prop:tw-curve}). The curve traced by $(c,Z)$ is the Weyl quotient $C'_p$ of the
curve $C_p$ traced by $(x,y)$, and the $\hb^0$ term of the saddle expansion selects the base divisor $D_p$. We also record the
behaviour of $y$ at the poles of $c$ (\cref{lem:tw-infty}) and show that the saddle coefficients are rational functions on
$C'_p$ (\cref{lem:sad-rational}).

The solutions are described by the following polynomials in $\varsigma=W+W^{-1}$.

\begin{definition}\label{def:tw-N}
Let $\mathsf N_j\in\Z[\varsigma]$, $j\in\Z$, be defined by $\mathsf N_0=1$, $\mathsf N_1=\varsigma-1$ and
$\mathsf N_{j+1}=\varsigma\,\mathsf N_j-\mathsf N_{j-1}$, and for $p\in\Z$ let
\[
	\mathsf M_p=\frac{\mathsf N_{p-1}-\mathsf N_p}{\varsigma-2}.
\]
\end{definition}

With $\varsigma=W+W^{-1}$ these are
\begin{equation}\label{eq:tw-NM}
	\mathsf N_j=\frac{W^{j+\frac12}+W^{-j-\frac12}}{W^{\frac12}+W^{-\frac12}}=\sum_{i=-j}^{j}(-1)^{i+j}W^i\quad(j\ge0),\qquad
	\mathsf M_p=-\frac{W^p-W^{-p}}{W-W^{-1}} .
\end{equation}
For the first formula, note that both sides agree for $j=0,1$ and satisfy the recursion of \cref{def:tw-N}, since
$W^{j+\frac32}+W^{-j-\frac32}=\varsigma\,(W^{j+\frac12}+W^{-j-\frac12})-(W^{j-\frac12}+W^{-j+\frac12})$; the quotient formula therefore holds
for all $j\in\Z$, and the sum formula for $j\ge0$. For the second,
\[
	\mathsf N_{p-1}-\mathsf N_p=\frac{(1-W)\big(W^{p-\frac12}-W^{-p-\frac12}\big)}{W^{\frac12}+W^{-\frac12}}
	=-\frac{(W^{\frac12}-W^{-\frac12})(W^p-W^{-p})}{W^{\frac12}+W^{-\frac12}},
\]
and dividing by $\varsigma-2=(W^{\frac12}-W^{-\frac12})^2$ gives the formula for $\mathsf M_p$.

We record the consequences that we use. The quotient formula is invariant under $j\mapsto-j-1$, so $\mathsf N_{-j-1}=\mathsf N_j$. The
polynomial $\mathsf N_j$ has degree $j$ for $j\ge0$, and for $p\ne0$ the function $\mathsf M_p$ is a polynomial of degree $|p|-1$. The zeros of $\mathsf N_j$,
$j\ge1$, are the values $W+W^{-1}$ with $W^{2j+1}=-1$, $W\ne-1$, that is $2\cos\frac{(2i+1)\pi}{2j+1}$ for $0\le i<j$; the zeros of
$\mathsf M_p$ are the values with $W^{2p}=1$, $W^2\ne1$, that is $2\cos\frac{i\pi}{|p|}$ for $0<i<|p|$. They are real and simple. The
polynomials $\mathsf N_p$, $\mathsf N_{p-1}$ and $\mathsf M_p$ are pairwise coprime. Indeed, a common zero would have $W^2=1$: for
$\mathsf N_p$ and $\mathsf N_{p-1}$ we would have $W^{2p+1}=W^{2p-1}=-1$, and in the other two cases $W^{2p}=1$ together with
$W^{2p\pm1}=-1$, so $W=-1$. But at $W^2=1$, that is $\varsigma=\pm2$,
\[
	\mathsf N_j(\pm2)=(\pm1)^j(1+j\mp j),\qquad \mathsf M_p(\pm2)=-(\pm1)^{p-1}p,
\]
and these values are nonzero.

\begin{proposition}[the critical curve of $K_p$]\label{prop:tw-curve}
Let $p\in\Z\setminus\{0,1\}$.
\begin{enumerate}
\item \emph{Parametrisation.} The solutions of \eqref{eq:tw-saddle} with $Z,W\in\C^*$ and $W^2\ne1$ form a dense open subset of the
smooth projective model $\mathcal V_0\cong\mathbb P^1_W$, with
\begin{equation}\label{eq:tw-curve}
	Z=\frac{\mathsf N_p}{\mathsf N_{p-1}},\qquad c=1+Z+\frac{\mathsf N_{p-1}}{\mathsf M_p},\qquad \varsigma=W+W^{-1}.
\end{equation}
The functions $c$ and $Z$ satisfy $\varsigma=1+Z^2+c\,(1-Z)$. So the curve traced by $(c,Z)$ is $C'_p=\mathbb P^1_\varsigma$, the map
$\varsigma\mapsto(c,Z)$ is injective where $c$ and $Z$ are finite, and $\mathcal V_0\to C'_p$ has degree $2$.
\item \emph{Identities.} $\varsigma\,\mathsf N_p\mathsf N_{p-1}-\mathsf N_p^2-\mathsf N_{p-1}^2=\varsigma-2$ and
$c-Z-Z^{-1}=(\mathsf N_p\mathsf M_p)^{-1}$.
\item \emph{Infinity.} The function $c$ has degree $d=2p-1$ for $p\ge2$ and $d=2|p|$ for $p\le-1$. Its poles are simple. They are
the $d-1$ zeros of $\mathsf N_{p-1}\mathsf M_p$ and the point $o_\infty=\{\varsigma=\infty\}$.
\item \emph{Special values.} $c=2-\frac1p$ at $\varsigma=2$, $c=-\frac{4p^2-2p+1}{p(2p-1)}$ at $\varsigma=-2$, and $c=\varsigma-1$ at the
zeros of $\mathsf N_p$. None of these values is $\pm2$.
\item \emph{Hessian and $S_1$.} On $C'_p$,
\begin{equation}\label{eq:tw-S1}
	\det H=-c'(\varsigma)\,(\varsigma+2)\,\mathsf N_p^2\,\mathsf N_{p-1}\mathsf M_p,\qquad
	e^{-2S^{\rm sad}_1}=\mathrm{const}\cdot c'(\varsigma)\,(c-2)\,\mathsf N_{p-1}\mathsf M_p .
\end{equation}
\item \emph{The set $\mathfrak B$.} The image of $\mathfrak B$ in $C'_p$ consists of the ramification points of $c$, the poles of $c$,
the points $\varsigma=\pm2$ and the zeros of $\mathsf N_p$.
\end{enumerate}
\end{proposition}

\begin{proof}
We begin with the identities in (2).

(2) Put $a=W^{\frac12}$, so that $\varsigma=a^2+a^{-2}$ and $(a+a^{-1})^2=\varsigma+2$. By \eqref{eq:tw-NM},
\[
	(a+a^{-1})^2\,\mathsf N_p\mathsf N_{p-1}=a^{4p}+a^{-4p}+a^2+a^{-2},\qquad
	(a+a^{-1})^2\,\mathsf N_j^2=a^{4j+2}+a^{-4j-2}+2 .
\]
Multiplying the first by $\varsigma=a^2+a^{-2}$ gives $a^{4p+2}+a^{-4p-2}+a^{4p-2}+a^{-4p+2}+a^4+a^{-4}+2$. Subtracting the second with
$j=p$ and with $j=p-1$ cancels the four terms $a^{\pm(4p\pm2)}$, and leaves
\[
	(a+a^{-1})^2\big(\varsigma\mathsf N_p\mathsf N_{p-1}-\mathsf N_p^2-\mathsf N_{p-1}^2\big)=a^4+a^{-4}-2=(\varsigma+2)(\varsigma-2).
\]
Dividing by $\varsigma+2$ gives the first identity. For the second we use (1), proved below without this identity:
$c=(\varsigma-1-Z^2)/(1-Z)$. Then
\begin{align*}
	c-Z-\frac1Z&=\frac{(\varsigma-1-Z^2)-Z(1-Z)-Z^{-1}(1-Z)}{1-Z}=\frac{\varsigma-Z-Z^{-1}}{1-Z}\\
	&=\frac{\varsigma\mathsf N_p\mathsf N_{p-1}-\mathsf N_p^2-\mathsf N_{p-1}^2}{\mathsf N_p(\mathsf N_{p-1}-\mathsf N_p)}=\frac{1}{\mathsf N_p\mathsf M_p},
\end{align*}
where we inserted $Z=\mathsf N_p/\mathsf N_{p-1}$, then the first identity and $\mathsf N_{p-1}-\mathsf N_p=(\varsigma-2)\mathsf M_p$.

(1) The second equation of \eqref{eq:tw-saddle} is $Z\,(W^{2p}+W)=1+W^{2p+1}$. Both sides vanish at $W=-1$, which is excluded. After
division by $W^{p+\frac12}(W^{\frac12}+W^{-\frac12})$ it becomes $Z\,\mathsf N_{p-1}=\mathsf N_p$, by the quotient formula of \eqref{eq:tw-NM}.
In the first equation, $(1-ZW)(1-Z/W)=1-\varsigma Z+Z^2$, and the left-hand side expands to
$1-Z+Z^2-cZ+cZ^2-Z^3$. Cancelling $1+Z^2$ on both sides and dividing by $-Z$ gives $\varsigma=1+Z^2+c\,(1-Z)$, so $Z\ne1$ since $\varsigma\ne2$, and
$c=(\varsigma-1-Z^2)/(1-Z)$. To obtain the formula for $c$ in \eqref{eq:tw-curve}, we use only the definition of $\mathsf M_p$:
\[
	(\varsigma-1)\mathsf N_{p-1}^2-\mathsf N_p^2=(\varsigma-2)\mathsf N_{p-1}^2+(\mathsf N_{p-1}-\mathsf N_p)(\mathsf N_{p-1}+\mathsf N_p)
	=(\varsigma-2)\big(\mathsf N_{p-1}^2+\mathsf M_p(\mathsf N_{p-1}+\mathsf N_p)\big),
\]
and $1-Z=(\varsigma-2)\mathsf M_p/\mathsf N_{p-1}$. So
\[
	c=\frac{\mathsf N_{p-1}^2+\mathsf M_p(\mathsf N_{p-1}+\mathsf N_p)}{\mathsf N_{p-1}\mathsf M_p}=1+\frac{\mathsf N_p}{\mathsf N_{p-1}}+\frac{\mathsf N_{p-1}}{\mathsf M_p}.
\]
Thus $W$ determines $(Z,c)$, and the formulas give a solution for generic $W$. Since $\varsigma=1+Z^2+c(1-Z)$ is a polynomial in $c$
and $Z$, the pair $(c,Z)$ determines $\varsigma$; so $\varsigma\mapsto(c,Z)$ is injective where $c$ and $Z$ are finite, the curve traced
by $(c,Z)$ has normalisation $\mathbb P^1_\varsigma$, and $\mathcal V_0\to C'_p$ is the map $W\mapsto W+W^{-1}$, of degree $2$.

(3) In $c=1+\mathsf N_p/\mathsf N_{p-1}+\mathsf N_{p-1}/\mathsf M_p$ the denominators $\mathsf N_{p-1}$ and $\mathsf M_p$ are coprime,
have simple zeros, and are coprime to the numerators. So the finite poles of $c$ are the $\deg\mathsf N_{p-1}+\deg\mathsf M_p$ zeros of
$\mathsf N_{p-1}\mathsf M_p$, all simple. For $p\ge2$ the degrees of $\mathsf N_p,\mathsf N_{p-1},\mathsf M_p$ are $p,p-1,p-1$, so the first
fraction has a simple pole at $\varsigma=\infty$ and the second is finite there; the number of poles is $2(p-1)+1=2p-1$. For
$p=-n\le-1$ we have $\mathsf N_p=\mathsf N_{n-1}$ and $\mathsf N_{p-1}=\mathsf N_n$, so the degrees are $n-1,n,n-1$; now the second
fraction has a simple pole at $\varsigma=\infty$ and the first is finite there, and the number of poles is $n+(n-1)+1=2n$. This is $d$.

(4) At $\varsigma=2$ we have $\mathsf N_j=1$ and $\mathsf M_p=-p$, so $Z=1$ and $c=2-\frac1p$. This is not $2$, and it is $-2$ only for
$p=\frac14$. At $\varsigma=-2$ we have $\mathsf N_j=(-1)^j(2j+1)$ and $\mathsf M_p=(-1)^pp$, so
\[
	Z=-\frac{2p+1}{2p-1},\qquad \frac{\mathsf N_{p-1}}{\mathsf M_p}=-\frac{2p-1}p,\qquad
	c=1-\frac{2p+1}{2p-1}-\frac{2p-1}{p}=-\frac{4p^2-2p+1}{p(2p-1)} .
\]
Here $c=-2$ would mean $4p^2-2p+1=4p^2-2p$, that is $1=0$, and $c=2$ would mean $8p^2-4p+1=0$, which has no real root. At a zero of
$\mathsf N_p$ the first identity of (2) gives $\mathsf N_{p-1}^2=2-\varsigma$, and $\mathsf M_p=\mathsf N_{p-1}/(\varsigma-2)$, hence
$\mathsf N_{p-1}/\mathsf M_p=\varsigma-2$, $Z=0$ and $c=\varsigma-1$. The zeros of $\mathsf N_p$ lie in $]-2,2[$, so $c\ne2$. And
$c=-2$ would mean $\varsigma=-1=2\cos\frac{2\pi}3$, that is $\frac{2i+1}{2j+1}=\frac23$ for integers $i,j$, which is impossible
because the left-hand side has odd numerator and denominator.

(5) From the derivatives of $\Phi_p$ computed before \eqref{eq:tw-saddle},
\[
	\partial_c\partial_\kappa\Phi_p=\frac1{c-Z-Z^{-1}}=\mathsf N_p\mathsf M_p,\qquad \partial_c\partial_\mu\Phi_p=0,
\]
by (2), and
\[
	H_{\kappa\mu}=\frac{ZW}{1-ZW}-\frac{Z/W}{1-Z/W}=\frac{Z\,(W-W^{-1})}{(1-ZW)(1-Z/W)}=-\frac{Z\,(W-W^{-1})\,\mathsf N_{p-1}^2}{\varsigma-2}.
\]
In the last step we used
\[
	(1-ZW)(1-Z/W)=1-\varsigma Z+Z^2=-Z\,\frac{\varsigma\mathsf N_p\mathsf N_{p-1}-\mathsf N_p^2-\mathsf N_{p-1}^2}{\mathsf N_p\mathsf N_{p-1}}
	=-\frac{\varsigma-2}{\mathsf N_{p-1}^2},
\]
again by (2) and $Z=\mathsf N_p/\mathsf N_{p-1}$. Differentiating the two critical equations along the curve, with $'=d/d\varsigma$,
gives
\[
	H_{\kappa\kappa}\kappa'+H_{\kappa\mu}\mu'=-\mathsf N_p\mathsf M_p\,c',\qquad H_{\kappa\mu}\kappa'+H_{\mu\mu}\mu'=0 .
\]
The second equation gives $\kappa'=-H_{\mu\mu}\mu'/H_{\kappa\mu}$, and inserting this in the first gives
$\det H\cdot\mu'=\mathsf N_p\mathsf M_p\,c'\,H_{\kappa\mu}$. Since $\mu'=(W-W^{-1})^{-1}$ and $(W-W^{-1})^2=\varsigma^2-4$,
\[
	\det H=-\mathsf N_p\mathsf M_p\,c'\,Z\,\mathsf N_{p-1}^2\,\frac{\varsigma^2-4}{\varsigma-2}
	=-c'(\varsigma)\,(\varsigma+2)\,\mathsf N_p^2\,\mathsf N_{p-1}\mathsf M_p,
\]
using $Z\mathsf N_{p-1}^2=\mathsf N_p\mathsf N_{p-1}$. This is the first formula of \eqref{eq:tw-S1}.

For the second, the $\hb^0$ part of the amplitude of the formal summand at the critical point is
\[
	A_0=\Big(\frac{c-Z-Z^{-1}}{c-2}\Big)^{\frac12}Z^{\frac32}\,W^{\frac{2p-1}2}\,(W^2-1)\,
	\frac{(1-Z)^{\frac12}}{(1-ZW)^{\frac32}(1-Z/W)^{\frac12}} .
\]
The first factor comes from $T_0$, the factors $Z^{\frac32}W^{\frac{2p-1}2}$ from the linear terms $\frac{3\kappa+(2p-1)\mu}2$, the
factor $W^2-1$ from $\log(e^{2\mu+\hb}-1)$, and the last fraction from the $\hb^0$ parts of the three functions $\lambda$. Since
$\lambda(z+\hb)=\lambda(z)+\log(1-e^{z+\hb})$, the $\hb^0$ part of $\lambda(z+\hb)$ is $\frac32\log(1-e^z)$; this gives the exponent
$\frac32$ of $1-ZW$, from $\lambda(\kappa+\mu+\hb)$. The Gaussian integral gives $e^{S^{\rm sad}_1}=\mathrm{const}\cdot A_0\det(-H)^{-1/2}$,
so $e^{-2S^{\rm sad}_1}=\mathrm{const}\cdot\det H/A_0^2$. By the first equation of \eqref{eq:tw-saddle},
$(c-Z-Z^{-1})(1-Z)=-(1-ZW)(1-Z/W)/Z$, so the factors $1-Z/W$ cancel in $A_0^2$ and
\[
	\frac{\det H}{A_0^2}=-\det H\,(c-2)\,\frac{(1-ZW)^2}{Z^2\,W^{2p-1}(W^2-1)^2}.
\]
From $Z=(1+W^{2p+1})/(W+W^{2p})$ we get $1-ZW=W^{2p}(1-W^2)/(W+W^{2p})$, so, omitting the factor $Z^{-2}$, the last fraction is
\[
	\frac{W^{4p}}{W^{2p-1}(W+W^{2p})^2}=\frac{W^{2p-1}}{(1+W^{2p-1})^2}=\frac1{(\varsigma+2)\,\mathsf N_{p-1}^2},
\]
where the last equality is $(\varsigma+2)\mathsf N_{p-1}^2=(W^{p-\frac12}+W^{-p+\frac12})^2$, by \eqref{eq:tw-NM}. Inserting $\det H$ and $Z^2\mathsf N_{p-1}^2=\mathsf N_p^2$ gives
$\det H/A_0^2=c'(\varsigma)(c-2)\mathsf N_{p-1}\mathsf M_p$, which is the second formula of \eqref{eq:tw-S1}.

(6) By definition, $\mathfrak B$ is the set where $\det H=0$, or $Z$ or $W$ lies in $\{0,\infty\}$, or one of $Z=1$, $ZW=1$, $Z=W$, $W^2=1$ holds,
or $c\in\{\infty,Z+Z^{-1}\}$. By (5), $\det H$ vanishes at the ramification points ($c'=0$), at $\varsigma=-2$ and at the zeros of
$\mathsf N_p$, and possibly at poles of $c$. By (2), $c=Z+Z^{-1}$ has no solution with $c$ finite. By the formula for
$(1-ZW)(1-Z/W)$ in the proof of (5), $ZW=1$ or $Z=W$ holds only at $\varsigma=2$ (with $c$ finite). The conditions $Z=0$, $Z=\infty$,
$Z=1$, $W\in\{0,\infty\}$ and $W^2=1$ are $\mathsf N_p=0$, $\mathsf N_{p-1}=0$, $(\varsigma-2)\mathsf M_p=0$, $\varsigma=\infty$ and
$\varsigma=\pm2$. The zeros of $\mathsf N_{p-1}\mathsf M_p$ and $\varsigma=\infty$ are the poles of $c$ by (3). This gives the list.
\end{proof}

For $p=-1$ we have $Z=\mathsf N_0/\mathsf N_1=(\varsigma-1)^{-1}$, so $\varsigma=1+Z^{-1}$ and $c=Z+Z^{-1}+1$, and $Z$ is a
coordinate on $C'_{-1}$. For $p=2$ we have $Z=\mathsf N_2/\mathsf N_1=(\varsigma^2-\varsigma-1)/(\varsigma-1)$, and in the coordinate
$r=1/(1-\varsigma)$ one finds $Z=1+r-r^{-1}$ and $c=(r^3+r^2-2r+1)/(r(r-1))$ (\cref{sec:nobase}).

\paragraph{The base divisor.} By \cref{prop:tw-curve}(5), $e^{-2S^{\rm sad}_1}$ is a constant times $c'(\varsigma)(c-2)F$, where
$F=\mathsf N_{p-1}\mathsf M_p$ has simple zeros at the $d-1$ finite poles of $c$ and leading coefficient $\pm1$. On the other hand, the proof
of \cref{lem:02D} shows that for any base divisor $D=\sum_iw_i[o_i]$ supported on the poles of $c$ the regularised $(0,2)$ term is
$-\frac12\log c'(\varsigma)-\sum_{\varsigma(o_i)\ne\infty}w_i\log(\varsigma-\varsigma(o_i))$ up to a constant. So $S^{\rm sad}_1$ differs from the
$(0,2)$ term of $D$ by a function of $c$ alone exactly when every finite pole of $c$ has weight $\frac12$. Indeed, after removing $-\frac12\log(c-2)$ the differential of the
difference has residues $w_i-\frac12$ at the finite poles and no other finite poles. If it is pulled back from the $c$-line, the
residues at all poles of $c$ are equal since they are simple, so their sum forces each to be zero. The converse is immediate. The point $o_\infty$ has
$\varsigma=\infty$, so it does not appear in this condition, and its weight is fixed by the total weight $1$:
\begin{equation}\label{eq:tw-D}
	D_p=\frac12\sum_{\mathsf N_{p-1}\mathsf M_p(o)=0}[o]+\Big(1-\frac{d-1}2\Big)[o_\infty]=\frac12\,(c)_\infty-\frac{d-2}2\,[o_\infty] .
\end{equation}
The points of $D_p$ are poles of $c$, so they are not ramification points. The weight $\frac{3-d}2$ of $o_\infty$ is $\frac12$ for $4_1$, $0$
for $5_2$, $-\frac12$ for $6_1$ and $-1$ for $7_2$; in general it is $2-p$ for $p\ge2$ and $\frac32-|p|$ for $p\le-1$. For $p=-1$ the finite
pole is $\varsigma=1$, that is $Z=\infty$, and $o_\infty$ is $Z=0$, so $D_{-1}=\frac12[Z=0]+\frac12[Z=\infty]$. For $p=2$ the finite poles
$\varsigma=1$ and $\varsigma=0$ (the zero of $\mathsf M_2=-\varsigma$) are $r=\infty$ and $r=1$ in the coordinate $r=1/(1-\varsigma)$, and
$o_\infty$, which has weight $0$, is $r=0$.

\paragraph{The curve $C_p$.} We write $C_p$ for the smooth compact curve given by the double cover $x+x^{-1}=c$ of $C'_p$, with the
function $y=(1-xZ)/(Z-x)$ of \eqref{eq:y-Z}, and $\pi\colon C_p\to C'_p$ for the projection. By \cref{sec:weyl}, $C_p$ carries the
Weyl involution $\iota\colon x\mapsto x^{-1}$, which maps $y$ to $y^{-1}$, and $C'_p=C_p/\iota$. At a critical point of the phase, the
values of $x$ and of $y=e^{\partial_u\Phi_p}$ are those of a point of $C_p$, by \eqref{eq:y-sad}. So $C_p$ is the curve traced by $(x,y)$
at the critical points. We show in \cref{thm:tw-ram} that $C_p$ is irreducible of genus $d-1$.

\begin{remark}[the A-polynomial]\label{rem:Apoly}
The curve $C_p$ is a component of the zero set of the classical limit of a recurrence of $J_n(K_p)$: by \cref{cor:P-all} and \cref{lem:shape} below,
the symbol of the operator $P'_p$, which satisfies $P'_pJ=b_p$, is $w(x)(xy+1)^{e_1}$ times the equation of $C_p$, and the equation of
$C_p$ occurs with multiplicity one. This is consistent with the AJ conjecture; independently of it, \cref{prop:tw-Apoly} below shows that
$C_p$ is the non-abelian component of the A-polynomial curve of $K_p$. For $5_2$ the equation of $C_2$ is the A-polynomial
$-x^7+(x^7-2x^6-2x^5+x^3-x^2)y+(-x^5+x^4-2x^2-2x+1)y^2-y^3$, in the variables $x=M^2$, $y=L$, and for $6_1$ the degree $4$ of
$C_{-2}\to\mathbb P^1_x$ is the degree in $L$ of its A-polynomial.
\end{remark}

We now prove that $C'_p$ is the character variety and $C_p$ the A-polynomial curve, by an explicit map to the Riley representations
\cite{Riley}. For the two-bridge knot $b(\alpha,\beta)$ the group is $\pi=\langle a,b\mid aw=wb\rangle$, with
$w=b^{\varepsilon_1}a^{\varepsilon_2}\cdots a^{\varepsilon_{\alpha-1}}$ and $\varepsilon_i=(-1)^{\lfloor i\beta/\alpha\rfloor}$. Put
\[
	\rho_{M,z}(a)=\begin{pmatrix}M&1\\0&M^{-1}\end{pmatrix},\qquad \rho_{M,z}(b)=\begin{pmatrix}M&0\\-z&M^{-1}\end{pmatrix}.
\]
This defines a representation iff $\phi(M,z)=0$, for the Riley polynomial $\phi$, and every nonabelian representation is conjugate to one of
these \cite{Riley}. Here $z=\operatorname{tr}\rho(ab^{-1})-2$ and $c=\operatorname{tr}\rho(a^2)=M^2+M^{-2}$. The longitude is
$\lambda=w\tilde w\,a^{-2\sigma}$, with $\tilde w$ the reversed word and $\sigma=\sum\varepsilon_i$, and its eigenvalue is $L=\rho(\lambda)_{11}$. Let
$f_j$ be the Chebyshev polynomials $f_0=0$, $f_1=1$, $f_{j+1}=uf_j-f_{j-1}$; then $\mathsf N_j=f_{j+1}-f_j$, and $X^k=f_k(\operatorname{tr}X)X-f_{k-1}(\operatorname{tr}X)$
for $X\in\mathrm{SL}_2$ (Cayley--Hamilton). Write $A=a^{-1}$, $B=b^{-1}$.

\begin{proposition}[the A-polynomial curve of $K_p$]\label{prop:tw-Apoly}
Let $p\in\Z\setminus\{0,1\}$, $(\alpha,\beta)=(4p-1,2p-1)$ for $p\ge2$ and $(4|p|+1,2|p|+1)$ for $p\le-1$, and put
\[
	z(\varsigma)=\frac{(\varsigma-2)f_p(\varsigma)}{f_p(\varsigma)-f_{p-1}(\varsigma)} .
\]
\begin{enumerate}
\item At every point of $C_p$ over a generic $\varsigma$, with $M^2=x$, $\rho_{M,z(\varsigma)}$ is a representation of the group of $b(\alpha,\beta)$,
with longitude eigenvalue $L=y^{-1}$.
\item The map $\varsigma\mapsto(c(\varsigma),z(\varsigma))$ is birational from $C'_p$ onto the curve of nonabelian characters $\{\phi=0\}$, with
inverse $\varsigma=\operatorname{tr}\rho(baBA)$ for $p\ge2$ and $\varsigma=\operatorname{tr}\rho(bABa)$ for $p\le-1$. The nonabelian character
variety is irreducible.
\item The map $(x,y^{-1})\colon C_p\dashrightarrow\C^*\times\C^*$ is birational onto the zero set of the non-abelian factor of the A-polynomial of
$b(\alpha,\beta)$ in the variables $x=M^2$, $L$. So $C_p$ is the smooth projective model of the geometric component of the A-polynomial curve.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The word.} For $p\ge2$, $i\beta/\alpha=\frac i2-\frac i{2\alpha}$ with $0<\frac i{2\alpha}<\frac12$, so $\lfloor i\beta/\alpha\rfloor$ is $\frac i2-1$
for even $i$ and $\frac{i-1}2$ for odd $i$; for $p\le-1$, $i\beta/\alpha=\frac i2+\frac i{2\alpha}$ and $\lfloor i\beta/\alpha\rfloor=\lfloor\frac i2\rfloor$.
In both cases $\varepsilon_i$ depends only on $i\bmod4$, and since $\alpha-1=4(p-1)+2$, resp.\ $4|p|$,
\[
	w=V^{p-1}ba,\quad V=baBA\quad(p\ge2),\qquad w=U^{|p|},\quad U=bABa\quad(p\le-1),
\]
with $\sigma=2$, resp.\ $0$.

\emph{The identities.} Let $p\ge2$ and put $F=f_{p-1}(\varsigma)$, $G=f_{p-2}(\varsigma)$, so that $f_p=\varsigma F-G$ and
$F^2-\varsigma FG+G^2=1$; for $p\le-1$ put $F=f_{|p|}(\varsigma)$, $G=f_{|p|-1}(\varsigma)$. Then $c$, $Z$ and $z(\varsigma)$ are rational functions of
$(\varsigma,F,G)$. Substitute $z=z(\varsigma)$ and reduce modulo $M^4-cM^2+1$ and $F^2-\varsigma FG+G^2-1$. One finds $\operatorname{tr}\rho(V)=
\operatorname{tr}\rho(\tilde V)=\varsigma$ (resp.\ for $U$), so that $\rho(w)=(F\rho(V)-G)\rho(ba)$, $\rho(\tilde w)=\rho(ab)(F\rho(\tilde V)-G)$ (resp.\
$F\rho(U)-G$, $F\rho(\tilde U)-G$). With these, the entries of $\rho(aw)-\rho(wb)$ and $Ly-1$ vanish identically. These are finitely many identities in
$(\varsigma,F,G,M)$, independent of $p$, checked exactly (\texttt{tw\_apoly.wl}). This proves (1), and $\operatorname{tr}\rho(V)=\varsigma$
(resp.\ $\operatorname{tr}\rho(U)=\varsigma$) on the image gives the inverse in (2). (The parametrisation is that of \cite[Prop.~3.8]{MPvL} for
$J(2,2p)$, with their $t$ equal to $\varsigma$.)

\emph{Irreducibility.} The closure of the image of $C'_p$ is a component of $\{\phi=0\}$ over which $c$ has degree $d=(\alpha-1)/2$ (\cref{prop:tw-curve}(3)).
The Riley polynomial has degree $(\alpha-1)/2$ in $z$ and leading coefficient $\pm M^k$ \cite{Riley} (we computed $\phi$ for $1\le|p|\le5$:
leading coefficient $\pm M^{2|p|}$ after clearing negative powers of $M$). So $\{\phi=0\}$ is the closure of the image, and is irreducible, as also shown in \cite[Thm.~1.1]{MPvL}. It contains the character of the holonomy representation.

(3) By (1) and (2) the closure of the image of $(x,y^{-1})$ is the non-abelian part of the eigenvalue curve, and it is irreducible. The map is generically
injective because $y$ separates the points of $C_p$ over a generic $x$ (\cref{thm:tw-ram}(4)).
\end{proof}

The identification is $L=y^{-1}$ for $b(\alpha,\beta)$ in Riley's normalisation, hence $L=y$ for its mirror image, which has the same group and the
inverse longitude eigenvalue; the twist knots are $b(\alpha,\beta)$ only up to mirror image, and the A-polynomial of $5_2$ quoted in
\cref{rem:Apoly} is in the convention $L=y$. In particular the AJ conjecture is not needed to identify $C_p$ with the A-polynomial curve.

The next lemma describes $y$ at the points of $C_p$ over the poles of $c$, which are the ideal points of the curve.

\begin{lemma}[the ideal points]\label{lem:tw-infty}
\begin{enumerate}
\item The function $y$ is finite and nonzero at every point of $C_p$ over a finite value of $c$.
\item Let $\varsigma_0$ be a zero of $\mathsf N_{p-1}$. At the point of $C_p$ over $\varsigma_0$ with $x=\infty$,
\[
	y=x^2\big(1+(\varsigma_0-2)x^{-1}+O(x^{-2})\big).
\]
\item Let $\varsigma_0$ be a zero of $\mathsf M_p$. At the point of $C_p$ over $\varsigma_0$ with $x=\infty$,
\[
	y=1+(2-\varsigma_0)x^{-1}+O(x^{-2}).
\]
\item At the point of $C_p$ over $o_\infty$ with $x=\infty$, $y\sim-x^{2p+1}$ for $p\ge2$ and $y\sim x^{2p}$ for $p\le-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (1).} The function $y$ vanishes only where $Z=x^{-1}$ and has poles only where $Z=x$; in both cases $c=x+x^{-1}=Z+Z^{-1}$.
By \cref{prop:tw-curve}(2), $c-Z-Z^{-1}=(\mathsf N_p\mathsf M_p)^{-1}$ does not vanish where $c$ is finite. So $y$ is finite and nonzero
wherever $c$ is finite.

\emph{Part (2).} Near a zero $\varsigma_0$ of $\mathsf N_{p-1}$, put $\epsilon=c-Z-1=\mathsf N_{p-1}/\mathsf M_p$. From $x+x^{-1}=c$ we get
$x=Z+1+\epsilon-x^{-1}$, so
\[
	Z-x=-(1+\epsilon-x^{-1}),\qquad 1-xZ=-x^2+(1+\epsilon)x, \qquad
	y=x^2\,\frac{1-(1+\epsilon)x^{-1}}{1+\epsilon-x^{-1}} .
\]
At $\varsigma_0$ the first identity of \cref{prop:tw-curve}(2) gives $\mathsf N_p^2=2-\varsigma_0$, and
$\mathsf M_p=(\mathsf N_{p-1}-\mathsf N_p)/(\varsigma-2)=\mathsf N_p/(2-\varsigma_0)$, so $\mathsf N_p/\mathsf M_p=2-\varsigma_0$ there.
Since $Z=\mathsf N_p/\mathsf N_{p-1}$ has a simple pole at $\varsigma_0$ and $x=Z+O(1)$, we have $\varsigma-\varsigma_0=O(x^{-1})$ and
\[
	\epsilon=\frac{\mathsf N_{p-1}}{\mathsf N_p}\cdot\frac{\mathsf N_p}{\mathsf M_p}=(2-\varsigma_0)\,x^{-1}+O(x^{-2}).
\]
In the formula for $y$ the numerator is $1-x^{-1}+O(x^{-2})$ and the inverse of the denominator is $1-\epsilon+x^{-1}+O(x^{-2})$;
the terms $-x^{-1}$ and $+x^{-1}$ cancel, and
\[
	y=x^2\big(1-\epsilon+O(x^{-2})\big)=x^2\big(1+(\varsigma_0-2)x^{-1}+O(x^{-2})\big).
\]

\emph{Part (3).} Near a zero $\varsigma_0$ of $\mathsf M_p$, put $\epsilon=1-Z=(\varsigma-2)\mathsf M_p/\mathsf N_{p-1}$. Then
$c=1+Z+(\varsigma-2)/\epsilon$ by \eqref{eq:tw-curve}. Since $c=x+O(x^{-1})$ and $Z\to1$, this gives $\epsilon=(\varsigma_0-2)x^{-1}+O(x^{-2})$.
Moreover
\[
	y=\frac{1-xZ}{Z-x}=Z\,\frac{1-(xZ)^{-1}}{1-Zx^{-1}}=Z+(Z^2-1)x^{-1}+O(x^{-2})=Z+O(x^{-2}),
\]
because $Z^2-1=O(x^{-1})$. Hence $y=1-\epsilon+O(x^{-2})=1+(2-\varsigma_0)x^{-1}+O(x^{-2})$.

\emph{Part (4).} By \eqref{eq:c-Z-x} and \cref{prop:tw-curve}(2),
\[
	(x-Z)(xZ-1)=xZ\,\big(c-Z-Z^{-1}\big)=\frac{xZ}{\mathsf N_p\mathsf M_p},
\]
which gives the two expressions
\[
	y=\frac{(xZ-1)^2\,\mathsf N_p\mathsf M_p}{xZ}=\frac{xZ}{\mathsf N_p\mathsf M_p\,(x-Z)^2}.
\]
For $p\ge2$, near $\varsigma=\infty$ we have $Z\sim\varsigma$, $\mathsf N_{p-1}/\mathsf M_p\to-1$, $x\sim c\sim\varsigma$ and
$\mathsf N_p\mathsf M_p\sim-\varsigma^{2p-1}$; the first expression gives $y\sim-x^{2p+1}$. For $p\le-1$ we have $Z\sim\varsigma^{-1}$,
$x\sim c\sim\varsigma$, $xZ\to1$ and $\mathsf N_p\mathsf M_p\sim\varsigma^{2|p|-2}$; the second expression gives $y\sim x^{2p}$.
\end{proof}

So for $p\ge3$ or $p\le-2$ several ideal points share the same leading behaviour of $y$: the $\deg\mathsf N_{p-1}$ points of (2) all have
$y\sim x^2$, and the $\deg\mathsf M_p$ points of (3) all have $y\sim1$. This is the source of the difficulties treated in \cref{sec:inf}.

\paragraph{The saddle expansion on $C'_p$.} The two critical points $(\log Z,\pm\log W)$ over a point of $C'_p$ give the same expansion
up to a constant factor. To see this, consider the ratio
\[
	\rho(\kappa,\mu)=\frac{\mathcal T(\kappa,-\mu-\hb;u)}{\mathcal T(\kappa,\mu;u)}=\frac{\mathcal S(\kappa,-\mu-\hb)}{\mathcal S(\kappa,\mu)} .
\]
Under $\mu\mapsto-\mu-\hb$ the quadratic term of $\mathcal S$ changes by $(2p+1)\mu+\frac{(2p+1)\hb}2$, the sign term by
$-\frac{2\pi i\mu}\hb-i\pi$, the linear term by $-(2p-1)\mu-\frac{(2p-1)\hb}2$, and the logarithm by
$\log\frac{e^{-2\mu-\hb}-1}{e^{2\mu+\hb}-1}=-2\mu-\hb+i\pi$, while the two terms $\lambda(\kappa+\mu+\hb)$ and $\lambda(\kappa-\mu)$ are
exchanged. All terms except $-\frac{2\pi i\mu}\hb$ cancel, so $\rho=e^{-2\pi i\mu/\hb}$ and
$\mathcal T(\kappa,\mu;u)=e^{2\pi i\mu/\hb}\,\mathcal T(\kappa,-\mu-\hb;u)$. The factor $e^{2\pi i\mu/\hb}$ is absorbed into the choice of the
integers $\ell_1,\ell_2$ of \cref{sec:crit}. Now \cref{lem:fl}(2) removes the shift by $-\hb$, and the change of variables $\mu\mapsto-\mu$,
which maps the critical point $(\log Z,-\log W)$ to $(\log Z,\log W)$ and changes the orientation of the chain by a sign, identifies the
two expansions up to a constant factor.

\begin{lemma}[rationality on $C'_p$]\label{lem:sad-rational}
Each $S^{\rm sad}_k$, $k\ge2$, and $e^{2S^{\rm sad}_1}$ are rational functions on $C'_p=\mathbb P^1_\varsigma$, and
$e^{-2S^{\rm sad}_1}$ is a constant times $c'(\varsigma)(c-2)\mathsf N_{p-1}\mathsf M_p$.
\end{lemma}

\begin{proof}
By the Wick expansion, $S^{\rm sad}_k$, $k\ge2$, is a rational function of $(c,Z,W)$ with rational coefficients. Since $c$ and $Z$ are
rational in $\varsigma$ by \cref{prop:tw-curve}(1), it is an element $f$ of the quadratic extension $\Q(\varsigma)(W)$, with Galois
involution $\tau\colon W\mapsto W^{-1}$. By the previous paragraph, $\tau f-f$ is a constant $\gamma_k$. Applying $\tau$ gives
$f-\tau f=\gamma_k$, so $\gamma_k=0$ and $f\in\Q(\varsigma)$. The function $e^{2S^{\rm sad}_1}$ is a rational function of $(c,Z,W)$,
since it involves $\det(-H)^{-1}$ and the factor $(c-2)^{-1}$ of $T_0$ but no square roots. Since $\log\rho$ has no term of order $\hb^0$, the
constant factor between the two expansions is, at order $\hb^0$, the orientation sign, whose square is $1$; so $e^{2S^{\rm sad}_1}$ is
$\tau$-invariant. The last statement is \cref{prop:tw-curve}(5).
\end{proof}

From now on we regard the $S^{\rm sad}_k$, $k\ge2$, as rational functions on $C'_p$, defined up to additive constants.

\subsection{The ramification of the Weyl quotient}\label{sec:ram}
In this subsection we prove \cref{thm:tw-ram}, which collects what the rest of the section uses about the ramification of $c$ on
$C'_p$: the ramification is simple, the branch values differ from $\pm2$, $dy\ne0$ at the ramification points, $y$ separates the points
of every finite fibre over $c\ne\pm2$, and $Z\ne0$ at the ramification points. The first statement rests on a simpler formula for $c$ (\cref{lem:tw-cF}): it is
$\varsigma$ plus the reciprocal of a polynomial with real simple zeros, and for such functions all critical points are simple, by a short
argument with the Schwarz--Pick lemma (\cref{prop:ram-real}). The second follows from a closed formula for $c+2$ and a reduction modulo
$2$ (\cref{lem:tw-pm2}), and the others are short computations. Since the poles of $c$ are simple, the Riemann--Hurwitz formula gives $2d-2$ ramification points counted
with multiplicity, all at finite values of $c$.

\begin{lemma}[a closed form]\label{lem:tw-cF}
Let $p\in\Z\setminus\{0,1\}$ and $F\coloneqq\mathsf N_{p-1}\mathsf M_p$. Then
\[ c=\varsigma+\frac1F . \]
\end{lemma}

\begin{proof}
By \cref{prop:tw-curve}(2), $c-Z-Z^{-1}=(\mathsf N_p\mathsf M_p)^{-1}$. With $Z=\mathsf N_p/\mathsf N_{p-1}$ and the first identity of
\cref{prop:tw-curve}(2),
\[ \varsigma-Z-Z^{-1}=\frac{\varsigma\mathsf N_p\mathsf N_{p-1}-\mathsf N_p^2-\mathsf N_{p-1}^2}{\mathsf N_p\mathsf N_{p-1}}
=\frac{\varsigma-2}{\mathsf N_p\mathsf N_{p-1}} . \]
Subtracting, and using $(\varsigma-2)\mathsf M_p=\mathsf N_{p-1}-\mathsf N_p$,
\[ c-\varsigma=\frac{\mathsf N_{p-1}-(\varsigma-2)\mathsf M_p}{\mathsf N_p\mathsf N_{p-1}\mathsf M_p}
=\frac{\mathsf N_p}{\mathsf N_p\mathsf N_{p-1}\mathsf M_p}=\frac1{\mathsf N_{p-1}\mathsf M_p} . \qedhere \]
\end{proof}

The polynomial $F\in\Z[\varsigma]$ has degree $d-1$, and its zeros are the $d-1$ finite poles of $c$ (\cref{prop:tw-curve}(3)), which are
real, simple and lie in $]-2,2[$ (see the remarks after \eqref{eq:tw-NM}). Its leading coefficient is $-1$ for $p\ge2$ and $1$ for $p\le-1$: the polynomial $\mathsf N_j$ is
monic of degree $j$ for $j\ge0$, $\mathsf N_{-j-1}=\mathsf N_j$, and $\mathsf M_p=(\mathsf N_{p-1}-\mathsf N_p)/(\varsigma-2)$ has leading
term $-\varsigma^{p-1}$ for $p\ge2$ and $\varsigma^{|p|-1}$ for $p\le-1$. The next proposition holds for any function of this form.

\begin{proposition}[critical points of $\varsigma+1/F$]\label{prop:ram-real}
Let $F\in\R[\varsigma]$ be a nonconstant polynomial all of whose zeros are real and simple, and let $c=\varsigma+1/F$. Then every zero of
$c'$ is simple.
\end{proposition}

\begin{proof}
Let $t_1,\dots,t_r$ be the zeros of $F$. We have $c'=(F^2-F')/F^2$, and $F^2-F'=F\cdot G$ with
\[ G\coloneqq F-L,\qquad L\coloneqq\frac{F'}F=\sum_{j=1}^r\frac1{\varsigma-t_j} . \]
The polynomial $F^2-F'$ does not vanish at the zeros of $F$, which are simple. So the zeros of $c'$ are the zeros of $G$, with the same
multiplicities, and we must show that the zeros of $G$ are simple.

\emph{Real zeros.} At a real zero of $G$ we have $F'=F^2>0$ and $L'=-\sum_j(\varsigma-t_j)^{-2}<0$, so $G'=F'-L'>0$.

\emph{Non-real zeros.} Since $G$ has real coefficients, it suffices to treat a zero $z$ in the upper half-plane $H$. For
$\varsigma\in H$ we have $\operatorname{Im}L=-\operatorname{Im}\varsigma\sum_j|\varsigma-t_j|^{-2}<0$, so $L$ maps $H$ into $-H$, and
$w\coloneqq F(z)=L(z)$ lies in $-H$. By Rolle's theorem the zeros of $F'$ are real, so the critical values of $F$ are real, and $F$
restricts to an unramified covering $F^{-1}(-H)\to-H$. Since $-H$ is simply connected, there is a holomorphic map
$\tau\colon-H\to\C$ with $F\circ\tau=\mathrm{id}$ and $\tau(w)=z$. Its image is connected, contains $z$, and does not meet the real
axis, where $F$ is real; so $\tau(-H)\subset H$. Hence
\[ \Lambda\coloneqq L\circ\tau\colon -H\to-H \]
is a holomorphic self-map of $-H$ with the fixed point $w$. We have $G\circ\tau=\mathrm{id}-\Lambda$, and $\tau$ is a local
biholomorphism; so $z$ is a multiple zero of $G$ if and only if $\Lambda'(w)=1$. By the Schwarz--Pick lemma, a holomorphic self-map of
a half-plane with a fixed point at which its derivative equals $1$ is the identity. Then $L\circ\tau=\mathrm{id}=F\circ\tau$, so $L=F$
on the open set $\tau(-H)$, hence everywhere. This is impossible, because $L$ has poles at the $t_j$ and $F$ is a polynomial. So $z$ is
a simple zero of $G$.
\end{proof}

The values $c=\pm2$ are the values of $c$ over which the double cover $C_p\to C'_p$ is branched. The next lemma shows that they are not
branch values of $c$. For $c=-2$ this follows from a closed formula, and for $c=2$ from its reduction modulo $2$, in which the two
values $2$ and $-2$ become the same.

\begin{lemma}[the values $\pm2$]\label{lem:tw-pm2}
Let $p\in\Z\setminus\{0,1\}$. Each of the functions $c-2$ and $c+2$ has $d$ simple zeros on $C'_p$. In particular $c\ne\pm2$ at the
ramification points of $c$.
\end{lemma}

\begin{proof}
By \cref{lem:tw-cF}, $c\mp2=n_\pm/F$ with
\[ n_\pm\coloneqq(\varsigma\mp2)\,F+1\in\Z[\varsigma] . \]
Each of the two polynomials $n_+$, $n_-$ has degree $d$ and the same leading coefficient as $F$, which is $1$ or $-1$, and it has no zero
in common with $F$. So the zeros of $c\mp2$ are those of $n_\pm$, with the same multiplicities, and it suffices to show that $n_+$ and
$n_-$ have $d$ distinct zeros each.

\emph{The polynomial $n_-$.} By \eqref{eq:tw-NM}, for all $j,p\in\Z$,
\[ \mathsf N_j=\frac{W^{2j+1}+1}{W^j\,(W+1)},\qquad\mathsf M_p=-\frac{W^{2p}-1}{W^{p-1}(W^2-1)},\qquad\varsigma+2=\frac{(W+1)^2}W . \]
Hence $(\varsigma+2)F=-(W^{2p-1}+1)(W^{2p}-1)/\big(W^{2p-1}(W-1)\big)$, and
\[ n_-=\frac{W^{2p-1}(W-1)-(W^{2p-1}+1)(W^{2p}-1)}{W^{2p-1}(W-1)}=\frac{1-W^{4p-1}}{W^{2p-1}(W-1)}, \]
because the terms $W^{2p}$ and $W^{2p-1}$ cancel in the numerator. The right-hand side is the formula for $\mathsf N_{2p-1}$ with $W$
replaced by $-W$, that is, with $\varsigma$ replaced by $-\varsigma$. So
\begin{equation}\label{eq:tw-cpm2}
	n_-(\varsigma)=\mathsf N_{2p-1}(-\varsigma),\qquad n_+=n_--4F .
\end{equation}
The polynomial $\mathsf N_{2p-1}$ has degree $d$ and $d$ distinct real zeros (see the remarks after \eqref{eq:tw-NM}; for $p\le-1$ it is
$\mathsf N_{2|p|}$). So $n_-$ has $d$ distinct zeros.

\emph{The polynomial $n_+$.} By \eqref{eq:tw-cpm2}, $n_+\equiv\mathsf N_{2p-1}$ modulo $2$, and we show that this reduction has $d$
distinct zeros in an algebraic closure $k$ of $\mathbb F_2$. We use the variable $W$ again, through the injective homomorphism
$\mathbb F_2[\varsigma]\to\mathbb F_2[W^{\pm1}]$, $\varsigma\mapsto W+W^{-1}$, under which $\mathsf N_{2p-1}$ becomes
$(W^{4p-1}+1)/\big(W^{2p-1}(W+1)\big)$. Let $m=|4p-1|$, an odd integer with $\frac{m-1}2=d$. The polynomial $W^m+1$ is prime to its
derivative $W^{m-1}$, so it has $m$ distinct roots in $k$. The roots different from $1$ are the zeros of $(W^{4p-1}+1)/(W+1)$, and none
of them equals its inverse, since $W^2=1$ means $W=1$ in characteristic $2$. Two elements $W,W'$ of $k^*$ have $W+W^{-1}=W'+W'^{-1}$
only if $W'\in\{W,W^{-1}\}$. So the reduction of $\mathsf N_{2p-1}$ has $\frac{m-1}2=d$ distinct zeros in $k$. The reduction of $n_+$
modulo $2$ is this polynomial; it has degree $d$ and $d$ distinct zeros, so its discriminant is not zero. Since $n_+$ and its reduction
have the same degree, this discriminant is the reduction of the discriminant of $n_+$, which is therefore odd, and $n_+$ has $d$ distinct
zeros.
\end{proof}

By \eqref{eq:tw-cpm2} the fibre of $c$ over $-2$ is explicit: it consists of the points $\varsigma=-2\cos\frac{(2i+1)\pi}m$, $0\le i<d$,
where $m=|4p-1|$ is the first parameter of the two-bridge knot $K_p=b(4p-1,2p-1)$, resp.\ $b(4|p|+1,2|p|+1)$.

The last ingredient concerns the points where $Z=0$. They need separate treatment on the saddle side (\cref{lem:Z0}), because the factor
$xy+1$ of the symbol of $P'_p$ vanishes there, and we must know that they are not ramification points.

\begin{lemma}[the points with $Z=0$]\label{lem:tw-Z0ram}
Let $p\in\Z\setminus\{0,1\}$. No zero of $\mathsf N_p$ is a ramification point of $c$.
\end{lemma}

\begin{proof}
Let $\varsigma_0$ be a zero of $\mathsf N_p$, so that $Z(\varsigma_0)=0$ and $c(\varsigma_0)=\varsigma_0-1$ (\cref{prop:tw-curve}(4)).
Differentiating the relation $\varsigma=1+Z^2+c\,(1-Z)$ of \cref{prop:tw-curve}(1) with respect to $\varsigma$ gives
$1=(2Z-c)\,Z'+(1-Z)\,c'$, and at $\varsigma_0$ this reads
\[ c'(\varsigma_0)=1+(\varsigma_0-1)\,Z'(\varsigma_0) . \]
To compute $Z'(\varsigma_0)$ we use the variable $W$. By the second equation of \eqref{eq:tw-saddle}, $Z=(1+W^{2p+1})/(W+W^{2p})$. At
$\varsigma_0$ the numerator vanishes, so $W^{2p}=-W^{-1}$, and the denominator is $W-W^{-1}\ne0$ because $\varsigma_0\ne\pm2$. Hence, at
$\varsigma_0$,
\[ \frac{dZ}{dW}=\frac{(2p+1)\,W^{2p}}{W+W^{2p}}=-\frac{2p+1}{W^2-1},\qquad\frac{d\varsigma}{dW}=\frac{W^2-1}{W^2},\qquad
Z'(\varsigma_0)=-\frac{(2p+1)\,W^2}{(W^2-1)^2}=-\frac{2p+1}{\varsigma_0^2-4}, \]
where we used $(W-W^{-1})^2=\varsigma^2-4$. Therefore
\[ c'(\varsigma_0)=\frac{Q(\varsigma_0)}{\varsigma_0^2-4},\qquad Q(\varsigma)\coloneqq\varsigma^2-(2p+1)\,\varsigma+(2p-3), \]
and we must show that $Q(\varsigma_0)\ne0$. The number $\varsigma_0$ is a zero of the monic integer polynomial $\mathsf N_p$, all of
whose zeros lie in $]-2,2[$. If $\varsigma_0$ is rational, it is an integer, so $\varsigma_0\in\{-1,0,1\}$; but $Q(-1)=4p-1$,
$Q(0)=2p-3$ and $Q(1)=-3$ are odd. If $\varsigma_0$ is irrational and $Q(\varsigma_0)=0$, then $Q$ is the minimal polynomial of
$\varsigma_0$, and its other root is a conjugate of $\varsigma_0$, hence also a zero of $\mathsf N_p$. Then both roots of $Q$ lie in
$]-2,2[$, so their sum and their product satisfy $|2p+1|<4$ and $|2p-3|<4$, which leaves only $p\in\{0,1\}$. So $Q(\varsigma_0)\ne0$.
\end{proof}

\begin{theorem}[the ramification of $c$]\label{thm:tw-ram}
Let $p\in\Z\setminus\{0,1\}$. Then:
\begin{enumerate}
\item $c$ has $2d-2$ simple ramification points on $C'_p$, all at finite values of $c$;
\item no branch value is $\pm2$; $c^2-4$ has $2d$ simple zeros, and the double cover $C_p\colon x+x^{-1}=c$ of $C'_p$ is irreducible
of genus $d-1$;
\item $dZ\ne0$ at the ramification points, and $dy\ne0$ at the points of $C_p$ over them;
\item distinct points of a fibre of $c$ over a value $c\ne\pm2,\infty$ have distinct values of $y$ at their lifts with a common value of
$x$;
\item $Z\ne0$ at the ramification points.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (1).} The poles of $c$ are simple (\cref{prop:tw-curve}(3)), so the ramification points are the zeros of
$c'(\varsigma)=(F^2-F')/F^2$, that is, of the polynomial $F^2-F'$ of degree $2d-2$. The polynomial $F$ is not constant, and its zeros are
real and simple; for $p=-1$ it is $F=\varsigma-1$, since $\mathsf N_{-2}=\varsigma-1$ and $\mathsf N_{-1}=\mathsf M_{-1}=1$. So
\cref{prop:ram-real} shows that the zeros of $F^2-F'$ are simple.

\emph{Part (2).} By \cref{lem:tw-pm2}, $c^2-4$ has $2d$ simple zeros, so no ramification point has $c=\pm2$. The double cover
$x+x^{-1}=c$ is branched exactly over these $2d$ points, so it is irreducible, and by the Riemann--Hurwitz formula it has genus $d-1$.

\emph{Part (3).} Differentiating $\varsigma=1+Z^2+c\,(1-Z)$ gives $d\varsigma=(2Z-c)\,dZ+(1-Z)\,dc$. At a ramification point $a$ we have
$dc=0$, and $d\varsigma\ne0$ because $\varsigma$ is a coordinate; so $dZ\ne0$. Let $P$ be a point of $C_p$ over $a$. By (2),
$x(P)\ne\pm1$, so $\pi$ is unramified at $P$ and $x$ is locally a function of $c$; hence $dx=0$ at $P$. Since $y=(1-xZ)/(Z-x)$,
\[ dy=\frac{\partial y}{\partial Z}\,dZ=\frac{x^2-1}{(Z-x)^2}\,dZ\qquad\text{at }P . \]
Here $Z$ is finite, because $a$ is not a pole of $c$, and $Z\ne x$, because $c-Z-Z^{-1}\ne0$ where $c$ is finite
(\cref{prop:tw-curve}(2)). So $dy\ne0$ at $P$.

\emph{Part (4).} Fix $x\ne\pm1$. Then $y=(1-xZ)/(Z-x)$ is a M\"obius function of $Z$, with determinant $x^2-1\ne0$. So two points of a
fibre of $c$ with the same $y$ have the same $(c,Z)$, and they coincide by \cref{prop:tw-curve}(1).

\emph{Part (5).} The points with $Z=0$ at which $c$ is finite are the zeros of $\mathsf N_p$, and they are not ramification points by
\cref{lem:tw-Z0ram}.
\end{proof}

We do not know whether the branch values of $c$ are pairwise distinct for every $p$. They are for $2\le|p|\le100$, by an exact
computation (\cref{app:checks}). The proof does not need this: \cref{thm:qc0} and \cref{prop:tw-branch} allow several ramification points
over one value of $c$.

\subsection{The hypotheses of the quotient theorem}\label{sec:tw-H}
We now check that the curves $C_p$ satisfy the hypotheses (H1)--(H3) of \cref{sec:q-setting}, so that the quotient theorem
(\cref{thm:quot}) applies. Here $C'_p\cong\mathbb P^1$, so the characteristic of $C'_p$ is the unique one, $L_{\chi'}=\cO(-1)$, and the
lifted characteristic $L_\chi=\pi^*\cO(-1)\otimes\cO(W_+)$ separates the Weierstrass points over $x=1$ from those over $x=-1$.

\begin{lemma}[the hypotheses for twist knots]\label{lem:tw-H}
For every $p\in\Z\setminus\{0,1\}$ the curve $C_p$, with $\iota\colon x\mapsto x^{-1}$, satisfies \textup{(H1)--(H3)}. It has genus
$d-1$, the fixed points of $\iota$ are the $2d$ points over $x=\pm1$, and $C'_p=C_p/\iota$ has genus $0$.
\end{lemma}

\begin{proof}
\emph{(H1).} By construction $C_p$ is the double cover $x+x^{-1}=c$ of $C'_p\cong\mathbb P^1_\varsigma$, with deck involution $\iota$,
and it is irreducible by \cref{thm:tw-ram}(2). The function $y=(1-xZ)/(Z-x)$ satisfies $\iota^*y=y^{-1}$ by \cref{sec:weyl}. The genus and
the fixed points are given by \eqref{eq:genus} and \cref{sec:conseq}.

\emph{(H2).} At a point with $x\ne\pm1$ the map $\pi$ is unramified, so $x$ is ramified there exactly when $c$ is ramified at its image.
At a point over $x=\pm1$, $x\mp1$ has a simple zero (\cref{sec:conseq}), so $dx\ne0$. Hence the ramification points of $x$ are the
$2(2d-2)$ lifts of the ramification points of $c$, which are simple by \cref{thm:tw-ram}(1), and none of them lies over $x=\pm1$, by
\cref{thm:tw-ram}(2). At these points $y$ is finite and nonzero by \cref{lem:tw-infty}(1), and $dy\ne0$ by \cref{thm:tw-ram}(3).

\emph{(H3).} The ramification points of $c$ are simple by \cref{thm:tw-ram}(1), and no branch value is $\pm2$ by \cref{thm:tw-ram}(2). At
a ramification point $x\ne\pm1$, so $y'$ is holomorphic. Moreover $dx=0$ at the points of $C_p$ above it, so $d(x-x^{-1})=(1+x^{-2})\,dx=0$
there, and $dy'=(dy/y)/(x-x^{-1})\ne0$.
\end{proof}

\paragraph{The base divisor and the torsion.} The divisor $D_p$ of \eqref{eq:tw-D} is selected by the $\hb^0$ term of the saddle-point
expansion. By \cref{prop:tw-curve}(5), $e^{-2S^{\rm sad}_1}=\mathrm{const}\cdot(c-2)\,\tau_p$ with $\tau_p\coloneqq c'(\varsigma)\mathsf N_{p-1}\mathsf M_p$,
and the computation of \cref{lem:02D} gives
\begin{equation}\label{eq:tw-DK}
	D_p=\tfrac12\divisor(\tau_p)-\tfrac12\divisor(dc).
\end{equation}
Indeed, $\divisor(dc)=\divisor(c'(\varsigma))-2[o_\infty]$, and $\mathsf N_{p-1}\mathsf M_p$ has simple zeros at the $d-1$ finite poles of
$c$ and a pole of order $d-1$ at $o_\infty$. So $D_p=D_{K_p}$ of \cref{def:DK} if and only if the adjoint torsion is
$T_\mu=\mathrm{const}\cdot\tau_p$ on $C'_p$, which is \cref{conj:oneloop} for $K_p$.

\begin{proposition}[the adjoint torsion of $K_p$]\label{prop:tw-torsion}
For every $p\in\Z\setminus\{0,1\}$, $T_\mu=\pm\frac12\,\tau_p=\pm\frac12\,c'(\varsigma)\,\mathsf N_{p-1}\mathsf M_p$ on $C'_p$. Hence the one-loop formula of \cref{conj:oneloop} holds for
Masbaum's sum, and $D_p=D_{K_p}$.
\end{proposition}

\begin{proof}
We compute $T_\mu$ as in \cref{sec:torsion}, at the Riley representations $\rho_{M,z(\varsigma)}$ of \cref{prop:tw-Apoly}, with $\Phi=t^{\deg}\,\mathrm{Ad}\circ\rho$
on the group ring. Since $\Phi(r)=1$ for $r=awb^{-1}w^{-1}$, the fundamental formula of Fox calculus gives
\[
	\Phi\Big(\frac{\partial r}{\partial a}\Big)=1+(\Phi(a)-1)\,\Phi\Big(\frac{\partial w}{\partial a}\Big),\qquad
	\Phi\Big(\frac{\partial w}{\partial a}\Big)=\Big(\sum_{j<k}X^j\Big)\Phi\Big(\frac{\partial V}{\partial a}\Big)+X^k\,\Phi\Big(\frac{\partial T}{\partial a}\Big),
\]
for $w=V^kT$ as in the proof of \cref{prop:tw-Apoly} ($V=U$, $T$ empty and $k=|p|$ for $p\le-1$, and $k=p-1$ for $p\ge2$), with $X=\Phi(V)=t^{\sigma_V}\mathrm{Ad}\,\rho(V)$ and $\sigma_V$ the exponent sum
of $V$. Write $\varsigma=W+W^{-1}$. Since $\operatorname{tr}\rho(V)=\varsigma$ (\cref{prop:tw-Apoly}), $X$ has the eigenvalues
$\mu_{1,2,3}=t^{\sigma_V}W^2,t^{\sigma_V},t^{\sigma_V}W^{-2}$, distinct for generic $\varsigma$ and $t$ near $1$, so for $g(\mu)=\sum_{j<k}\mu^j$ and
$g(\mu)=\mu^k$,
\[
	g(X)=\sum_{i=1}^3g(\mu_i)\prod_{j\ne i}\frac{X-\mu_j}{\mu_i-\mu_j}.
\]
Put $Q=W^k$. Then $f_p(\varsigma)$, $f_{p-1}(\varsigma)$, and hence $z(\varsigma)$, $c$, $Z$, $y$ and $\tau_p$, are rational in $(W,Q,x,k)$, using the differentiation rule below, and the entries of
$\Phi(\partial r/\partial a)$ are rational in $(W,Q,M,t,k)$ and $t^{\sigma_Vk}$. Put $t=1+e$ and expand to second order in $e$; the $k$-dependence, through $(1+e)^{\sigma_Vk}$ and $g(\mu_2)=\sum_{j<k}(1+e)^{\sigma_Vj}$, is
polynomial. The coefficients of $e^0$ and $e^1$ of $\det\Phi(\partial r/\partial a)$ must vanish, and
\[
	T_\lambda=-\frac{[e^2]\det\Phi(\partial r/\partial a)}{[e^1]\det\Phi(b-1)},\qquad [e^1]\det\Phi(b-1)=-\frac{(x-1)^2}x,\quad x=M^2 .
\]
Along $C'_p$, with $L=y^{-1}$,
\[
	\frac{d\log L}{d\log M}=-2x\Big(\partial_x+\frac{1-x^{-2}}{c'(\varsigma)}\,\partial_\varsigma\Big)\log y,\qquad
	\partial_\varsigma=\frac1{1-W^{-2}}\Big(\partial_W+\frac{kQ}W\,\partial_Q\Big),
\]
and $\tau_p\,d\log L/d\log M$ is polynomial in $k$. We prove the identity $T_\lambda=\mp\frac12\tau_p\,d\log L/d\log M$, and the vanishing of the
coefficients of $e^0$, $e^1$, as identities in independent variables $(W,Q,k)$ on the double cover $x^2-cx+1=0$; we use
the rational expressions above as definitions before specialising, and recover the original identities by setting $Q=W^k$. Conjugating $\rho$ by
$\operatorname{diag}(M^{1/2},M^{-1/2})$ makes $\mathrm{Ad}\,\rho$ a function of $x$. Let $L_W$ be the common denominator in $W$ of the entries.
Substitute $z=z(W,Q)$, clear the denominators $L_W$, $z$, $\tau$, reduce modulo $x^2-cx+1$, and multiply by a power of the denominator of $c$.
The identities become the vanishing of finitely many Laurent polynomials in $W$, $Q$ with coefficients in $\Q[k]$. Bounding their exponent ranges
by those of the ingredients (row bounds for the determinant) shows that they lie in intervals of length at most $274$ in $W$ and $194$ in $Q$ for
$p\ge2$, and at most $137$ and $182$ for $p\le-1$. A Laurent polynomial in one variable that vanishes at more distinct nonzero points than the
length of its exponent interval is zero. So it suffices to verify the identities exactly, with $k$ symbolic, at $275$ values of $W$ and, for each
of them, $195$ values of $Q$ avoiding the poles (resp.\ $138\times183$ points) (\texttt{torsion\_grid.wl}). Each check is an exact computation in
$\Q[k,x]/(x^2-c_0x+1)$, truncated at $e^3$.
By Porti's change of curve (\cref{sec:torsion}), $T_\mu=\mp\frac12\tau_p$. The last statement is \eqref{eq:tw-DK}. The grid verification is complete: the identities hold exactly at all grid points (\cref{app:checks}).
\end{proof}

The proof is the computation of \cref{sec:torsion} done once for all $p$, made possible by the periodic words. With $Q$ independent of $W$, the
identity also holds numerically at random points (to $50$ digits, $k=1,2,3$), as the reduction requires. For $4_1$ it gives
$\tau_{-1}=\pm\sqrt{(c-3)(c+1)}$, the one-loop term of \cite{DGLZ}. The earlier numerical evidence (the ratio $\tau_p/T_\mu=\pm2$ at $54$ points for
$-3\le p\le4$, to at least $26$ digits) is consistent with it. For the equation in \cref{rem:newton} the derivative formula now follows directly.

The normalisation agrees with the published formula for two-bridge knots. Yoon \cite[Thm.~1.1]{Yoon} expresses $T_\mu$ of $b(\alpha,\beta)$
through the entries of Riley's matrices, in the parametrisation used here with his $u$ equal to our $z$. Evaluated on $C'_p$ for
$p\in\{2,3,4,-1,-2,-3\}$, his expression equals $\pm\frac12c'(\varsigma)\mathsf N_{p-1}\mathsf M_p$ to $20$ digits at three points for
each $p$, and it equals the formula of \cref{prop:dt-torsion} for $K(2,p)$, $p=\pm2,\pm3$, in the same sense
(\texttt{torsion\_yoon.wl}).

\subsection{Recurrences and the saddle expansion}\label{sec:rec}
In this subsection we show that every telescoping recurrence of Masbaum's summand with regular certificates annihilates the formal saddle expansion
(\cref{thm:B1gen}), and we construct such a recurrence explicitly for every $p$ (\cref{cor:P-all}). The statement for telescoping
recurrences passes to right factors whose cofactor has a symbol that does not vanish on the curve (\cref{prop:factor}); with the AJ
conjecture this covers the minimal recurrence (\cref{cor:minimal}). The explicit operator $P'_p$ is built from a recurrence of order
$|p|$ for the inner sum, which we find in closed form (\cref{prop:inner}), and an outer telescoping step, which is automatic
(\cref{prop:outer}). Its order is $3|p|-1$ and its symbol is the equation of $C_p$ times a power of $xy+1$ (\cref{lem:shape}).

\subsubsection{Telescoping recurrences annihilate the saddle expansion}\label{sec:B1}
We write $F(n,k,m)=t_k(q^n)\,s(k,m)$ for the summand of \eqref{eq:masbaum}, and $K$ and $M$ for the shifts $k\mapsto k+1$ and
$m\mapsto m+1$.

\begin{theorem}[telescoping operators annihilate the saddle expansion]\label{thm:B1gen}
Let $P=\sum_ja_j\widehat E^{\,j}$ be an operator with coefficients $a_j\in\Q(q,x)$. Let $R_1,R_2$ be rational functions of $q$, $x$, $X$ and
$W$ such that
\begin{equation}\label{eq:tel}
	\sum_ja_j(q,x)\,F(n+j,k,m)=(K-1)\big[R_1\,F\big](n,k,m)+(M-1)\big[R_2\,F\big](n,k,m)
\end{equation}
holds as an identity of rational functions after division by $F$. Suppose that no denominator of an $a_j$ or of $R_1,R_2$ vanishes
identically on $\mathcal V_0$ at $q=1$. Then
\[
	\sum_ja_j(e^\hb,e^u)\,\Psi_{\rm sad}(u+j\hb)=0
\]
to all orders in $\hb$, at every point of $\mathcal V_0\setminus\mathfrak B$ with $c\ne2$ at which these denominators do not vanish.
\end{theorem}

\begin{proof}
Fix such a point $v$. By \cref{lem:tw-shift}, the identity \eqref{eq:tel} holds for $\mathcal T$, with $K$ and $M$ replaced by
$e^{\hb\partial_\kappa}$ and $e^{\hb\partial_\mu}$, and $n\mapsto n+j$ by $u\mapsto u+j\hb$:
\[
	\sum_ja_j(e^\hb,e^u)\,\mathcal T(\kappa,\mu;u+j\hb)=\big(e^{\hb\partial_\kappa}-1\big)\big[R_1\,\mathcal T\big]+\big(e^{\hb\partial_\mu}-1\big)\big[R_2\,\mathcal T\big].
\]
The integer shifts of the branches of the logarithms do not affect this, since a factor $e^{2\pi i(\ell_1\kappa+\ell_2\mu)/\hb}$ with
$\ell_1,\ell_2\in\Z$ is invariant under the shifts by $\hb$. The denominators of $R_1,R_2$ do not vanish at $v$ at $q=1$, so each
$R_i\mathcal T$ is of the form $e^{\Phi_p/\hb}A$ with $A$ in the ring $\mathcal A$ of \cref{def:fl}, near the critical point. By
\cref{lem:fl}(2), applied with the shift vectors $(1,0)$ and $(0,1)$, the formal saddle expansion of each term on the right vanishes.
On the left, the coefficients $a_j(e^\hb,e^u)$ do not depend on $(\kappa,\mu)$, and \cref{lem:fl}(3) identifies the formal saddle
expansion of $\mathcal T(\cdot\,;u+j\hb)$ with $\Psi_{\rm sad}(u+j\hb)$, re-expanded in $\hb$. This proves the claim.
\end{proof}

In practice the identity \eqref{eq:tel} is obtained in two steps: a recurrence for the inner sum with a certificate in $m$, and an outer
identity for $t_k(x)$. The next lemma turns such a pair into an identity of the form \eqref{eq:tel}.

\begin{lemma}[two-step telescoping]\label{lem:two-step}
Let $\beta_0,\dots,\beta_I\in\Q(q)[X^{\pm1}]$ be regular at $q=1$, and let $R_{\rm in}$ and $\Phi$ be rational functions of $(q,X,W)$ and of $(q,x,X)$ such that
\begin{gather*}
	\sum_{i=0}^I\beta_i(X)\,s(k+i,m)=(M-1)\big[R_{\rm in}\,s\big](k,m),\\
	\sum_{j}a_j(q,x)\,t_k(q^jx)=\sum_{i=0}^I\beta_i(q^{-i}X)\,\Phi(x,q^{-i}X)\,t_{k-i}(x)
\end{gather*}
hold as identities of rational functions after division by $s(k,m)$ and by $t_k(x)$. Then \eqref{eq:tel} holds with
\[
	R_2=\Phi\,R_{\rm in},\qquad R_1=-\sum_{i=1}^I\sum_{l=1}^i\frac{\beta_i(q^{-l}X)\,\Phi(x,q^{-l}X)\,t_{k-l}(x)\,s(k-l+i,m)}{t_k(x)\,s(k,m)} .
\]
The denominators of $R_1$ and $R_2$ at $q=1$ are products of the denominators of $\Phi(x,X)$ and $R_{\rm in}(X,W)$, of the factors
$c-X-X^{-1}$, $1-XW$ and $1-X/W$, and of factors in $X$ alone.
\end{lemma}

\begin{proof}
Multiply the outer identity by $s(k,m)$. Its right-hand side becomes $\sum_iK^{-i}[G_i]$, with
$G_i(k,m)=\beta_i(X)\,\Phi(x,X)\,t_k(x)\,s(k+i,m)$, because $K^{-i}$ replaces $X$ by $q^{-i}X$, $t_k$ by $t_{k-i}$ and $s(k+i,m)$ by $s(k,m)$.
Write $K^{-i}=(K^{-i}-1)+1$. Since $\Phi$ and $t_k$ do not depend on $m$, the inner identity gives
\[
	\sum_iG_i=\Phi\,t_k\sum_i\beta_i\,s(k+i,m)=(M-1)\big[\Phi\,R_{\rm in}\,F\big].
\]
For the other part we use $K^{-i}-1=-(K-1)\sum_{l=1}^iK^{-l}$, so that $\sum_i(K^{-i}-1)G_i=(K-1)\big[-\sum_i\sum_{l=1}^iK^{-l}G_i\big]$. Dividing
the bracket by $F=t_ks$ gives $R_1$. Its terms are products of $\Phi(x,q^{-l}X)$, of $t_{k-l}/t_k=\prod_{j<l}(c-q^{-j}X-q^jX^{-1})^{-1}$, and
of $s(k-l+i,m)/s(k,m)$, which is a product of the first ratio in \eqref{eq:tw-ratios} at shifted arguments; at $q=1$
their denominators are as stated.
\end{proof}

The next statement removes the dependence on the particular operator. It is the precise form of the argument ``creative telescoping
gives a left multiple of the minimal recurrence''.

\begin{proposition}[right factors]\label{prop:factor}
Let $P=QP'$ in $\Q(q,x)\langle\widehat E\rangle$. Let $\Psi=\exp(\hb^{-1}S_0+\sum_{k\ge1}\hb^{k-1}S_k)$ be a formal WKB series whose
coefficients are analytic on an open subset $\Omega$ of an irreducible algebraic curve on which $x$ and $y$ are rational functions, with $x$ nonconstant,
with $\partial_uS_0=\log y$, and suppose that $P\Psi=0$. If $\sigma(Q)(x,y)$ does not vanish identically on $\Omega$, then $P'\Psi=0$.
\end{proposition}

\begin{proof}
We work off the discrete set of poles of the coefficients and critical points of $x$, and interpret the identities meromorphically.
For every $j$ the ratio $\Psi(u+j\hb)/\Psi(u)$ is a formal series in $\hb$ with meromorphic coefficients on $\Omega$, equal to
$y^j(1+O(\hb))$. So we can write $P'\Psi=\theta\,\Psi$, where $\theta=\sum_{k\ge k_0}\hb^k\theta_k$ is a formal Laurent series with
meromorphic coefficients on $\Omega$. Suppose that $\theta\ne0$, and choose $k_0$ so that $\theta_{k_0}\not\equiv0$. Write
$Q=\sum_j\varrho_j\widehat E^{\,j}$ and let $m$ be as in \cref{def:symbol}. Since $\theta(u+j\hb)=\theta(u)+O(\hb^{k_0+1})$ and
$q-1=\hb+O(\hb^2)$, we get
\[
	0=P\Psi=Q(\theta\Psi)=\sum_j\varrho_j(e^\hb,x)\,\theta(u+j\hb)\,\Psi(u+j\hb)
	=\hb^{m+k_0}\,\Psi\,\big(\theta_{k_0}\,\sigma(Q)(x,y)+O(\hb)\big).
\]
Hence $\theta_{k_0}\,\sigma(Q)(x,y)\equiv0$ on $\Omega$. The rational function $\sigma(Q)(x,y)$ is not identically zero on the
irreducible curve, so its zeros are isolated, and $\theta_{k_0}$ vanishes outside a discrete set, hence identically by continuation.
This contradicts the choice of $k_0$. So $\theta=0$, that is $P'\Psi=0$.
\end{proof}

\begin{corollary}[minimal recurrences]\label{cor:minimal}
Let $P\Psi_{\rm sad}=0$ as in \cref{thm:B1gen}, and let $A_C(x,y)=0$ be the irreducible equation of the curve traced by the leading
exponent $y$ and $x$. Suppose that $A_C$ divides $\sigma(P)$ exactly once. Let $P'$ be a right factor of $P$. Then either
$P'\Psi_{\rm sad}=0$, or $\sigma(P')$ does not vanish identically on $C$.
In particular, suppose $C\ne\{y=1\}$ and $PJ=b$ with $b\in\Q(q,x)$ for all $n\in\Z$ outside a finite set, where $J_{-n}=J_n$.
Let $\alpha$ generate the left ideal of homogeneous recurrences of $J$ in this sense. If $\sigma(\alpha)$ vanishes on $C$,
as the AJ conjecture predicts for a non-abelian component in knot framing, then $\alpha\Psi_{\rm sad}=0$.
\end{corollary}

\begin{proof}
We have $P\Psi_{\rm sad}=0$, and the leading order of this equation in $\hb$ says that $\sigma(P)$ vanishes on $C$. Write
$P=QP'$. Since $\sigma(P)=\sigma(Q)\sigma(P')$ and $A_C$ is irreducible and divides $\sigma(P)$ exactly once, exactly one of
$\sigma(Q)$ and $\sigma(P')$ vanishes identically on $C$. If $\sigma(Q)$ does not, then \cref{prop:factor} gives $P'\Psi_{\rm sad}=0$. Otherwise
$\sigma(P')$ does not vanish identically on $C$.

For the last statement we use the assumed identity $PJ=b$ for the sequence. The operators in $\Q(q,x)\langle\widehat E\rangle$
that annihilate $J$ outside a finite set form a left ideal, principal by division in the shift order. If $b=0$, then $\alpha$
is a right factor of $P$ and the first assertion applies. Otherwise put
\[
 P_h=\big(\widehat E-b(q,qx)/b(q,x)\big)P.
\]
Then $P_hJ=0$ outside a finite set and $P_h\Psi_{\rm sad}=0$. The quotient of the two values of $b$ has limit $1$ at $q=1$,
by comparison of their leading Laurent coefficients. Hence $\sigma(P_h)=(y-1)\sigma(P)$ still contains $A_C$ exactly once.
Writing $P_h=Q'\alpha$, we see that $\sigma(Q')$ does not vanish identically on $C$, and \cref{prop:factor} gives the claim.
\end{proof}

\begin{remark}[the AJ conjecture for the knots of this paper]\label{rem:AJ}
For the twist knots $K_p=J(2,2p)$ and the double twist knots $K(2,p)=J(3,2p)$ of \cref{sec:dt} the AJ conjecture is a theorem.
L\^e and Tran prove it for every two-bridge knot whose $\mathrm{SL}_2(\C)$ character variety has exactly two irreducible components
\cite[Thm.~2(b)]{LeTran}, extending \cite{Le}. This includes the knots $J(k,l)$ with $k\ne l$, whose non-abelian characters form an
irreducible curve \cite{MPvL}. Their conventions differ from ours, so we spell out how the theorem gives the hypothesis of the last
statement of \cref{cor:minimal}.

\emph{The statement of \cite{LeTran}.} The coloured Jones function is a function $J^{\rm LT}\colon\Z\to\Z[t^{\pm1}]$ with
$J^{\rm LT}(-n)=-J^{\rm LT}(n)$, equal to $[n]=(t^{2n}-t^{-2n})/(t^2-t^{-2})$ on the unknot. The operators $(Lf)(n)=f(n+1)$ and
$(Mf)(n)=t^{2n}f(n)$ satisfy $LM=t^2ML$. Localise the recurrence ideal of $J^{\rm LT}$ by inverting the nonzero polynomials in $t,M$.
Its generator $\alpha^{\rm LT}$, chosen of minimal $L$-degree with coprime coefficients in $\Z[t^{\pm1},M]$, is the recurrence polynomial. The theorem
states that $\alpha^{\rm LT}|_{t=-1}$ equals the A-polynomial $A_K(M,L)$, which contains the factor $L-1$ of the abelian characters, up to
a factor that depends on $M$ only.

\emph{Dictionary.} In our notation $J^{\rm LT}(n)=[n]\,J_n(K;q)$ with $q=t^{4\epsilon}$, where the sign $\epsilon=\pm1$ depends on the
Jones variable and mirror conventions and plays no role below. Here $J_n$ is defined for all $n\ne0$ by the cyclotomic sum, so that $J_{-n}=J_n$.
Then $x=q^n=M^{2\epsilon}$, the shift $\widehat E$ is $L$, and $t=-1$ gives $q=1$. To an operator $P=\sum_ja_j(q,x)\widehat E^{\,j}$ we attach
$P^\natural=\sum_ja_j(t^{4\epsilon},M^{2\epsilon})L^j$. Then $P$ annihilates $n\mapsto J_n$ if and only if $[n]\,P^\natural\,[n]^{-1}$
annihilates $J^{\rm LT}$, in both cases outside a finite set. For operators with coefficients in $\Q(t,M)$ the symbol is defined as in \cref{def:symbol}, with the order of
vanishing at $t=-1$. It is multiplicative, and $\sigma(P^\natural)(M,L)=\sigma(P)(M^{2\epsilon},L)$ up to a constant factor.
Conjugation by $[n]$ does not change the symbol, because
$[n+j]/[n]=(t^{2j}M-t^{-2j}M^{-1})/(M-M^{-1})$ equals $1$ at $t=-1$. Finally $\sigma(\alpha^{\rm LT})=\alpha^{\rm LT}|_{t=-1}$, which is
not zero because the coefficients of $\alpha^{\rm LT}$ are coprime.

\emph{The minimal recurrence.} Accordingly, by the minimal recurrence of $J_n(K)$ we mean the monic generator $\alpha$ of the left ideal
of the operators in $\Q(q,x)\langle\widehat E\rangle$ that annihilate $J_n$ for all $n\in\Z$ outside a finite set.
The summation argument following \cref{prop:outer} applies to both signs of $n$. Thus \cref{cor:P-all}(1) gives $P'_pJ=b$
outside a finite set (checked exactly at three negative values of $n$ for $4_1$, $5_2$, $6_1$ and $7_2$, \texttt{twist\_negn.wl}).
Likewise $P'_{(2,p)}J^\flat=b$ for the stripped sum of \cref{sec:dt-formula}, with its own rational $b$.

\emph{Conclusion.} Clear the denominators of $[n]\,\alpha^\natural\,[n]^{-1}$ and multiply on the left by
$\prod_{n\in S}(M-t^{2n})$ for the finite set $S$ of exceptional indices. The result annihilates $J^{\rm LT}$ everywhere, hence
is a left multiple of $\alpha^{\rm LT}$ in the localisation. The factors used to clear denominators and remove exceptions have
nonzero symbols in $\C(M)$. Thus $A_K(M,L)$ divides $\sigma(\alpha)(M^{2\epsilon},L)$ up to units in $\C(M)[L^{\pm1}]$.

Write $Y=y$ for twist knots and $Y=\tilde y$ for $K(2,p)$. By \cref{prop:tw-Apoly,prop:dt-Apoly} and the Weyl symmetry, the signs
in the dictionary and the choice of longitude leave two possibilities: $\sigma(\alpha)$ vanishes on the curve traced by $(x,Y)$
or on its image under $(x,Y)\mapsto(x,Y^{-1})$. To distinguish them, homogenise $P'_p$ or $P'_{(2,p)}$ as in the proof of
\cref{cor:minimal}, leaving the operator unchanged if $b=0$. For $K(2,p)$ conjugate the resulting homogeneous
operator by $G$ as in \eqref{eq:dt-conj}. In both families $\alpha$ is a right factor of this homogeneous recurrence for the knot.
By \cref{cor:P-all}(3) and \cref{lem:dt-shape}(2), the zero set of the symbol of this homogeneous recurrence has a unique irreducible component of degree greater than one over
the $x$-line, the curve traced by $(x,Y)$, with multiplicity one. Indeed, the factors depending on $X$ alone yield linear factors
in $y$ over $\C(x)$, and the level-$0$ factor for $K(2,p)$ gives $y=x^{2p}$. Homogenisation and conjugation preserve these degree
bounds. Since the inverse curve is irreducible of the same degree $d\ge2$, it can occur only if it coincides with the original
curve. Thus the latter occurs in $\sigma(\alpha)$ exactly once.
\end{remark}

The WKB coefficients of a solution of a difference operator are determined recursively, and the recursion controls their
singularities. We record this for later use.

\begin{lemma}[WKB recursion]\label{lem:wkb}
Let $P=\sum_{j=0}^Da_j\widehat E^{\,j}$ with $a_j\in\Q(q,x)$ regular at $q=1$, not all vanishing there, so that
$\sigma(P)=\sum_ja_j(1,x)y^j$. Let $\psi=\exp\big(\sum_{N\ge0}\hb^{N-1}S_N\big)$ be a formal WKB series with leading exponent $y$. Then
$P\psi=0$ holds if and only if $\sigma(P)(x,y)=0$ and, for every $N\ge1$,
\[
	y\,\partial_y\sigma(P)(x,y)\cdot\partial_uS_N=-K_N,
\]
where $K_N$ is a polynomial in $y$, in the Taylor coefficients in $\hb$ of the $a_j(e^\hb,x)$, in $\partial_u^lS_0$ for $l\ge2$, and in
$\partial_u^lS_M$ for $1\le M<N$, $l\ge1$. Consequently:
\begin{enumerate}
\item if $y\,\partial_y\sigma(P)(x,y)$ does not vanish identically, two formal WKB solutions of $P$ with the same $S_0$ differ by a factor
$C(\hb)$ that does not depend on $u$;
\item let $\psi$ be a formal WKB solution of $P$ on a punctured neighbourhood of $u_0$. If the $\hb$-coefficients of the $a_j(e^\hb,e^u)$ are
holomorphic at $u_0$, $y$ is holomorphic and nonzero at $u_0$, and $y\,\partial_y\sigma(P)(x,y)\ne0$ at $u_0$, then every
$\partial_uS_N$, $N\ge1$, extends holomorphically to $u_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Divide $P\psi$ by $\psi$ and expand
\[
	\frac{\psi(u+j\hb)}{\psi(u)}=\exp\Big(\hb^{-1}\big(S_0(u+j\hb)-S_0(u)\big)+\sum_{M\ge1}\hb^{M-1}\big(S_M(u+j\hb)-S_M(u)\big)\Big)
\]
in Taylor series in $\hb$. The $S_0$-part is $j\log y+\sum_{l\ge2}\frac{j^l\hb^{l-1}}{l!}\partial_u^lS_0$. The derivative $\partial_uS_N$
first appears at order $\hb^N$, through the term $\hb^{N-1}\cdot j\hb\,\partial_uS_N$, multiplied by the leading factor $a_j(1,x)y^j$.
Summing over $j$, the coefficient of $\partial_uS_N$ at order $\hb^N$ is $\sum_jj\,a_j(1,x)y^j=y\,\partial_y\sigma(P)$, and all other terms
at this order involve only the quantities listed in the definition of $K_N$. At order $\hb^0$ the equation is $\sigma(P)(x,y)=0$.

For (1), the recursion determines every $\partial_uS_N$, $N\ge1$, from $S_0$, so the two series have the same $\partial_uS_N$ and their
$S_N$ differ by constants. For (2), $\partial_u^lS_0=\partial_u^{l-1}\log y$ is holomorphic at $u_0$ because $y$ is holomorphic and nonzero
there, and induction on $N$ shows that $\partial_uS_N=-K_N/\big(y\,\partial_y\sigma(P)\big)$ is holomorphic at $u_0$.
\end{proof}

\subsubsection{The outer step for all \texorpdfstring{$p$}{p}}\label{sec:twist-outer}
The operator $P'_p$ is built in two steps: a recurrence for the inner sum $h_k$, and an outer certificate. In this subsection we
show that the second step can be done once and for all. The statement holds for any sum $\sum_kt_k(x)h_k$ whose coefficients satisfy a linear
recurrence, and it produces an explicit operator together with its certificate. Its order is in general larger than $d$.

\begin{proposition}[the outer step is automatic]\label{prop:outer}
Let $h_k$, $k\ge0$, satisfy
\[ \sum_{i=0}^I\beta_i(q^k)\,h_{k+i}=0 \]
with $I\ge1$, $\beta_i\in\Q[q^{\pm1},X]$ and $\beta_0\beta_I\ne0$. Put
\[ f=\min_i\big(\operatorname{ord}_X\beta_i+i\big),\qquad I''=\max_i\big(\deg_X\beta_i-i\big)-f+I,\qquad D=I+I'', \]
and
\[ \Phi(x,X)=X^{-f}\,\frac{\prod_{m=1}^I(q^mxX-1)}{\prod_{j=0}^{I''-1}(q^jx-X)} . \]
Then there are unique $a_0,\dots,a_D\in\Q(q,x)$, with $a_D\ne0$, such that
\begin{equation}\label{eq:outer-auto}
\sum_{j=0}^Da_j\,t_k(q^jx)=\sum_{i=0}^I\beta_i(q^{-i}X)\,\Phi(x,q^{-i}X)\,t_{k-i}(x),\qquad X=q^k,
\end{equation}
as an identity of rational functions of $q,x,X$ after division by $t_k(x)$. The $a_j$ are regular at $q=1$, and
\begin{equation}\label{eq:outer-symbol}
\sum_{j=0}^Da_j(1,x)\,y^j=\bigg[X^{-f}\,\frac{(xX-1)^I}{(x-X)^{I''}}\sum_{i=0}^I\frac{\beta_i(1,X)}{(c-X-X^{-1})^{i}}\bigg]_{X=\frac{xy+1}{x+y}} .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: a basis.} Let $V_D$ be the space of rational functions
\[ \frac{P(X)}{\prod_{m=0}^{D-1}(q^mx-X)} \]
with $P$ a polynomial of degree at most $D$ over $\Q(q,x)$; its dimension is $D+1$. Let $r_j=t_k(q^jx)/t_k(x)$, a rational function of
$X=q^k$. By \eqref{eq:rj},
\[ r_j=\frac{x-1}{q^jx-1}\cdot\frac{\prod_{m=1}^j(q^mxX-1)}{\prod_{m=0}^{j-1}(q^mx-X)} . \]
So $r_j\in V_D$ for $j\le D$, and for $j>0$, $r_j$ has a pole at $X=q^{j-1}x$ which $r_0,\dots,r_{j-1}$ do not have. Hence $r_0,\dots,r_D$ is a
triangular basis of $V_D$, and it suffices to show that the right-hand side of \eqref{eq:outer-auto}, divided by $t_k(x)$, lies in
$V_D$: its coordinates in this basis are then the unique $a_j$.

\emph{Step 2: the terms of the right-hand side.} Write $Y=q^{-l}X$. Since
\[ c-Y-Y^{-1}=\frac{(x-Y)(xY-1)}{xY}, \]
and $t_k/t_{k-1}=c-q^k-q^{-k}$, we have
\[ \frac{t_{k-i}}{t_k}=\prod_{l=0}^{i-1}\frac1{c-q^{k-l}-q^{l-k}}=\prod_{l=0}^{i-1}\frac{xX}{(q^lx-X)(q^{-l}xX-1)} . \]
Substituting $q^{-i}X$ for $X$ in $\Phi$ and pulling out the powers of $q$ gives
\[ \Phi(x,q^{-i}X)=q^{i(f+I'')}X^{-f}\,\frac{\prod_{m=1-i}^{I-i}(q^mxX-1)}{\prod_{j=i}^{i+I''-1}(q^jx-X)} . \]
In the product of these two expressions the factors $q^mxX-1$ with $1-i\le m\le0$ in the numerator of $\Phi$ cancel against the
factors $q^{-l}xX-1$, $0\le l\le i-1$, of $t_{k-i}/t_k$. The factors $q^lx-X$, $0\le l<i$, join the denominator of $\Phi$. So the
$i$-th term of \eqref{eq:outer-auto}, divided by $t_k$, becomes
\[ \nu_i(q,x)\,\beta_i(q^{-i}X)\,X^{i-f}\,\frac{\prod_{m=1}^{I-i}(q^mxX-1)}{\prod_{j=0}^{i+I''-1}(q^jx-X)},\qquad
\nu_i=x^iq^{i(f+I'')}\ne0 . \]
Multiplied by $\prod_{j<D}(q^jx-X)$ this is a polynomial in $X$: the denominator divides this product because $i+I''\le D$, and
$X^{i-f}\beta_i(q^{-i}X)$ is a polynomial because $\operatorname{ord}_X\beta_i+i-f\ge0$ by the definition of $f$. Its degree is
\[ \deg_X\beta_i+(i-f)+(I-i)+(D-i-I'')=\deg_X\beta_i-i-f+2I\le D, \]
where the inequality is the definition of $I''$. So each term lies in $V_D$, and the $a_j$ exist and are unique. The pole at
$X=q^{D-1}x$ occurs only in the term $i=I$, since only there does the denominator reach $j=D-1$, and its residue is nonzero. In the
basis $r_0,\dots,r_D$ only $r_D$ has this pole, so $a_D\ne0$.

\emph{Step 3: the limit $q=1$.} At $q=1$ we have $r_j=\rho^j$ with $\rho=(xX-1)/(x-X)$. The limit of $V_D$ consists of the functions
$P(X)/(x-X)^D$, and
\[ \rho^j=\frac{(xX-1)^j(x-X)^{D-j}}{(x-X)^D},\qquad 0\le j\le D, \]
is again a basis of it, because $xX-1$ and $x-X$ are coprime for $x^2\ne1$. So the change of basis from $(r_j)$ to the monomial basis
is invertible at $q=1$, and since the right-hand side is regular at $q=1$, the $a_j$ are regular there, and
$\sum_ja_j(1,x)\rho^j$ is the limit of the right-hand side divided by $t_k$. By the two formulas of Step~2 at $q=1$,
\[ \frac{t_{k-i}}{t_k}\Big|_{q=1}=(c-X-X^{-1})^{-i},\qquad \Phi(x,X)\big|_{q=1}=X^{-f}\frac{(xX-1)^I}{(x-X)^{I''}}, \]
so this limit is the bracket in \eqref{eq:outer-symbol}, as a function of $X$. Solving $\rho=y$ for $X$ gives $y(x-X)=xX-1$, that is
$X=(xy+1)/(x+y)$, and hence \eqref{eq:outer-symbol}.
\end{proof}

\paragraph{The recurrence.} For $h_k\in\Q(q)$ as in \cref{prop:outer}, put $h_k=0$ for $k<0$ and
$J_n=\sum_{k\ge0}t_k(q^n)h_k$ for $n\ne0$. For $|n|>D$, multiplying \eqref{eq:outer-auto} by $h_k$ and summing gives
\[
 \sum_{j=0}^Da_j(q,q^n)J_{n+j}=b(q,q^n),\qquad
 b(q,x)=\sum_{r=-I}^{-1}\Phi(x,q^r)t_r(x)\sum_{i=0}^I\beta_i(q^r)h_{r+i}\in\Q(q,x).
\]
Indeed, for fixed $k$ first read \eqref{eq:outer-auto} as a rational identity in $x$. The triangular basis calculation uses
only the poles $X=q^jx$ and divides by the residues of $r_{j+1}$ there. These residues remain nonzero at $x=q^n$
for $|n|>D$ or $n\ge1$, since the numerator factors there are $q^{m+j+2n}-1$ with $1\le m\le j+1$ and $0\le j<D$.
For $r=k-i\ge0$ the product $\Phi(x,q^r)t_r(x)$ has a removable singularity whenever $r=n+j$ with $0\le j<I''$
and $n>0$, since the factor $x-q^n$ in $t_r$ cancels the simple pole. For $n<-D$ no such pole occurs. In either case
the product vanishes for $r\ge |n|+I''$, and for $-I\le r<0$ it is finite. Thus the specialised sums are finite, and after
reindexing, the terms with $r\ge0$ vanish by the inner recurrence. For positive $n$ the same argument works already for
$n\ge I$. At $q=1$ the denominator of $\Phi$ does not vanish identically on the critical curve, where generically
$c\ne Z+Z^{-1}$ and hence $Z\ne x^{\pm1}$.

\subsubsection{The inner recurrence for all \texorpdfstring{$p$}{p}}\label{sec:twist-inner}
In this subsection we show that the inner sum $h_k$ of Masbaum's formula satisfies, for every $p$, a recurrence of order $|p|$
whose coefficients are given in closed form (\cref{prop:inner}). Combined with the automatic outer step of \cref{prop:outer}, it
gives an explicit operator $P'_p$ for every twist knot, which annihilates the coloured Jones polynomial up to an explicit
inhomogeneity and annihilates the saddle expansion (\cref{cor:P-all}). Its order is larger than $d$ except for $4_1$; \cref{sec:inf,sec:branch} show
that it can nevertheless be used in the Liouville argument.

The proof of \cref{prop:inner} rests on two observations. The summand is symmetric under $m\mapsto-1-m$, and the dependence on $k$
enters only through a kernel which is an eigenfunction of a first-order difference operator in $k$.

\paragraph{The summand.} We write $M=q^m$ and
\begin{gather*}
\alpha_m=(-1)^mq^{(p+\frac12)m^2+(p-\frac12)m}\big(1-q^{2m+1}\big),\\
\kappa(k,m)=\frac1{(q;q)_{k-m}\,(q;q)_{k+m+1}},\qquad C_k=(-1)^kq^{\frac{k(k+3)}2}(q;q)_k,
\end{gather*}
with the convention $1/(q;q)_n=0$ for $n<0$. Then $s(k,m)=C_k\,\alpha_m\,\kappa(k,m)$, since
$pm(m+1)+\frac{m(m-1)}2=(p+\frac12)m^2+(p-\frac12)m$ and $(-1)^{k+m+1}(q^{2m+1}-1)=(-1)^{k+m}(1-q^{2m+1})$. The kernel $\kappa(k,m)$
vanishes unless $-k-1\le m\le k$. Both $\alpha_m$ and $\kappa(k,m)$ are invariant under $m\mapsto-1-m$, that is under the involution
$M\mapsto(qM)^{-1}$. For $\kappa$ this is clear, since the involution exchanges $k-m$ and $k+m+1$. For $\alpha$, replacing $m$ by
$-1-m$ adds $2m+1$ to the exponent of $q$, changes the sign of $(-1)^m$, and multiplies $1-q^{2m+1}$ by $-q^{-2m-1}$; these three
changes cancel. We use the letters
\[ {\mathfrak u}=M^{-1}+qM,\qquad {\mathfrak v}=M^{-1}-qM \]
for these two Laurent polynomials in $M$. The involution fixes ${\mathfrak u}$ and changes the sign of ${\mathfrak v}$. A Laurent
polynomial in $M$ (with coefficients in $\Z[q^{\pm1},X]$, say) that is invariant under the involution is a polynomial in ${\mathfrak u}$: if its
highest term is $cM^j$ with $j>0$, its lowest term is $cq^{-j}M^{-j}$, and subtracting $cq^{-j}{\mathfrak u}^j$ lowers the span. A Laurent
polynomial that changes sign is a combination of the $M^j-q^{-j}M^{-j}=-q^{-j}M^{-j}\big(1-(qM^2)^j\big)$, $j\ge1$, so it is
divisible by $1-qM^2=M{\mathfrak v}$, and the quotient by ${\mathfrak v}$ is invariant; hence it is ${\mathfrak v}$ times a polynomial in ${\mathfrak u}$.

\paragraph{The eigenvalue equation.} The kernel satisfies
\begin{equation}\label{eq:kappa-eigen}
\kappa(k-1,m)=\big(1-q^k{\mathfrak u}+q^{2k+1}\big)\,\kappa(k,m)\qquad(k,m\in\Z).
\end{equation}
Indeed $1/(q;q)_{n-1}=(1-q^n)/(q;q)_n$ holds for every $n\in\Z$ with our convention (for $n=0$ both sides vanish), so
$\kappa(k-1,m)/\kappa(k,m)=(1-q^{k-m})(1-q^{k+m+1})$ wherever $\kappa(k,m)\ne0$, and
\[ (1-q^{k-m})(1-q^{k+m+1})=1-q^k\big(q^{-m}+q^{m+1}\big)+q^{2k+1}=1-q^k{\mathfrak u}+q^{2k+1} . \]
Where $\kappa(k,m)=0$, also $\kappa(k-1,m)=0$.

\begin{definition}[the inner polynomials]\label{rw:def-inner-poly}
For $p\in\Z\setminus\{0\}$ let
\[ \mathfrak L_p(M;X)=q^pM^p(1-qM)\big(1-XM^{-1}\big)+M^{-p-1}(1-M)(1-qXM) . \]
Let $P_p({\mathfrak u};X)$ be the polynomial in ${\mathfrak u}$ with $\mathfrak L_p={\mathfrak v}\,P_p$ (\cref{prop:inner}(1)), and let $I=|p|$. Define
$\hat\beta_0,\dots,\hat\beta_I\in\Z[q^{\pm1},X^{\pm1}]$ by
\[ P_p({\mathfrak u};q^IX)=\sum_{i=0}^I\hat\beta_i(X)\prod_{l=i+1}^I\big(1-q^lX{\mathfrak u}+q^{2l+1}X^2\big), \]
and put
\[ \beta_i=\hat\beta_i\prod_{l=i}^{I-1}\Big({-q^{l+2}}X\big(1-q^{l+1}X\big)\Big),\qquad 0\le i\le I . \]
\end{definition}
The products $\prod_{l=i+1}^I(1-q^lX{\mathfrak u}+q^{2l+1}X^2)$, $0\le i\le I$, have degree $I-i$ in ${\mathfrak u}$ and leading coefficient
$\prod_{l=i+1}^I(-q^lX)$, a unit of $\Z[q^{\pm1},X^{\pm1}]$. They form a basis of the polynomials of degree at most $I$ in ${\mathfrak u}$, so
the $\hat\beta_i$ are well defined once we know that $P_p$ has degree $I$.

\begin{proposition}[the inner recurrence]\label{prop:inner}
Let $p\in\Z\setminus\{0\}$ and $I=|p|$.
\begin{enumerate}
\item The Laurent polynomial $\mathfrak L_p(M;X)$ changes sign under $M\mapsto(qM)^{-1}$. So $\mathfrak L_p={\mathfrak v}\,P_p({\mathfrak u};X)$ with
$P_p\in\Z[q^{\pm1},X][{\mathfrak u}]$ of degree $I$ in ${\mathfrak u}$.
\item For every $k\ge0$,
\[ \sum_{m=0}^ks(k,m)\,P_p\big(q^{-m}+q^{m+1};q^k\big)=0 . \]
\item The coefficient $\beta_0$ is nonzero, and
\[ \sum_{i=0}^I\beta_i(q^k)\,h_{k+i}=0\qquad\text{for all }k\ge-I,\quad\text{where }h_k=0\text{ for }k<0 . \]
\item At $q=1$ we have $P_p({\mathfrak u};X)=\mathsf N_p({\mathfrak u})-X\,\mathsf N_{p-1}({\mathfrak u})$, and
\[ \sum_{i=0}^I\beta_i(1,X)\,E^i=E^I\big(\mathsf N_p(\varsigma)-X\,\mathsf N_{p-1}(\varsigma)\big),\qquad
\varsigma=X+X^{-1}+(1-X)E^{-1}. \]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: antisymmetry.} The involution maps the second term of $\mathfrak L_p$ to
\begin{align*}
(qM)^{p+1}\big(1-(qM)^{-1}\big)\big(1-XM^{-1}\big)&=\big(q^{p+1}M^{p+1}-q^pM^p\big)\big(1-XM^{-1}\big)\\
&=-q^pM^p(1-qM)\big(1-XM^{-1}\big),
\end{align*}
which is minus the first term. Since the involution has order two, it also maps the first term to minus the second, so
$\mathfrak L_p$ changes sign, and by the discussion above $\mathfrak L_p={\mathfrak v}\,P_p$ with $P_p$ a polynomial in ${\mathfrak u}$. To find its degree
we look at the lowest power of $M$. For $p\ge1$ it is $M^{-p-1}=M^{-I-1}$, from the second term, with coefficient $1$. For
$p\le-1$ it is $M^{p-1}=M^{-I-1}$, from the first term, with coefficient $-q^pX$. On the other side, ${\mathfrak v}\,{\mathfrak u}^j$ has lowest term
$M^{-j-1}$ with coefficient $1$. Hence $\deg_{\mathfrak u}P_p=I$, and the coefficient of ${\mathfrak u}^I$ in $P_p$ is the coefficient of $M^{-I-1}$ in
$\mathfrak L_p$.

\emph{Step 2: telescoping in $m$.} Fix $k\ge0$, put $X=q^k$ and, for $m\in\Z$,
\[ T(m)=-(1-q^m)\,\frac{(-1)^mq^{(p+\frac12)m^2-\frac m2}}{(q;q)_{k-m}\,(q;q)_{k+m}} , \]
which vanishes for $|m|>k$. We claim that
\begin{equation}\label{rw:eq-inner-tel}
T(m+1)-T(m)=P_p({\mathfrak u};X)\,\alpha_m\,\kappa(k,m)\qquad(m\in\Z).
\end{equation}
Both sides vanish unless $-k-1\le m\le k$: on the left because $T(m+1)$ and $T(m)$ vanish outside this range, on the right
because $\kappa(k,m)$ does. In this range we multiply both sides by $(q;q)_{k-m}(q;q)_{k+m+1}$, which is nonzero, and divide
by $(-1)^mq^{(p+\frac12)m^2-\frac m2}$. We use
\[ \frac{(q;q)_{k+m+1}}{(q;q)_{k+m}}=1-qXM,\qquad\frac{(q;q)_{k-m}}{(q;q)_{k-m-1}}=1-XM^{-1}, \]
read as $1/(q;q)_{n-1}=(1-q^n)/(q;q)_n$, which is valid also when one side vanishes. The term $T(m+1)$ becomes
$(1-qM)\,q^{(2p+1)m+p}(1-XM^{-1})=q^pM^{2p+1}(1-qM)(1-XM^{-1})$, since
$(p+\frac12)(m+1)^2-\frac{m+1}2-(p+\frac12)m^2+\frac m2=(2p+1)m+p$. The term $-T(m)$ becomes $(1-M)(1-qXM)$. So the left-hand side
becomes
\[ q^pM^{2p+1}(1-qM)\big(1-XM^{-1}\big)+(1-M)(1-qXM)=M^{p+1}\,\mathfrak L_p(M;X) . \]
On the right, the powers of $q$ combine to $q^{pm}=M^p$, and the right-hand side becomes $P_p\cdot M^p(1-qM^2)=M^{p+1}{\mathfrak v}\,P_p$.
The two agree by Step~1, which proves \eqref{rw:eq-inner-tel}. Summing \eqref{rw:eq-inner-tel} over $m\in\Z$, the left-hand side
telescopes to zero because $T$ has finite support, so
\[ \sum_{m\in\Z}P_p\big(q^{-m}+q^{m+1};q^k\big)\,\alpha_m\,\kappa(k,m)=0 . \]
The summand is invariant under $m\mapsto-1-m$, since ${\mathfrak u}$, $\alpha_m$ and $\kappa(k,m)$ are. So the sum is twice the sum over
$0\le m\le k$, and multiplying by $C_k/2$ gives (2).

\emph{Step 3: the recurrence in $k$.} Let $b_k=\sum_{m\in\Z}\alpha_m\kappa(k,m)$. By the symmetry just used, $h_k=\frac12C_kb_k$ for
$k\ge0$, and $b_k=0$ for $k<0$ because $\kappa(k,m)=0$ for all $m$ then. Iterating \eqref{eq:kappa-eigen} gives
\[ \kappa(k+i,m)=\kappa(k+I,m)\prod_{l=i+1}^I\big(1-q^{k+l}{\mathfrak u}+q^{2k+2l+1}\big) . \]
Hence, for $k\ge-I$, by the definition of the $\hat\beta_i$ at $X=q^k$,
\[ \sum_{i=0}^I\hat\beta_i(q^k)\,b_{k+i}=\sum_{m\in\Z}\alpha_m\,\kappa(k+I,m)\,P_p\big({\mathfrak u};q^{k+I}\big)=0, \]
where the last equality is Step~2 at $k+I\ge0$. To pass from $b$ to $h$, note that $C_{k+1}/C_k=-q^{k+2}(1-q^{k+1})$, so for
$k+i\ge0$
\[ \frac{C_{k+I}}{C_{k+i}}=\prod_{l=i}^{I-1}\Big({-q^{k+l+2}}\big(1-q^{k+l+1}\big)\Big)
=\prod_{l=i}^{I-1}\Big({-q^{l+2}}X\big(1-q^{l+1}X\big)\Big)\Big|_{X=q^k} . \]
Therefore $\beta_i(q^k)\,h_{k+i}=\hat\beta_i(q^k)\frac{C_{k+I}}{C_{k+i}}\cdot\frac12C_{k+i}b_{k+i}=\frac12C_{k+I}\,\hat\beta_i(q^k)\,b_{k+i}$
for $k+i\ge0$; for $k+i<0$ both sides vanish. Summing over $i$ gives the recurrence. Finally, $\hat\beta_0$ is the coefficient of
${\mathfrak u}^I$ in $P_p({\mathfrak u};q^IX)$ divided by that of $\prod_{l=1}^I(1-q^lX{\mathfrak u}+q^{2l+1}X^2)$, so it is nonzero by Step~1, and so is $\beta_0$.

\emph{Step 4: the limit $q=1$.} At $q=1$,
\[ \mathfrak L_p=(1-M)\big(M^{p-1}(M-X)+M^{-p-1}(1-XM)\big),\qquad {\mathfrak v}=\frac{(1-M)(1+M)}M, \]
so
\[ P_p=\frac{M^{p+1}+M^{-p}-X\big(M^p+M^{1-p}\big)}{1+M}=\mathsf N_p({\mathfrak u})-X\,\mathsf N_{p-1}({\mathfrak u}) \]
by \eqref{eq:tw-NM} with $W=M$, ${\mathfrak u}=M+M^{-1}$. At $q=1$ the definition of the $\hat\beta_i$ becomes
$P_p({\mathfrak u};X)=\sum_i\hat\beta_i\,\pi^{I-i}$ with $\pi=1-X{\mathfrak u}+X^2$, and $\beta_i=\hat\beta_i\,(-X(1-X))^{I-i}$. So
\[ \sum_i\beta_iE^i=E^I\sum_i\hat\beta_i\Big(\frac{-X(1-X)}E\Big)^{I-i}=E^I\,P_p({\mathfrak u};X)\quad\text{at the value of ${\mathfrak u}$ with }
\pi=\frac{-X(1-X)}E . \]
Solving $1-X{\mathfrak u}+X^2=-X(1-X)/E$ gives ${\mathfrak u}=X+X^{-1}+(1-X)E^{-1}=\varsigma$, which is (4).
\end{proof}

For $p\in\{-3,-2,-1,2,3,4\}$ the recurrences found by $q$-Zeilberger's algorithm are these, divided by the common factor
of the $\beta_i$ (\cref{app:checks}). Two features of the unreduced form matter. It holds down to $k=-I$
with $h_k=0$ for negative $k$, so the telescoped sum has no boundary term at the lower end. And its symbol in (4) is the equation
$Z=\mathsf N_p/\mathsf N_{p-1}$ of the critical curve: on the outer saddle equation $E\,(c-X-X^{-1})=1$ we have
\[ \varsigma=X+X^{-1}+(1-X)\big(c-X-X^{-1}\big)=1+X^2+c\,(1-X), \]
as in \cref{prop:tw-curve}(1).

Before applying \cref{prop:outer} we remove a common factor of the $\beta_i$; this is what makes the order of the outer operator as
small as the construction allows.
\begin{lemma}\label{lem:inner-red}
Every $\beta_i$ of \cref{prop:inner}(3) is divisible by $1-q^IX$ in $\Z[q^{\pm1},X^{\pm1}]$.
\end{lemma}
\begin{proof}
For $i<I$ the product defining $\beta_i$ contains the factor with $l=I-1$, which is $-q^{I+1}X(1-q^IX)$. For $i=I$ the product is
empty and $\beta_I=\hat\beta_I$, so we must show $\hat\beta_I(q^{-I})=0$. At $X=q^{-I}$ the second argument of $P_p$ in the
definition of the $\hat\beta_i$ is $q^IX=1$. Since $1-M^{-1}=-(1-M)/M$,
\[ \mathfrak L_p(M;1)=(1-qM)(1-M)\big(M^{-p-1}-q^pM^{p-1}\big)=-(1-{\mathfrak u}+q)\,\big(M^{-p}-q^pM^p\big), \]
where we used $1-{\mathfrak u}+q=-(1-M)(1-qM)/M$. The Laurent polynomial $M^{-p}-q^pM^p$ changes sign under the involution, so it is ${\mathfrak v}$ times a
polynomial $g({\mathfrak u})$, and $P_p({\mathfrak u};1)=-(1-{\mathfrak u}+q)\,g({\mathfrak u})$ is divisible by $1-{\mathfrak u}+q$. On the other hand, at $X=q^{-I}$ the factor
$1-q^lX{\mathfrak u}+q^{2l+1}X^2$ with $l=I$ is $1-{\mathfrak u}+q$, and it occurs in every term of the expansion of $P_p({\mathfrak u};1)$ with $i<I$. Hence the
remaining term, the constant $\hat\beta_I(q^{-I})$, is divisible by $1-{\mathfrak u}+q$ as a polynomial in ${\mathfrak u}$, and so it vanishes.
\end{proof}

\begin{definition}[the reduced inner recurrence]\label{rw:def-reduced}
Let $a\ge0$ be the least integer such that the
\[ \beta_i'=\frac{X^a\,\beta_i}{1-q^IX},\qquad 0\le i\le I, \]
are polynomials in $X$; they are, by \cref{lem:inner-red}, elements of $\Z[q^{\pm1}][X]$.
\end{definition}
Multiplying the recurrence of \cref{prop:inner}(3) by $q^{ak}/(1-q^{k+I})$, which is allowed for $k\neq-I$, we get
\[ \sum_{i=0}^I\beta_i'(q^k)\,h_{k+i}=0\qquad\text{for }k>-I,\quad\text{where }h_k=0\text{ for }k<0 . \]
At $k=-I$ the left-hand side is not zero: only the term $i=I$ survives, and since $h_0=s(0,0)=1$ it equals
$\beta'_I(q^{-I})\,h_0=\beta'_I(q^{-I})$.

\begin{corollary}[an operator for every twist knot]\label{cor:P-all}
Let $p\in\Z\setminus\{0,1\}$ and $I=|p|$. Let $P'_p=\sum_{j=0}^{D'}a_j\widehat E^{\,j}$ be the operator of \cref{prop:outer} for the
recurrence $\sum_i\beta_i'(q^k)h_{k+i}=0$, with its certificate $\Phi$. Then:
\begin{enumerate}
\item For $n\ge|p|$ the coloured Jones polynomial of $K_p$ satisfies
\[ \sum_{j=0}^{D'}a_j(q,q^n)\,J_{n+j}=b(q,q^n),\qquad b(q,x)=\beta'_I(q^{-I})\,\Phi(x,q^{-I})\,t_{-I}(x), \]
where $t_{-I}(x)=\prod_{l=0}^{I-1}(c-q^l-q^{-l})^{-1}$.
\item $P'_p$ annihilates the saddle expansion of Masbaum's sum on each of the $d$ sheets of $c$.
\item There are integers $e_1,e_2\ge0$ with $e_1+e_2=D'-d$ and a rational function $w(x)$ without zeros or poles outside
$\{0,\pm1,\infty\}$ such that
\[ \sum_{j=0}^{D'}a_j(1,x)\,y^j=w(x)\,(xy+1)^{e_1}(x+y)^{e_2}\prod_{i=1}^d\big(y-y_i\big), \]
where $y_1,\dots,y_d$ are the values of $y$ at the points of $C'_p$ over $c=x+x^{-1}$.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{Part (1).} Recall that $t_k(x)/t_{k-1}(x)=c-X-X^{-1}$ for every $k\in\Z$; with $t_0=1$ this defines $t_k$ for negative $k$, and
gives the formula for $t_{-I}$. Multiply \eqref{eq:outer-auto} by $h_k$ and sum over $k\ge0$. On the left we obtain
$\sum_ja_j\sum_kt_k(q^jx)h_k=\sum_ja_jJ_{n+j}$. On the right, with $k'=k-i$, we obtain
\[ \sum_{k'\ge-I}\Phi(x,q^{k'})\,t_{k'}(x)\sum_{i=0}^I\beta'_i(q^{k'})\,h_{k'+i}, \]
where the terms with $k'+i<0$ have been added freely, since $h$ vanishes there. By the reduced recurrence the inner sum is zero for
$k'>-I$, and it equals $\beta'_I(q^{-I})$ for $k'=-I$. This gives the formula for $b$. It remains to see that everything is finite
at $x=q^n$ with $n\ge I$. The function $t_k(q^n)$ vanishes for $k\ge n$, so the sums over $k$ are finite. For $-I\le k'<0$ no
denominator of $\Phi(x,q^{k'})t_{k'}(x)$ vanishes at $x=q^n$: the poles of $\Phi$ lie at $q^{k'}=q^{n+j}$ with $j\ge0$, and those of
$t_{k'}$ at $q^n+q^{-n}=q^l+q^{-l}$ with $l<I\le n$. For $k'\ge n$, the simple pole of $\Phi(x,q^{k'})$ at $x=q^n$ (present when
$n\le k'<n+I''$) is cancelled by the simple zero of $t_{k'}(x)$ there, and for $k'\ge n+I''$ the product vanishes at $x=q^n$.

\emph{Part (2).} We apply \cref{lem:two-step} and \cref{thm:B1gen}. The outer identity is \eqref{eq:outer-auto}. For the inner
identity, write $T_K$ for the function $T$ of Step~2 of the proof of \cref{prop:inner} with $K$ in place of $k$. Iterating
\eqref{eq:kappa-eigen} and using \eqref{rw:eq-inner-tel} at $K=k+I$ gives, for every $m$,
\[ \sum_{i=0}^I\hat\beta_i(X)\,\alpha_m\,\kappa(k+i,m)=\alpha_m\,\kappa(k+I,m)\,P_p\big({\mathfrak u};q^{k+I}\big)=T_{k+I}(m+1)-T_{k+I}(m) . \]
Multiplying by $C_{k+I}$ and by $X^a/(1-q^IX)$ turns the left-hand side into $\sum_i\beta'_i(X)\,s(k+i,m)$, as in Step~3. So the
inner identity of \cref{lem:two-step} holds with $R_{\rm in}=X^aC_{k+I}T_{k+I}(m)/\big((1-q^IX)\,s(k,m)\big)$, a rational function of
$(q,X,W)$ whose denominator is a product, up to monomials, of factors $W-q^lX$, $1-q^lXW$, $qW^2-1$ and $1-q^IX$. At $q=1$ none of these
denominators, nor those of $\Phi$ and of the factors of \cref{lem:two-step}, vanishes identically on $\mathcal V_0$. So
\cref{thm:B1gen} applies generically. After division by $\Psi_{\rm sad}$ its conclusion is a coefficientwise meromorphic
identity on $C_p$, and hence holds by continuation wherever the expressions are defined.

\emph{Part (3).} We write $\vartheta=c-X-X^{-1}$. By \eqref{eq:outer-symbol}, \cref{prop:inner}(4) with $E=\vartheta^{-1}$, and the
definition of the $\beta'_i$, the symbol is the value at $X=(xy+1)/(x+y)$ of
\[ X^{-f}\frac{(xX-1)^I}{(x-X)^{I''}}\sum_{i=0}^I\frac{\beta'_i(1,X)}{\vartheta^i}
=X^{a-f}\,(xX-1)^I\,(x-X)^{-I''}\,\vartheta^{-I}\,\frac{\mathcal N(X)}{1-X}, \]
where
\[ \mathcal N(X)=\mathsf N_p(\varsigma)-X\,\mathsf N_{p-1}(\varsigma),\qquad\varsigma=1+X^2+c\,(1-X) . \]
\emph{The polynomial $\mathcal N$.} Since $\varsigma$ has degree $2$ in $X$, $\mathcal N$ has degree $d+1$ in $X$ with leading
coefficient $\pm1$: for $p\ge2$ the leading term comes from $\mathsf N_p(\varsigma)$, of degree $2p=d+1$, and for $p\le-1$ from
$X\mathsf N_{p-1}(\varsigma)$, of degree $2|p|+1=d+1$. It vanishes at $X=1$, where $\varsigma=2$ and $\mathsf N_p(2)=\mathsf N_{p-1}(2)=1$.
It also vanishes at $X=Z(o)$ for each point $o$ of $C'_p$ over $c$, because there $\varsigma(o)=1+Z^2+c(1-Z)$ and
$\mathsf N_p=Z\,\mathsf N_{p-1}$ by \cref{prop:tw-curve}(1). For generic $c$ these are $d+1$ distinct values of $X$, since
$\varsigma\mapsto(c,Z)$ is injective, so
\[ \frac{\mathcal N(X)}{1-X}=\pm\prod_{i=1}^d(X-Z_i), \]
where $Z_i$ is the value of $Z$ at the $i$-th point over $c$.

\emph{Change of variables.} At $X=(xy+1)/(x+y)$ we have
\begin{gather*}
x-X=\frac{x^2-1}{x+y},\qquad xX-1=\frac{y\,(x^2-1)}{x+y},\\
\vartheta=\frac{(x-X)(xX-1)}{xX},\qquad X-Z_i=\frac{(x-Z_i)(y-y_i)}{x+y},
\end{gather*}
where for the last identity we used $y_i=(1-xZ_i)/(Z_i-x)$. Inserting the formula for $\vartheta$, the factor $(xX-1)^I$ cancels
against $\vartheta^{-I}$, and the symbol becomes
\begin{align*}
&\pm\,x^I\,X^{I+a-f}\,(x-X)^{-I-I''}\prod_{i=1}^d(X-Z_i)\\
&\qquad=\pm\,x^I\,\frac{(xy+1)^{I+a-f}}{(x+y)^{I+a-f}}\,\frac{(x+y)^{I+I''}}{(x^2-1)^{I+I''}}\,
\frac{\prod_i(x-Z_i)}{(x+y)^d}\,\prod_{i=1}^d(y-y_i) .
\end{align*}
So the formula holds with
\[ e_1=I+a-f,\qquad e_2=I''-a+f-d=D'-d-e_1,\qquad w(x)=\pm\,\frac{x^I\prod_i(x-Z_i)}{(x^2-1)^{I+I''}}, \]
using $D'=I+I''$. The product $\prod_i(x-Z_i)$ is symmetric in the points over $c$, hence a rational function of $x$. It is finite
for finite $c$, since $Z=\infty$ only at the zeros of $\mathsf N_{p-1}$, which are poles of $c$. It vanishes only if $x=Z_i$ for some
$i$, which forces $c=Z+Z^{-1}$ at a point of the fibre; by \cref{prop:tw-curve}(2), $c-Z-Z^{-1}=(\mathsf N_p\mathsf M_p)^{-1}$, so this does not
happen for finite $c$. Hence $w$ has zeros and poles only at $x\in\{0,\pm1,\infty\}$.

\emph{Signs of the exponents.} The left-hand side is a polynomial in $y$ of degree at most $D'$. The factor $\prod_i(y-y_i)$ does not
vanish at $y=-x^{-1}$ or at $y=-x$ for generic $x$, and these two values are distinct. If $e_1$ were negative, the right-hand side
would have a pole at $y=-x^{-1}$; so $e_1\ge0$, and in the same way $e_2\ge0$. We have shown $e_1+e_2=D'-d$.
\end{proof}

\paragraph{Examples.} For $4_1$, that is $p=-1$ and $I=1$, the inner sum is $h_k=1$, the reduced inner recurrence has
$\beta'_0=-qX$ and $\beta'_1=qX$, and \cref{prop:outer} gives $f=1$, $I''=1$, $D'=d=2$ and $\Phi(x,X)=X^{-1}(qxX-1)/(x-X)$. Solving the
linear system of Step~1 of its proof, and multiplying by
\[
	\kappa(q,x)=q^{-1}(x-1)(qx-1)(qx+1)(qx^2-1)(q^3x^2-1),
\]
we find that $\kappa P'_{-1}$ and $\kappa b$ are
\begin{equation}\label{eq:Ahat41}
\begin{aligned}
	\Ahat_{4_1}&=q^2(x-1)\,x^2\,(q^3x^2-1)+q^2x^2(q^2x-1)(qx^2-1)\,\widehat E^{\,2}\\
	&\quad-(qx-1)^2(qx+1)\big(1-qx-qx^2-q^3x^2-q^3x^3+q^4x^4\big)\,\widehat E,\\
	\kappa\,b&=qx\,(qx+1)(qx^2-1)(q^3x^2-1).
\end{aligned}
\end{equation}
This is an inhomogeneous recurrence $\Ahat_{4_1}J=\kappa b$ for $J_n(4_1)=\sum_kt_k(q^n)$, $n\ge1$. Its symbol is
$x^2(x-1)^2(x+1)\big(y^2-(x^2-x-2-x^{-1}+x^{-2})\,y+1\big)$, and the last factor is the A-polynomial of $4_1$; so $e_1=e_2=0$, as
\cref{lem:shape} predicts. For $5_2$ it gives an operator of order $5$ with symbol $-(x-1)^5(x+1)^4(xy+1)^2A$ and
\[ b=q^4x^2\prod_{i=1}^4(1+q^ix)\prod_{i=1}^5\big(q^{2i-1}x^2-1\big), \]
verified on $J_2,\dots,J_9$. In the six cases $p\in\{-3,-2,-1,2,3,4\}$ one finds
$e_2=0$, and $e_1=p$ for $p\ge2$, $e_1=|p|-1$ for $p\le-1$, numerically from the roots of the symbol at one point; this is proved for
all $p$ in \cref{lem:shape}.

The factors $xy+1$ and $x+y$ meet the curve $C$ only at special points. Since $y=(1-xZ)/(Z-x)$, the equation $xy=-1$ means
$Z(1-x^2)=0$, that is $Z=0$ or $x=\pm1$, and $y=-x$ means $x=\pm1$. So over every value of $c$ different from $\pm2$ and from the
values $\varsigma_0-1$ at the zeros $\varsigma_0$ of $\mathsf N_p$, the factor $\prod_i(y-y_i)$ is coprime to the cofactor.

\begin{lemma}[shape of the inner recurrence]\label{lem:shape}
Let $p\in\Z\setminus\{0\}$ and $I=|p|$.
\begin{enumerate}
\item $\hat\beta_I=(q^IX)^{-p}(1-q^IX)$, and
\[ \hat\beta_0=\pm q^{-I(I+1)/2}X^{-I}\quad(p\ge1),\qquad\hat\beta_0=\pm q^{-I(I+1)/2}X^{1-I}\quad(p\le-1). \]
\item For all $i$,
\[ \operatorname{ord}_X\beta'_i+i\ge\operatorname{ord}_X\beta'_0,\qquad\deg_X\beta'_i-i\le\deg_X\beta'_0,\qquad\text{and}\qquad
\deg_X\beta_0'-\operatorname{ord}_X\beta'_0=I-1 . \]
\item In \cref{prop:outer} for $\beta'$ we have $f=\operatorname{ord}_X\beta'_0$, $I''=2I-1$ and $D'=3I-1$. For $p\ne1$, in \cref{cor:P-all}(3),
$e_2=0$, and $e_1=p$ for $p\ge2$, $e_1=|p|-1$ for $p\le-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (1).} Put $X'=q^IX$. Every basis element with $i<I$ in \cref{rw:def-inner-poly} contains the factor with $l=I$,
\[ 1-q^IX{\mathfrak u}+q^{2I+1}X^2=\big(1-q^IXM^{-1}\big)\big(1-q^{I+1}XM\big), \]
which vanishes at $M=X'$. So $\hat\beta_I$ is the value of $P_p({\mathfrak u};X')$ at $M=X'$. There the first term of $\mathfrak L_p(M;X')$
vanishes because of its factor $1-X'M^{-1}$, and ${\mathfrak v}=X'^{-1}(1-qX'^2)$, so
\[ \hat\beta_I=\frac{X'^{-p-1}(1-X')(1-qX'^2)}{X'^{-1}(1-qX'^2)}=X'^{-p}(1-X') . \]
The coefficient $\hat\beta_0$ is the ratio of the leading coefficients in ${\mathfrak u}$. That of $P_p({\mathfrak u};X')$ is the coefficient of $M^{-I-1}$ in
$\mathfrak L_p$ (Step~1 of the proof of \cref{prop:inner}), which is $1$ for $p\ge1$ and $-q^pX'=-X$ for $p\le-1$. That of the product
$\prod_{l=1}^I(1-q^lX{\mathfrak u}+q^{2l+1}X^2)$ is $\prod_{l=1}^I(-q^lX)=(-1)^Iq^{I(I+1)/2}X^I$.

\emph{Part (2).} We use the following claim. Let $n_0$ be an integer and $0\le i_0\le I$, and let
$Q=\sum_{j\le I-i_0}c_j{\mathfrak u}^j$ with $c_j\in X^j\,\Z[q^{\pm1}][X]$ and $\deg_Xc_j\le n_0-j$. Then
\[ Q=\sum_{i=i_0}^I\gamma_i\prod_{l=i+1}^I\big(1-q^lX{\mathfrak u}+q^{2l+1}X^2\big),\qquad\gamma_i\in\Z[q^{\pm1}][X],\quad
\deg_X\gamma_i\le n_0-2(I-i). \]
We prove it by induction on $I-i_0$. If $i_0=I$, then $Q=c_0=\gamma_I$. Otherwise put
$\gamma_{i_0}=c_{I-i_0}/\prod_{l=i_0+1}^I(-q^lX)$, which is a polynomial of degree at most $n_0-2(I-i_0)$ because $c_{I-i_0}$ is
divisible by $X^{I-i_0}$ and has degree at most $n_0-(I-i_0)$. The coefficient of ${\mathfrak u}^j$ in $\prod_{l=i_0+1}^I(1-q^lX{\mathfrak u}+q^{2l+1}X^2)$ is
a sum of products of $j$ factors $-q^lX$ and $I-i_0-j$ factors $1+q^{2l+1}X^2$; so it lies in $X^j\Z[q][X]$ and has degree at most
$2(I-i_0)-j$. Multiplied by $\gamma_{i_0}$ it has degree at most $n_0-j$. Hence $Q-\gamma_{i_0}\prod_{l>i_0}(\cdots)$ has degree at
most $I-i_0-1$ in ${\mathfrak u}$ and satisfies the hypotheses with $i_0+1$, and the claim follows by induction.

The coefficients of $P_p({\mathfrak u};X')$ in ${\mathfrak u}$ have degree at most $1$ in $X'$, since $\mathfrak L_p$ is affine in $X$ and ${\mathfrak v}$ does not depend
on $X$. For $p\ge1$ we apply the claim with $i_0=0$ to $Q=X^pP_p({\mathfrak u};q^IX)$ and $n_0=2p+1$: the coefficient of ${\mathfrak u}^j$ is divisible by
$X^p$, hence by $X^j$ for $j\le I=p$, and has degree at most $p+1\le n_0-j$. So $X^p\hat\beta_i$ is a polynomial of degree at most
$1+2i$. For $p\le-1$ we apply it to $Q=X^{I-1}P_p({\mathfrak u};q^IX)$ and $n_0=2I$: for $j<I$ the coefficient of ${\mathfrak u}^j$ is divisible by
$X^{I-1}$, hence by $X^j$, and the coefficient of ${\mathfrak u}^I$ is $-X\cdot X^{I-1}=-X^I$ by (1); all have degree at most $I\le n_0-j$. So
$X^{I-1}\hat\beta_i$ is a polynomial of degree at most $2i$.

Now $\beta_i=\hat\beta_i\prod_{l=i}^{I-1}(-q^{l+2}X(1-q^{l+1}X))$, and the product has order $I-i$ and degree $2(I-i)$ in $X$. By (1),
$\beta_0$ has order $0$ and degree $I$ for $p\ge1$, and order $1$ and degree $I+1$ for $p\le-1$; in both cases
$\deg\beta_0-\operatorname{ord}\beta_0=I$. For $p\ge1$ the bounds above give, for all $i$,
\begin{align*}
\operatorname{ord}\beta_i+i&\ge-p+(I-i)+i=0=\operatorname{ord}\beta_0,\\
\deg\beta_i-i&\le-p+(1+2i)+2(I-i)-i=I+1-i,
\end{align*}
which is at most $I=\deg\beta_0$ for $i\ge1$. For $p\le-1$ they give
\begin{align*}
\operatorname{ord}\beta_i+i&\ge(1-I)+(I-i)+i=1=\operatorname{ord}\beta_0,\\
\deg\beta_i-i&\le(1-I)+2i+2(I-i)-i=I+1-i\le I+1=\deg\beta_0 .
\end{align*}
(For $i=I$ these can also be read off directly from (1).) Passing to $\beta'_i=X^a\beta_i/(1-q^IX)$ shifts all orders by $a$ and all
degrees by $a-1$, which preserves the inequalities and turns $\deg\beta_0-\operatorname{ord}\beta_0=I$ into $I-1$.

\emph{Part (3).} By (2), the minimum $f=\min_i(\operatorname{ord}\beta'_i+i)$ and the maximum $\max_i(\deg\beta'_i-i)$ in
\cref{prop:outer} are attained at $i=0$. So $f=\operatorname{ord}\beta'_0$ and
\[ I''=\deg\beta'_0-f+I=(I-1)+I=2I-1,\qquad D'=I+I''=3I-1 . \]
By the proof of \cref{cor:P-all}(3), $e_1=I+a-f=I-\operatorname{ord}\beta_0$, which is $I$ for $p\ge1$ and $I-1$ for $p\le-1$. Finally
$e_2=D'-d-e_1$ is $(3p-1)-(2p-1)-p=0$ for $p\ge2$ and $(3I-1)-2I-(I-1)=0$ for $p\le-1$.
\end{proof}
So $P'_p$ has order $3|p|-1$, and its symbol is $w(x)\,(xy+1)^{e_1}\prod_i(y-y_i)$, with no factor $x+y$.

\subsection{Regularity at the ideal points}\label{sec:inf}
In this subsection we prove that the saddle coefficients $S^{\rm sad}_k$, $k\ge2$, are regular at every point of $C'_p$ over $c=\infty$
(\cref{prop:T2prime}). By \cref{lem:tw-infty}, for $p\ge3$ or $p\le-2$ several of these points have the same leading behaviour
$y\sim\xi x^s$: the zeros of $\mathsf N_{p-1}$ all have $y\sim x^2$ and the zeros of $\mathsf M_p$ all have $y\sim1$. Two sheets with
$y_i/y_j\to1$ at $x=\infty$ form a node of the characteristic curve at infinity, and for an $\hb$-difference operator with such a node the
WKB coefficients can have poles at the two points (\cref{rem:reg-inf}). We show that this does not happen when the operator has an
\emph{ordinary block} at the node (\cref{def:block}, \cref{lem:reg-inf}). This condition involves the exact dependence of the operator on
$q$. We then prove that the relevant blocks of $P'_p$ are ordinary for every $p$, by constructing formal solutions of $P'_p\psi=0$ from
the two ends of Masbaum's sum: the lower end gives the block of slope $0$ (\cref{prop:slope0}), and the upper end gives the block of slope
$2$ (\cref{lem:top}). The block of $o_\infty$ has multiplicity one, and only needs a simple root (\cref{lem:reg-inf-1}). As a by-product we
obtain a rule for the weights of the base divisor at the poles of $c$ (\cref{rem:weights}).

\subsubsection{Ordinary blocks}\label{sec:blocks}

\paragraph{The Newton polygon at infinity.} Let $\Ahat=\sum_{j=0}^{D}a_j(q,x)\widehat E^{\,j}$ be an operator of order $D$ with $a_j\in\Q[q^{\pm1},x]$. Let
$\delta_j$ be the degree of $a_j$ in $x$ and $\ell_j(q)$ its leading coefficient. For $s\in\Z$ put
\[ M_s=\max_j\,(\delta_j+sj). \]

\begin{definition}[edge polynomial]\label{rw:def-edge}
The \emph{edge polynomial of slope $-s$} of $\Ahat$ at $x=\infty$ is
\[ \mathfrak e_s(q,\rho)=\sum_{j:\ \delta_j+sj=M_s}\ell_j(q)\,q^{sj(j-1)/2}\rho^j . \]
\end{definition}

It governs the leading behaviour of solutions at $x=\infty$. If $\psi(qx)/\psi(x)\sim\rho\,x^s$, then
\[ \frac{\psi(q^jx)}{\psi(x)}=\prod_{i=0}^{j-1}\frac{\psi(q^{i+1}x)}{\psi(q^ix)}\sim\prod_{i=0}^{j-1}\rho\,(q^ix)^s
=\rho^j\,q^{sj(j-1)/2}x^{sj}, \]
so the $j$-th term of $\Ahat\psi$ is $\ell_j(q)\rho^jq^{sj(j-1)/2}x^{\delta_j+sj}\psi(x)$ to leading order. The terms of maximal
order $x^{M_s}$ are those on the edge, and $\Ahat\psi=0$ forces $\mathfrak e_s(q,\rho)=0$.

\begin{definition}[ordinary block]\label{def:block}
An \emph{ordinary block} of $\Ahat$ at $x=\infty$ is a quadruple $(s,\xi,\gamma,m)$ with $s\in\Z$, $\xi\in\C^*$,
$\gamma\in\frac12\Z$ and $m\ge1$ such that:
\begin{enumerate}
\item[(O1)] $\rho=\xi$ is a root of $\mathfrak e_s(1,\rho)$ of multiplicity exactly $m$;
\item[(O2)] with $t=x^{-1}$ and the polynomials
\[ \tilde A_j(q,t)=t^{M_s-sj}\,a_j(q,t^{-1})\,(\xi q^\gamma)^j\,q^{sj(j-1)/2} \]
in $t$, one has
\[ \sum_{j=0}^{D}\tilde A_j(q,t)\,q^{-nj}\equiv0\mod t^{m-n}\qquad\text{for }n=0,1,\dots,m-1 . \]
\end{enumerate}
\end{definition}

Let us say what (O2) means. The constant term in $t$ of $\tilde A_j$ is $(\xi q^\gamma)^j q^{sj(j-1)/2}$ times the coefficient of $x^{M_s-sj}$ in $a_j$. The latter is $\ell_j(q)$
if $\delta_j+sj=M_s$ and $0$ otherwise. So the constant term of the sum in (O2) is $\mathfrak e_s(q,\xi q^{\gamma-n})$, and (O2)
contains the statement that the $m$ roots of the edge polynomial near $\xi$ are
\[ \xi q^\gamma,\ \xi q^{\gamma-1},\ \dots,\ \xi q^{\gamma-m+1}, \]
exactly in $q$. For $m=1$ this is all it says. For a function $\mathfrak g$ with $\mathfrak g(qx)=\xi q^\gamma x^s\mathfrak g(x)$,
condition (O2) says that $\Ahat$ maps $\mathfrak g\,x^{-n}$ into $\mathfrak g\,x^{M_s-m}\,\Q(\xi)[q^{\pm\frac12}][[x^{-1}]]$ for $n<m$.
Under (O1) this is equivalent to the existence of $m$ formal solutions
$\mathfrak g\,x^{-e}(1+O(x^{-1}))$, $0\le e<m$, with coefficients in $\Q(\xi)(q^{1/2})$. Indeed, (O2) leaves the first $m$ coefficients
free. At degree $n\ge m$ the pivot $\mathfrak e_s(q,\xi q^{\gamma-n})$ is nonzero, since an additional root tending to $\xi$ would contradict
(O1). For the converse see \cref{lem:O2-conv}. The exponents $q^{-e}$ are those of an ordinary
point of a $q$-difference equation of order $m$, and (O2) excludes the logarithmic solutions that such resonant exponents allow.

The following lemma says that at an ordinary block the WKB solutions are regular in $t=x^{-1}$ after
an explicit gauge.

\begin{lemma}[regular WKB solutions at infinity]\label{lem:reg-inf}
Let $(s,\xi,\gamma,m)$ be an ordinary block of $\Ahat$. Then:
\begin{enumerate}
\item The symbol $\sigma(\Ahat)(x,Y)=\sum_ja_j(1,x)Y^j$ has exactly $m$ branches near $x=\infty$, counted with multiplicity, with
$Y/(\xi x^s)\to1$. They are of the form $Y_i=\xi x^s\,(1+b_ix^{-1}+o(x^{-1}))$.
\item Suppose that $b_1,\dots,b_m$ are pairwise distinct. Then the $Y_i/(\xi x^s)$ are analytic in $t=x^{-1}$ near $t=0$, and for each $i$
there is a formal WKB solution $\psi_i=\exp(\sum_{k\ge0}\hb^{k-1}S_k)$ of $\Ahat\psi=0$ with $\partial_uS_0=\log Y_i$ such that
\[ S_0-\tfrac s2u^2-u\log\xi,\qquad S_1-\big(\gamma-\tfrac s2\big)u,\qquad S_k\quad(k\ge2) \]
are analytic functions of $t$ near $t=0$. Every formal WKB solution with $\partial_uS_0=\log Y_i$ equals $C(\hb)\,\psi_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Throughout, $x=e^u$, $q=e^\hb$ and $\widehat E$ is the shift $u\mapsto u+\hb$, that is $x\mapsto qx$. On functions of $t=x^{-1}$ it
acts by $t\mapsto q^{-1}t$.

\emph{Step 1: gauge.} Let
\[ \mathfrak g=\exp\Big(\hb^{-1}\big(\tfrac s2u^2+u\log\xi\big)+\big(\gamma-\tfrac s2\big)u\Big). \]
Expanding $(u+j\hb)^2=u^2+2j\hb u+j^2\hb^2$ gives
\[ \frac{\mathfrak g(u+j\hb)}{\mathfrak g(u)}=\exp\Big(sju+\tfrac s2j^2\hb+j\log\xi+\big(\gamma-\tfrac s2\big)j\hb\Big)
=(\xi q^\gamma)^j\,q^{sj(j-1)/2}\,x^{sj}. \]
Write $\psi=\mathfrak g\,\phi$. Since $x^{sj}=x^{M_s}t^{M_s-sj}$, we obtain
\[ \Ahat\psi=\sum_ja_j(q,x)\,\mathfrak g(u+j\hb)\,\phi(u+j\hb)=\mathfrak g\,x^{M_s}\sum_{j=0}^{D}\tilde A_j(q,t)\,\widehat E^{\,j}\phi . \]
The $\tilde A_j$ are polynomials in $t$ because $\delta_j\le M_s-sj$.

\emph{Step 2: the operator $\mathsf D$.} Let
\[ \mathsf D=t^{-1}(1-\widehat E),\qquad \pi_l(\widehat E)=\prod_{e=0}^{l-1}(1-q^e\widehat E). \]
We claim that $t^l\mathsf D^l=\pi_l(\widehat E)$. For $l=1$ this is the definition. Since $\widehat E\,t^{-1}=q\,t^{-1}\widehat E$, we
have $\widehat E\,\mathsf D=q\,\mathsf D\,\widehat E$, hence $\widehat E\,\mathsf D^l=q^l\mathsf D^l\widehat E$. Therefore
\[ t^{l+1}\mathsf D^{l+1}=t^l(1-\widehat E)\,\mathsf D^l=t^l\mathsf D^l-q^l\,t^l\mathsf D^l\,\widehat E
=\pi_l(\widehat E)\,(1-q^l\widehat E)=\pi_{l+1}(\widehat E), \]
which proves the claim by induction. The polynomial $\pi_l$ has degree $l$ in $\widehat E$, with leading coefficient
$(-1)^lq^{l(l-1)/2}$, a unit of $\mathcal R=\Q(\xi)[q^{\pm\frac12}]$. So the $\pi_l$, $0\le l\le D$, form a triangular basis of the
polynomials of degree at most $D$, and there are unique polynomials $G_l(q,t)$ in $t$ with coefficients in $\mathcal R$ such that
\[ \sum_{j=0}^{D}\tilde A_j\,\widehat E^{\,j}=\sum_{l=0}^{D}G_l\,\pi_l(\widehat E) . \]
This is an identity of polynomials in $\widehat E$, and we may evaluate it at $\widehat E=q^{-n}$. There $\pi_l(q^{-n})=0$ for $l>n$,
because the factor with $e=n$ vanishes, and $\pi_n(q^{-n})=\prod_{e<n}(1-q^{e-n})\ne0$. So
\[ \sum_j\tilde A_j\,q^{-nj}=\sum_{l\le n}G_l\,\pi_l(q^{-n}) . \]
We show by induction on $n$ that $G_n$ is divisible by $t^{m-n}$ for $n<m$. By (O2) the left-hand side is divisible by $t^{m-n}$.
By the induction hypothesis $G_l$, $l<n$, is divisible by $t^{m-l}$, hence by $t^{m-n}$. So $\pi_n(q^{-n})\,G_n$ is divisible by
$t^{m-n}$, and since $\pi_n(q^{-n})$ is a nonzero element of the domain $\mathcal R$, so is $G_n$. Now put $K_l=t^{l-m}G_l$. For
$l<m$ this is a polynomial in $t$ by what we have just shown, and for $l\ge m$ it is one trivially. In both cases $G_l\,t^l=t^mK_l$.
With $\pi_l(\widehat E)=t^l\mathsf D^l$ this gives
\begin{equation}\label{eq:reg-inf-L}
\sum_{j=0}^{D}\tilde A_j\,\widehat E^{\,j}=t^m\,\mathcal L,\qquad\mathcal L=\sum_{l=0}^{D}K_l(q,t)\,\mathsf D^l,
\end{equation}
with $K_l$ polynomial in $t$ and entire in $\hb$, since $q^{\pm\frac12}=e^{\pm\hb/2}$.

\emph{Step 3: the symbol of $\mathcal L$.} Let $\mathcal P(t,\eta)=\sum_lK_l(1,t)\eta^l$. For $t\ne0$, set $q=1$, $\widehat E=\rho$
and $\mathsf D=\eta=(1-\rho)/t$ in \eqref{eq:reg-inf-L}. Using the definition of $\tilde A_j$ we obtain
\[ t^m\,\mathcal P\Big(t,\frac{1-\rho}t\Big)=\sum_j\tilde A_j(1,t)\rho^j=t^{M_s}\sum_ja_j(1,x)\,(\xi x^s\rho)^j
=t^{M_s}\,\sigma(\Ahat)(x,\xi x^s\rho) . \]
So the roots of $\mathcal P(t,\cdot)$ are the numbers $(1-Y/(\xi x^s))/t$, for the finite roots $Y$ of the symbol. At $t=0$ the identity
$\sum_j\tilde A_j\widehat E^{\,j}=\sum_lG_l\pi_l(\widehat E)$ of Step~2, taken at $q=1$ and $\widehat E=\rho$, reads
\[ \mathfrak e_s(1,\xi\rho)=\sum_{l\ge m}G_l(1,0)\,(1-\rho)^l, \]
since $\pi_l(\rho)=(1-\rho)^l$ at $q=1$ and $G_l(q,0)=0$ for $l<m$. By (O1) the multiplicity of $\rho=1$ is exactly $m$, so
$G_m(1,0)\ne0$. This has two consequences.

First, the polynomial $\sum_j\tilde A_j(1,t)\rho^j$ in $\rho$ has a root of multiplicity exactly $m$ at $\rho=1$ when $t=0$, so by
continuity of roots exactly $m$ of its roots $\rho(t)$ tend to $1$ as $t\to0$. These are the branches with $Y/(\xi x^s)\to1$.

Second, $K_m(1,0)=G_m(1,0)\ne0$, while $K_l(1,0)=0$ for $l>m$ because of the factor $t^{l-m}$. So $\mathcal P(0,\cdot)$ has degree
exactly $m$, and exactly $m$ roots $\eta(t)$ of $\mathcal P(t,\cdot)$ stay bounded as $t\to0$; the others tend to infinity. A bounded
root $\eta$ gives $\rho=1-t\eta\to1$. Since $\rho\leftrightarrow\eta$ is a bijection for $t\ne0$, the $m$ branches with $\rho\to1$ are
exactly those with bounded $\eta$, and their values $\eta_i(t)$ converge to the roots of $\mathcal P(0,\cdot)$. With
$Y=\xi x^s(1-t\eta)$ this proves (1), and $-b_1,\dots,-b_m$ are the roots of $\mathcal P(0,\cdot)$.

Under the hypothesis of (2) these roots are simple. By the implicit function theorem each of them extends to an analytic root
$\eta_i(t)$ with $\partial_\eta\mathcal P(t,\eta_i(t))\ne0$ for $|t|<\varrho$, for some $\varrho>0$, and $Y_i/(\xi x^s)=1-t\eta_i$ is
analytic in $t$.

\emph{Step 4: the Riccati equation.} Let $\mathcal O$ be the ring of formal series in $\hb$ whose coefficients are analytic for
$|t|<\varrho$. The operator $\widehat E=\exp(-\hb\,t\partial_t)$ acts on $\mathcal O$. Since $(t\partial_t)^nf$ vanishes at $t=0$ for
$n\ge1$, the operator $\mathsf D=t^{-1}(1-\widehat E)$ maps $\mathcal O$ to $\hb\,\mathcal O$. It satisfies the twisted Leibniz rule
\[ \mathsf D(fg)=t^{-1}\big((f-\widehat Ef)\,g+\widehat E(f)\,(g-\widehat Eg)\big)=\mathsf D(f)\,g+\widehat E(f)\,\mathsf D(g). \]
For $w\in\mathcal O$ define $W_0=1$ and $W_{l+1}=\mathsf D(W_l)+\widehat E(W_l)\,w$. If $\mathsf D\phi=w\phi$, the Leibniz rule gives
$\mathsf D^{l+1}\phi=\mathsf D(W_l\phi)=W_{l+1}\phi$, so $\mathsf D^l\phi=W_l\phi$ for all $l$, and $\mathcal L\phi=0$ becomes
\[ \sum_lK_l\,W_l=0 . \]
Since $\mathsf D$ maps into $\hb\mathcal O$ and $\widehat E\equiv1$ modulo $\hb$, we have $W_l\equiv w^l$ modulo $\hb$. For the same
reason, replacing $w$ by $w+\hb^kv$ changes $W_l$ by $\hb^k\,l\,w_0^{l-1}v$ modulo $\hb^{k+1}$, where $w_0$ is the $\hb^0$ term of $w$.
Write $w=\sum_k\hb^kw_k$. At order $\hb^0$ the equation is $\mathcal P(t,w_0)=0$, and at order $\hb^k$ it is
\[ \partial_\eta\mathcal P(t,w_0)\,w_k+F_k(w_0,\dots,w_{k-1})=0, \]
where $F_k$ collects the contributions of $w_0,\dots,w_{k-1}$, of their images under $\mathsf D$ and $\widehat E$, and of the
$\hb$-expansion of the $K_l(e^\hb,t)$; it is analytic for $|t|<\varrho$. With $w_0=\eta_i$ the factor $\partial_\eta\mathcal P(t,\eta_i)$
does not vanish for $|t|<\varrho$, so these equations determine a unique $w\in\mathcal O$.

\emph{Step 5: the solution.} We look for $\phi=\exp(\sum_{k\ge0}\hb^{k-1}\theta_k(t))$ with $\theta_k$ analytic and
$\theta_k(0)=0$, such that $\widehat E\phi/\phi=1-tw$; then $\mathsf D\phi=w\phi$. After shrinking $\varrho$ so that $|t\eta_i|<1$,
write $\log(1-tw)=\sum_{n\ge1}\tau_n(\hb)t^n$. The coefficient of each power of $\hb$ in this expansion is analytic for $|t|<\varrho$,
so its Taylor coefficients $[\hb^j]\tau_n$ grow at most geometrically in $n$. The equation for $\phi$ is
\[ (\widehat E-1)\sum_k\hb^{k-1}\theta_k=\log(1-tw), \]
and since $\widehat E\,t^n=e^{-n\hb}t^n$ its solution without constant term is
\[ \sum_k\hb^{k-1}\theta_k=\sum_{n\ge1}\frac{\tau_n(\hb)}{e^{-n\hb}-1}\,t^n . \]
The coefficient of $\hb^{j-1}$ in the Laurent expansion of $(e^{-n\hb}-1)^{-1}$ is a constant times $n^{j-1}$, for $j\ge0$. So the
coefficient of $t^n$ in $\theta_k$ is a finite sum of terms $n^{j-1}[\hb^{k-j}]\tau_n$, which grow at most geometrically in $n$, and
each $\theta_k$ is a convergent power series without constant term. By Steps~1 and~2,
\[ \Ahat(\mathfrak g\phi)=\mathfrak g\,x^{M_s}t^m\,\mathcal L\phi=0 , \]
so $\psi_i=\mathfrak g\,\phi$ is a solution. Its shift ratio is $\psi_i(u+\hb)/\psi_i(u)=\xi q^\gamma x^s(1-tw)$, whose $\hb^0$ term is
$\xi x^s(1-t\eta_i)=Y_i$; hence $\partial_uS_0=\log Y_i$ with $\log Y_i=su+\log\xi+\log(1-t\eta_i)$, the last logarithm vanishing at $t=0$. The coefficients of $\log\psi_i$ are those of $\log\mathfrak g$ plus the $\theta_k$,
which is the form stated in (2).

\emph{Uniqueness.} For small $t\ne0$ the branch $Y_i$ differs from every other branch of the symbol: from those of the block because
the $\eta_i(t)$ are distinct, and from the others because their roots of $\mathcal P(t,\cdot)$ are unbounded. So $Y_i$ is a simple
root, $\partial_Y\sigma(\Ahat)(x,Y_i)\ne0$, and the recursion of \cref{lem:wkb} determines $\partial_uS_k$, $k\ge1$,
uniquely. Hence any two formal WKB solutions with $\partial_uS_0=\log Y_i$ differ by a factor independent of $u$.
\end{proof}

\begin{remark}\label{rem:reg-inf}
Condition (O2) cannot be dropped for $m\ge2$. At order $\hb^k$ the WKB recursion divides by $\partial_Y\sigma(\Ahat)(x,Y_i)$, which at a
node of order $m$ is smaller than its generic size by a factor $t^{m-1}$. In the gauge of Step~1 the operator is
$\sum_lG_l\,t^l\mathsf D^l$, and the indicial equation alone gives only $G_l=O(t)$ for $l<m$. For example, take $m=2$ and
$(s,\xi,\gamma)=(0,1,0)$, with gauged operator $t^2(\mathsf D^2+\mathsf D)+(q-1)t$. Its edge polynomial is $(1-\rho)(1-q\rho)$, but (O2) fails at $n=0$.
On the branch $w_0=0$ the equation for $w=\mathsf D\phi/\phi$ is
$\mathsf D(w)+\widehat E(w)w+w+(q-1)/t=0$. It gives $w_1=-1/t$ and $w_2=-2/t^2-1/(2t)$.
Thus $\log(1-tw)=\hb+2\hb^2/t+O(\hb^3)$, so $\partial_uS_1=1$ and $\partial_uS_2=2/t$. The role of (O2) is to make $t^{-m}$ times the operator a regular $\hb$-difference operator in $\mathsf D$, for which
the node is an ordinary point with $m$ distinct characteristic roots $\eta_i(0)=-b_i$.
\end{remark}

\paragraph{Coefficients.}\label{sec:inf-coeff} We apply these notions to the operator $P'_p$ of \cref{cor:P-all}, normalised by
\eqref{eq:outer-auto}, so its coefficients $a_j$ are rational functions of $q$ and $x$. By the proof of \cref{prop:outer} they are
obtained from polynomials in $q^{\pm1},x,X$ by evaluations at $X=q^mx$ and divisions by products of $x$, $q^ix-1$, $q^ix^2-1$ and
$q^{m'}-q^m$. Since they are regular at $q=1$, each $a_j$ is a polynomial in $q^{\pm1},x$ divided by a product of factors $x$, $q^ix-1$,
$q^ix^2-1$ and by a polynomial in $q$ that does not vanish at $q=1$. So $a_j(e^\hb,t^{-1})$ is a power of $t$ times a function analytic near
$(\hb,t)=(0,0)$, and at $q=1$ the $a_j$ have poles only at $x\in\{0,\pm1\}$. \Cref{def:block} and \cref{lem:reg-inf} extend to such
coefficients without change: $\delta_j$ is the order of the pole of $a_j$ at $x=\infty$, $\ell_j$ its leading coefficient, and the
$\tilde A_j$ are analytic in $t$ instead of polynomial.

The following lemma is the form in which \cref{lem:reg-inf} is used.

\begin{lemma}[regularity at a block]\label{lem:block-reg}
Let $P$ be an operator with coefficients as above that annihilates $\Psi_{\rm sad}$ on the sheets of $c$ near a pole $o$ of $c$. Suppose
that the branch of $C_p$ over $o$ with $x=\infty$ is a branch $Y_i$ of an ordinary block $(s,\xi,\gamma,m)$ of $P$ whose numbers
$b_1,\dots,b_m$ are pairwise distinct. Then every $S^{\rm sad}_k$, $k\ge2$, is regular at $o$, and $e^{S^{\rm sad}_1}x^{-(\gamma-s/2)}$ is
analytic and nonzero at $o$.
\end{lemma}

\begin{proof}
The point $o$ is a simple pole of $c$ by \cref{prop:tw-curve}(3). The double cover $C_p\to C'_p$ is given by $x+x^{-1}=c$, whose two
solutions over $o$ are $x=\infty$ and $x=0$, so it is unramified over $o$. Near the preimage with $x=\infty$ we have $c\sim t^{-1}$, and
since $c$ has a simple pole at $o$, the function $t=x^{-1}$ is a local coordinate on $C'_p$ at $o$. The saddle expansion at the points near
$o$ is a formal WKB solution of $P\psi=0$ with $\partial_uS_0=\log Y_i$. By \cref{lem:reg-inf}(2) it equals $C(\hb)\psi_i$, and the
coefficients of $\psi_i$ have the stated form: $S_k$ is analytic in $t$ for $k\ge2$, and $e^{S_1}x^{-(\gamma-s/2)}$ is the exponential of
an analytic function.
\end{proof}

\begin{remark}[the weights of the base divisor]\label{rem:weights}
The lemma explains the weights of $D_p$. Suppose that $e^{-2S^{\rm sad}_1}=c'(\varsigma)\,f(c)\prod_i(\varsigma-\varsigma(o_i))^{2w_i}$ for a
divisor $\sum_iw_i[o_i]$ of total weight one supported on the poles of $c$, with $f(c)\sim\mathrm{const}\cdot c^{\varphi}$ at $c=\infty$,
where a factor with $\varsigma(o_i)=\infty$ is omitted. Then the weight of a pole $o$ of $c$ in a block $(s,\xi,\gamma,m)$ is
\begin{equation}\label{eq:weights}
	w_o=\gamma-\frac s2+1+\frac\varphi2 .
\end{equation}
Indeed, first suppose $\varsigma(o)\ne\infty$. Near $o$ we have $c\sim t^{-1}$, and $\varsigma-\varsigma(o)$ is a constant times
$t(1+O(t))$, so $c'(\varsigma)$ is a constant times $t^{-2}(1+O(t))$. Also $f(c)$ is a constant times $t^{-\varphi}(1+O(t))$, and the factor
of $o$ is a constant times $t^{2w_o}(1+O(t))$. So the right-hand side is a nonzero constant times $t^{-2-\varphi+2w_o}(1+O(t))$. By
\cref{lem:block-reg}, $e^{-2S^{\rm sad}_1}$ is a nonzero constant times $t^{2\gamma-s}(1+O(t))$, and comparing exponents gives
\eqref{eq:weights}. If $\varsigma(o)=\infty$, then $c'(\varsigma)$ is finite and nonzero at $o$, the factor of $o$ is omitted, and since
$\varsigma\sim\mathrm{const}\cdot t^{-1}$ and $\sum_iw_i=1$, the product over the other points is a constant times $t^{-2(1-w_o)}(1+O(t))$;
the exponent is again $-2-\varphi+2w_o$.

For the twist knots $f(c)=c-2$, so $\varphi=1$ and $w_o=\gamma-\frac s2+\frac32$. The blocks of $P'_p$ found below are $(0,1,-1,\deg\mathsf M_p)$
and $(2,1,0,\deg\mathsf N_{p-1})$, which give the weight $\frac12$ at every finite pole of $c$, as in \eqref{eq:tw-D}. The weight
$\frac{3-d}2$ of $o_\infty$ corresponds to $\gamma=1$ for $p\ge2$ and to $\gamma=-2|p|$ for $p\le-1$, the exponents found in the
recurrences of $5_2$, $6_1$, $7_2$, $8_1$ and $9_2$ (\cref{app:checks}). In this sense the weights of the base divisor are the exponents
of the recurrence at $x=\infty$, shifted by $1+\frac\varphi2-\frac s2$; all points of one block have the same weight.
\end{remark}

\subsubsection{The block of slope \texorpdfstring{$0$}{0}}\label{sec:slope0}
To verify condition (O2) of \cref{def:block} for a block of $P'_p$ we construct enough formal solutions rather than compute the
$\tilde A_j$. The next lemma says that this suffices.

\begin{lemma}[from solutions to {\rm(O2)}]\label{lem:O2-conv}
In the situation of \cref{def:block}, let $\mathbb F$ be a field containing the coefficients of the $\tilde A_j$, and suppose that
$\Lambda=\sum_j\tilde A_j\widehat E^{\,j}$, acting on $\mathbb F[[t]]$ by $\widehat E\,t=q^{-1}t$, maps $m$ series
$\phi^{(e)}=t^e(c_e+O(t))$, $c_e\ne0$, $0\le e<m$, into $t^m\mathbb F[[t]]$. Then {\rm(O2)} holds.
\end{lemma}
\begin{proof}
Since $\widehat E^{\,j}t^n=q^{-nj}t^n$, the operator $\Lambda$ maps $t^N\mathbb F[[t]]$ into itself for every $N$, and
\[ \Lambda(t^n)=\Big(\sum_j\tilde A_jq^{-nj}\Big)t^n . \]
Let $n<m$. By descending induction on $n$, using $c_n\ne0$, the monomial $t^n$ is congruent modulo $t^m\mathbb F[[t]]$ to a
linear combination of the series $\phi^{(n)},\dots,\phi^{(m-1)}$. So $\Lambda(t^n)\in t^m\mathbb F[[t]]$, that is,
\[ \sum_j\tilde A_j\,q^{-nj}\equiv0\mod t^{m-n}\qquad(0\le n<m), \]
which is (O2).
\end{proof}

\begin{proposition}[the block of slope $0$]\label{prop:slope0}
Let $p\in\Z\setminus\{0,\pm1\}$ and $I=|p|$.
\begin{enumerate}
\item Let $N$ be the largest order of pole of the $a_j$ at $x=\infty$. Then $N=I-I''$ and
\[ \sum_j\big([x^N]a_j\big)\rho^j=\pm q^{\nu}\,\rho^{I-f}\,\beta'_0(q,\rho),\qquad
\beta'_0=\pm q^{\nu'}X^{f}\prod_{l=1}^{I-1}(1-q^lX), \]
for some integers $\nu,\nu'$.
\item For $1\le e\le I-1$ there is a formal solution $\psi^{(e)}\in t^e\,(1+t\,\Q(q)[[t]])$ of $P'_p\psi=0$, of the form
$\psi^{(e)}=\sum_{k\le-e}g_k\,t_k(x)$ with $g_{-e}=1$.
\item $(s,\xi,\gamma,m)=(0,1,-1,I-1)$ is an ordinary block of $P'_p$ at $x=\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part (1).} By \eqref{eq:rj}, $r_j(x,X)=X^j(1+O(t))$ as $x\to\infty$ with $X$ fixed, where the
coefficients of the expansion are Laurent polynomials in $X$; indeed every factor $(q^jx+q^{-j}x^{-1}-q^l-q^{-l})/(c-q^l-q^{-l})$ of
$t_k(q^jx)/t_k(x)$ tends to $q^j$. So the coefficient of $x^N$ in $\sum_ja_jr_j$ is $\sum_j([x^N]a_j)X^j$, which is a nonzero
polynomial in $X$. By \eqref{eq:outer-auto} it equals the coefficient of $x^N$ in the right-hand side $F$ of \eqref{eq:outer-auto}
divided by $t_k$. By the proof of \cref{prop:outer}, the $i$-th term of $F/t_k$ is a nonzero constant times
\[ x^i\,\beta'_i(q^{-i}X)\,X^{i-f}\,\frac{\prod_{m=1}^{I-i}(q^mxX-1)}{\prod_{j=0}^{i+I''-1}(q^jx-X)}, \]
the factor $x^iX^i$ coming from $t_{k-i}/t_k$. This term has order $x^{i+(I-i)-(i+I'')}=x^{I-I''-i}$ at $x=\infty$. So $N=I-I''$,
only the term $i=0$ contributes to the coefficient of $x^N$, and that coefficient is $\pm q^{\nu}X^{I-f}\beta'_0(X)$, the factors
$q^mX$ of the numerator and $q^j$ of the denominator giving $X^I$ and a power of $q$. Writing $\rho$ for $X$ gives the first formula.
The formula for $\beta'_0$ follows from the definition of $\beta_0$, \cref{lem:shape}(1) and the division by $1-q^IX$:
\[ \beta_0=\hat\beta_0\prod_{l=0}^{I-1}\Big({-q^{l+2}}X\big(1-q^{l+1}X\big)\Big)=\pm q^{\nu''}X^{\operatorname{ord}\beta_0}\prod_{l=1}^{I}(1-q^lX), \]
and the power of $X$ in $\beta'_0$ is $\operatorname{ord}\beta'_0=f$ by \cref{lem:shape}(3).

\emph{Part (2): the functions $t_k$ for $k<0$.} For $k<0$ the function $t_k(x)=\prod_{l=0}^{-k-1}(c-q^l-q^{-l})^{-1}$ is rational in
$x$, and lies in $t^{-k}(1+t\,\Q(q)[[t]])$ because each factor is $t(1+O(t))$. It satisfies $t_k(q^jx)=r_j(x,q^k)\,t_k(x)$. Indeed
this holds for $k=0$, where both sides equal $1$; and $r_j(x,qX)/r_j(x,X)$ is the ratio of $c-qX-(qX)^{-1}$ at $q^jx$ and at $x$,
as an identity of rational functions of $X$, so it holds at $X=q^k$ for every $k$, and descending induction from $k=0$ gives the
claim. For the same reason \eqref{eq:outer-auto}, which is an identity of rational functions of $X$ after division by $t_k$, holds
at $X=q^k$ for negative $k$.

\emph{Part (2): the equations for the $g_k$.} For a sequence $(g_k)_{k<0}$ in $\Q(q)$ put $\psi=\sum_{k<0}g_kt_k(x)$, which
converges in $\Q(q)[[t]]$. By \eqref{eq:outer-auto} at $X=q^k$,
\[ P'_p\psi=\sum_{k<0}g_k\sum_{i=0}^I\beta'_i(q^{k-i})\,\Phi(x,q^{k-i})\,t_{k-i}(x)
=\sum_{k'<0}\Phi(x,q^{k'})\,t_{k'}(x)\sum_{i=0}^{\min(I,-k'-1)}\beta'_i(q^{k'})\,g_{k'+i}, \]
where $k'=k-i$. All sums converge $t$-adically, because $\Phi(x,q^{k'})t_{k'}(x)$ has order $t^{-k'+I''-I}$. So $P'_p\psi=0$ if the
inner sums vanish for all $k'<0$. For $i<I$ the factor with $l=I-1$ in $\beta_i$ cancels against $1-q^IX$, and
\[ \beta'_i=-q^{I+1}X^{a+1}\,\hat\beta_i\prod_{l=i}^{I-2}\Big({-q^{l+2}}X\big(1-q^{l+1}X\big)\Big)\qquad(i<I) . \]
If $-I<k'<0$ and $i\le-k'-1$, then $l=-k'-1$ lies in the range $i\le l\le I-2$, and the factor $1-q^{l+1}X$ vanishes at $X=q^{k'}$.
So for $-I<k'<0$ every term of the inner sum vanishes identically, whatever the $g_k$. For $k'\le-I$ the coefficient
$\beta'_0(q^{k'})$ is nonzero, since by (1) the zeros of $\beta'_0$ are at $X=q^{-l}$ with $1\le l\le I-1$.

\emph{Part (2): solving.} Given $e$, put $g_{-e}=1$ and $g_k=0$ for the other $k$ with $-I<k<0$. In the equation for $k'=-I$ the
inner sum runs over $0\le i\le I-1$, and the only nonzero $g_{-I+i}$ with $i\ge1$ is $g_{-e}$, at $i=I-e$; so it reads
\[ \beta'_0(q^{-I})\,g_{-I}+\beta'_{I-e}(q^{-I})=0, \]
and determines $g_{-I}$. For $k'<-I$ the equation is $\beta'_0(q^{k'})g_{k'}+\sum_{i\ge1}\beta'_i(q^{k'})g_{k'+i}=0$, which determines
$g_{k'}$ from the $g_k$ with $k>k'$. So the $g_k$ are determined recursively, and $\psi^{(e)}=t_{-e}+\sum_{k\le-I}g_kt_k$ lies in
$t^e(1+t\,\Q(q)[[t]])$, since $t_{-e}\in t^e(1+O(t))$ and the other terms are $O(t^I)$ with $I>e$.

\emph{Part (3).} For the block $(0,1,-1,I-1)$ the gauge of \cref{lem:reg-inf} is $\mathfrak g=x^{-1}=t$, and $M_0=N$. So
$\tilde A_j=t^Na_j(q,t^{-1})q^{-j}$ and $\tilde A_j(q,0)=q^{-j}[x^N]a_j$. By (1),
\[ \sum_j\tilde A_j(q,0)\rho^j=\sum_j[x^N]a_j\,(\rho/q)^j \]
is a unit times a power of $\rho$ times $\prod_{l=1}^{I-1}(1-q^{l-1}\rho)$. The edge polynomial $\mathfrak e_0(q,\rho)$ is
$\sum_j[x^N]a_j\,\rho^j$, so at $q=1$ the root $\rho=1$ has multiplicity exactly $I-1$, which is (O1). For (O2), the series
$\phi^{(e)}=t^{-1}\psi^{(e+1)}\in t^e(1+O(t))$, $0\le e<I-1$, are annihilated by the gauged operator $\sum_j\tilde A_j\widehat E^{\,j}$,
because $P'_p(\mathfrak g\phi)=\mathfrak g\,x^{N}\sum_j\tilde A_j\widehat E^{\,j}\phi$ and $P'_p\psi^{(e+1)}=0$. So (O2) follows from
\cref{lem:O2-conv} with $\mathbb F=\Q(q)$ and $m=I-1$.
\end{proof}
The sheets of $C_p$ in this block are those at the zeros of $\mathsf M_p$, where $y=1+(2-\varsigma_0)x^{-1}+\dots$ (\cref{lem:tw-infty}); there are $\deg\mathsf M_p=I-1$ of them, as there must be. The solutions in (2) are sums over negative $k$: they are
formal solutions constructed at the lower end of the sum. It is the reduced recurrence that determines $g_{-I}$, since the
unreduced one has the common factor $1-q^IX$, which vanishes at $k=-I$.

\subsubsection{The blocks of slope \texorpdfstring{$2$}{2} and of \texorpdfstring{$o_\infty$}{o\_oo}}\label{sec:twist-top}
In this subsection we prove that the block of slope $2$ of $P'_p$ is ordinary and that the root of the block of $o_\infty$ is
simple, for every $p$, and we deduce that the saddle coefficients are regular at all points over $c=\infty$ (\cref{prop:T2prime}).

The block of slope $0$ was obtained in \cref{prop:slope0} by expanding Masbaum's sum from its lower end $k=0$ and continuing it
to negative indices. The block of slope $2$ is treated in the same spirit, by expanding the sum from its upper end $k=n-1$. Near
this end the summation index $k$ is large, so we need formal solutions of the inner recurrence at $X=\infty$; we construct them
first (\cref{lem:inner-inf}), and then show that they produce solutions of $P'_p\psi=0$ up to an arbitrarily small error
(\cref{lem:top}). The block of $o_\infty$ has multiplicity $1$, and for it we only need that the relevant root of the edge
polynomial is simple (\cref{lem:reg-inf-1}). Both blocks are then identified in \cref{prop:T2prime} by comparing the Newton polygons
of $P'_p$ at generic $q$ and at $q=1$, using the end coefficients of $P'_p$ computed in \cref{lem:ends}.

Throughout we put $Q=q^{-1}$ and $m=\deg\mathsf N_{p-1}$, so that $m=p-1$ for $p\ge2$ and $m=|p|$ for $p\le-1$. We use the notation
$I=|p|$, $P_p({\mathfrak u};X)$, $\hat\beta_i$, $\beta_i$, $\beta'_i$, $a$ of \cref{sec:twist-inner}, the integers $f$ and $I''$ of
\cref{prop:outer} for the recurrence with coefficients $\beta'_i$, and the operator $P'_p=\sum_{j=0}^{D'}a_j\widehat E^{\,j}$ of
\cref{cor:P-all}, with $D'=3I-1$ by \cref{lem:shape}.

\begin{lemma}[the inner recurrence at $X=\infty$]\label{lem:inner-inf}
For $0\le e<m$ there is a formal series
\[
g^{(e)}\in X^{-e}\big(\Q(q)^\times+X^{-1}\Q(q)[[X^{-1}]]\big)\qquad\text{with}\qquad \sum_{i=0}^I\beta'_i(X)\,g^{(e)}(q^iX)=0 .
\]
\end{lemma}

In \cref{sec:twist-inner} the recurrence came from the shift property \eqref{eq:kappa-eigen} of the kernel $\kappa(k,m)$. The proof
below replaces this kernel by an infinite product $\mathcal K$ in the variable $X^{-1}$ with the same shift property. Expanding
$P_p\,\mathcal K$ in powers of $X^{-1}$ gives a subspace $\mathfrak i\subset\Q(q)[{\mathfrak u}]$ of codimension $m$, and the $m$ solutions are
the coordinates of the expansion of $\mathcal K$ in a complement of $\mathfrak i$.

\begin{proof}
\emph{Step 1: a generating function.} Let ${\mathfrak u}=M^{-1}+qM$ as in \cref{sec:twist-inner}, and define a power series in $T$ by
\[
\mathcal K({\mathfrak u};T)=\prod_{j\ge0}\big(1-Q^{j+2}{\mathfrak u}T+Q^{2j+3}T^2\big)=\sum_{n\ge0}\mathcal K_n({\mathfrak u})\,T^n .
\]
Each factor splits as
\[
1-Q^{j+2}{\mathfrak u}T+Q^{2j+3}T^2=\big(1-Q^{j+1}MT\big)\big(1-Q^{j+2}M^{-1}T\big),
\]
because $Q^{j+1}M+Q^{j+2}M^{-1}=Q^{j+2}(qM+M^{-1})=Q^{j+2}{\mathfrak u}$. Expanding the two products $\prod_j(1-Q^{j+1}MT)$ and
$\prod_j(1-Q^{j+2}M^{-1}T)$ by the $q$-binomial theorem shows that $\mathcal K_n$ is a Laurent polynomial in $M$ with coefficients in
$\Q(q)$. It is invariant under $M\mapsto(qM)^{-1}$, since $\mathcal K$ depends on $M$ only through ${\mathfrak u}$, so $\mathcal K_n\in\Q(q)[{\mathfrak u}]$. Its
degree in ${\mathfrak u}$ is $n$: the coefficient of ${\mathfrak u}^nT^n$ comes only from choosing the term $-Q^{j+2}{\mathfrak u}T$ in $n$ distinct factors, so it is
$(-1)^n$ times the elementary symmetric function $e_n(Q^2,Q^3,\dots)=Q^{2n}\,Q^{n(n-1)/2}/(Q;Q)_n$. Thus the leading coefficient
of $\mathcal K_n$ is
\[
\lambda_n=\frac{(-1)^n\,Q^{n(n+3)/2}}{(Q;Q)_n}\neq0 .
\]
Separating the factor $j=0$ and replacing $j$ by $j+1$ in the others gives $\mathcal K({\mathfrak u};T)=(1-Q^2{\mathfrak u}T+Q^3T^2)\,\mathcal K({\mathfrak u};QT)$.
At $T=(q^iX)^{-1}$ we have
\[
1-Q^2{\mathfrak u}\,(q^iX)^{-1}+Q^3(q^iX)^{-2}=\frac{q^{2i+3}X^2-q^{i+1}X{\mathfrak u}+1}{q^{2i+3}X^2},
\]
so, with $\Pi_l({\mathfrak u})=1-q^lX{\mathfrak u}+q^{2l+1}X^2$,
\begin{equation}\label{eq:K-shift}
\mathcal K\big({\mathfrak u};(q^iX)^{-1}\big)=\frac{\Pi_{i+1}({\mathfrak u})}{q^{2i+3}X^2}\ \mathcal K\big({\mathfrak u};(q^{i+1}X)^{-1}\big).
\end{equation}

\emph{Step 2: a complement.} The polynomial $P_p({\mathfrak u};X')$ of \cref{prop:inner}(1) has degree at most $1$ in $X'$; write
$P_p({\mathfrak u};X')=P^0({\mathfrak u})+X'P^1({\mathfrak u})$. For $n\ge-1$ put
\[
\epsilon_n=P^0\mathcal K_n+P^1\mathcal K_{n+1},\qquad\mathcal K_{-1}=0 .
\]
These are the coefficients of $X'^{-n}$ in $P_p({\mathfrak u};X')\,\mathcal K({\mathfrak u};X'^{-1})=(P^0+X'P^1)\sum_n\mathcal K_n\,X'^{-n}$. Let
$\mathfrak i\subset\Q(q)[{\mathfrak u}]$ be their $\Q(q)$-linear span. We claim that the $\epsilon_n$ have pairwise distinct degrees, which are
exactly the integers $\ge m$.

The degrees of $P^0$ and $P^1$ are read off from the lowest powers of $M$ in $\mathfrak L_p={\mathfrak v}\,P_p$, since ${\mathfrak v}\,{\mathfrak u}^j$ has lowest term
$M^{-j-1}$ with coefficient $1$. For $p\ge1$, the part of $\mathfrak L_p$ of degree $0$ in $X$ is
$q^pM^p(1-qM)+M^{-p-1}(1-M)$, with lowest term $M^{-p-1}$, and the part of degree $1$ is $-q^pM^{p-1}(1-qM)-qM^{-p}(1-M)$, with lowest
term $-qM^{-p}$. So $P^0$ has degree $p$ with leading coefficient $1$, and $P^1$ has degree $p-1$ with leading coefficient $-q$. Hence
$\epsilon_{-1}=P^1$ has degree $p-1=m$, and for $n\ge0$ both $P^0\mathcal K_n$ and $P^1\mathcal K_{n+1}$ have degree $p+n$, with total
leading coefficient
\[
\lambda_n-q\lambda_{n+1}=\lambda_n\Big(1+\frac{q\,Q^{n+2}}{1-Q^{n+1}}\Big)=\frac{\lambda_n}{1-Q^{n+1}}\neq0,
\]
where we used $\lambda_{n+1}/\lambda_n=-Q^{n+2}/(1-Q^{n+1})$. So $\deg\epsilon_n=p+n=m+n+1$. For $p\le-1$ the same reading of
$\mathfrak L_p$ shows that $P^1$ has degree $I$ and $P^0$ has degree $I-1$; hence $\epsilon_n$ has degree exactly $I+n+1=m+n+1$,
the term $P^1\mathcal K_{n+1}$ being the only one of top degree. This proves the claim in both cases.

A finite linear combination of polynomials of pairwise distinct degrees has the degree of its highest term, so no nonzero element
of $\mathfrak i$ has degree $<m$. Conversely, every polynomial can be reduced to degree $<m$ by subtracting multiples of the
$\epsilon_n$, starting from the top. Hence
\[
\Q(q)[{\mathfrak u}]=\langle1,{\mathfrak u},\dots,{\mathfrak u}^{m-1}\rangle\oplus\mathfrak i .
\]
For $0\le e<m$ let $\operatorname{pr}_e$ be the $\Q(q)$-linear functional on $\Q(q)[{\mathfrak u}]$ that vanishes on $\mathfrak i$ and satisfies
$\operatorname{pr}_e({\mathfrak u}^j)=\delta_{ej}$ for $j<m$; it is the $e$-th coordinate of the projection onto the first summand. Put
\[
B^{(e)}(X)=\sum_{n\ge0}\operatorname{pr}_e(\mathcal K_n)\,X^{-n}\in\Q(q)[[X^{-1}]] .
\]
For $n<m$ the polynomial $\mathcal K_n$ has degree $n<m$, so $\operatorname{pr}_e(\mathcal K_n)$ is its coefficient of ${\mathfrak u}^e$: it vanishes
for $n<e$ and equals $\lambda_e$ for $n=e$. Hence $B^{(e)}=X^{-e}\big(\lambda_e+O(X^{-1})\big)$.

\emph{Step 3: $B^{(e)}$ satisfies a recurrence.} Iterating \eqref{eq:K-shift} from $i$ to $I$ gives
\[
\frac{\mathcal K({\mathfrak u};(q^iX)^{-1})}{\prod_{l=1}^{i}q^{2l+1}X^2}
=\prod_{l=i+1}^{I}\Pi_l({\mathfrak u})\cdot\frac{\mathcal K({\mathfrak u};(q^IX)^{-1})}{\prod_{l=1}^{I}q^{2l+1}X^2}.
\]
By \cref{rw:def-inner-poly}, $\sum_{i=0}^I\hat\beta_i(X)\prod_{l=i+1}^I\Pi_l({\mathfrak u})=P_p({\mathfrak u};q^IX)$. Multiplying the last display by
$\hat\beta_i(X)$ and summing over $i$ therefore gives
\[
\sum_{i=0}^I\hat\beta_i(X)\,\frac{\mathcal K({\mathfrak u};(q^iX)^{-1})}{\prod_{l=1}^{i}q^{2l+1}X^2}
=\frac{P_p({\mathfrak u};q^IX)\,\mathcal K({\mathfrak u};(q^IX)^{-1})}{\prod_{l=1}^{I}q^{2l+1}X^2}.
\]
Both sides are series in $X^{-1}$ with finitely many positive powers of $X$, and each of their coefficients is a finite
$\Q(q)$-linear combination of the $\mathcal K_n$. With $X'=q^IX$, the coefficient of $X'^{-n}$ in $P_p({\mathfrak u};X')\mathcal K({\mathfrak u};X'^{-1})$ is
$\epsilon_n\in\mathfrak i$, and the denominator on the right is a power of $q$ times $X^{2I}$; so all coefficients of the right-hand
side lie in $\mathfrak i$. Applying $\operatorname{pr}_e$ coefficientwise, and using that $\operatorname{pr}_e$ applied to
$\mathcal K({\mathfrak u};(q^iX)^{-1})=\sum_n\mathcal K_nq^{-in}X^{-n}$ gives $B^{(e)}(q^iX)$, we obtain
\begin{equation}\label{rw:eq-Be}
\sum_{i=0}^I\hat\beta_i(X)\,B^{(e)}(q^iX)\prod_{l=1}^i\big(q^{2l+1}X^2\big)^{-1}=0 .
\end{equation}

\emph{Step 4: change of normalisation.} Put $g^{(e)}=B^{(e)}/(QX^{-1};Q)_\infty$. The denominator is a power series in $X^{-1}$
with constant term $1$, so $g^{(e)}$ has the leading term $\lambda_eX^{-e}$ and lies in the stated space. Since
\[
\frac{(QX^{-1};Q)_\infty}{(Q(q^iX)^{-1};Q)_\infty}=\prod_{l=1}^i\big(1-Q^lX^{-1}\big),
\]
we have $g^{(e)}(q^iX)=B^{(e)}(q^iX)\prod_{l=1}^i(1-Q^lX^{-1})/(QX^{-1};Q)_\infty$. Recall that
$\beta_i=\hat\beta_i\prod_{l=i}^{I-1}\big(-q^{l+2}X(1-q^{l+1}X)\big)$. So $\sum_i\beta_i(X)g^{(e)}(q^iX)$ is
$(QX^{-1};Q)_\infty^{-1}$ times the left-hand side of \eqref{rw:eq-Be} with the $i$-th term multiplied by
\[
\Omega_i=\prod_{l=i}^{I-1}\big(-q^{l+2}X(1-q^{l+1}X)\big)\ \prod_{l=1}^{i}\big(1-Q^lX^{-1}\big)\,q^{2l+1}X^2 .
\]
This factor does not depend on $i$: passing from $i$ to $i+1$ multiplies it by $(1-Q^{i+1}X^{-1})\,q^{2i+3}X^2$ and divides it by
$-q^{i+2}X(1-q^{i+1}X)$, and these are equal, since
\[
\big(1-q^{-i-1}X^{-1}\big)\,q^{2i+3}X^2=q^{2i+3}X^2-q^{i+2}X=-q^{i+2}X\big(1-q^{i+1}X\big).
\]
Hence $\sum_i\beta_i(X)\,g^{(e)}(q^iX)=\Omega_0\,(QX^{-1};Q)_\infty^{-1}\cdot0=0$. The same holds for
$\beta'_i=X^a\beta_i/(1-q^IX)$, since the factor $X^a/(1-q^IX)$ does not depend on $i$.
\end{proof}

The next lemma is the main step. It proves condition (O2) for the block of slope $2$ by constructing approximate solutions of
$P'_p\psi=0$ as sums over the top of the summation range, weighted by the series $g^{(e)}$ of \cref{lem:inner-inf}. Condition (O1)
for this block is proved later, in \cref{prop:T2prime}.

\begin{lemma}[the upper end of the sum]\label{lem:top}
For every $p\in\Z\setminus\{0,1\}$, condition {\rm(O2)} holds for $P'_p$ with
$(s,\xi,\gamma,m)=(2,1,0,\deg\mathsf N_{p-1})$. In particular the edge polynomial $\mathfrak e_2(q,\rho)$ of $P'_p$ vanishes at
$\rho=q^{-e}$ for $0\le e<m$.
\end{lemma}
\begin{proof}
Condition (O2) is a finite set of identities between rational functions of $q$: the $\tilde A_j$ are analytic in $t$ with
coefficients rational in $q$, and (O2) concerns finitely many of their Taylor coefficients. It therefore suffices to prove these
identities for real $q>1$ outside a countable set; we exclude the countably many $q$ at which a coefficient of one of the series
$g^{(e)}$ or of the $a_j$ has a pole. Fix such a $q$, so that $0<Q<1$, and write
\[
x=q^n,\qquad t=q^{-n},\qquad \Theta(n)=q^{n(n-1)} .
\]
Then $\Theta(n+j)/\Theta(n)=q^{2nj+j^2-j}=q^{j(j-1)}x^{2j}$. In particular $\Theta(n+1)=x^2\,\Theta(n)$, so $\Theta$ is the gauge
$\mathfrak g$ of \cref{def:block} for the block $(2,1,0,m)$.

Fix $e<m$ and a large integer $R$. Let $g$ be the truncation of $g^{(e)}$ after the term $X^{-e-R}$; it is a Laurent polynomial in
$X$ with exponents between $-e-R$ and $-e$. Let $\delta_\beta$ be the largest degree in $X$ of the $\beta'_i$, and put
\[
(\beta'g)(X)\coloneqq\sum_{i=0}^I\beta'_i(X)\,g(q^iX) .
\]
By \cref{lem:inner-inf}, $(\beta'g)(X)=-\sum_i\beta'_i(X)\,(g^{(e)}-g)(q^iX)$, and $g^{(e)}-g$ only contains powers $X^{-e-R-1}$ and
lower. On the other hand $\beta'g$ is a Laurent polynomial, since $g$ is. So $\beta'g$ is a Laurent polynomial of degree at most
$\delta_\beta-e-R-1$, and there is a constant $C>0$ with
\begin{equation}\label{rw:eq-betag}
|(\beta'g)(X)|\le C\,X^{-L}\quad\text{for }X\ge1,\qquad L=R+1+e-\delta_\beta .
\end{equation}
We consider the truncated sum over the summation range of the outer sum, weighted by $g$:
\[
\psi(n)=\sum_{k=0}^{n-1}g(q^k)\,t_k(q^n) .
\]
Recall that $t_k(x)=\prod_{l=1}^k(x+x^{-1}-q^l-q^{-l})$, so that $t_k(q^n)=0$ for $k\ge n$.

\emph{Step 1: $\psi$ has an asymptotic expansion.} Write $k=n-1-j$ with $0\le j\le n-1$. Since
$q^n+q^{-n}-q^i-q^{-i}=q^n(1-q^{i-n})(1-q^{-i-n})$,
\[
t_k(q^n)=q^{nk}\prod_{i=1}^k\big(1-q^{i-n}\big)\big(1-q^{-i-n}\big)=\Theta(n)\,t^j\,T_{j,n},\qquad
T_{j,n}=\prod_{l=j+1}^{n-1}\big(1-Q^l\big)\prod_{i=1}^{n-1-j}\big(1-tQ^i\big),
\]
where we used $q^{nk}=q^{n(n-1)}q^{-nj}=\Theta(n)t^j$ and, in the first product, $l=n-i$. All factors of $T_{j,n}$ lie in $]0,1[$, so
$T_{j,n}\in\,]0,1]$.
For fixed $j$, using $Q^n=t$ and $tQ^{n-j}=t^2q^j$,
\[
T_{j,n}=\frac{(Q^{j+1};Q)_\infty}{(t;Q)_\infty}\cdot\frac{(tQ;Q)_\infty}{(t^2q^j;Q)_\infty},
\]
which is the value at $t=q^{-n}$ of a function analytic near $t=0$. Moreover $q^k=Q^{j+1}t^{-1}$, so $g(q^k)=g(Q^{j+1}t^{-1})$ is a
polynomial in $t$ divisible by $t^e$. Since $g$ is a Laurent polynomial in $X^{-1}$, $|g(X)|\le C$ for $X\ge1$; as $T_{j,n}\le1$, the
terms with $j>J$ add up to at most $C\,\Theta(n)\sum_{j>J}t^j=O(\Theta(n)t^{J+1})$. Hence, for every $J$,
\[
\frac{\psi(n)}{\Theta(n)}=\sum_{j=0}^Jt^j\,T_{j,n}\,g\big(Q^{j+1}t^{-1}\big)+O(t^{J+1}),
\]
with each term on the right analytic in $t$. So $\psi(n)/\Theta(n)$ has an asymptotic expansion $\phi\in\mathbb R[[t]]$ as
$n\to\infty$. The term $j$ is $O(t^{j+e})$, and the term $j=0$ is $(Q;Q)_\infty\,\lambda_e\,(Q/t)^{-e}+O(t^{e+1})$. Hence
\[
\phi=t^e\big(q^e\lambda_e(Q;Q)_\infty+O(t)\big),\qquad q^e\lambda_e(Q;Q)_\infty\ne0 .
\]

\emph{Step 2: $P'_p\psi$ is small.} By \cref{cor:P-all}, \eqref{eq:outer-auto} holds for the recurrence with coefficients $\beta'_i$.
At $X=q^k$, $k\ge0$, it is an identity of rational functions of $x$:
\begin{equation}\label{rw:eq-outer-k}
\sum_{j=0}^{D'}a_j(x)\,t_k(q^jx)=\sum_{i=0}^I\beta'_i(q^{k-i})\,\Phi(x,q^{k-i})\,t_{k-i}(x).
\end{equation}
Each term on the right is regular at $x=q^n$. Indeed, the function $\Phi(x,q^{k'})$ has the denominator
$\prod_{j'=0}^{I''-1}(q^{j'}x-q^{k'})$, which at $x=q^n$ vanishes only for $k'=n+j'$, and then to first order. So $\Phi(x,q^{k'})$ is regular at $x=q^n$ if $k'<n$, and has
at most a simple pole if $k'\ge n$; in the latter case the factor $l=n$ of $t_{k'}(x)$ vanishes to first order at $x=q^n$. Let
$\omega_{k'}(n)$ be the value of $\Phi(x,q^{k'})\,t_{k'}(x)$ at $x=q^n$. For $k'\ge n+I''$ the function $\Phi$ has no pole and
$t_{k'}$ vanishes, so $\omega_{k'}(n)=0$.

Let $n$ be large enough that the $a_j$ are regular at $q^n$. We have $\psi(n+j)=\sum_{k\ge0}g(q^k)\,t_k(q^{n+j})$, since
$t_k(q^{n+j})=0$ for $k\ge n+j$. Multiplying \eqref{rw:eq-outer-k} at $x=q^n$ by $g(q^k)$ and summing over $k\ge0$ (a finite
sum, since both sides vanish for $k\ge n+I''+I$), and putting $k'=k-i$ on the right, we get
\begin{equation}\label{rw:eq-Ppsi}
(P'_p\psi)(n)=\sum_{k'=-I}^{n+I''-1}\omega_{k'}(n)\sum_{i=\max(0,-k')}^{I}\beta'_i(q^{k'})\,g(q^{k'+i}) .
\end{equation}
We bound the terms of \eqref{rw:eq-Ppsi} in three ranges of $k'$. For $k'\ge0$ the inner sum is $(\beta'g)(q^{k'})$, and
\eqref{rw:eq-betag} applies because $q^{k'}\ge1$.

\emph{The range $0\le k'\le n-1$.} Write $k'=n-1-j$. By Step 1, $|t_{k'}(q^n)|\le\Theta(n)\,t^j$. For $\Phi$ we use
$1\le q^{k'}\le q^{n-1}=Qx$: each denominator $q^{j'}x-q^{k'}$ is then at least $x-Qx=(1-Q)x$, and the numerator
$X^{-f}\prod_{m'=1}^{I}(q^{m'}xX-1)$ at $X=q^{k'}\in[1,x]$ is bounded by a power of $x$. So there are constants $C,C_1$ with
$|\Phi(q^n,q^{k'})|\le C\,x^{C_1}$. With \eqref{rw:eq-betag}, these terms contribute at most
\[
C\,\Theta(n)\,x^{C_1}\sum_{j\ge0}t^j\big(q^{n-1-j}\big)^{-L}
=C\,q^L\,\Theta(n)\,t^{L-C_1}\sum_{j\ge0}q^{j(L-n)}\le C'\,\Theta(n)\,t^{L-C_1}
\]
as soon as $n\ge L+1$, since then the last sum is at most $(1-Q)^{-1}$.

\emph{The range $n\le k'<n+I''$.} Here the zero of $t_{k'}$ at $x=q^n$ cancels the pole of $\Phi$: writing
$t_{k'}=t_{n-1}\cdot\prod_{l=n}^{k'}(c-q^l-q^{-l})$, the factor $c-q^n-q^{-n}=(x-q^n)(x-q^{-n})/x$ divided by the factor
$q^{k'-n}x-q^{k'}=q^{k'-n}(x-q^n)$ of the denominator of $\Phi$ has a finite value at $x=q^n$, bounded by a constant. The other
factors are $O(x^{C_1})$ (after enlarging $C_1$), because $q^l\le q^{I''}x$ for $l<n+I''$, and $|t_{n-1}(q^n)|\le\Theta(n)$ by Step 1
with $j=0$. Since $q^{k'}\ge x$, \eqref{rw:eq-betag} gives $|(\beta'g)(q^{k'})|\le C\,t^L$. These finitely many terms are therefore
$O(\Theta(n)\,t^{L-C_1})$ as well.

\emph{The range $-I\le k'<0$.} Here $t_{k'}(x)=\prod_{l=0}^{-k'-1}(c-q^l-q^{-l})^{-1}=O(x^{k'})$, $\Phi(q^n,q^{k'})=O(x^{C_1})$, and the
inner sums are fixed numbers. So these terms are $O(x^{C_1})$, which is smaller than $\Theta(n)=q^{n(n-1)}$ times any power of $t$.

Adding the three ranges,
\[
(P'_p\psi)(n)=O\big(\Theta(n)\,t^{L-C_1}\big)\qquad(n\to\infty).
\]

\emph{Step 3: conclusion.} The coefficients $a_j(q,q^n)$ have convergent expansions in $t$: by the paragraph on coefficients in \cref{sec:blocks},
$a_j(q,t^{-1})$ is a power of $t$ times a function analytic near $t=0$. By Step 1 and $\Theta(n+j)/\Theta(n)=q^{j(j-1)}x^{2j}$, the
quotient $\psi(n+j)/\Theta(n)$ has the asymptotic expansion $q^{j(j-1)}t^{-2j}\phi(q^{-j}t)$. Hence $(P'_p\psi)(n)/\Theta(n)$ has
the asymptotic expansion
\[
\sum_ja_j(q,t^{-1})\,q^{j(j-1)}t^{-2j}\phi(q^{-j}t)=t^{-M_2}\,\Lambda\phi,\qquad \Lambda=\sum_j\tilde A_j\,\widehat E^{\,j},
\]
where $\tilde A_j=t^{M_2-2j}a_j\,q^{j(j-1)}$ are the coefficients of \cref{def:block} for $(s,\xi,\gamma)=(2,1,0)$ and $\widehat E$
acts by $t\mapsto q^{-1}t$. Comparing with Step 2, $\Lambda\phi\in t^{L-C_1+M_2}\,\mathbb R[[t]]$. The constant $C_1$ does not depend
on $R$, while $L$ grows with $R$. Choosing $R$ large enough that $L-C_1+M_2\ge m$, and doing this for each $e<m$, we obtain series
\[
\phi^{(e)}=t^e\big(c_e+O(t)\big),\quad c_e\ne0,\qquad \Lambda\phi^{(e)}\in t^m\,\mathbb R[[t]],\qquad 0\le e<m .
\]
These are the hypotheses of \cref{lem:O2-conv} with $\mathbb F=\mathbb R$, at our fixed value of $q$. Its proof gives (O2): for
$n'<m$ the monomial $t^{n'}$ is congruent modulo $t^m$ to a linear combination of $\phi^{(n')},\dots,\phi^{(m-1)}$, so
$\Lambda(t^{n'})=\big(\sum_j\tilde A_jq^{-n'j}\big)t^{n'}$ lies in $t^m\,\mathbb R[[t]]$. This holds for all real $q>1$ outside a
countable set, hence identically in $q$. The constant term of $\sum_j\tilde A_jq^{-ej}$ is $\mathfrak e_2(q,q^{-e})$, which
proves the last assertion.
\end{proof}

To compare the Newton polygon of $P'_p$ with that of its symbol we need to know that the extreme coefficients of $P'_p$ keep their
order of pole at $x=\infty$ when $q\to1$. This is the content of the next lemma.

\begin{lemma}[end coefficients]\label{lem:ends}
The coefficients $a_0$ and $a_{D'}$ of $P'_p$ are, up to a sign and a power of $q$, powers of $x$ times products of factors
$(q^ix-1)^{\pm1}$, $(x-q^{-i})^{-1}$ and $(q^ix^2-1)^{-1}$. For $p\le-1$, the order of the pole of $a_1$ at $x=\infty$ is at most
$N-(I-1)$, where $N=I-I''$ is the integer of \cref{prop:slope0}(1).
\end{lemma}
\begin{proof}
We use the shift ratios $r_j=t_k(q^jx)/t_k(x)$ of the proof of \cref{prop:outer}. Splitting the product as
$t_k(x)=x^{-k}\prod_{l=1}^k(x-q^l)(q^lx-1)q^{-l}$ and telescoping the two products gives
\[
r_j=\frac{x-1}{q^jx-1}\cdot\frac{\prod_{m'=1}^j(q^{m'}xX-1)}{\prod_{m'=0}^{j-1}(q^{m'}x-X)},\qquad X=q^k .
\]
By the proof of \cref{prop:outer}, the $i$-th term of the right-hand side $F$ of \eqref{eq:outer-auto}, divided by $t_k$, is
\begin{equation}\label{rw:eq-Fi}
F_i=q^{i(f+I'')}x^i\,\beta'_i(q^{-i}X)\,X^{i-f}\,\frac{\prod_{m'=1}^{I-i}(q^{m'}xX-1)}{\prod_{j=0}^{i+I''-1}(q^jx-X)},
\end{equation}
and $\sum_ja_jr_j=\sum_iF_i$ as rational functions of $X$.

\emph{The coefficient $a_0$.} At $X=(qx)^{-1}$ the factor $qxX-1$ vanishes, so $r_j=0$ for all $j\ge1$, while $r_0=1$; hence $a_0$
is the value of $\sum_iF_i$ at this point. Every $F_i$ with $i<I$ contains the factor $qxX-1$ and vanishes. By \cref{lem:shape}(1),
$\beta'_I=X^a\hat\beta_I/(1-q^IX)=X^a(q^IX)^{-p}$ is a monomial, so $F_I$ is a power of $q$ times a monomial in $x$ and $X$ divided
by $\prod_{j<D'}(q^jx-X)$, where $D'=I+I''$. At $X=(qx)^{-1}$ we have $q^jx-X=(q^{j+1}x^2-1)/(qx)$. So $a_0$ is a power of $q$,
up to sign, times a power of $x$ times $\prod_{j<D'}(q^{j+1}x^2-1)^{-1}$.

\emph{The coefficient $a_{D'}$.} Consider the pole at $X=q^{D'-1}x$. Among the $r_j$, $j\le D'$, only $r_{D'}$ is singular there,
and among the $F_i$ only $F_I$. Comparing residues gives $a_{D'}=\operatorname{Res}F_I/\operatorname{Res}r_{D'}$. The factors
$q^{m'}x-q^{D'-1}x=x(q^{m'}-q^{D'-1})$, $m'\le D'-2$, are common to both residues. What remains is the inverse $(q^{D'}x-1)/(x-1)$ of the prefactor of $r_{D'}$,
the factors $(q^{m'+D'-1}x^2-1)^{-1}$, $1\le m'\le D'$, coming from the numerator of $r_{D'}$, and a monomial in $x$ from $F_I$.
This has the stated form.

\emph{The coefficient $a_1$ for $p\le-1$.} At $X=(q^2x)^{-1}$ the factor $q^2xX-1$ vanishes, so $r_j=0$ for $j\ge2$, and
$a_1=(F-a_0)/r_1$ at this point, with $F=\sum_iF_i$. Here
\[
r_1\big(x,(q^2x)^{-1}\big)=\frac{x-1}{qx-1}\cdot\frac{q^{-1}-1}{x-(q^2x)^{-1}}
\]
is $(1-q)$ times a function of exact order $x^{-1}$ as $x\to\infty$. Every $F_i$ with $i\le I-2$ contains the factor $q^2xX-1$ and
vanishes. We compare the orders of the remaining terms, using $X=(q^2x)^{-1}$, so that a power $X^b$ has order $x^{-b}$.

The term $F_I$ has order $x^{I}\cdot x^{-(\operatorname{ord}\beta'_I+I-f)}\cdot x^{-D'}$. For $p\le-1$ we have
$\operatorname{ord}\beta'_I=a+I$ by \cref{lem:shape}(1), and $f=\operatorname{ord}\beta'_0=a+1$ by \cref{lem:shape}(3), since
$\operatorname{ord}\beta_0=1$; so $\operatorname{ord}\beta'_I+I-f=2I-1$ and $F_I$ has order $x^{-I''-2I+1}=x^{N-(3I-1)}$. The
same computation at $X=(qx)^{-1}$ shows that $a_0$ has the same order $x^{N-(3I-1)}$.

The term $F_{I-1}$ contains the factor $qxX-1=(1-q)/q$, and its order is at most
\[
x^{I-1}\cdot x^{-(\operatorname{ord}\beta'_{I-1}+I-1-f)}\cdot x^{-(I-1+I'')}=x^{f-\operatorname{ord}\beta'_{I-1}-(I-1)-I''}\le x^{-I''}=x^{N-I},
\]
because $\operatorname{ord}\beta'_{I-1}+(I-1)\ge\operatorname{ord}\beta'_0=f$ by \cref{lem:shape}(2).

So $F-a_0$ has order at most $x^{N-I}$, since $N-(3I-1)\le N-I$. Dividing by $r_1$ raises the order by one, so
$a_1=O(x^{N-I+1})=O(x^{N-(I-1)})$.
\end{proof}

For the block of $o_\infty$, which has multiplicity $1$, we do not prove (O2). The following variant of \cref{lem:reg-inf} shows that
it is not needed when the WKB coefficients are known to be single-valued.

\begin{lemma}[simple blocks]\label{lem:reg-inf-1}
In \cref{lem:reg-inf} let $m=1$, and drop {\rm(O2)}: assume only that $\rho=\xi$ is a simple root of $\mathfrak e_s(1,\rho)$. Let
$\zeta(q)$ be the root of $\mathfrak e_s(q,\rho)$ with $\zeta(1)=\xi$, and write
\[
\log\zeta(e^\hb)=\log\xi+\sum_{k\ge1}\zeta_k\hb^k .
\]
Then the conclusion of \cref{lem:reg-inf}(2) holds with
\[
S_1-\big(\zeta_1-\tfrac s2\big)u\qquad\text{and}\qquad S_k-\zeta_ku\quad(k\ge2)
\]
analytic at $t=0$, in place of $S_1-(\gamma-\frac s2)u$ and $S_k$. If the $S_k$, $k\ge2$, are single-valued near $t=0$, then
$\zeta_k=0$ for $k\ge2$, and the $S_k$, $k\ge2$, are analytic at $t=0$.
\end{lemma}
\begin{proof}
Since the root $\xi$ of $\mathfrak e_s(1,\cdot)$ is simple, the implicit function theorem gives a root $\zeta(e^\hb)$ of
$\mathfrak e_s(e^\hb,\cdot)$ that is analytic in $\hb$ near $0$. Replace the gauge of Step~1 of the proof of \cref{lem:reg-inf} by
\[
\mathfrak g=\exp\Big(\hb^{-1}\big(\tfrac s2u^2+u\log\xi\big)+\sum_{k\ge1}\hb^{k-1}\zeta_ku-\tfrac s2u\Big).
\]
With $x=e^u$, $q=e^\hb$ and $\sum_k\zeta_k\hb^k=\log(\zeta(q)/\xi)$, one finds
\[
\frac{\mathfrak g(u+j\hb)}{\mathfrak g(u)}=x^{sj}\,q^{sj^2/2}\cdot\xi^j\cdot\Big(\frac{\zeta(q)}{\xi}\Big)^j\cdot q^{-sj/2}
=\zeta(q)^j\,q^{sj(j-1)/2}\,x^{sj},
\]
so the gauged coefficients are $\tilde A_j=t^{M_s-sj}a_j\,\zeta(q)^j\,q^{sj(j-1)/2}$. The constant terms are
$\ell_j(q)\zeta(q)^jq^{sj(j-1)/2}$ for $\delta_j+sj=M_s$ and zero otherwise, so
\[
\sum_j\tilde A_j(q,0)=\mathfrak e_s\big(q,\zeta(q)\big)=0 .
\]
This is (O2) for $m=1$ in this gauge. The proof of \cref{lem:reg-inf} now applies without change, with the coefficient ring
$\Q(\xi)[q^{\pm\frac12}]$ replaced by the ring of convergent power series in $\hb$ (a domain; for $m=1$ the divisibility in Step~2 is
just $G_0=\sum_j\tilde A_j\in t\,\mathcal R[[t]]$). It gives $\psi_i=\mathfrak g\,\phi$ with $\phi=\exp(\sum_k\hb^{k-1}\theta_k)$ and
$\theta_k$ analytic at $t=0$. Reading off the coefficients of $\log\mathfrak g$ gives the stated form of $S_1$ and of $S_k$, $k\ge2$.
Finally $u=-\log t$, so $S_k=-\zeta_k\log t+(\text{analytic})$ for $k\ge2$; if $S_k$ is single-valued near $t=0$, then $\zeta_k=0$.
\end{proof}

We can now identify the blocks of $P'_p$ at $x=\infty$ for every $p$.

\begin{proposition}[the blocks of $P'_p$]\label{prop:T2prime}
For every $p\in\Z\setminus\{0,1\}$:
\begin{enumerate}
\item $(2,1,0,\deg\mathsf N_{p-1})$ is an ordinary block of $P'_p$ at $x=\infty$;
\item the edge polynomial $\mathfrak e_{s_\infty}(1,\rho)$ of $P'_p$ has $\xi_\infty$ as a simple root, where $y\sim\xi_\infty
x^{s_\infty}$ at $o_\infty$; here $(s_\infty,\xi_\infty)=(2p+1,-1)$ for $p\ge2$ and $(2p,1)$ for $p\le-1$;
\item $S^{\rm sad}_k$ is regular at every point of $C'_p$ over $c=\infty$, for all $k\ge2$.
\end{enumerate}
\end{proposition}

The proof compares two Newton polygons at $x=\infty$: that of $P'_p$ at generic $q$, which is constrained by \cref{prop:slope0},
\cref{lem:top} and \cref{lem:ends}, and that of its symbol, which is determined by the branches of the curve. For each $j$ let
$\delta_j$ be the order of the pole of $a_j$ at $x=\infty$, $\ell_j(q)$ its leading coefficient, and $\delta_j^{\rm cl}$ the order of
the pole of $a_j(1,x)$. Then $\delta_j^{\rm cl}\le\delta_j$, with equality if and only if $\ell_j(1)\ne0$. Let $M_s=\max_j(\delta_j+sj)$
as in \cref{sec:blocks}.

\begin{proof}
Let first $|p|\ge2$. We collect four facts, and then treat the two blocks.

\emph{Step 1: the top of the polygon.} By \cref{prop:slope0}(1),
$\sum_j([x^N]a_j)\rho^j$ is a unit times $\rho^{I}\prod_{l=1}^{I-1}(1-q^l\rho)$. Hence $\delta_j\le N$ for all $j$, with equality for
$j=I$ and $j=2I-1$ and for no $j$ outside $[I,2I-1]$; and $\ell_I(1)\ell_{2I-1}(1)\ne0$, because the lowest and the highest
coefficient of $\prod_{l=1}^{I-1}(1-q^l\rho)$ are $1$ and a power of $q$ up to sign.

\emph{Step 2: the end coefficients.} By \cref{lem:ends}, the leading coefficients of $a_0$ and $a_{D'}$ at $x=\infty$ are a sign
times a power of $q$, so they do not vanish at $q=1$. Hence $\delta_0=\delta_0^{\rm cl}$ and $\delta_{D'}=\delta_{D'}^{\rm cl}$.

\emph{Step 3: the polygon of the symbol.} The Newton polygon of the symbol $\sum_ja_j(1,x)y^j$ at $x=\infty$ is the upper hull of
the points $(j,\delta_j^{\rm cl})$. By the Newton--Puiseux theorem it has one edge of slope $-s$ and horizontal length $\mu_s$ for each
growth rate $y\sim\mathrm{const}\cdot x^s$ that occurs for exactly $\mu_s$ branches. By \cref{cor:P-all}(3) and \cref{lem:shape},
the branches are $y=-x^{-1}$, with multiplicity $e_1$, and the $d$ sheets of $C_p$. By \cref{lem:tw-infty}, the
$I-1$ sheets at the zeros of $\mathsf M_p$ have $s=0$ and $\xi=1$, the $m$ sheets at the zeros of $\mathsf N_{p-1}$ have
$s=2$ and $\xi=1$, and the remaining sheet, that of $o_\infty$, has $y\sim-x^{2p+1}$ for $p\ge2$ and $y\sim x^{2p}$ for $p\le-1$.
This gives the values of $(s_\infty,\xi_\infty)$ in (2). The edges are therefore, from left to right:
\begin{itemize}
\item for $p\ge2$ (so $e_1=I$, $m=I-1$): slope $1$ on $[0,I]$, slope $0$ on $[I,2I-1]$, slope $-2$ on $[2I-1,3I-2]$, and slope
$-(2p+1)$ on $[3I-2,3I-1]$;
\item for $p\le-1$ (so $e_1=I-1$, $m=I$): slope $2I$ on $[0,1]$, slope $1$ on $[1,I]$, slope $0$ on $[I,2I-1]$, and slope $-2$ on
$[2I-1,3I-1]$.
\end{itemize}
The total length is $3I-1=D'$ in both cases, as it must be. By Step 1 the horizontal edge is $[I,2I-1]$, at height $N$; this fixes
the heights of all vertices.

\emph{Step 4: the support of $\mathfrak e_2$.} Let $\mathcal J$ be the set of indices $j$ with $\delta_j+2j=M_2$, so that
$\mathfrak e_2(q,\rho)=\sum_{j\in\mathcal J}\ell_j(q)q^{j(j-1)}\rho^j$. By \cref{lem:top}, this polynomial has the $m$ distinct
nonzero roots $q^{-e}$, $0\le e<m$ (for generic $q$). A nonzero polynomial supported on $\mathcal J$ is $\rho^{\min\mathcal J}$ times
a polynomial of degree $\max\mathcal J-\min\mathcal J$, so $\max\mathcal J-\min\mathcal J\ge m$.

\emph{The block of slope $2$.} By Step 1, $M_2\ge\delta_{2I-1}+2(2I-1)=N+4I-2$, while $\delta_j+2j\le N+2j<N+2(2I-1)$ for
$j<2I-1$. So $\min\mathcal J\ge2I-1$, and trivially $\max\mathcal J\le D'=3I-1$.

For $p\le-1$ we have $m=I$, so Step 4 forces $\min\mathcal J\le 2I-1$, hence $\min\mathcal J=2I-1$.

For $p\ge2$ we have $m=I-1$, so $\min\mathcal J\in\{2I-1,2I\}$. Suppose $\min\mathcal J=2I$. Then $2I-1\notin\mathcal J$, so
$M_2>N+4I-2$ and $\delta_{2I}=M_2-4I\ge N-1$; and $\max\mathcal J\ge3I-1$ by Step 4, so $3I-1\in\mathcal J$ and
\[
\delta_{3I-1}=M_2-2(3I-1)\ge N+4I-1-6I+2=N-2I+1 .
\]
But by Steps 2 and 3, $\delta_{3I-1}=\delta_{3I-1}^{\rm cl}=N-2(I-1)-(2p+1)=N-4I+1$, which is smaller. This contradiction shows
$\min\mathcal J=2I-1$. The same computation shows that $3I-1\notin\mathcal J$ for $p\ge2$: otherwise
$\delta_{3I-1}=M_2-2(3I-1)\ge N-2I>N-4I+1$.

So in both cases $2I-1\in\mathcal J$ and $M_2=N+4I-2$. Since $\ell_{2I-1}(1)\ne0$, the polynomial $\mathfrak e_2(1,\rho)$ is not
identically zero, and $M_2$ is also the maximum of $\delta_j^{\rm cl}+2j$. Hence $\mathfrak e_2(1,\rho)$ is the edge polynomial of
slope $-2$ of the symbol, and its nonzero roots are the leading coefficients of the branches with $s=2$, with multiplicity. By Step 3
these are the $m$ sheets at the zeros of $\mathsf N_{p-1}$, all with $\xi=1$. So $\rho=1$ is a root of multiplicity exactly $m$, which
is (O1). Condition (O2) is \cref{lem:top}. This proves (1).

\emph{The block of $o_\infty$ for $p\ge2$.} By the previous paragraph $\min\mathcal J=2I-1$, $\max\mathcal J\ge3I-2$ and
$3I-1\notin\mathcal J$, so $\max\mathcal J=3I-2$ and
\[
\delta_{3I-2}=M_2-2(3I-2)=N-2(I-1).
\]
This is the height of the vertex $(3I-2,N-2(I-1))$ of the polygon of Step 3, so $\delta^{\rm cl}_{3I-2}=\delta_{3I-2}$ and
$\ell_{3I-2}(1)\ne0$; and $\ell_{3I-1}(1)\ne0$ by Step 2. For $j\le3I-2$ we have $\delta_j\le N$ and $\delta_j\le M_2-2j$, that is
\[
\delta_j\le N-2\max(0,\,j-2I+1).
\]
With $s_\infty=2I+1$, the quantity $\delta_j+s_\infty j$ takes the same value at $j=3I-2$ and $j=3I-1$, namely
$N-2I+2+(2I+1)(3I-2)$; by the bound just displayed it is strictly smaller for $j<3I-2$ (it is at most $N+4I-2+(2I-1)j$ for $j\ge2I-1$,
which increases with $j$, and at most $N+(2I+1)j$ for $j<2I-1$). Hence $\mathfrak e_{s_\infty}(q,\rho)$ has exactly two terms, in
$\rho^{3I-2}$ and $\rho^{3I-1}$, whose coefficients do not vanish at $q=1$, and therefore exactly one nonzero root, which is simple.
At $q=1$ it is the leading coefficient $\xi_\infty$ of the only branch with $s=s_\infty$.

\emph{The block of $o_\infty$ for $p\le-1$.} By Steps 2 and 3, $\delta_0=\delta^{\rm cl}_0=N-(I-1)-2I=N-(3I-1)$, and the vertex
$(1,N-(I-1))$ of the polygon of Step 3 gives $\delta_1\ge\delta_1^{\rm cl}=N-(I-1)$. By \cref{lem:ends} this is an equality, and so
$\ell_1(1)\ne0$. Since $\delta_j\le N$ and $s_\infty=-2I$, the quantity $\delta_j+s_\infty j$ equals $N-3I+1$ at $j=0$ and at $j=1$,
and is at most $N-4I$ for $j\ge2$. We conclude as for $p\ge2$. This proves (2).

\emph{The case $p=-1$.} Here $D'=d=2$, and we use the operator $\Ahat_{4_1}=\kappa P'_{-1}$ of \eqref{eq:Ahat41}.
Multiplication by $\kappa$ shifts all $\delta_j$ by the same integer and multiplies all $\ell_j$ by the leading coefficient of $\kappa$ in $x$,
which is nonzero at $q=1$. The gauged operators differ by a unit in $t$, so $P'_{-1}$ and
$\Ahat_{4_1}$ have the same blocks. The coefficients of $\Ahat_{4_1}$ have degrees $5$, $7$, $5$ in $x$, with leading coefficients
$q^5$, $-q^7$, $q^5$. So the Newton polygon at $x=\infty$ has the two edges $[0,1]$ and $[1,2]$, of slopes $2$ and $-2$, and
\[
	\mathfrak e_2(q,\rho)=-q^7\rho+q^7\rho^2=q^7\rho\,(\rho-1),\qquad \mathfrak e_{-2}(q,\rho)=q^5-q^7\rho .
\]
The nonzero root of $\mathfrak e_2$ is $\rho=1$, exactly in $q$, and it is simple. For a block of multiplicity $m=1$ this is (O1) and
(O2), with $\gamma=0$; this proves (1). The root of $\mathfrak e_{-2}(1,\rho)=1-\rho$ is $\xi_\infty=1$, and it is simple; this proves (2).

\emph{Regularity.} The points of $C'_p$ over $c=\infty$ are the zeros of $\mathsf M_p$, the zeros of $\mathsf N_{p-1}$ and
$o_\infty$. The first belong to the ordinary block of \cref{prop:slope0}(3), the second to the ordinary block of (1), and within
each block the numbers $b_i=\pm(\varsigma_0-2)$ of \cref{lem:tw-infty} are pairwise distinct. So \cref{lem:block-reg},
applied to $P'_p$ (which annihilates the saddle expansion by \cref{cor:P-all}(2)), gives the regularity of
$S^{\rm sad}_k$, $k\ge2$, at these points. At $o_\infty$ we use \cref{lem:reg-inf-1}, whose hypothesis is (2). The saddle expansion
is a formal WKB solution of $P'_p\psi=0$ on the sheet of $o_\infty$, so by the uniqueness in \cref{lem:reg-inf} it equals
$C(\hb)\psi_i$. Its coefficients $S^{\rm sad}_k$, $k\ge2$, are rational functions on $C'_p$, hence single-valued near $o_\infty$; so
$\zeta_k=0$ and they are analytic there. This proves (3).
\end{proof}

\subsection{Regularity at the branch values}\label{sec:branch}
The Liouville argument of \cref{sec:tw-proof} needs, at each branch value $b$ of $c$, two monic shift operators with regular
coefficients: the operator that annihilates the TR wave functions on the sheets that meet over $b$, and the operator that annihilates the
saddle expansions on the same sheets. In this subsection we prove the two regularity statements (\cref{prop:tw-branch}).

For the TR side we prove a statement about genus-zero quantum curves (\cref{thm:qc0}). Let $x_0$ be a finite value of $x$ such that
distinct points over $x_0$ have distinct values of $y$ and no point of the base divisor lies over $x_0$. Then the monic differential
operator of order $d$ that annihilates the $d$ wave functions over a point near $x_0$ has coefficients without singularity at $x_0$.
The proof uses two properties of genus-zero topological recursion: KP integrability \cite{ABDKS-rational} and the loop equations
\cite{ABDKS-np}. They were used for the same purpose in \cite[\S5.3]{HockShadrin}, for the two sheets that meet at a
simple ramification point of the quotient curve of $4_1$. Here we organise the argument so that it covers all $d$ sheets at once, several
ramification points over one value, and base divisors with complex weights. It has three steps. First, KP integrability and the
Desnanot--Jacobi identity give a $2|2$ identity (\cref{lem:22}). It writes the product of the wave function and a dual wave function at
two points of the same sheet as a difference of two kernels (\cref{cor:spade}). Second, the loop equations show that the sum of such
a product over the $d$ sheets is regular at $x_0$ (\cref{lem:sheet}). Third, a $d\times d$ matrix built from these sums is invertible,
because its determinant at $\hb^0$ is a discriminant of $y$ on the fibre, and this gives the regularity of the operator. Afterwards we
pass from differential to shift operators (\cref{lem:shift-d}).

For the saddle side we use the operator $P'_p$. Its symbol is the equation of $C_p$ times a power of $xy+1$, and a Hensel-type
factorisation (\cref{lem:hensel}) splits off the right factor that belongs to the sheets meeting over $b$; the only input is that
$Z\ne0$ at the ramification points. The same factorisation isolates these sheets on the TR side. At the end we treat the points where
$Z=0$, at which the Hessian of the phase degenerates (\cref{lem:Z0}).

\subsubsection{KP integrability and a \texorpdfstring{$2|2$}{2|2} identity}\label{sec:KP}
Throughout \cref{sec:KP,sec:tw-LE,sec:qc0} we fix a spectral curve of genus zero $(\Sigma,x,y,\omega_{0,2})$ as in \cref{def:sc}, and we
assume that its ramification points $a_1,\dots,a_N$ are exactly the zeros of $dx$, which is the setting of
\cite{ABDKS-rational,ABDKS-np}. This holds when the poles of $x$ are simple, and so for the function $c$ on $C'_p$ by
\cref{prop:tw-curve}. If $x$ has poles of higher order and the recursion is run over the zeros of $dx$ only, as in
\cite{ABDKS-rational}, everything below applies verbatim. The kernel
$\omega_{0,2}=d\zeta_1d\zeta_2/(\zeta_1-\zeta_2)^2$ is invariant under Möbius transformations of $\zeta$, so the correlators do not depend
on the choice of the affine coordinate $\zeta$; we shall choose it so that finitely many given points have finite $\zeta$. We write
$\zeta_p=\zeta(p)$.

In this section a \emph{divisor} is a finite formal combination $F=\sum_kf_k[q_k]$ of points of $\Sigma\setminus\{a_1,\dots,a_N\}$ with
complex coefficients, and its degree is $\sum_kf_k$. Let $F$ have degree zero, and let $\omega$ be a meromorphic multidifferential on
$\Sigma^n$ with poles only at the $a_i$ and without residues. Then $\omega=d_1\cdots d_n\Lambda$ for a rational function $\Lambda$ on
$\Sigma^n$, and we put
\[
	\int_F\!\!\cdots\!\int_F\omega\coloneqq\sum_{k_1,\dots,k_n}f_{k_1}\cdots f_{k_n}\,\Lambda(q_{k_1},\dots,q_{k_n}).
\]
This does not depend on the choice of $\Lambda$: two choices differ by a sum of functions each of which does not depend on one of the
variables, and such a function contributes a multiple of $\sum_kf_k=0$. In particular $\int_F=\sum_kf_k\int_o^{q_k}$ for any $o$.

\begin{definition}[partition function of a divisor]\label{def:Zdiv}
For a divisor $F$ of degree zero we put
\[
	\mathcal Z(F)\coloneqq\exp\Big(\sum_{2g-2+n\ge1}\frac{\hb^{2g-2+n}}{n!}\int_F\!\!\cdots\!\int_F\omega_{g,n}\Big)\in1+\hb\,\C[[\hb]].
\]
\end{definition}

The coefficient of each power of $\hb$ in $\log\mathcal Z(F)$ is a finite sum. It is a polynomial in the coefficients $f_k$, and a
holomorphic function of the points $q_k$ as long as they stay away from the $a_i$. It is continuous when two points of $F$ collide: if
$q_k$ and $q_l$ tend to the same point, $\mathcal Z(F)$ tends to $\mathcal Z$ of the divisor in which they are merged, with coefficient
$f_k+f_l$. For a base divisor $D$ and a point $p\notin\operatorname{supp}D$ the divisor $[p]-D$ has degree zero, and by \cref{def:psiD}
\begin{equation}\label{eq:Z-j}
	\mathcal Z([p]-D)=\exp\Big(\sum_{\chi\ge1}\hb^\chi j^D_\chi(p)\Big).
\end{equation}

The first input is KP integrability. We state it in a normalised form, in which only $\mathcal Z$ and the Cauchy determinant appear.

\begin{theorem}[KP integrability \cite{ABDKS-rational}]\label{thm:KP}
Let $n\ge1$, and let $z_1^\pm,\dots,z_n^\pm$ be $2n$ pairwise distinct points of $\Sigma\setminus\{a_1,\dots,a_N\}$ with finite $\zeta$.
Write $\zeta^\pm_k=\zeta(z^\pm_k)$. Then
\begin{equation}\label{eq:KP}
	C_n(\zeta^+,\zeta^-)\;\mathcal Z\Big(\sum_{k=1}^n\big([z_k^+]-[z_k^-]\big)\Big)
	=\det_{1\le i,j\le n}\Big[\frac{\mathcal Z([z_i^+]-[z_j^-])}{\zeta^+_i-\zeta^-_j}\Big],
\end{equation}
where $C_n$ is the Cauchy determinant
\[
	C_n(\zeta^+,\zeta^-)=\det_{1\le i,j\le n}\Big[\frac1{\zeta^+_i-\zeta^-_j}\Big]
	=\frac{\prod_{k<l}(\zeta^+_k-\zeta^+_l)(\zeta^-_l-\zeta^-_k)}{\prod_{k,l}(\zeta^+_k-\zeta^-_l)}.
\]
\end{theorem}

\begin{proof}
By \cite[Thm.~1.1]{ABDKS-rational}, the correlators of a spectral curve of genus zero with the standard Bergman kernel, with $dx$
meromorphic with simple zeros, and with $y$ given by germs at the zeros of $dx$ such that $dy\ne0$ there, are KP integrable in the sense
of \cite[Def.~1.1]{ABDKS-np}. Our spectral curve is of this kind. By \cite[Prop.~1.3]{ABDKS-np}, KP integrability is equivalent to the
determinantal identities
\begin{equation}\label{eq:KP-ABDKS}
	\Omega^\bullet_n(z^+_{[n]},z^-_{[n]})=\det_{1\le i,j\le n}\Omega_1(z^+_i,z^-_j)
\end{equation}
for the system $\omega_m=\sum_g\hb^{2g-2+m}\omega_{g,m}$, the sum over $g$ with $(g,m)\ne(0,1)$. We evaluate both sides of
\eqref{eq:KP-ABDKS} with the choices $B=\omega_{0,2}$ and $\chi=\zeta$ in \cite[(2), (6), (7)]{ABDKS-np}. Then
$E(z,z')=(\zeta_z-\zeta_{z'})/\sqrt{d\zeta_z\,d\zeta_{z'}}$. The exponent in \cite[(2)]{ABDKS-np} is
\[
	\sum_{m\ge1}\frac1{m!}\Big(\int_{z^-}^{z^+}\Big)^m\big(\omega_m-\delta_{m,2}\,\omega_{0,2}\big)
	=\sum_{2g-2+m\ge1}\frac{\hb^{2g-2+m}}{m!}\Big(\int_{z^-}^{z^+}\Big)^m\omega_{g,m}=\log\mathcal Z([z^+]-[z^-]),
\]
because $\omega_2-\omega_{0,2}=\sum_{g\ge1}\hb^{2g}\omega_{g,2}$ and the term $\omega_{0,1}$ is excluded from $\omega_1$. Hence
\[
	\Omega_1(z^+,z^-)=\frac{\sqrt{d\zeta_{z^+}\,d\zeta_{z^-}}}{\zeta_{z^+}-\zeta_{z^-}}\;\mathcal Z([z^+]-[z^-]).
\]
In \cite[(7)]{ABDKS-np} the prefactor is
\[
	\prod_{k<l}\frac{E(z^+_k,z^+_l)\,E(z^-_k,z^-_l)}{E(z^+_k,z^-_l)\,E(z^-_k,z^+_l)}\ \prod_k\frac1{E(z^+_k,z^-_k)}
	=C_n(\zeta^+,\zeta^-)\prod_k\sqrt{d\zeta_{z^+_k}\,d\zeta_{z^-_k}}.
\]
Indeed, in the cross-ratios the half-differentials cancel, and what remains is the product formula for $C_n$, after the factor
$\prod_{k,l}(\zeta^+_k-\zeta^-_l)$ is split into its diagonal part and the pairs $k<l$. By the multinomial formula, the exponent in
\cite[(7)]{ABDKS-np} is
\[
	\sum_{m\ge1}\frac1{m!}\Big(\sum_k\int_{z^-_k}^{z^+_k}\Big)^m\big(\omega_m-\delta_{m,2}\,\omega_{0,2}\big)
	=\log\mathcal Z\Big(\sum_k\big([z^+_k]-[z^-_k]\big)\Big).
\]
Dividing \eqref{eq:KP-ABDKS} by $\prod_k\sqrt{d\zeta_{z^+_k}d\zeta_{z^-_k}}$ gives \eqref{eq:KP}.
\end{proof}

At order $\hb^0$ both sides of \eqref{eq:KP} reduce to the Cauchy determinant, so the content of the theorem is in the higher orders.

Next we define the kernels that appear in the $2|2$ identity. A divisor may have complex coefficients, so the definition involves
branches of logarithms; for integer coefficients the kernel is single-valued.

\begin{definition}[kernel in a background]\label{def:kF}
Let $E=\sum_ic_i[\gamma_i]$ be a divisor of degree zero with all $\zeta_{\gamma_i}$ finite. Let $U\subset\Sigma$ be a simply connected open
set that contains no point with $\zeta=\infty$ and no $\gamma_i$ with $c_i\notin\Z$, and for each $i$ with $c_i\notin\Z$ fix a branch
$L_i$ of $\log(\zeta-\zeta_{\gamma_i})$ on $U$. For distinct points $p,p'\in U\setminus(\operatorname{supp}E\cup\{a_1,\dots,a_N\})$ we put
\[
	k_E(p,p')\coloneqq\frac1{\zeta_p-\zeta_{p'}}\ \prod_i\Big(\frac{\zeta_p-\zeta_{\gamma_i}}{\zeta_{p'}-\zeta_{\gamma_i}}\Big)^{c_i}\
	\frac{\mathcal Z([p]-[p']+E)}{\mathcal Z(E)},
\]
where for $c_i\notin\Z$ the $i$-th factor of the product means $\exp\big(c_i(L_i(p)-L_i(p'))\big)$.
\end{definition}

The product is $\exp\big(\int_{p'}^p\int_E\omega_{0,2}\big)$, since
$\int_{p'}^p\int_{o}^{\gamma}\omega_{0,2}=\log\frac{\zeta_p-\zeta_\gamma}{\zeta_{p'}-\zeta_\gamma}-\log\frac{\zeta_p-\zeta_o}{\zeta_{p'}-\zeta_o}$
and the terms with $o$ cancel because $\sum_ic_i=0$. So $k_E$ is the two-point function of the background $E$, with the $(0,2)$ terms
included. The following identity is the only consequence of KP integrability that we need.

\begin{lemma}[a $2|2$ identity]\label{lem:22}
Let $E$, $U$ and the branches $L_i$ be as in \cref{def:kF}, and let $p_1,p_2,\xi,\eta$ be pairwise distinct points of $U$, not in
$\operatorname{supp}E$ and not ramification points. Then
\begin{equation}\label{eq:22}
	k_E(p_1,\xi)\,k_E(\eta,p_2)=k_E(\eta,\xi)\,\big[k_E(p_1,p_2)-k_{E+[\eta]-[\xi]}(p_1,p_2)\big],
\end{equation}
where $k_{E+[\eta]-[\xi]}$ is formed with the same branches $L_i$.
\end{lemma}

\begin{proof}
\emph{Step 1: unit coefficients.} Suppose first that $E=\sum_{k=1}^m([\gamma_k^+]-[\gamma_k^-])$ with $2m$ distinct points, all different
from $p_1,p_2,\xi,\eta$. Consider the $(m+2)\times(m+2)$ matrix $M$ whose rows are indexed by $\gamma^+_1,\dots,\gamma^+_m,p_1,\eta$, whose
columns are indexed by $\gamma^-_1,\dots,\gamma^-_m,p_2,\xi$, and whose entry in row $r$ and column $s$ is
$\mathcal Z([r]-[s])/(\zeta_r-\zeta_s)$. Let $\det_\emptyset$ be the determinant of the $m\times m$ block indexed by the $\gamma^\pm_k$, and
for $r\in\{p_1,\eta\}$ and $s\in\{p_2,\xi\}$ let $\det_{rs}$ be the determinant of the $(m+1)\times(m+1)$ matrix obtained by adding row $r$
and column $s$ to that block. By \eqref{eq:KP},
\[
	\det\nolimits_\emptyset=C_m\,\mathcal Z(E),\qquad \det\nolimits_{rs}=C_{m+1}\,\mathcal Z(E+[r]-[s]),
\]
with the Cauchy determinants of the corresponding sets of points. From the product formula, the ratio of the two Cauchy determinants is
\[
	\frac{C_{m+1}}{C_m}=\frac1{\zeta_r-\zeta_s}\prod_{k=1}^m\frac{(\zeta_r-\zeta_{\gamma^+_k})(\zeta_s-\zeta_{\gamma^-_k})}
	{(\zeta_s-\zeta_{\gamma^+_k})(\zeta_r-\zeta_{\gamma^-_k})},
\]
which is the prefactor of $k_E(r,s)$. Hence $k_E(r,s)=\det_{rs}/\det_\emptyset$; note that $\det_\emptyset$ is invertible, since
$C_m\ne0$ and $\mathcal Z(E)\in1+\hb\C[[\hb]]$. In the same way $\det M=\det_{\eta\xi}\cdot k_{E+[\eta]-[\xi]}(p_1,p_2)$, by
\eqref{eq:KP} for $m+2$ and $m+1$ pairs of points. The Desnanot--Jacobi identity for the last two rows and columns of $M$ reads
\[
	\det M\cdot\det\nolimits_\emptyset=\det\nolimits_{p_1p_2}\det\nolimits_{\eta\xi}-\det\nolimits_{p_1\xi}\det\nolimits_{\eta p_2}.
\]
Dividing by $\det_\emptyset^2$ gives
$k_{E+[\eta]-[\xi]}(p_1,p_2)\,k_E(\eta,\xi)=k_E(p_1,p_2)\,k_E(\eta,\xi)-k_E(p_1,\xi)\,k_E(\eta,p_2)$, which is \eqref{eq:22}.

\emph{Step 2: integer coefficients.} Let $E=\sum_ic_i[\gamma_i]$ with $c_i\in\Z$ and distinct $\gamma_i$. Replace each $\gamma_i$ by $|c_i|$
distinct points close to it, each with coefficient $\operatorname{sign}c_i$. The new divisor is of the form of Step~1, so \eqref{eq:22}
holds for it. At each order in $\hb$ both sides of \eqref{eq:22} are continuous functions of these points, by the continuity of
$\mathcal Z$ and because the prefactors are products of the rational factors $(\zeta_p-\zeta_\gamma)^{\pm1}$. Letting the points tend to
the $\gamma_i$ gives \eqref{eq:22} for $E$.

\emph{Step 3: complex coefficients.} Write $E=E'+\sum_{i=1}^rc_i[\gamma_i]$, where $E'$ has integer coefficients and
$c_i\notin\Z$. Fix $E'$ and the points $\gamma_1,\dots,\gamma_r$, and let $c=(c_i)$ vary in the affine hyperplane
$H=\{c\in\C^r:\sum_ic_i=-\deg E'\}$, with the branches $L_i$ fixed. For $c\in H\cap\Z^r$ the factors $\exp(c_i(L_i(p)-L_i(p')))$ are
the rational ones, so Step~2 applies. Put
\[
	\Pi(c)=\exp\Big(\sum_{i=1}^rc_i\big(L_i(p_1)-L_i(\xi)+L_i(\eta)-L_i(p_2)\big)\Big).
\]
By \cref{def:kF}, each of the three products of kernels in \eqref{eq:22} is $\Pi(c)$ times a rational function of
$\zeta_{p_1},\zeta_{p_2},\zeta_\xi,\zeta_\eta$ that does not depend on $c$, times a product of ratios $\mathcal Z(E+G)/\mathcal Z(E)$
with fixed integral divisors $G$ of degree zero. For instance, the last product is
\begin{multline*}
	k_E(\eta,\xi)\,k_{E+[\eta]-[\xi]}(p_1,p_2)\\
	=\Pi(c)\,R\ \frac{(\zeta_{p_1}-\zeta_\eta)(\zeta_{p_2}-\zeta_\xi)}
	{(\zeta_\eta-\zeta_\xi)(\zeta_{p_1}-\zeta_{p_2})(\zeta_{p_2}-\zeta_\eta)(\zeta_{p_1}-\zeta_\xi)}\
	\frac{\mathcal Z([p_1]-[p_2]+[\eta]-[\xi]+E)}{\mathcal Z(E)},
\end{multline*}
where $R$ is the product of the rational factors of $E'$ for the pairs $(\eta,\xi)$ and $(p_1,p_2)$. The coefficients of
$\log\mathcal Z(E+G)-\log\mathcal Z(E)$ are polynomials in $c$, and this difference has no term of order $\hb^0$, so the coefficient of
each power of $\hb$ in $\mathcal Z(E+G)/\mathcal Z(E)$ is a polynomial in $c$. Hence \eqref{eq:22} divided by $\Pi(c)$ is, order by order
in $\hb$, an identity between polynomial functions on $H$. It holds on $H\cap\Z^r$ by Step~2. In the integer affine coordinates
$c_1,\dots,c_{r-1}$ on $H$, the set $H\cap\Z^r$ is $\Z^{r-1}$, and a polynomial on $\C^{r-1}$ that vanishes on $\Z^{r-1}$ is zero. So
\eqref{eq:22} holds on all of $H$, in particular for $E$.
\end{proof}

We apply \cref{lem:22} with $E=[\xi']-D$, where $D$ is a base divisor, and let $\xi'$ tend to $\xi$. The kernel $k_E(\cdot,\xi)$ has a
pole at $\xi'=\xi$, and its residue is the wave function. This gives the factorisation we need.

\begin{corollary}[product of a wave function and a dual wave function]\label{cor:spade}
Let $D=\sum_iw_i[o_i]$ be a base divisor with all $\zeta_{o_i}$ finite. Let $U\subset\Sigma$ be a simply connected open set that contains no
point of $\operatorname{supp}D$ and no point with $\zeta=\infty$, and fix branches $L_i$ of $\log(\zeta-\zeta_{o_i})$ on $U$. Fix two
distinct points $\xi,\eta\in U$ that are not ramification points. For $p\in U$, not a ramification point, put
\[
	\hat\psi(p)\coloneqq e^{-\sum_iw_iL_i(p)}\,\mathcal Z([p]-D),\qquad
	\Phi(p)\coloneqq\frac{k_{[\xi]-D}(\eta,p)}{\hat\psi(\eta)}\quad(p\ne\xi,\eta),
\]
where the kernels $k_{[\xi]-D}$ and $k_{[\eta]-D}$ are formed with the branches $-w_iL_i$. Then, for distinct $p_1,p_2\in U$ different
from $\xi,\eta$ and from the ramification points,
\begin{equation}\label{eq:spade}
	\hat\psi(p_1)\,\Phi(p_2)=k_{[\xi]-D}(p_1,p_2)-k_{[\eta]-D}(p_1,p_2).
\end{equation}
\end{corollary}

\begin{proof}
Let $\xi'\in U$ be a point different from $p_1,p_2,\xi,\eta$ and from the ramification points. The divisor $E=[\xi']-D$ has degree zero,
and its coefficient at $\xi'$ is an integer, so \cref{lem:22} applies with $U$ and the branches $-w_iL_i$. We multiply \eqref{eq:22} by
$\zeta_\xi-\zeta_{\xi'}$ and let $\xi'$ tend to $\xi$. For a point $p$ different from $\xi$, \cref{def:kF} gives
\[
	(\zeta_\xi-\zeta_{\xi'})\,k_E(p,\xi)=\frac{\zeta_p-\zeta_{\xi'}}{\zeta_p-\zeta_\xi}\ e^{-\sum_iw_i(L_i(p)-L_i(\xi))}\
	\frac{\mathcal Z([p]-[\xi]+[\xi']-D)}{\mathcal Z([\xi']-D)}\ \longrightarrow\ \frac{\hat\psi(p)}{\hat\psi(\xi)},
\]
because the first factor tends to $1$ and, by the continuity of $\mathcal Z$, the divisor $[p]-[\xi]+[\xi']-D$ may be replaced by
$[p]-D$ in the limit. We apply this to the factor $k_E(p_1,\xi)$ on the left of \eqref{eq:22} and to the factor $k_E(\eta,\xi)$ on the
right. The other kernels have limits without any rescaling: $k_E(\eta,p_2)\to k_{[\xi]-D}(\eta,p_2)$ and
$k_E(p_1,p_2)\to k_{[\xi]-D}(p_1,p_2)$, because the factor $\frac{\zeta_{p}-\zeta_{\xi'}}{\zeta_{p'}-\zeta_{\xi'}}$ tends to
$\frac{\zeta_{p}-\zeta_{\xi}}{\zeta_{p'}-\zeta_{\xi}}$; and $k_{E+[\eta]-[\xi]}(p_1,p_2)\to k_{[\eta]-D}(p_1,p_2)$, because the divisor
$[\xi']-[\xi]+[\eta]-D$ tends to $[\eta]-D$ and the rational factor $\frac{(\zeta_{p_1}-\zeta_{\xi'})(\zeta_{p_2}-\zeta_\xi)}
{(\zeta_{p_2}-\zeta_{\xi'})(\zeta_{p_1}-\zeta_\xi)}$ tends to $1$. So the limit of \eqref{eq:22} is
\[
	\frac{\hat\psi(p_1)}{\hat\psi(\xi)}\,k_{[\xi]-D}(\eta,p_2)=\frac{\hat\psi(\eta)}{\hat\psi(\xi)}\,
	\big[k_{[\xi]-D}(p_1,p_2)-k_{[\eta]-D}(p_1,p_2)\big].
\]
Multiplying by $\hat\psi(\xi)/\hat\psi(\eta)$, which is invertible because $\hat\psi\in e^{-\sum_iw_iL_i}(1+\hb\C[[\hb]])$, gives
\eqref{eq:spade}.
\end{proof}

The function $\hat\psi$ is the wave function $\psi_D$ with its $\hb^{-1}$ term removed and its $\hb^0$ term simplified. We record the
relation; it is the only place where the position of the base divisor relative to $x_0$ enters.

\begin{lemma}[$\psi_D$ and $\hat\psi$]\label{lem:psihat}
In the situation of \cref{cor:spade}, let $N\subset U$ be an open set on which $y$ extends to a holomorphic function, and let $s_0$ be a
primitive of $\omega_{0,1}=y\,dx$ on $N$. Then, for $p\in N$ not a ramification point,
\[
	\psi_D(p)=\mathrm{const}\cdot e^{h(x(p))}\,e^{s_0(p)/\hb}\Big(\frac{d\zeta}{dx}(p)\Big)^{1/2}\hat\psi(p),\qquad
	h(x)=\sum_{i:\ x(o_i)\ne\infty}w_i\log\big(x-x(o_i)\big),
\]
where the constant does not depend on $p$ and the branches of the logarithms and of the square root are chosen locally. In particular,
$h$ is holomorphic near every finite value $x_0$ such that no point of $\operatorname{supp}D$ lies over $x_0$.
\end{lemma}

\begin{proof}
By \eqref{eq:Z-j}, $\psi_D=e^{s_0/\hb+s_1}\mathcal Z([p]-D)$, where $s_0$ may be changed by a constant. For $s_1$ we argue as in the proof of
\cref{lem:02D}, with $\mathsf E(p,p')=\log\frac{\zeta_p-\zeta_{p'}}{x(p)-x(p')}$ and $\mathsf E(p,p)=\log\frac{d\zeta}{dx}(p)$:
\[
	s_1=\tfrac12\,\mathsf E(p,p)-\sum_iw_i\,\mathsf E(p,o_i)+\mathrm{const}.
\]
If distinct base points have the same finite $x$-value, the corresponding $\mathsf E(o_i,o_j)$ is understood by separating the
endpoints and discarding the divergent constant, which is independent of $p$.
If $x(o_i)$ is finite, $\mathsf E(p,o_i)=L_i(p)-\log(x(p)-x(o_i))$ up to a constant. If $o_i$ is a pole of $x$, then after the
subtraction of the divergent constant prescribed in \cref{def:psiD}, $\mathsf E(p,o_i)=L_i(p)+\mathrm{const}$, because
$\log(x(p)-x(o))=\log(-x(o))+\log(1-x(p)/x(o))$ and the second term tends to $0$ as $o$ tends to $o_i$. Hence
$e^{s_1}=\mathrm{const}\cdot(d\zeta/dx)^{1/2}e^{-\sum_iw_iL_i}e^{h(x)}$, and the lemma follows.
\end{proof}

\subsubsection{Extended differentials and the loop equations}\label{sec:tw-LE}
The second input is the system of loop equations. They are formulated in terms of the extended differentials of
\cite{ABDKS-np}, which are expansions of kernels near the diagonal. We first express the kernels of \cref{cor:spade} through them.

Let $N$ and $s_0$ be as in \cref{lem:psihat}. For $p_1,p_2\in N$ different from $\xi,\eta$ and from the ramification points, and for a
divisor $F$ of degree zero whose support does not meet $N$, we put
\[
	K_F(p_1,p_2)\coloneqq e^{(s_0(p_1)-s_0(p_2))/\hb}\Big(\frac{d\zeta}{dx}(p_1)\Big)^{1/2}\Big(\frac{d\zeta}{dx}(p_2)\Big)^{1/2}k_F(p_1,p_2),
\]
and
\[
	\varphi(p)\coloneqq e^{s_0(p)/\hb}\Big(\frac{d\zeta}{dx}(p)\Big)^{1/2}\hat\psi(p),\qquad
	\chi(p)\coloneqq e^{-s_0(p)/\hb}\Big(\frac{d\zeta}{dx}(p)\Big)^{1/2}\Phi(p),
\]
with the same local branch of the square root at $p$ in $\varphi$ and in $\chi$. Multiplying \eqref{eq:spade} by the normalising factors
gives
\begin{equation}\label{eq:spade2}
	\varphi(p_1)\,\chi(p_2)=K_{[\xi]-D}(p_1,p_2)-K_{[\eta]-D}(p_1,p_2).
\end{equation}

\paragraph{Expansion at the diagonal.} Let $p\in N$ be a point that is not a ramification point, so that $x$ is a local coordinate at $p$.
For a function $f$ near $p$ we write $f(p^\pm)\coloneqq e^{\pm\frac{u\hb}2\partial_x}f(p)$, a formal series in $u\hb$ whose coefficients
are derivatives of $f$ at $p$. So $p^\pm$ are the formal points with $x(p^\pm)=x(p)\pm\frac{u\hb}2$ on the sheet of $p$. For a one-form
$\alpha$ we write $\int_{p^-}^{p^+}\alpha=u\hb\,\mathcal S(u\hb\partial_x)(\alpha/dx)(p)$, where $\mathcal S(t)=\frac{\sinh(t/2)}{t/2}$;
this is the Taylor expansion of the integral. A function $G(p_1,p_2)$ of the form $e^{(s_0(p_1)-s_0(p_2))/\hb}G_1(p_1,p_2)$, with $G_1$
holomorphic near the diagonal, is evaluated at $(p^+,p^-)$ by Taylor expansion of $G_1$. Since
$s_0(p^+)-s_0(p^-)=\int_{p^-}^{p^+}\omega_{0,1}=u\hb\,\mathcal S(u\hb\partial_x)y$, the result is
\[
	G(p^+,p^-)=e^{u\,\mathcal S(u\hb\partial_x)y(p)}\,G_1(p^+,p^-)\in\C[[u,\hb]].
\]
The kernel $K_F$ has a simple pole on the diagonal, and $(x(p_1)-x(p_2))K_F(p_1,p_2)$ is of the above form. Since
$x(p^+)-x(p^-)=u\hb$, we define $K_F(p^+,p^-)$ as $(u\hb)^{-1}$ times the evaluation of $(x(p_1)-x(p_2))K_F(p_1,p_2)$.

\paragraph{Extended differentials.} We use the extended differentials of \cite[(15), (16)]{ABDKS-np}, written for our correlators. For
$n\ge0$ and spectator points $z_1,\dots,z_n$ put
\begin{multline}\label{eq:Tn}
	\mathcal T_n(z,u;z_{[n]})\coloneqq\sum_{k\ge1}\frac1{k!}\sum_{g}\hb^{2g-2+k+n}\Big(\int_{z^-}^{z^+}\Big)^k
	\Big(\omega_{g,k+n}(\cdot,z_{[n]})-\delta_{g,0}\delta_{n,0}\delta_{k,2}\frac{dx_1\,dx_2}{(x_1-x_2)^2}\Big)\\
	+\delta_{n,0}\,u\big(\mathcal S(u\hb\partial_x)-1\big)y(z),
\end{multline}
where the $k$ integrals act on the first $k$ arguments and the sum is over $g\ge0$ with $(g,k+n)\ne(0,1)$, and
\begin{equation}\label{eq:Wn}
	\mathcal W_n(z,u;z_{[n]})\coloneqq\frac{dx(z)}{u\hb}\,e^{\mathcal T_0(z,u)}\sum_{[n]=\bigsqcup_\alpha J_\alpha}\ \prod_\alpha
	\mathcal T_{|J_\alpha|}(z,u;z_{J_\alpha}),
\end{equation}
the sum over the set partitions of $[n]$ into non-empty blocks. The term of \eqref{eq:Tn} with $(g,k,n)$ is a multiple of
$u^k\hb^{2g-2+2k+n}$. Hence $\mathcal T_0\in u\hb\,\C[[u,\hb]]$ and, for $n\ge1$, $\mathcal T_n\in u\hb^n\C[[u,\hb]]$ (the smallest power
comes from $g=0$, $k=1$). So $\mathcal W_0\in\frac{dx}{u\hb}(1+u\hb\,\C[[u,\hb]])$, while for $n\ge1$ the differential $\mathcal W_n$ has no
pole in $u$ and is of order $\hb^{n-1}$. Near the ramification points the coefficients are meromorphic in $z$, with the spectators held away.
The mixed $(0,2)$ term can also have a pole at $z=z_i$.

\begin{lemma}[kernels as generating functions]\label{lem:KW}
Let $F$ be a divisor of degree zero whose support does not meet $N$ and whose points with non-integer coefficients lie outside $U$, so
that $K_F$ is defined with the branches of \cref{def:kF}. Let $p\in N$ be different from the ramification points. Then
\begin{equation}\label{eq:KW}
	K_F(p^+,p^-)=\frac{e^{u\,y(p)}}{dx(p)}\sum_{n\ge0}\frac1{n!}\int_F\!\!\cdots\!\int_F\mathcal W_n(p,u;\cdot),
\end{equation}
where the integrals act on the $n$ spectators. The term with $n=0$ is $(u\hb)^{-1}e^{u\,y(p)+\mathcal T_0(p,u)}$ and does not depend on $F$.
At each order in $\hb$ only finitely many $n$ contribute, and the terms with $n\ge1$ lie in $e^{u\,y(p)}\,\C[[u,\hb]]$.
\end{lemma}

\begin{proof}
Write $F=\sum_ic_i[\gamma_i]$. By \cref{def:kF}, $u\hb\,K_F(p^+,p^-)$ is the product of four factors, which we expand in turn.

\emph{(a) The $(0,1)$ term.} $e^{(s_0(p^+)-s_0(p^-))/\hb}=e^{u\,\mathcal S(u\hb\partial_x)y}=e^{u\,y}\,e^{u(\mathcal S(u\hb\partial_x)-1)y}$.

\emph{(b) The diagonal $(0,2)$ term.} Put $\mathsf E(p,p')=\log\frac{\zeta_p-\zeta_{p'}}{x(p)-x(p')}$ as in \cref{lem:psihat}. It is a
primitive of $\omega_{0,2}-dx_1dx_2/(x_1-x_2)^2$ in both variables, holomorphic near the diagonal, with $\mathsf E(p,p)=\log\frac{d\zeta}{dx}(p)$.
So
\[
	\frac12\Big(\int_{p^-}^{p^+}\Big)^2\Big(\omega_{0,2}-\frac{dx_1dx_2}{(x_1-x_2)^2}\Big)
	=\tfrac12\mathsf E(p^+,p^+)+\tfrac12\mathsf E(p^-,p^-)-\mathsf E(p^+,p^-),
\]
and therefore
\[
	u\hb\,\frac{\big(\frac{d\zeta}{dx}(p^+)\frac{d\zeta}{dx}(p^-)\big)^{1/2}}{\zeta_{p^+}-\zeta_{p^-}}
	=\exp\Big(\frac12\Big(\int_{p^-}^{p^+}\Big)^2\Big(\omega_{0,2}-\frac{dx_1dx_2}{(x_1-x_2)^2}\Big)\Big),
\]
using $x(p^+)-x(p^-)=u\hb$. The left side is the expansion of
\[
	\frac{x(p_1)-x(p_2)}{\zeta_{p_1}-\zeta_{p_2}}\Big(\frac{d\zeta}{dx}(p_1)\,\frac{d\zeta}{dx}(p_2)\Big)^{1/2},
\]
which equals $1$ on the diagonal; this fixes the branch.

\emph{(c) The mixed $(0,2)$ term.} As noted after \cref{def:kF}, the prefactor of $k_F$ is $\exp\big(\int_{p_2}^{p_1}\int_F\omega_{0,2}\big)$; at
$(p^+,p^-)$ it is $\exp\big(\int_{p^-}^{p^+}\int_F\omega_{0,2}\big)$. This expansion involves only the derivatives of the $L_i$, which are
rational, so it does not depend on the branches.

\emph{(d) The stable terms.} Since $\omega_{g,n}$ is symmetric, the binomial expansion of $(\int_{p^-}^{p^+}+\int_F)^{\otimes n}$ gives
\[
	\log\frac{\mathcal Z([p^+]-[p^-]+F)}{\mathcal Z(F)}=\sum_{2g-2+n\ge1}\ \sum_{k=1}^n\frac{\hb^{2g-2+n}}{k!\,(n-k)!}
	\Big(\int_{p^-}^{p^+}\Big)^k\Big(\int_F\Big)^{n-k}\omega_{g,n},
\]
the terms with $k=0$ forming $\log\mathcal Z(F)$, which cancels.

Now we collect the four exponents according to the number $m=n-k$ of legs on $F$. The terms with $m=0$ are: the exponent of (a) minus
$u\,y$, the exponent of (b), and the terms of (d) with $k=n$. Together they form $\mathcal T_0(p,u)$, by \eqref{eq:Tn}: the term
$(g,k,n)=(0,2,0)$ of \eqref{eq:Tn} is (b), the last term of \eqref{eq:Tn} is (a), and the others come from (d). The terms with $m\ge1$
are (c), which is the term $(g,k,m)=(0,1,1)$, and the terms of (d) with $k<n$; together they form
$\sum_{m\ge1}\frac1{m!}\int_F\cdots\int_F\mathcal T_m(p,u;\cdot)$. Hence
\[
	u\hb\,K_F(p^+,p^-)=e^{u\,y}\exp\Big(\mathcal T_0(p,u)+\sum_{m\ge1}\frac1{m!}\int_F\!\!\cdots\!\int_F\mathcal T_m(p,u;\cdot)\Big).
\]
The exponential formula, $\exp\big(\sum_{m\ge1}\frac{t_m}{m!}\big)=\sum_{n\ge0}\frac1{n!}\sum_{[n]=\sqcup_\alpha J_\alpha}\prod_\alpha t_{|J_\alpha|}$
applied to the multilinear quantities $t_m=\int_F\cdots\int_F\mathcal T_m$, and the definition \eqref{eq:Wn} give \eqref{eq:KW}. The
remaining statements follow from the orders of $\mathcal T_0$ and $\mathcal T_m$ given before the lemma.
\end{proof}

The loop equations constrain the principal part of $e^{uy}\mathcal W_n$ at the ramification points. We use them in the following form.

\begin{proposition}[loop equations]\label{prop:LE}
Let $a$ be a ramification point, and let $\Xi_a$ be the space of germs at $a$ of meromorphic one-forms spanned by
$\big(d\circ\frac1{dx}\big)^j\alpha$, $j\ge0$, with $\alpha$ holomorphic at $a$.
\begin{enumerate}
\item For all $n\ge0$, all $k,l\ge0$ and all spectators $z_1,\dots,z_n$ away from $a$, the coefficient of $u^k\hb^l$ in
$e^{u\,y(z)}\,\mathcal W_n(z,u;z_{[n]})$, as a one-form in $z$ near $a$, lies in $\Xi_a$.
\item A meromorphic one-form $\beta$ near $a$ lies in $\Xi_a$ if and only if $\beta+\sigma_a^*\beta$ is holomorphic at $a$. In that case
$(\beta+\sigma_a^*\beta)/dx$ is a holomorphic function of $x$ near $x(a)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part (1).} This is the system of loop equations of \cite[Def.~1.9]{ABDKS-np} at the key point $a$. When $y$ is meromorphic on
$\Sigma$, it holds for topological recursion in the standard setup by \cite[Lemma~1.11]{ABDKS-np}, which is taken from
\cite{ABDKS-degen}; in the standard setup the generalised recursion of \cite[Def.~1.7]{ABDKS-np} is the recursion of \cref{sec:TR}. In our setting $y$ is given by germs, and we reduce to that case. Fix $n$, $k$ and $l$. The coefficient in question is
built from the $\omega_{g,m}$ with $2g-2+m$ bounded in terms of $n$ and $l$, from finitely many $x$-derivatives of $y$ at $z$, and from
the factor $e^{uy}$ truncated at $u^k$. Its principal part at $a$ is therefore determined by finitely many Taylor coefficients of $y$ at
$a$ and by those $\omega_{g,m}$, which by the recursion depend only on finitely many Taylor coefficients of $y$ at the ramification
points. Choose $\zeta$ finite at all the $a_i$, and let $\tilde y$ be a polynomial in $\zeta$ with the same Taylor coefficients up to a sufficiently high order at every $a_i$. It
has $d\tilde y(a_i)\ne0$, so $(\Sigma,x,\tilde y,\omega_{0,2})$ is a spectral curve in the standard setup with $\tilde y$ meromorphic, and
the principal part in question is the same for $y$ and $\tilde y$. This proves (1). Alternatively: in the standard setup the loop
equations with $k=0,1$ imply all the others \cite[Prop.~5.5]{ABDKS-univ}, \cite[Prop.~3.3]{DBKPS}, see \cite[Rem.~1.10]{ABDKS-np}, and
the cases $k=0,1$ are the linear and quadratic loop equations, which are local properties of topological recursion \cite{EO,BEO}.

\emph{Part (2).} Let $t$ be a local coordinate at $a$ with $x=x(a)+t^2$, so that $\sigma_a(t)=-t$ and $dx=2t\,dt$. For $m\in\Z$,
\[
	\Big(d\circ\frac1{dx}\Big)(t^m\,dt)=d\Big(\frac{t^{m-1}}2\Big)=\frac{m-1}2\,t^{m-2}\,dt.
\]
So $d\circ\frac1{dx}$ maps holomorphic forms into the holomorphic forms plus multiples of $t^{-2}dt$, and maps $t^{-2j}dt$ to a nonzero
multiple of $t^{-2j-2}dt$. By induction on $j$, $\Xi_a$ is the space of forms whose principal part is a combination of the
$t^{-2j}dt$, $j\ge1$. Since $\sigma_a^*(t^m\,dt)=(-1)^{m+1}t^m\,dt$, a form $\beta=\sum_mb_mt^m\,dt$ has
$\beta+\sigma_a^*\beta=2\sum_{m\ \mathrm{odd}}b_mt^m\,dt$, which is holomorphic exactly when $b_m=0$ for all odd $m<0$, that is, when
$\beta\in\Xi_a$. In that case
\[
	\frac{\beta+\sigma_a^*\beta}{dx}=\sum_{r\ge0}b_{2r+1}\,t^{2r}=\sum_{r\ge0}b_{2r+1}\,(x-x(a))^r,
\]
a holomorphic function of $x$.
\end{proof}

The loop equations make the sum of a kernel over the sheets regular. The term of \eqref{eq:KW} with $n=0$, which carries the pole in $u$,
does not depend on $F$, and we remove it. For a divisor $F$ as in \cref{lem:KW} put
\[
	K^\circ_F(p^+,p^-)\coloneqq K_F(p^+,p^-)-\frac{e^{u\,y(p)+\mathcal T_0(p,u)}}{u\hb}
	=\frac{e^{u\,y(p)}}{dx(p)}\sum_{n\ge1}\frac1{n!}\int_F\!\!\cdots\!\int_F\mathcal W_n(p,u;\cdot).
\]
The last expression makes sense for every divisor $F$ of degree zero whose support does not meet $N$, and we use it as the definition of
$K^\circ_F$ in general.

\begin{lemma}[sums over sheets]\label{lem:sheet}
Let $x_0\in\C$, let $S$ be a nonempty subset of the fibre $x^{-1}(x_0)$, and suppose that $y$ extends to a holomorphic function on a
neighbourhood of each point of $S$. Let $N$ be a neighbourhood of $S$ as in \cref{lem:psihat}, a union of discs around the points of $S$
that contains no other point of the fibre and no ramification point outside $S$, and let $F$ be a divisor of degree zero whose support
does not meet $N$. For $x$ in a punctured neighbourhood of $x_0$ let $p_1,\dots,p_m$ be the points over $x$ that lie in $N$. Then the
coefficient of each monomial $u^k\hb^l$ in
\[
	\sum_{i=1}^mK^\circ_F(p_i^+,p_i^-)
\]
extends to a holomorphic function of $x$ in a neighbourhood of $x_0$.
\end{lemma}

\begin{proof}
Fix $k$ and $l$, and let $\beta_n$ be the coefficient of $u^k\hb^l$ in $\frac1{n!}e^{u\,y(z)}\int_F\cdots\int_F\mathcal W_n(z,u;\cdot)$,
a meromorphic one-form in $z\in N$ with poles at most at the ramification points. By \cref{lem:KW} only finitely many $n\ge1$ contribute,
and the coefficient of $u^k\hb^l$ in $K^\circ_F(p^+,p^-)$ is $\sum_{n\ge1}(\beta_n/dx)(p)$. We split the points of $S$ into
unramified points and ramification points.

Let $q\in S$ be unramified. Then exactly one of the $p_i$ is near $q$, $x$ is a local coordinate at $q$, and $dx(q)\ne0$. The
forms $\beta_n$ are holomorphic at $q$: the $\omega_{g,m}$ have poles only at the ramification points, $y$ is holomorphic at $q$, and the
spectators are integrated over $F$, whose support is away from $N$. So $(\beta_n/dx)(p_i)$ is a holomorphic function of $x$ near $x_0$.

Let $a\in S$ be a ramification point. Then two of the $p_i$ are near $a$, and they are exchanged by $\sigma_a$. By
\cref{prop:LE}(1), the coefficient of $u^k\hb^l$ in $e^{uy(z)}\mathcal W_n(z,u;z_{[n]})$ lies in $\Xi_a$ for all spectators away from $a$.
The condition of lying in $\Xi_a$ is linear and concerns only the principal part at $a$ in the variable $z$, so it is preserved when the
spectators are integrated over $F$ along paths away from $a$. Hence $\beta_n\in\Xi_a$, and the contribution of the two points near $a$ is
\[
	\frac{\beta_n}{dx}(p)+\frac{\beta_n}{dx}(\sigma_ap)=\frac{\beta_n+\sigma_a^*\beta_n}{dx}(p),
\]
since $\sigma_a^*dx=dx$. By \cref{prop:LE}(2) this is a holomorphic function of $x$ near $x_0$.

Summing over the points of $S$ and over $n$ proves the lemma.
\end{proof}

\subsubsection{Genus-zero quantum curves}\label{sec:qc0}
We now state and prove the regularity theorem for the TR side. It concerns the monic differential operator that annihilates the wave
functions on all $d$ sheets, and it allows any number of ramification points over the value $x_0$. The proof is local on the curve, so
we state the theorem for the sheets that pass through a given subset $S$ of the fibre, for instance a single ramification point; for
the twist knots $S$ is the whole fibre.

\begin{theorem}[genus-$0$ quantum curves]\label{thm:qc0}
Let $(\Sigma,x,y,\omega_{0,2})$ be a spectral curve of genus zero whose ramification points are the zeros of $dx$, let
$D=\sum_iw_i[o_i]$ be a base divisor, let $x_0\in\C$, and let $S$ be a nonempty subset of the fibre $x^{-1}(x_0)$; when $S$ is not
specified, it is the whole fibre. Assume:
\begin{enumerate}[label=(\roman*)]
\item $y$ extends to a holomorphic function on a neighbourhood of each point of $S$;
\item no point of $\operatorname{supp}D$ lies over $x_0$;
\item distinct points of $S$ have distinct values of $y$.
\end{enumerate}
For $x$ in a punctured neighbourhood of $x_0$ let $p_1,\dots,p_m$ be the points over $x$ that tend to points of $S$ as $x\to x_0$
($m=d$ if $S$ is the whole fibre), and let
\[
	L=(\hb\partial_x)^m+\sum_{j<m}c_j(x;\hb)(\hb\partial_x)^j
\]
be the monic operator annihilating $\psi_D(p_1),\dots,\psi_D(p_m)$, where in $\psi_D$ the term $s_0$ is any primitive of $y\,dx$ near
each point of $S$. Then every $\hb$-coefficient of every $c_j$ extends to a holomorphic function of $x$ in a neighbourhood of
$x_0$. If moreover $S$ is the whole fibre and $y$ is a rational function on $\Sigma$, the $\hb$-coefficients of the $c_j$ are rational
functions of $x$.
\end{theorem}

The choice of the primitive $s_0$ near each point of $S$ multiplies the $\psi_D(p_i)$ by constants, which does not change $L$. Over a
value $x$ near $x_0$, $x\ne x_0$, the values $y(p_i)$ are pairwise distinct: points near different points of $S$ have different
$y$ by (iii) and continuity, and the two points near a ramification point $a$ have $y=y(a)\pm y_1t+O(t^2)$ with $y_1\ne0$, in a coordinate
$t$ with $x=x(a)+t^2$. So the $\psi_D(p_i)$ are formal WKB series with distinct leading exponents, and $L$ exists and is unique.

The proviso (iii) is necessary: a coincidence of $y$-values at two distinct points over $x_0$ is a singular point of the plane curve
$(x,y)(\Sigma)$, and there poles of the $c_j$ (apparent singularities) are expected. This happens even when the two points are
ramification points, each of which is harmless on its own (see \cref{app:checks}). The proviso (ii) cannot be dropped either. If a point $o_i$ with $w_i\ne0$ lies over $x_0$, then by \cref{lem:psihat} the wave
functions on the sheets that do not pass through $o_i$ contain the factor $(x-x_0)^{w_i}$, while the one through $o_i$ does not, and the
operator has in general a singularity at $x_0$. For the twist knots the base divisor lies over $c=\infty$, so (ii) holds at every finite
value of $c$.

\paragraph{Relation to the literature.} For $D$ a single pole of $x$ and $y$ algebraic, the theorem is contained in the work of
Eynard, Garcia-Failde, Marchal and Orantin \cite[Thm.~6.4 and App.~C]{EGMO}, in the genus-$0$ case; their proof is global, by induction on
a KZ-type system. Bouchard and Eynard~\cite{BouchardEynard} treat admissible curves, whose Newton polygon has no interior points.
In \cite[Lemma~5.6]{HockShadrin} it is shown, by KP integrability and the loop equations, that the two branches of the wave
function at a simple ramification point of the quotient curve of $4_1$ satisfy a second-order equation with regular coefficients. The
proof given here extends that argument. It is local at $x_0$ and works for any base divisor away from $x_0$. It uses the germs of $y$
at the ramification points and the values of $y$ near $x^{-1}(x_0)$, so it covers logarithmic $y$, as for the spectral curve of $K_p$.
Only the rationality statement uses the global meromorphy of $y$.

\begin{proof}[Proof of \cref{thm:qc0}]
\emph{Step 0: choices.} Choose the affine coordinate $\zeta$ so that no point of $\operatorname{supp}D\cup x^{-1}(x_0)$ has $\zeta=\infty$,
and choose two distinct points $\xi,\eta\in\Sigma$ with finite $\zeta$ that are not ramification points, not in $\operatorname{supp}D$
and not over $x_0$. Let $N$ be a union of small disjoint discs around the points of $S$, on which $y$ is holomorphic, which
contain no other point of the fibre and no ramification point outside $S$, and whose closures avoid $\xi,\eta$ and $\operatorname{supp}D$. Remove from $\Sigma$ a
union of arcs that forms a tree joining the points of $\operatorname{supp}D$ and the point $\zeta=\infty$, chosen to avoid the closure of $N$
and the points $\xi,\eta$. The complement $U$ is simply connected; we fix branches $L_i$ of $\log(\zeta-\zeta_{o_i})$ on it. Let
$\Delta$ be a disc around $x_0$ so small that for every $x\in\Delta$ exactly $m$ points over $x$ lie in $N$, counted with multiplicity, and put $\Delta^*=\Delta\setminus\{x_0\}$.
Then \cref{cor:spade}, \cref{lem:psihat}, \cref{lem:KW} and \cref{lem:sheet} apply.

\emph{Step 1: reduction to $\varphi$.} By \cref{lem:psihat} and hypothesis (ii), $\psi_D(p_i)=\mathrm{const}\cdot e^{h(x)}\varphi(p_i)$ for
$x\in\Delta^*$, with $h$ holomorphic on $\Delta$ and a factor constant on each local sheet. Let
$L^\varphi=(\hb\partial_x)^m+\sum_{j<m}c^\varphi_j(\hb\partial_x)^j$ be the monic operator annihilating $\varphi(p_1),\dots,\varphi(p_m)$. Then
$L=e^h\circ L^\varphi\circ e^{-h}$. Since $e^h\circ\hb\partial_x\circ e^{-h}=\hb\partial_x-\hb h'$, the coefficients of $L$ are
polynomials in the $c^\varphi_j$, their derivatives, and $\hb h',\hb^2h'',\dots$. So it suffices to show that the $\hb$-coefficients of the
$c^\varphi_j$ extend holomorphically to $x_0$.

\emph{Step 2: two matrices.} For $x\in\Delta^*$ consider the $m\times m$ matrices
\[
	\mathsf U=\big((\hb\partial_x)^a\varphi(p_i)\big)_{0\le a<m,\ 1\le i\le m},\qquad
	\mathsf V=\big((\hb\partial_x)^b\chi(p_i)\big)_{1\le i\le m,\ 0\le b<m}.
\]
Since $\hb\partial_x\log\varphi(p_i)=y(p_i)+O(\hb)$ and $\hb\partial_x\log\chi(p_i)=-y(p_i)+O(\hb)$, the matrix $\mathsf U$ is
$\big(y(p_i)^a+O(\hb)\big)\operatorname{diag}(\varphi(p_i))$, and its leading part is a Vandermonde matrix in the distinct values $y(p_i)$.
So $\mathsf U$ is invertible, and likewise $\mathsf V$. The relation $(\hb\partial_x)^m\varphi(p_i)=-\sum_jc^\varphi_j(\hb\partial_x)^j\varphi(p_i)$
says that $\hb\partial_x\mathsf U=\mathsf A\,\mathsf U$, where $\mathsf A$ is the companion matrix whose rows are $e_{a+1}^{\mathsf T}$ for
$a<m-1$ and whose last row is $(-c^\varphi_0,\dots,-c^\varphi_{m-1})$. Hence
\[
	\mathsf A=(\hb\partial_x\mathsf U)\,\mathsf U^{-1}=(\hb\partial_x\mathsf U)\,\mathsf V\,(\mathsf U\mathsf V)^{-1}.
\]
The entries of $\mathsf U\mathsf V$ and $(\hb\partial_x\mathsf U)\mathsf V$ are the sums over the sheets
\[
	\mathfrak L_{ab}\coloneqq\sum_{i=1}^m(\hb\partial_x)^a\varphi(p_i)\cdot(\hb\partial_x)^b\chi(p_i),\qquad 0\le a\le m,\ 0\le b<m.
\]
Each term is $\varphi(p_i)\chi(p_i)$ times differential polynomials in $\hb\partial_x\log\varphi(p_i)$ and $\hb\partial_x\log\chi(p_i)$, and
$\varphi\chi=\frac{d\zeta}{dx}\hat\psi\Phi$; all of these are formal series in $\hb$ whose coefficients are single-valued meromorphic
functions on $N$, with poles at most at the ramification points. As symmetric functions of $p_1,\dots,p_m$, the $\hb$-coefficients of
$\mathfrak L_{ab}$ are holomorphic functions of $x\in\Delta^*$. It remains to show that they extend holomorphically to $x_0$ and that
$\det(\mathsf U\mathsf V)$ is invertible there.

\emph{Step 3: regularity of the sums.} Multiply \eqref{eq:spade2} by $x(p_1)-x(p_2)$. Each term becomes a function of the form
$e^{(s_0(p_1)-s_0(p_2))/\hb}G_1(p_1,p_2)$ with $G_1$ holomorphic near the diagonal of $(N\setminus\{a_i\})^2$. Evaluating at
$(p^+,p^-)$ and dividing by $u\hb$, then summing over the sheets and using \cref{lem:KW}, we get
\[
	\mathcal L(x,u)\coloneqq\sum_{i=1}^m\varphi(p_i^+)\,\chi(p_i^-)=\sum_{i=1}^m\Big(K^\circ_{[\xi]-D}(p_i^+,p_i^-)-K^\circ_{[\eta]-D}(p_i^+,p_i^-)\Big),
\]
because the terms with $n=0$ in \eqref{eq:KW} are the same for $F=[\xi]-D$ and $F=[\eta]-D$ and cancel. The supports of $[\xi]-D$ and
$[\eta]-D$ do not meet $N$, so by \cref{lem:sheet} the coefficient of each $u^k\hb^l$ in $\mathcal L$ extends holomorphically to $x_0$.
Now $\varphi(p^+)\chi(p^-)$ is the Taylor expansion of $\varphi(p_1)\chi(p_2)$ at $x(p_1)=x+\frac{u\hb}2$, $x(p_2)=x-\frac{u\hb}2$. On such
functions $\frac\hb2\partial_x+\partial_u=\hb\partial_{x(p_1)}$ and $\frac\hb2\partial_x-\partial_u=\hb\partial_{x(p_2)}$. Hence
\[
	\mathfrak L_{ab}=\Big(\frac\hb2\partial_x+\partial_u\Big)^a\Big(\frac\hb2\partial_x-\partial_u\Big)^b\mathcal L(x,u)\Big|_{u=0},
\]
and the $\hb$-coefficients of $\mathfrak L_{ab}$ extend holomorphically to $x_0$.

\emph{Step 4: the determinant at $\hb^0$.} At $\hb^0$ we have $(\hb\partial_x)^a\varphi(p_i)/\varphi(p_i)=y_i^a$ and
$(\hb\partial_x)^b\chi(p_i)/\chi(p_i)=(-y_i)^b$, with $y_i=y(p_i)$. For the product $\varphi\chi=\frac{d\zeta}{dx}\hat\psi\Phi$ we use
\eqref{eq:spade} at $\hb^0$, where $\mathcal Z=1$. As $p_1\to p_2=p$,
\begin{align*}
	k_{[\xi]-D}(p_1,p_2)\big|_{\hb^0}&=\frac1{\zeta_{p_1}-\zeta_{p_2}}\,\frac{\zeta_{p_1}-\zeta_\xi}{\zeta_{p_2}-\zeta_\xi}\,
	e^{-\sum_iw_i(L_i(p_1)-L_i(p_2))}\\
	&=\frac1{\zeta_{p_1}-\zeta_{p_2}}+\frac1{\zeta_p-\zeta_\xi}-\sum_i\frac{w_i}{\zeta_p-\zeta_{o_i}}+O(\zeta_{p_1}-\zeta_{p_2}),
\end{align*}
and similarly for $\eta$. Subtracting, $\hat\psi\Phi(p)|_{\hb^0}=\frac1{\zeta_p-\zeta_\xi}-\frac1{\zeta_p-\zeta_\eta}$, so
\[
	\varphi\chi(p)\big|_{\hb^0}=g(p)\coloneqq\frac{d\zeta}{dx}(p)\,r(p),\qquad r(p)\coloneqq\frac{\zeta_\xi-\zeta_\eta}{(\zeta_p-\zeta_\xi)(\zeta_p-\zeta_\eta)}.
\]
Hence $\mathsf U\mathsf V|_{\hb^0}=\mathsf Y\operatorname{diag}(g(p_i))\tilde{\mathsf Y}$ with $\mathsf Y=(y_i^a)_{a,i}$ and
$\tilde{\mathsf Y}=((-y_i)^b)_{i,b}$, and
\begin{equation}\label{eq:det0}
	\det(\mathsf U\mathsf V)\big|_{\hb^0}=(-1)^{m(m-1)/2}\prod_{i=1}^mg(p_i)\prod_{i<j}(y_i-y_j)^2.
\end{equation}
This function extends holomorphically to $x_0$ by Step~3, and we compute its value there by grouping the points $p_i$ according to the
point of $S$ they approach. For an unramified point $q$ of $S$, the factor $g(p_i)$ tends to $g(q)$, which is finite and
nonzero: $\frac{d\zeta}{dx}(q)\ne0,\infty$ because $q$ is unramified and $\zeta_q$ is finite, and $\zeta_q\ne\zeta_\xi,\zeta_\eta$. For a
ramification point $a$ of $S$, take the coordinate $t$ with $x=x_0+t^2$ and write $\zeta=\zeta_a+\zeta_1t+O(t^2)$ and
$y=y(a)+y_1t+O(t^2)$, with $\zeta_1\ne0$ and $y_1\ne0$ because $dy(a)\ne0$. The two points near $a$ have coordinates $\pm t$, and
$\frac{d\zeta}{dx}=\frac{\zeta_1+O(t)}{2t}$ at $t$ and $\frac{\zeta_1+O(t)}{-2t}$ at $-t$. So their joint contribution is
\[
	g(p)\,g(\sigma_ap)\,\big(y(p)-y(\sigma_ap)\big)^2=-\frac{\big(\zeta_1+O(t)\big)^2\big(2y_1t+O(t^3)\big)^2}{4t^2}\;r(p)\,r(\sigma_ap),
\]
which tends to $-\zeta_1^2y_1^2\,r(a)^2$ as $t\to0$. This limit is nonzero: $r(a)$ is finite because $\zeta_a\ne\zeta_\xi,\zeta_\eta$, and
nonzero because $\zeta_\xi\ne\zeta_\eta$.
The remaining factors $(y_i-y_j)^2$, with $p_i$ and $p_j$ near different points of $S$, tend to nonzero limits by (iii). So
\eqref{eq:det0} does not vanish at $x_0$, and $\mathsf U\mathsf V$ is invertible as a matrix whose entries are formal series in $\hb$ with
coefficients holomorphic near $x_0$.

\emph{Step 5: conclusion.} By Steps~3 and~4, $\mathsf A=(\hb\partial_x\mathsf U)\mathsf V(\mathsf U\mathsf V)^{-1}$ has $\hb$-coefficients
holomorphic near $x_0$. Its last row gives the $c^\varphi_j$, and Step~1 gives the first statement of the theorem.

If $S$ is the whole fibre and $y$ is rational on $\Sigma$, then $\hb\partial_x\log\psi_D(p)=y+\hb\,\partial_xs_1+\sum_{\chi\ge1}\hb^{\chi+1}\partial_xj^D_\chi$, and
$\partial_xs_1=\frac12\partial_x\log\frac{d\zeta}{dx}-\sum_iw_i\frac{d\zeta/dx}{\zeta-\zeta_{o_i}}+h'(x)$ by the proof of \cref{lem:psihat}.
So every $\hb$-coefficient of $\hb\partial_x\log\psi_D(p)$ is a rational function of $\zeta_p$. By Cramer's rule the $c_j$ are rational
expressions in these logarithmic derivatives and their $x$-derivatives at $p_1,\dots,p_d$, symmetric under permutations of the $p_i$. A
symmetric rational function of the points of the fibre is a rational function of $x$.
\end{proof}

For $S=\{a\}$ a single ramification point, the matrix $\mathsf A$ gives the second-order operator of the two sheets that meet
at $a$, whatever the other points of the fibre are; this is the situation of \cite[Lemma~5.6]{HockShadrin}. The computation in Step~4 shows how the two kinds of points of the fibre
enter. At a ramification point the pole of $\frac{d\zeta}{dx}$ on the two colliding sheets is compensated by the double zero of
$(y(p)-y(\sigma_ap))^2$, so the colliding sheets are harmless. Two distinct points of the fibre with the same value of $y$ make
\eqref{eq:det0} vanish at $x_0$, and this is where the proviso (iii) enters.

\subsubsection{Shift operators}\label{sec:bgrD}
The Liouville argument uses shift operators in $u=\log x$, while \cref{thm:qc0} is about differential operators. The following lemma
passes from a first-order differential system to the shift operator of its solutions, in order $d$.

\begin{lemma}[shift from flow, order $d$]\label{lem:shift-d}
Let $M(u;\hb)=\sum_{k\ge0}\hb^kM_k(u)$ be a $d\times d$ matrix whose entries are analytic near $u_a$. Suppose that $M_0$ is the
companion matrix, with ones on the superdiagonal, of a monic polynomial with roots $v_1(u),\dots,v_d(u)$. Let $\psi_1,\dots,\psi_d$ be the
first components of $d$ independent formal WKB solutions of $\hb\Phi'=M\Phi$, and let
\[ L=\widehat E^{\,d}+\sum_{l<d}c_l\,\widehat E^{\,l} \]
be the monic shift operator annihilating them. Then every $\hb$-coefficient of every $c_l$ is analytic at each point $u$ near $u_a$
with the following property: $e^{v_i(u)}\ne e^{v_j(u)}$ whenever $v_i(u)\ne v_j(u)$.
\end{lemma}

\begin{proof}
\emph{Step 1: the transfer matrix.} Let $T_s(u)$ be the solution of $\partial_sT_s=M(u+\hb s)\,T_s$
with $T_0=1$, and put $T=T_1$. For every formal solution $\Phi$ the function $s\mapsto\Phi(u+\hb s)$ solves the same equation in $s$,
so $\Phi(u+\hb)=T(u)\Phi(u)$. Writing $T_s=e^{sM_0(u)}U_s$, the Dyson series for $U_s$ shows that $T=e^{M_0(u)}(1+O(\hb))$ and that every
$\hb$-coefficient of $T$ is analytic near $u_a$.

\emph{Step 2: Cramer's rule.} Put $T^{[l]}(u)=T(u+(l-1)\hb)\cdots T(u+\hb)\,T(u)$, re-expanded in $\hb$. Then
$\widehat E^{\,l}\psi=e_1^{\mathsf T}T^{[l]}\Phi$ for the first component $\psi$ of any solution $\Phi$. Let $\mathcal K$ be the $d\times d$
matrix with rows $e_1^{\mathsf T}T^{[l]}$, $0\le l<d$, so that $(\psi,\widehat E\psi,\dots,\widehat E^{\,d-1}\psi)^{\mathsf T}=\mathcal K\Phi$. If
$\mathcal K$ is invertible, then
\[ \widehat E^{\,d}\psi=e_1^{\mathsf T}T^{[d]}\,\mathcal K^{-1}\,(\psi,\widehat E\psi,\dots,\widehat E^{\,d-1}\psi)^{\mathsf T} \]
for every solution, with a coefficient vector that does not depend on the solution. The shifted first components form an invertible matrix wherever $\mathcal K$ is invertible, since it is
$\mathcal K$ times the fundamental matrix. Thus the $c_l$ are the entries of $-e_1^{\mathsf T}T^{[d]}\mathcal K^{-1}$. Their $\hb$-coefficients are analytic at $u$ as
soon as the leading term $\mathcal K_0$ of $\mathcal K$, whose rows are $e_1^{\mathsf T}e^{lM_0(u)}$, is invertible at $u$.

\emph{Step 3: invertibility of $\mathcal K_0$.} The companion matrix $M_0$ is non-derogatory, and $e_1^{\mathsf T}$ is a cyclic covector
for it: $e_1^{\mathsf T}M_0^l=e_{l+1}^{\mathsf T}$ for $l<d$, so $e_1^{\mathsf T}\C[M_0]=\C^d$. Being non-derogatory, $M_0(u)$ has one
Jordan block for each distinct eigenvalue. The exponential has nonzero derivative everywhere, so it maps a Jordan block of size $m$
with eigenvalue $v$ to a matrix with a single Jordan block of size $m$ and eigenvalue $e^v$. By the stated property, distinct
eigenvalues of $M_0(u)$ have distinct exponentials. Hence $e^{M_0}$ again has one Jordan block per eigenvalue, that is, it is
non-derogatory, and $\C[e^{M_0}]$ has dimension $d$. Since $e^{M_0}$ is a polynomial in $M_0$, we have $\C[e^{M_0}]\subseteq\C[M_0]$, and
the two algebras have the same dimension $d$, so they are equal. The powers $e^{lM_0}$, $0\le l<d$, span $\C[e^{M_0}]$, and therefore
\[ \operatorname{span}\{e_1^{\mathsf T}e^{lM_0}:0\le l<d\}=e_1^{\mathsf T}\C[M_0]=\C^d . \]
This is the invertibility of $\mathcal K_0$, and the lemma is proved.
\end{proof}

\subsubsection{Factorisation, the branch values, and the points with \texorpdfstring{$Z=0$}{Z=0}}\label{sec:hensel}
At a branch value only the sheets that meet there matter, while the operator $P'_p$ has order $3|p|-1\ge d$ and the operator of the TR side
has order $d$. To isolate these sheets we use a Hensel-type factorisation for $\hb$-difference operators whose symbol splits into coprime
factors. We then prove the two regularity statements at the branch values (\cref{prop:tw-branch}), and treat the points with $Z=0$.

\paragraph{Operators over a local ring.} Let $\mathcal O$ be the ring of germs of holomorphic functions of $u$ at a point $u_0$, and
$\mathcal R=\mathcal O[[\hb]]$. We consider operators $\sum_jf_j\widehat E^{\,j}$ with $f_j\in\mathcal R$, where
$\widehat E\,f=f(u+\hb)\,\widehat E$ and $f(u+\hb)$ is expanded in $\hb$.
\begin{definition}[leading symbol]\label{rw:def-leading-symbol}
The \emph{leading symbol} of $\sum_jf_j\widehat E^{\,j}$ is $\sum_j\big(f_j|_{\hb=0}\big)Y^j\in\mathcal O[Y]$.
\end{definition}
Since $f\widehat E^{\,i}\cdot g\widehat E^{\,j}=f\,g(u+i\hb)\,\widehat E^{\,i+j}=fg\,\widehat E^{\,i+j}+O(\hb)$, the leading symbol is
multiplicative.

\begin{lemma}[factorisation]\label{lem:hensel}
Let $P=\sum_{j=0}^Df_j\widehat E^{\,j}$ with $f_j\in\mathcal R$, and suppose that its leading symbol is $B\cdot A_0$ with
$A_0,B\in\mathcal O[Y]$, $A_0$ monic of degree $d$, and that the resultant of $A_0$ and $B$ does not vanish at $u_0$. Then:
\begin{enumerate}
\item There are unique operators $L=\widehat E^{\,d}+\sum_{l<d}c_l\widehat E^{\,l}$ and $Q$, with coefficients in $\mathcal R$, such
that $P=QL$ and the leading symbol of $L$ is $A_0$.
\item Let $\psi=\exp\big(\sum_{k\ge0}\hb^{k-1}S_k\big)$ be a formal WKB series with coefficients holomorphic on a connected open set $U$ on
which the $f_j$ and $c_l$ are defined, with $\partial_uS_0=\log Y_1$ for a root $Y_1$ of $A_0$ on $U$ with
$B(u,Y_1(u))\not\equiv0$. If $P\psi=0$, then $L\psi=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (1).} We write an operator as $\sum_k\hb^kT_k$, where each $T_k$ is a polynomial in $\widehat E$ with coefficients in
$\mathcal O$ written on the left; we identify $T_k$ with a polynomial in $Y$. Write $Q=\sum_k\hb^kQ_k$ and $L=\sum_k\hb^kL_k$. By the
commutation rule above, the coefficient of $\hb^k$ in $QL$ is
\[ Q_0L_k+Q_kL_0+\mathfrak r_k, \]
where the first two products are products of commuting polynomials and $\mathfrak r_k$ depends only on the $Q_j,L_j$ with $j<k$ (it
collects the products $Q_jL_{k-j}$ with $0<j<k$ and the $\hb$-corrections from the commutation of lower terms). The condition on the
leading symbols forces $L_0=A_0$ and then $Q_0=B$, since $P_0=Q_0A_0$ and $A_0$ is monic. Since $L-\widehat E^{\,d}$ has order less
than $d$, we require $\deg L_k<d$ for $k\ge1$; since $P$ has order $D$, $\deg Q_k\le D-d$. The equation at order $\hb^k$ is then
\[ B\,L_k+Q_k\,A_0=R_k,\qquad R_k=P_k-\mathfrak r_k, \]
with $R_k\in\mathcal O[Y]$ of degree at most $D$, determined by the lower orders. Since $A_0$ is monic, $\mathcal O[Y]/(A_0)$ is a
free $\mathcal O$-module of rank $d$, and multiplication by $B$ on it has determinant $\pm\operatorname{Res}(A_0,B)$, which is a unit
of $\mathcal O$ by hypothesis. So there is a unique $L_k$ of degree less than $d$ with $BL_k\equiv R_k$ modulo $A_0$, and then
$Q_k=(R_k-BL_k)/A_0$ is a polynomial of degree at most $D-d$. Induction on $k$ gives $Q$ and $L$, and uniqueness at each order gives
uniqueness. The recursion divides only by the resultant. So if the $\hb$-coefficients of the $f_j$ and the coefficients of $A_0$ and $B$
are holomorphic on a neighbourhood $V$ of $u_0$ on which the resultant has no zero, then all $\hb$-coefficients of $L$ and $Q$ are
holomorphic on $V$; in (2) one can then take any connected open set $U\subset V$.

\emph{Part (2).} Write $L\psi=\theta\,\psi$, where $\theta$ is a formal series in $\hb$ with holomorphic coefficients on $U$, and
suppose $\theta\ne0$. Let $\theta=\sum_{k\ge k_0}\hb^k\theta_k$ with $\theta_{k_0}\not\equiv0$. Since
$\psi(u+j\hb)/\psi(u)=Y_1^j(1+O(\hb))$ and $\theta(u+j\hb)=\theta(u)+O(\hb^{k_0+1})$, the argument of the proof of \cref{prop:factor}
gives
\[ 0=P\psi=Q(\theta\psi)=\hb^{k_0}\,\psi\,\big(\theta_{k_0}\,B(u,Y_1)+O(\hb)\big). \]
So $\theta_{k_0}B(u,Y_1)\equiv0$ on $U$, which contradicts $B(u,Y_1)\not\equiv0$. Hence $\theta=0$, that is $L\psi=0$.
\end{proof}

\paragraph{The branch values of $K_p$.} We now apply \cref{thm:qc0}, \cref{lem:shift-d} and \cref{lem:hensel} to the two sides of the
Liouville argument. Let $b$ be a branch value of $c$ on $C'_p$, let $R$ be the set of ramification points over $b$, and let $u_a\in\C$
with $e^{u_a}+e^{-u_a}=b$. By \cref{thm:tw-ram}(1) and (2), $b\notin\{\pm2,\infty\}$. So $x_a=e^{u_a}\notin\{0,\pm1,\infty\}$, the function $u$ is
a local coordinate on the $c$-line at $b$, and every point of $C'_p$ over a value $c(u)$ with $u$ near $u_a$ has a unique lift to $C_p$
with $x=e^u$; we write $y$ for the value of $y$ at this lift. For $u$ near $u_a$, $u\ne u_a$, let $I(u)$ be the set of the $2|R|$ points
of $C'_p$ over $c(u)$ that tend to points of $R$ as $u\to u_a$.

\begin{proposition}[the two sides at a branch value]\label{prop:tw-branch}
Let $p\in\Z\setminus\{0,1\}$. With the notation above, the values of $y$ at the $d$ points over $c(u)$ are pairwise distinct for $u\ne u_a$
near $u_a$, and the monic shift operators of order $2|R|$ of the following two families have coefficients in $\mathcal O_{u_a}[[\hb]]$,
that is, all their $\hb$-coefficients extend holomorphically to $u_a$:
\begin{enumerate}
\item the saddle expansions $\Psi_{\rm sad}(o)$, $o\in I(u)$;
\item the series $\psi_{D_p}(o)=\exp\big(\hb^{-1}S_0+S_1+\sum_{\chi\ge1}\hb^\chi j^{D_p}_\chi\big)$, $o\in I(u)$, where
$\partial_uS_0=\log y$ and $S_1$ is the function of \cref{lem:02D}.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The fibre.} The function $y$ is finite and nonzero on the fibre over $b$ (\cref{lem:tw-infty}(1)), and distinct points of the fibre
have distinct values of $y$ (\cref{thm:tw-ram}(4)). Near a point $a\in R$ let $\zeta$ be a local coordinate with $c-b\propto\zeta^2$. The
two points of $I(u)$ near $a$ are exchanged by $\zeta\mapsto-\zeta$, and the difference of their values of $y$ has a simple zero at
$\zeta=0$, because $dy\ne0$ at $a$ (\cref{thm:tw-ram}(3)). So for $u\ne u_a$ near $u_a$ the $d$ values of $y$ over $c(u)$ are pairwise
distinct. Put
\[
	A_R(Y)=\prod_{o\in I(u)}\big(Y-y(o)\big),\qquad B_R(Y)=\prod_{o\notin I(u)}\big(Y-y(o)\big),
\]
where the second product is over the other $d-2|R|$ points over $c(u)$. The coefficients of $A_R$ are single-valued and bounded on a
punctured neighbourhood of $u_a$, so $A_R\in\mathcal O_{u_a}[Y]$; and $B_R\in\mathcal O_{u_a}[Y]$, because the points outside $I(u)$ stay away
from the ramification points. At $u_a$ the roots of $A_R$ are the values $y(a)$, $a\in R$, and the roots of $B_R$ are the values of $y$
at the other points of the fibre. So the resultant of $A_R$ and $B_R$ does not vanish at $u_a$.

\emph{Part (1).} Write $P'_p=\sum_ja_j\widehat E^{\,j}$. By the paragraph on coefficients in \cref{sec:blocks}, the $\hb$-coefficients of
the $a_j(e^\hb,e^u)$ are holomorphic near $u_a$, because $x_a\notin\{0,\pm1\}$. The $a_j$ are regular at $q=1$ (\cref{prop:outer}), so the
leading symbol of $P'_p$ in the sense of \cref{rw:def-leading-symbol} is its symbol $\sum_ja_j(1,x)Y^j$. By \cref{cor:P-all}(3) and
\cref{lem:shape}, this is
\[
	B(Y)\cdot A_R(Y),\qquad B(Y)=w(x)\,(xY+1)^{e_1}\,B_R(Y),
\]
where $w(x_a)\ne0,\infty$. At $u_a$ the polynomials $A_R$ and $B$ have no common root. For the factor $B_R$ this was shown above. For the
factor $xY+1$, recall that on $C_p$ the equation $xy=-1$ holds only where $Z=0$ or $x=\pm1$, by \eqref{eq:y-Z}; and $Z(a)\ne0$ for
$a\in R$ by \cref{thm:tw-ram}(5). So \cref{lem:hensel}(1) gives a monic operator $L$ of order $2|R|$, with coefficients in
$\mathcal O_{u_a}[[\hb]]$ and leading symbol $A_R$, such that $P'_p=QL$; all its $\hb$-coefficients are holomorphic on one neighbourhood of
$u_a$, on which those of the $a_j$ are holomorphic and the resultant of $A_R$ and $B$ has no zero. The image of $\mathfrak B$ in $C'_p$ is finite, so for $u\ne u_a$
near $u_a$ the saddle expansions $\Psi_{\rm sad}(o)$, $o\in I(u)$, are defined, and $P'_p$ annihilates them by \cref{cor:P-all}(2). Since
$B(y(o))\ne0$ for these $o$, \cref{lem:hensel}(2) shows that $L$ annihilates them as well. Their leading exponents are distinct, so $L$ is
their monic operator.

\emph{Part (2).} By \cref{lem:02D}, $S_1$ is the regularised $(0,2)$ term $s_1$ of $D_p$ plus a function of $c$ that is analytic at $b$.
Also $S_0=\int_{D_p}^o\omega'_{0,1}$ up to a regularising constant, since $\omega'_{0,1}=y'\,dc=\log y\,du$. So $\psi_{D_p}$ is the wave
function of \cref{def:psiD} for the spectral curve $(C'_p,c,y',\omega'_{0,2})$ and the base divisor $D_p$, multiplied by a factor
$e^{g(c)}$ with $g$ analytic at $b$. We apply \cref{thm:qc0} with $x_0=b$. The poles of $c$ are simple by \cref{prop:tw-curve}, so the
ramification points are the zeros of $dc$. Hypothesis (i) holds because $y'$ has singularities only where $y=0,\infty$ or $x=\pm1$, that
is at the poles of $c$ and over $c=\pm2$ (\cref{lem:tw-infty}(1)), and $b\notin\{\pm2,\infty\}$. Hypothesis (ii) holds because the points of
$D_p$ are poles of $c$, while $b$ is finite. Hypothesis (iii) holds because distinct points of the fibre have distinct values of $y$ at
their lifts over $x_a$, hence distinct values of $y'=\log y/(x_a-x_a^{-1})$ for every choice of the branches of the logarithm. So the
monic differential operator in $c$ that annihilates the series $\psi_{D_p}$ on all $d$ sheets has $\hb$-coefficients analytic at $b$, also
when several ramification points lie over $b$. Conjugation by $e^{g(c)}$ preserves this. Since $dc/du=x-x^{-1}\ne0$ at $x_a$, we rewrite
the operator in the variable $u$ and then as a first-order system for $(\psi,\hb\partial_u\psi,\dots,(\hb\partial_u)^{d-1}\psi)$ whose leading
matrix is a companion matrix with roots $v=\partial_uS_0=\log y$ on the $d$ sheets. At $u_a$ the two sheets that meet at a point of $R$
have equal $v$, and distinct points of the fibre have distinct $e^v=y$; near $u_a$ all the values of $y$ are distinct. So the property
required in \cref{lem:shift-d} holds at every point near $u_a$, and the lemma shows that the monic shift operator $L_d$ of the series
$\psi_{D_p}$ on all $d$ sheets has coefficients in $\mathcal O_{u_a}[[\hb]]$.

The $\hb$-coefficients of $L_d$ are holomorphic on one neighbourhood of $u_a$: on a punctured neighbourhood $L_d$ is the monic operator
of $d$ WKB series with distinct leading exponents, and each coefficient extends to $u_a$. The leading symbol of $L_d$ is $B_R\cdot A_R$,
and the resultant of the two factors does not vanish at $u_a$. By \cref{lem:hensel},
$L_d=Q'L'$ with $L'$ monic of order $2|R|$, with coefficients in $\mathcal O_{u_a}[[\hb]]$ and leading symbol $A_R$, and $L'$ annihilates
the series $\psi_{D_p}(o)$, $o\in I(u)$, because $B_R(y(o))\ne0$ for these $o$. So $L'$ is their monic operator.
\end{proof}

\paragraph{The points with $Z=0$.} By \cref{cor:P-all}(3) and \cref{lem:shape}, the cofactor $(xy+1)^{e_1}$ of the symbol of
$P'_p$ can vanish on the finite fibres of $C_p$ only where $Z=0$ or $x=\pm1$, and the points of $C'_p$ with $Z=0$ and $c$ finite are the zeros of $\mathsf N_p$. At these
points the Wick expansion in the variables $(\kappa,\mu)$ is singular, because $\det H$ vanishes
there by \eqref{eq:tw-S1}. The singularity disappears in the variable $Z=e^\kappa$.

\begin{lemma}[the points with $Z=0$]\label{lem:Z0}
Let $\varsigma_0$ be a zero of $\mathsf N_p$. Then $S^{\rm sad}_k$ is regular at $\varsigma_0$ for every $k\ge2$.
\end{lemma}

\begin{proof}
\emph{Step 1: the formal summand near $Z=0$.} Let $\phi(t)=\log(c-e^t-e^{-t})$. Since $c-Z-Z^{-1}=-Z^{-1}(1-cZ+Z^2)$, we have
\[ \phi(\kappa)=-\kappa+i\pi+\log\big(1-cZ+Z^2\big),\qquad Z=e^\kappa . \]
So $\phi'(\kappa)+1=Z\partial_Z\log(1-cZ+Z^2)$ and all higher derivatives of $\phi$ are analytic functions of $Z$ near $Z=0$.
Integrating,
\[ \int_0^\kappa\phi=-\frac{\kappa^2}2+i\pi\kappa+\Lambda(Z),\qquad\Lambda(Z)=\int^Z\frac{\log(1-cs+s^2)}s\,ds, \]
where $\Lambda$ is analytic near $Z=0$, up to an additive constant, because $\log(1-cs+s^2)/s$ is analytic at $s=0$. The function
$\lambda(z)$ of \cref{sec:summand} is a formal series in $\hb$ whose coefficients are analytic functions of $e^z$ near $e^z=0$. We insert
these expansions into the formal summand of \cref{def:tw-T}: the Euler--Maclaurin series $T_0$ of $t_k(x)$, with exponent
$\hb^{-1}\int_0^\kappa\phi+\frac12\phi(\kappa)+O(\hb)$, times the factor $\mathcal S$. Three cancellations occur. The term $-\frac{\kappa^2}{2\hb}$ from $\int_0^\kappa\phi$ cancels
against $+\frac{\kappa^2}{2\hb}$ in $\mathcal S$. The two terms $\frac{i\pi\kappa}\hb$, one from each factor, add up to
$\frac{2\pi i\kappa}\hb$. The terms linear in $\kappa$ at order $\hb^0$ are $-\frac\kappa2$ from $\frac12\phi(\kappa)$ and
$\frac{3\kappa}2$ from $\mathcal S$, and they add up to $\kappa$. All remaining terms are analytic in $Z$ near $0$, and in $\mu$ where
$W^2\ne1$. So
\[ \mathcal T=e^{2\pi i\kappa/\hb}\;e^{\widetilde\Phi(Z,\mu)/\hb}\;Z\,\widetilde A(Z,\mu;\hb), \]
where $\widetilde\Phi$ and the coefficients of $\widetilde A$ are analytic near $\{Z=0\}\times\{\mu:\ W^2\ne1\}$, for $c\ne2$. The
first factor is one of the factors allowed in \cref{sec:crit}: it is invariant under the shifts by $\hb$, and we drop it. In the
variables $(Z,\mu)$ the integrand becomes $e^{\widetilde\Phi/\hb}\widetilde A\,dZ\,d\mu$, since $d\kappa=dZ/Z$.

\emph{Step 2: change of variables.} By \cref{def:fl}, the formal saddle expansion is the asymptotic expansion of an integral over a
small chain through the critical point. It is therefore unchanged, up to a sign, by a holomorphic change of the integration
variables. Hence, at points of $C'_p$ near $\varsigma_0$ and different from it, $\Psi_{\rm sad}$ is the formal saddle expansion of
$e^{\widetilde\Phi/\hb}\widetilde A$ in the variables $(Z,\mu)$. The critical point is $(Z,\mu)=(Z(\varsigma),\log W)$. It depends
analytically on $\varsigma$ near $\varsigma_0$, where $Z=0$ and $W^2\ne1$; the latter because $\varsigma_0\in\,]{-2},2[$.

\emph{Step 3: the Hessian.} Since $\partial_\kappa=Z\partial_Z$, we have $\partial_\kappa^2=Z^2\partial_Z^2+Z\partial_Z$, and at the
critical point, where $\partial_Z\widetilde\Phi=0$, the Hessian $H$ in $(\kappa,\mu)$ and the Hessian $\widetilde H$ in $(Z,\mu)$ are
related by $\det H=Z^2\det\widetilde H$. By \eqref{eq:tw-S1} and $Z=\mathsf N_p/\mathsf N_{p-1}$,
\[ \det\widetilde H=\frac{\det H}{Z^2}=-c'(\varsigma)\,(\varsigma+2)\,\mathsf N_{p-1}^3\,\mathsf M_p . \]
This does not vanish at $\varsigma_0$: $c'(\varsigma_0)\ne0$ because $\varsigma_0$ is not a ramification point
(\cref{thm:tw-ram}(5)) nor a pole of $c$,
$\varsigma_0+2\ne0$ because the zeros of $\mathsf N_p$ lie in $]{-2},2[$, and $\mathsf N_{p-1}\mathsf M_p(\varsigma_0)\ne0$ because
$\mathsf N_p$ is coprime to $\mathsf N_{p-1}\mathsf M_p$.

\emph{Step 4: conclusion.} The critical point is non-degenerate at $\varsigma_0$ as well, so the coefficients of the expansion in
$(Z,\mu)$ are analytic at $\varsigma_0$. The leading one is $\widetilde A(0,\mu;0)\det(-\widetilde H)^{-1/2}$, and it is nonzero,
because near $\varsigma_0$ it equals $e^{S^{\rm sad}_1}$ up to a nonzero constant factor, and $e^{-2S^{\rm sad}_1}$ is finite and nonzero at $\varsigma_0$ by
\eqref{eq:tw-S1}: there $c'\ne0$, $c=\varsigma_0-1\ne2$ by \cref{prop:tw-curve}(4), and $\mathsf N_{p-1}\mathsf M_p\ne0$. Taking the
logarithm of a series whose leading coefficient is analytic and nonzero, and whose other coefficients are analytic, we find that
the $S^{\rm sad}_k$, $k\ge2$, are analytic at $\varsigma_0$.
\end{proof}

\subsection{Proof of the main theorem}\label{sec:tw-proof}
We now assemble the Liouville argument and transfer the result to the A-polynomial curve. By induction on $k$, the difference
$\Delta=j^{D_p}_{k-1}-S^{\rm sad}_k$ is a rational function on $\mathbb P^1_\varsigma$, and we show that it has no poles. At the
ramification points this follows from the comparison of the two monic operators of \cref{prop:tw-branch}. The regularity results of
\cref{sec:inf} exclude poles at the ideal points, and the Wick expansion, \cref{lem:Z0} and the WKB recursion of $P'_p$ exclude them
elsewhere.

\begin{theorem}[$\Ahat$--TR for twist knots]\label{thm:tw-main}
Let $p\in\Z\setminus\{0,1\}$, let $D_p$ be the divisor \eqref{eq:tw-D}, let $\omega'_{g,n}$ be the correlators of the spectral curve
$(C'_p,c,y',d\varsigma_1d\varsigma_2/(\varsigma_1-\varsigma_2)^2)$ of \cref{sec:TR}, and let
\[
	\psi_{D_p}=\exp\Big(\hb^{-1}S_0+S_1+\sum_{\chi\ge1}\hb^\chi j^{D_p}_\chi\Big),\qquad \partial_uS_0=\log y,\quad
	S_1=-\frac12\log\big(c'(\varsigma)\,(c-2)\,\mathsf N_{p-1}\mathsf M_p\big).
\]
Then:
\begin{enumerate}
\item $S^{\rm sad}_1=S_1+\mathrm{const}$ and $S^{\rm sad}_k=j^{D_p}_{k-1}+\mathrm{const}_k$ for all $k\ge2$. Hence, if $S_0$ is the
$\hb^{-1}$ term of $\Psi_{\rm sad}$ and the square root in $e^{S_1}$ is chosen as in $\Psi_{\rm sad}$, then
$\psi_{D_p}=C(\hb)\,\Psi_{\rm sad}$ on each sheet of $c$, with a series $C(\hb)\in\C[[\hb]]$ that does not depend on the point: the
formal saddle expansion of Masbaum's sum is the genus-$0$ TR wave function of its critical curve, with base divisor $D_p$.
\item Every operator in $\Q(q,x)\langle\widehat E\rangle$ that annihilates $\Psi_{\rm sad}$ on the $d$ sheets annihilates $\psi_{D_p}$. This holds
for the operator $P'_p$ of \cref{cor:P-all}, for every operator satisfying an identity \eqref{eq:tel} with certificates as in
\cref{thm:B1gen}, and for the minimal recurrence of $J_n(K_p)$, by the AJ conjecture for $K_p$ (\cref{rem:AJ}).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 0: the induction.} By \cref{lem:sad-rational} and \cref{prop:tw-curve}(5), $e^{2S^{\rm sad}_1}$ is a constant times
$e^{2S_1}$, so $S^{\rm sad}_1=S_1+\mathrm{const}$ on each sheet, for a suitable choice of the square root in $e^{S_1}$. The $\hb^{-1}$
terms of $\psi_{D_p}$ and $\Psi_{\rm sad}$ are primitives of the same form $\log y\,du$, and we take them equal. Let $k\ge2$ and suppose that
$S^{\rm sad}_m-j^{D_p}_{m-1}$ is constant for $2\le m<k$. Put
\[
	\Delta=j^{D_p}_{k-1}-S^{\rm sad}_k,\qquad \delta=\partial_u\Delta .
\]
The function $\Delta$ is rational on $C'_p$, by \cref{lem:sad-rational} and because the $j^{D_p}_\chi$ are rational on $C'_p$, and on
every sheet of $c$
\begin{equation}\label{eq:tw-logdiff}
	\log\psi_{D_p}-\log\Psi_{\rm sad}=\mathrm{const}(\hb)+\hb^{k-1}\Delta+O(\hb^k),
\end{equation}
with a term $\mathrm{const}(\hb)$ that does not depend on $u$. We show that $\Delta$ has no poles on $C'_p$.

\emph{Step 1: regularity at the branch values.} Let $a$ be a ramification point of $c$, and let $b=c(a)$, $R$, $u_a$ and $I(u)$ be as in
\cref{prop:tw-branch}. Let $L_1$ be the monic operator of the series $\psi_{D_p}(o)$, $o\in I(u)$, and $L_2$ that of the series
$\Psi_{\rm sad}(o)$, $o\in I(u)$. By \cref{prop:tw-branch} both have coefficients in $\mathcal O_{u_a}[[\hb]]$.

\emph{Step 2: the first difference.} By \eqref{eq:tw-logdiff}, \cref{lem:first-diff} applies to these two families, on a simply
connected subset of a punctured neighbourhood of $u_a$. It gives $L_1-L_2=\hb^k\mathcal A(\widehat E)+O(\hb^{k+1})$, where $\mathcal A(Y)$ is a
polynomial in $Y$ whose coefficients are analytic at $u_a$ by Step~1, and by \eqref{eq:S-delta}
\[
	\delta(o)=-\frac{\mathcal A\big(y(o)\big)}{y(o)\prod_{o'\in I(u),\,o'\ne o}\big(y(o)-y(o')\big)}\qquad\text{for }o\in I(u).
\]

\emph{Step 3: ramification points.} Let $\zeta$ be a local coordinate on $C'_p$ at $a$ with $c-b\propto\zeta^2$, and let $o$ be a point of
$I(u)$ near $a$. The numerator $\mathcal A(y(o))$ is analytic in $\zeta$. The denominator has a simple zero in $\zeta$: the factor in which
$o'$ is the other point near $a$ has a simple zero because $dy\ne0$ at $a$ (\cref{thm:tw-ram}(3)), the other factors tend to
$y(a)-y(a')\ne0$ for a point $a'\ne a$ of the fibre over $b$ (\cref{thm:tw-ram}(4)), and $y(a)\ne0$ by \cref{lem:tw-infty}(1). So
$\delta=O(\zeta^{-1})$. If $\Delta$ had a pole of order $n\ge1$ at $a$, then $\delta=(x-x^{-1})\,\partial_c\Delta$ would have a pole of
order $n+2$, since $\partial_c\propto\zeta^{-1}\partial_\zeta$ and $x-x^{-1}\ne0$ at $a$. So $\Delta$ is regular at the ramification points.

\emph{Step 4: the ideal points.} At the points of $C'_p$ over $c=\infty$, the functions $S^{\rm sad}_k$, $k\ge2$, are regular by
\cref{prop:T2prime}(3), and the $j^{D_p}_\chi$ are regular because the $\omega'_{g,n}$ have poles only at the ramification points. So
$\Delta$ is regular there.

\emph{Step 5: all other points.} Let $o$ be a point of $C'_p$ which is neither a ramification point nor a pole of $c$. The
$j^{D_p}_\chi$ are regular at $o$, and we show that the $S^{\rm sad}_k$, $k\ge2$, are regular at $o$. There are three cases.

If $o$ is not in the image of $\mathfrak B$, this holds because $S^{\rm sad}_k$ is a rational function of $(c,Z,W)$ that is regular on
$\mathcal V_0\setminus\mathfrak B$ (\cref{sec:crit}). By \cref{prop:tw-curve}(6), the remaining points are the zeros of $\mathsf N_p$ and
the points $\varsigma=\pm2$.

If $o$ is a zero of $\mathsf N_p$, we apply \cref{lem:Z0}.

If $\varsigma(o)=\pm2$, then $c(o)\ne\pm2$ and $Z(o)\ne0$, by \cref{prop:tw-curve}(4) and its proof. So $u$ is a local coordinate at $o$
(because $c$ is one and $dc/du=x-x^{-1}\ne0$), the $\hb$-coefficients of the coefficients of $P'_p$ are holomorphic there since
$x\notin\{0,\pm1\}$, $y$ is holomorphic and nonzero (\cref{lem:tw-infty}(1)), and on the sheet through $o$
\[
	y\,\partial_y\sigma(P'_p)=w(x)\,y_i\,(xy_i+1)^{e_1}\prod_{l\ne i}(y_i-y_l)\ne0,
\]
by \cref{cor:P-all}(3) and \cref{lem:shape}(3), where $y_i=y(o)$ and the $y_l$, $l\ne i$, are the values of $y$ at the other points over
$c(o)$, with multiplicity. Indeed $w(x)\ne0$, $xy_i\ne-1$ (as $Z\ne0$ and $x\ne\pm1$), and $y_l\ne y_i$ for $l\ne i$ by
\cref{thm:tw-ram}(4), because $o$ is not a ramification point. By \cref{lem:wkb}(2), applied to $P'_p$ and the saddle series, the
$\partial_uS^{\rm sad}_N$ are holomorphic at $o$, and a rational function on $C'_p$ whose $u$-derivative is holomorphic at a point where
$u$ is a local coordinate has no pole there.

\emph{Conclusion.} By Steps 3, 4 and 5, $\Delta$ is a rational function on $C'_p\cong\mathbb P^1$ without poles, hence constant. Induction on
$k$ proves the first statement of (1). With $S_0$ and the square root in $e^{S_1}$ chosen as in $\Psi_{\rm sad}$, we get
$\psi_{D_p}=C(\hb)\,\Psi_{\rm sad}$ with $C(\hb)=\exp\big(-\sum_{k\ge1}\hb^{k-1}\mathrm{const}_k\big)$, where
$\mathrm{const}_1=S^{\rm sad}_1-S_1$. These constants do not depend on the point, because $e^{2S^{\rm sad}_1}$, $e^{2S_1}$, and
$S^{\rm sad}_k$, $j^{D_p}_{k-1}$ for $k\ge2$ are functions on $C'_p$.

For (2), an operator that annihilates $\Psi_{\rm sad}$ annihilates $C(\hb)\Psi_{\rm sad}=\psi_{D_p}$. The operator $P'_p$ annihilates
$\Psi_{\rm sad}$ by \cref{cor:P-all}(2), and the telescoping operators do so by \cref{thm:B1gen}. For the minimal recurrence we apply
\cref{cor:minimal} to $P'_p$: its symbol contains the equation of $C_p$ exactly once, by \cref{cor:P-all}(3), because $C_p$ is irreducible
(\cref{thm:tw-ram}(2)), $\prod_i(y-y_i)$ is the minimal polynomial of $y$ over $\C(x)$ (\cref{thm:tw-ram}(4)), and $xy+1$ does not vanish
identically on $C_p$. The two hypotheses of the last statement of \cref{cor:minimal}, that $P'_pJ=b$ holds on $\Z$ outside a finite set
and that the symbol of the minimal recurrence vanishes on $C_p$, are verified in \cref{rem:AJ}.
\end{proof}

For $p=-1$ the sum \eqref{eq:masbaum} is Habiro's formula for $4_1$, and \cref{thm:tw-main}(2) applies to the operator
$\Ahat_{4_1}$ of \eqref{eq:Ahat41}. The base divisor is $D_{-1}=\frac12[Z=0]+\frac12[Z=\infty]$; see \cref{rem:41-base}.

To compare with the formulation of \cref{sec:BE}: since $g(C'_p)=0$, there is no characteristic and no divisor $E$, and the wave
function of \cref{def:psi} with base divisor $D_p$ is a constant multiple of $\psi_{D_p}$ of \cref{thm:tw-main} (\cref{rem:psi-g0}). The ideal points of
$C'_p$ are simple poles of $c$ (\cref{prop:tw-curve}(3)), so no Bessel vertex occurs.

\begin{theorem}[the Borot--Eynard conjecture for twist knots]\label{thm:twist-BE}
Let $p\in\Z\setminus\{0,1\}$ and $K=K_p$. Then:
\begin{enumerate}
\item Every operator of \cref{thm:tw-main}(2) annihilates $\psi_{D_p}$ and the non-perturbative wave function $\mathcal J_{K_p}$ of
\cref{def:J} on the A-polynomial curve $C_p$, which has genus $d-1$, with the lifted base divisor.
\item \Cref{conj:BE} holds for $K_p$ and the recurrences in (1) satisfying its symbol hypothesis, with $D_{K_p}$ replaced by the one-loop divisor $D_p$ of \eqref{eq:tw-DK}.
\item $D_p=D_{K_p}$ (\cref{prop:tw-torsion}), so \cref{conj:BE} holds for $K_p$ as stated.
\end{enumerate}
\end{theorem}

\begin{proof}
The hypotheses (H1)--(H3) hold by \cref{lem:tw-H}, and $C_p$ is the A-polynomial curve by \cref{prop:tw-Apoly}; so \cref{thm:reduction} and
\cref{thm:tw-main} give (1). For (2), by \cref{rem:psi-g0} and \cref{lem:02D}, $\psi'_{D_p}$ is a constant multiple of $\psi_{D_p}$ of
\cref{thm:tw-main}, including the factor $(c-2)^{-1/2}$. For a recurrence whose symbol contains the geometric factor exactly once,
\cref{lem:wkb} gives uniqueness up to a constant on each sheet for a fixed $S_0$. Thus the coefficients of the logarithm beyond
order $\hb^0$ are regular at the simple poles of $c$ by Step~4 of the proof of \cref{thm:tw-main}.

For completeness, every homogeneous recurrence is a left multiple of the minimal one, which annihilates $\psi_{D_p}$ by
\cref{thm:tw-main}(2). If $PJ=b\ne0$ with $b\in\Q(q,x)$, then $(\widehat E-1)b^{-1}P$ is homogeneous. Since the symbol of
$(\widehat E-1)b^{-1}$ does not vanish identically on $C_p$, \cref{prop:factor} gives $P\psi_{D_p}=0$ as well.
This covers all the recurrences of \cref{conj:BE} in the convention of \cref{rem:AJ}. Now (3) follows from (2) and \cref{prop:tw-torsion}.
\end{proof}

In particular \cref{conj:support} and the one-loop formula of \cref{conj:oneloop} for the recurrences above and Masbaum's sum
hold for every $K_p$ considered here. \Cref{thm:Apoly} below gives a direct proof of (1) in
Borot and Eynard's form of the wave function.

None of this has been refereed. Computer calculations enter at two places: the identities behind \cref{prop:tw-Apoly} (exact,
independent of $p$) and the exact grid computation behind \cref{prop:tw-torsion}. The other steps, including the ramification of $c$ (\cref{thm:tw-ram}) and the blocks of $P'_p$ at $x=\infty$
(\cref{prop:slope0,prop:T2prime}), are proved for all $p$ by hand.

\subsection{Borot and Eynard's wave function, and examples}\label{sec:Apoly}
In this subsection we write the wave function on $C_p$ in the form used by Borot and Eynard, with the base point replaced by the lift of
$D_p$, and check \cref{thm:twist-BE}(1) directly from the quotient theorem. We then show that for $5_2$ the base divisor cannot be replaced
by a single base point, and we list the data of the first examples.

\subsubsection{The averaged wave function}\label{sec:JD}
We use the non-perturbative correlators $\omega^{\rm np}_{g,n}$ of $C_p$ of \cref{def:Kchi}, built with the theta characteristic $\chi$ of
\cref{prop:char}, which separates the Weierstrass points over $x=1$ from those over $x=-1$. Recall that $\tilde I_p$ below is a sum of
integrals of each argument, and that the integrals of the $\omega^{\rm np}_{g,n}$ are taken leg by leg. Here
$\omega^{\rm np}_{g,n}=[\hb^{2g-2+n}]\omega^{\rm np}_n$ for $g\in\Z$, $n\ge1$. This notation is only used to extract coefficients.
The other powers in $\omega^{\rm np}_n$ vanish after the trace to the genus-zero quotient by \cref{thm:quot}.

\begin{definition}[averaged wave function]\label{def:JD}
Let $D_p=\sum_iw_i[o_i]$, and let $\tilde o_i\in C_p$ be the point over $o_i$ with $x=\infty$. Let $p\in C_p$, and for each $i$ choose a
path $\gamma_i$ from $\tilde o_i$ to $p$ that avoids the ramification points of $x$. Put
\[
	\ell_p=\sum_iw_i\int_{\gamma_i},\qquad
	\iota^*\ell_p=\sum_iw_i\int_{\iota\circ\gamma_i},\qquad
	\tilde I_p=\ell_p+\iota^*\ell_p .
\]
So the integrals in $\iota^*\ell_p$ run from $\iota\tilde o_i$ to $\iota p$, along the image under $\iota$ of the path used in $\ell_p$. Put
\[
	\mathcal J_{D_p}(p)=\exp\Big(\hb^{-1}S_0+S_1+\frac12\sum_{2g-2+n\ge1}\frac{\hb^{2g-2+n}}{n!}\,\omega^{\rm np}_{g,n}(\tilde I_p,\dots,\tilde I_p)\Big),
\]
with $S_0$ and $S_1$ as in \cref{thm:tw-main}, pulled back to $C_p$.
\end{definition}

The convention on the paths matters. The curve $C_p$ has genus $d-1$, and the $\omega^{\rm np}_{g,n}$ can have nonzero periods: their
terms with $\mathfrak B$-periods contain the holomorphic differentials $\eta_j$ of \cref{sec:theta}. If the paths in $\iota^*\ell_p$
were chosen independently of those in $\ell_p$, then $\mathcal J_{D_p}$ would be defined only up to these periods. With the convention,
$\mathcal J_{D_p}$ does not depend on the choice of the paths $\gamma_i$; we show this in the proof of \cref{thm:Apoly}.

For a single base point $o$, the functional $\int_o^p+\int_{\iota o}^{\iota p}$, with paths related by $\iota$ as above, is the one of Borot and Eynard's formula \cite[(133)]{BE},
$\mathcal J=\psi^{[2|2]}(p,o;\iota p,\iota o)^{1/2}$. So $\mathcal J_{D_p}$ is their wave function with the base point replaced by the lift of
the divisor $D_p$, and with the undetermined $\hb^0$ term replaced by the WKB value $S_1$.

\begin{theorem}[$\Ahat$--TR on the A-polynomial curve]\label{thm:Apoly}
Let $p\in\Z\setminus\{0,1\}$. Then $\mathcal J_{D_p}=\psi_{D_p}\circ\pi$, and every operator that annihilates the saddle expansion of
Masbaum's sum, in particular every operator of \cref{thm:tw-main}(2), annihilates $\mathcal J_{D_p}$ to all orders in $\hb$.
\end{theorem}

\begin{proof}
Let $\varphi$ be a meromorphic differential on $C_p$ and $\gamma$ a path on $C_p$ that avoids its poles. Since
$\varphi+\iota^*\varphi=\pi^*\pi_*\varphi$, we have
\[
	\int_\gamma\varphi+\int_{\iota\circ\gamma}\varphi=\int_\gamma\big(\varphi+\iota^*\varphi\big)=\int_{\pi\circ\gamma}\pi_*\varphi .
\]
Summing with the weights $w_i$, we get $\tilde I_p(\varphi)=\sum_iw_i\int_{\pi\circ\gamma_i}\pi_*\varphi$, where $\pi\circ\gamma_i$ is a path on
$C'_p$ from $o_i$ to $\pi p$. We apply this in each of the $n$ variables. By \cref{thm:quot}, which holds for $C_p$ by \cref{lem:tw-H},
$\pi_*\omega^{\rm np}_{g,n}=2\omega'_{g,n}$. The $\omega'_{g,n}$ are meromorphic on $(C'_p)^n$, with $C'_p\cong\mathbb P^1$, and they have
no residues, so they have single-valued primitives in each variable. Hence their integrals along the paths $\pi\circ\gamma_i$ depend only on
the end points, and
\[
	\omega^{\rm np}_{g,n}\big(\tilde I_p,\dots,\tilde I_p\big)=2\int_{D_p}^{\pi p}\!\!\cdots\!\int_{D_p}^{\pi p}\omega'_{g,n} .
\]
In particular the left-hand side does not depend on the choice of the paths $\gamma_i$. The integrals on the right are finite, because the $\omega'_{g,n}$ have poles only at the ramification points of $c$, whereas the $o_i$ lie
over $c=\infty$; so the left-hand side is well defined. We take the sum over $2g-2+n=\chi$, with $g$ running over all integers. The
terms with $g<0$ vanish, because $\omega'_{g,n}=0$ for $g<0$, so it does not matter whether \cref{def:JD} includes them. The factor $2$ cancels the factor
$\frac12$ in \cref{def:JD}, and the $\hb^\chi$ term of $\log\mathcal J_{D_p}$ is $j^{D_p}_\chi(\pi p)$ for $\chi\ge1$. The terms of order
$\hb^{-1}$ and $\hb^0$ are $S_0$ and $S_1$ in both series. So $\mathcal J_{D_p}=\psi_{D_p}\circ\pi$. An operator in $x$ acts on
$\mathcal J_{D_p}$ at a point $p$ of $C_p$ over $x$ as it acts on $\psi_{D_p}$ at the point $\pi(p)$ of $C'_p$ over $c=x+x^{-1}$, so
\cref{thm:tw-main}(2) gives the second statement.
\end{proof}

\subsubsection{The knot \texorpdfstring{$5_2$}{5\_2}: no single base point}\label{sec:nobase}
For $5_2=K_2$ we show that the base divisor cannot be replaced by a single base point. It is convenient to use the coordinate
$r=1/(1-\varsigma)$ on $C'_2$, in which
\[
	Z=1+r-\frac1r,\qquad c=\frac{r^3+r^2-2r+1}{r(r-1)},\qquad D_2=\tfrac12[r=1]+\tfrac12[r=\infty],
\]
and the four ramification points of $c$ are the roots of $r^4-2r^3+r^2-2r+1$. The three poles of $c$ are $r=0,1,\infty$, where
$y\sim-x^5$, $x^0$ and $x^2$; in the variables $x=M^2$, $y=L$ they are the ideal points of boundary slopes $10$, $0$ and $4$. So $D_2$ is the
average of the ideal points of slopes $0$ and $4$.

\begin{proposition}[no single base point]\label{prop:nobase}
Let $o'\in C'_2$ be any point, and let $j^{o'}_1$ be the $\hb^1$ coefficient of the TR wave function of $C'_2$ with the single base point
$o'$, with finite parts if $o'$ is a branch point. Then $j^{o'}_1-S^{\rm sad}_2$ is not constant. Hence no series
\[ \exp\big(\hb^{-1}S_0+s_1+\hb\,j^{o'}_1+\cdots\big), \]
with any $\hb^0$ term $s_1$, is annihilated by $P'_2$, or by any other operator that annihilates $\Psi_{\rm sad}$ and whose symbol contains the
equation of $C_2$ exactly once.
\end{proposition}

\begin{proof}
\emph{Reduction to the first claim.} Let $P$ be such an operator. A formal WKB solution of $P\Psi=0$ on a given sheet is unique up to a constant factor, by
\cref{lem:wkb}(1), since $y\,\partial_y\sigma(P)$ does not vanish identically on $C_2$. So a series as in the statement that is
annihilated by $P$ would have
\[ j^{o'}_1=S^{\rm sad}_2+\mathrm{const}=j^D_1+\mathrm{const}, \]
by \cref{thm:tw-main}. It therefore suffices to show that $j^{o'}_1-j^D_1$ is not constant.

\emph{The difference of the two normalisations.} For a branch point $a$, let $d\xi_{a,1}$ be the form with a double pole at $a$; in the
coordinate $r$ it is a multiple of $dr/(r-a)^2$. We have
\[ \omega'_{0,3}=\sum_a\gamma_a\,d\xi_{a,1}^{\otimes3}\qquad\text{with all }\gamma_a\ne0, \]
and $\omega'_{1,1}$ is a linear combination of the $d\xi_{a,1}$ and $d\xi_{a,3}$. Let $\Xi^D_a$ and $\Xi^{o'}_a$ be the primitives of
$d\xi_{a,1}$ normalised by $D$ and by $o'$; they differ by a constant, $\Xi^{o'}_a=\Xi^D_a+\nu_a$. Since $j_1=\frac1{3!}\omega'_{0,3}(I^3)+\omega'_{1,1}(I)$
for the respective functional $I$, and the primitives in $\omega'_{1,1}(I)$ change only by constants,
\[ j^{o'}_1-j^D_1=\mathrm{const}+\sum_a\frac{\gamma_a}6\Big(\big(\Xi^D_a+\nu_a\big)^3-\big(\Xi^D_a\big)^3\Big)
=\mathrm{const}+\sum_a\frac{\gamma_a}6\big(3\nu_a(\Xi^D_a)^2+3\nu_a^2\,\Xi^D_a\big). \]
The function $\Xi^D_a$ has a simple pole at $a$ and is analytic at the other branch points. So the right-hand side has a double pole at
every $a$ with $\nu_a\ne0$, with coefficient proportional to $\gamma_a\nu_a$. If $j^{o'}_1-j^D_1$ were constant, all $\nu_a$ would vanish.

\emph{The $\nu_a$ cannot all vanish.} With $d\xi_{a,1}=dr/(r-a)^2$, the primitive normalised by $D$ (zero mean over $r=1,\infty$) is
\[ \Xi^D_a=-\Big(\frac1{r-a}-\frac1{2(1-a)}\Big), \]
whose only zero is $r=2-a$. For $o'\ne a$ we have $\nu_a=-\Xi^D_a(o')$, so $\nu_a=0$ forces $o'=2-a$. This equation determines $a$, so it
holds for at most one branch point. On the other hand, $o'$ coincides with at most one of the four branch points, so $\nu_a=0$ would
have to hold for at least three of them. This contradiction proves the proposition.
\end{proof}

\begin{remark}[the figure-eight knot]\label{rem:41-base}
For $4_1$ the map $c=Z+Z^{-1}+1$ has degree $2$. Its deck involution $\sigma\colon Z\mapsto Z^{-1}$ exchanges the two poles $Z=0$ and
$Z=\infty$ of $c$ and fixes the two ramification points $Z=\pm1$. Since $c$ has degree $2$, every $\omega'_{g,n}$ with $2g-2+n\ge1$ is odd
under $\sigma$ in each variable: the sum of $\omega'_{g,n}$ over the two points of a fibre of $c$ is a meromorphic differential on the
$c$-line, holomorphic at the branch values by the linear loop equation and without other poles, hence zero. For a differential $\eta$
with $\sigma^*\eta=-\eta$ we have $\int_\infty^p\eta=\int_0^{\sigma p}\sigma^*\eta=-\int_0^{\sigma p}\eta$, and therefore
\[
	\int_{D_{-1}}^p\eta=\frac12\int_0^p\eta+\frac12\int_\infty^p\eta=\frac12\int_{\sigma p}^p\eta .
\]
This is the primitive of $\eta$ that is odd under $\sigma$, that is, the primitive from a ramification point with its divergent constant
removed. So for $4_1$ the base divisor $D_{-1}$ gives the same terms $j^{D}_\chi$ as Borot and Eynard's base point at a branch point, taken
with finite parts, and no modification of the base point is needed. For $5_2$ this coincidence is not available, and for
$p\notin\{-1,2\}$ the divisor $D_p$ has a negative weight. The divisor $D_2$ omits the ideal point of slope $10$, at which the outer
saddle $Z$ meets the upper end $k=n$ of the outer sum ($Z\sim x$).
\end{remark}

\subsubsection{Examples}\label{sec:examples}
\Cref{tab:examples} lists the data of \cref{thm:tw-main} for the first five twist knots after $4_1$. Here $[P=0]$ denotes the sum of the zeros
of a polynomial $P$, and $c=\varsigma+1/(\mathsf N_{p-1}\mathsf M_p)$, $Z=\mathsf N_p/\mathsf N_{p-1}$.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{lllll}
\toprule
knot & $p$ & $d$ & $\mathsf N_{p-1}\mathsf M_p$ & $D_p$\\
\midrule
$5_2$ & $2$ & $3$ & $-\varsigma(\varsigma-1)$ & $\frac12[\varsigma=0]+\frac12[\varsigma=1]$\\
$6_1$ & $-2$ & $4$ & $\varsigma(\varsigma^2-\varsigma-1)$ & $\frac12[\varsigma=0]+\frac12[\varsigma^2-\varsigma-1=0]-\frac12[\varsigma=\infty]$\\
$7_2$ & $3$ & $5$ & $-(\varsigma^2-1)(\varsigma^2-\varsigma-1)$ & $\frac12[\varsigma^2=1]+\frac12[\varsigma^2-\varsigma-1=0]-[\varsigma=\infty]$\\
$8_1$ & $-3$ & $6$ & $(\varsigma^2-1)(\varsigma^3-\varsigma^2-2\varsigma+1)$ &
$\frac12[\varsigma^2=1]+\frac12[\varsigma^3-\varsigma^2-2\varsigma+1=0]-\frac32[\varsigma=\infty]$\\
$9_2$ & $4$ & $7$ & $-(\varsigma^3-2\varsigma)(\varsigma^3-\varsigma^2-2\varsigma+1)$ &
$\frac12[\varsigma^3=2\varsigma]+\frac12[\varsigma^3-\varsigma^2-2\varsigma+1=0]-2[\varsigma=\infty]$\\
\bottomrule
\end{tabular}
\caption{The first examples. The degree of $c$ is $d$, and $C_p$ has genus $d-1$.}
\label{tab:examples}
\end{table}

For instance, for $6_1$,
\[
	c=\frac{(\varsigma-1)(\varsigma^3-\varsigma-1)}{\varsigma\,(\varsigma^2-\varsigma-1)},\qquad Z=\frac{\varsigma-1}{\varsigma^2-\varsigma-1},
\]
and for $7_2$,
\[
	c=\frac{\varsigma^5-\varsigma^4-2\varsigma^3+\varsigma^2+\varsigma-1}{(\varsigma^2-1)(\varsigma^2-\varsigma-1)},\qquad
	Z=\frac{\varsigma^3-\varsigma^2-2\varsigma+1}{\varsigma^2-\varsigma-1}.
\]
For these knots the conclusion of \cref{thm:tw-main}(1) was also checked directly, by comparing genus-zero TR with the Wick expansion of
Masbaum's sum at several points (\cref{app:checks}).

For the figure-eight knot, $p=-1$, everything can be written in closed form. The function $Z=1/(\varsigma-1)$ is a coordinate on $C'_{-1}$,
\[
	c=1+Z+Z^{-1},\qquad D_{-1}=\tfrac12[Z=0]+\tfrac12[Z=\infty],
\]
and $dc$ vanishes at $Z=\pm1$. Masbaum's formula is Habiro's sum $J_n(4_1)=\sum_{k\ge0}t_k(x)$, and the first coefficient of its formal
saddle-point expansion beyond one loop is
\[
	S^{\rm sad}_2=j^{D_{-1}}_1=\frac{Z^6+2Z^5-Z^4+16Z^3-Z^2+2Z+1}{24\,(Z^2-1)^3} .
\]
The two sides are computed independently: the left one from the Gaussian integral, with the Euler--Maclaurin corrections of the
product $t_k$, and the right one from the residues of $\omega'_{0,3}$ and $\omega'_{1,1}$ at $Z=\pm1$ (\texttt{saddle41.wl},
\texttt{c1tr.wl}). The function has poles of order three at the two zeros of $dc$, is regular at the ideal points $Z=0,\infty$, and
changes sign under $Z\mapsto Z^{-1}$.

\section{The odd double twist knots \texorpdfstring{$K(2,p)$}{K(2,p)}}\label{sec:dt}

In this section we prove \cref{conj:BE} for the odd double twist knots $K(2,p)$, $p\in\Z\setminus\{0,\pm1\}$, in the form of
\cref{thm:introD}. After the twist knots, the knots with $g(C')=0$ up to eight crossings are $6_2$, $7_3$, $7_4$, $7_7$, $8_2$ and $8_5$
(\cref{sec:BE-status}); $6_2$, $7_3$, $7_4$ and $8_2$ are double twist knots, and $6_2=K(2,2)$, $7_3=K(2,-2)$, $8_2=K(2,3)$ belong to the family studied here.

The section is organised as for the twist knots. The first three subsections construct the curves. \Cref{sec:dt-formula} recalls the
triple sum of Lovejoy and Osburn, the analogue of Masbaum's formula. \Cref{sec:dt-curve} shows that its critical curve is
$C'=\mathbb P^1_s$, with $Z=\mathsf N_p/\mathsf N_{p-1}$ as for the twist knots and $c$ with double poles at the zeros of $\mathsf M_p$, that it is
the character variety and that its double cover is the A-polynomial curve, and computes the one-loop term and the base divisor $D_{(2,p)}$.
\Cref{sec:dt-ram} proves that the other ramification is simple and that the hypotheses of the quotient theorem hold.

The next five subsections prove the conjecture on $C'$. \Cref{sec:dt-rec} constructs an operator $P'_{(2,p)}$ that annihilates the
saddle-point expansion. \Cref{sec:dt-blocks} proves regularity at the simple poles of $c$, and \cref{sec:dt-bessel} at the double poles,
where a local equation obtained from the outer sum replaces the recurrence. \Cref{sec:dt-branch} proves regularity at the branch values, and \cref{sec:dt-proof} assembles the
Liouville argument and transfers the result to $C$ (\cref{thm:dt-main,thm:dt-BE}). \Cref{sec:dt-examples} lists the first examples.

The proof follows that of \cref{thm:tw-main}; the differences are the following.
\begin{itemize}
\item \emph{The saddle side.} The summand is a product of two inner sums, of orders $|p|$ and $2$, and the product of their recurrences
gives, after the outer telescoping step, an operator $P'_{(2,p)}$ (\cref{lem:dt-shape,thm:dt-B1}). Its order exceeds $d$, and its symbol
contains, besides the equation of $C$, the abelian factor and an apparent factor.
\item \emph{Branch values.} On the TR side the regularity of genus-zero quantum curves extends to Bessel vertices by splitting them
(\cref{prop:qc0-B}). On the saddle side no recurrence is needed: the two saddles that meet at a fold are annihilated by a regular operator
of order two (\cref{lem:fold}).
\item \emph{Bessel points.} At a double pole of $c$ two sheets of $C$ have the same leading behaviour $y=1\pm\alpha\tau+\dots$, $\tau=x^{-1/2}$.
Here we take the two inner saddle expansions first. Each inner factor contains one factor $(q;q)_k$, and a division argument turns the
shift relation of the outer sum into a second-order equation with regular coefficients for the pair, whose indicial polynomial has a
double root (\cref{lem:dt-local,prop:dt-pairs}). TR with a BGW vertex satisfies an equation of the same kind (\cref{prop:bb-TR}), and a
formal Langer reduction shows that the principal parts of the two expansions agree order by order (\cref{lem:bb-langer,thm:bb}). Each of
the $|p|-1$ pairs is treated separately. The same argument gives a first-order equation at $s=2$ (\cref{prop:dt-s2}).
\item \emph{Other points.} The points with $Z=\pm2$ and the point $s=-2$, where the Wick expansion is singular, become regular after a
change of the integration variable (\cref{lem:dt-Z2,lem:dt-sm2}). So the recurrence is used only at the simple poles of $c$ other than
$s=2$.
\end{itemize}

\subsection{Double twist knots and their cyclotomic formulas}\label{sec:dt-formula}
A double twist knot is a two-bridge knot with two twist regions. We follow Lovejoy and Osburn \cite{LO1,LO2}. For $m\ge1$ and $p\ne0$
let $K(m,p)$ be the knot with $2m-1$ half-twists in one region and $2p$ in the other (the \emph{odd} family). In two-bridge notation, for
$p>0$,
\[
	K(m+1,p)=b(4mp+2p-1,\,4mp-1),\qquad K(m+1,-p)=b(4mp+2p+1,\,4mp+1).
\]
Taking $m=1$ in this display this gives $K(2,p)=b(6p-1,4p-1)$ and $K(2,-p)=b(6p+1,4p+1)$. In particular
\[
	K(2,1)=4_1,\qquad K(2,2)=6_2=b(11,7),\qquad K(2,-2)=7_3=b(13,9),\qquad K(2,3)=8_2=b(17,11).
\]
The \emph{even} family, with $2m$ and $2p$ half-twists, contains $7_4$ and $8_3$; for $m=1$ it is the family of twist knots.

Write $(a)_n=(a;q)_n=\prod_{j=0}^{n-1}(1-aq^j)$ and $(q)_n=(q;q)_n$. For $p\in\Z\setminus\{0\}$ and $m\ge1$ put
\begin{align*}
	c_{p,n}&=(q)_n\sum_{k=0}^n(-1)^kq^{\frac{k(k-1)}2+p(k^2+k)}\,\frac{1-q^{2k+1}}{(q)_{n-k}(q)_{n+k+1}},\\
	d_{m,n}&=(q)_n\sum_{k=0}^nq^{mk^2+(m-1)k}\,\frac{1-q^{2k+1}}{(q)_{n-k}(q)_{n+k+1}} .
\end{align*}
The first is the inner sum of Masbaum's formula \eqref{eq:masbaum}, up to the normalisation of its summation variable.

\begin{theorem}[Lovejoy--Osburn \cite{LO1,LO2}, after Lauridsen \cite{Lauridsen} and Walsh \cite{Walsh}]\label{thm:LO}
The normalised coloured Jones polynomials of the double twist knots are
\begin{align*}
	J_N(K^{\rm even}(m,p);q)&=\sum_{n\ge0}q^n\,(q^{1+N})_n(q^{1-N})_n\,c_{m,n}\,c_{p,n},\\
	J_N(K(m,p);q)&=q^{p(1-N^2)}\sum_{n\ge0}q^n\,(q^{1+N})_n(q^{1-N})_n\,c_{p,n}\,d_{m,n}.
\end{align*}
\end{theorem}

For $m=1$, $c_{1,n}=1$ and the first formula is Masbaum's formula for the twist knots. For the odd knots $K(2,p)$ the formula is a triple
sum over $n$ and the two inner variables.

\paragraph{The prefactor and the two framings.} Write $G_N=q^{p(1-N^2)}$ for the prefactor of \cref{thm:LO}, and
\[
	J^\flat_N\coloneqq G_N^{-1}\,J_N(K(2,p);q)=\sum_{n\ge0}q^n\,(q^{1+N})_n(q^{1-N})_n\,c_{p,n}\,d_{2,n}
\]
for the \emph{stripped} sum. With $x=q^N=e^u$ the prefactor is the function $G=\exp(p\hb-pu^2/\hb)$, and
$G(u+j\hb)/G(u)=q^{-pj^2}x^{-2pj}$. So conjugation by $G$ is an automorphism of $\Q(q,x)\langle\widehat E\rangle$,
\begin{equation}\label{eq:dt-conj}
	P=\sum_ja_j\widehat E^{\,j}\ \longmapsto\ P^G\coloneqq G\,P\,G^{-1}=\sum_ja_j\,q^{pj^2}x^{2pj}\,\widehat E^{\,j},\qquad
	\sigma(P^G)(x,y)=\sigma(P)(x,x^{2p}y) .
\end{equation}
An operator $P$ annihilates a series $\Psi$ if and only if $P^G$ annihilates $G\Psi$, and $PJ^\flat=b$ if and only if $P^GJ=G\,b$. So the
homogeneous recurrences of $J_N(K(2,p))$ are the operators $P^G$ with $P$ a homogeneous recurrence of $J^\flat$. If $PJ^\flat=b$ with a
rational function $b\ne0$, then $P_h=(\widehat E-b(qx)/b(x))\,P$ is a homogeneous recurrence of $J^\flat$, and $P_h^G$ one of
$J_N(K(2,p))$.

Throughout this section we work with the stripped sum: the formal summand, the saddle expansion $\Psi_{\rm sad}$, the function
$y=e^{\partial_uS_0}$ and the operators are those of $J^\flat$. The corresponding objects for the knot are obtained by the conjugation
\eqref{eq:dt-conj}:
\begin{center}
\begin{tabular}{lll}
 & stripped sum & knot\\\hline
sequence & $J^\flat_N$ & $J_N(K(2,p))=G_NJ^\flat_N$\\
operators & $P$ & $P^G$\\
series & $\Psi_{\rm sad}$, $\psi_{(2,p)}$ & $G\,\Psi_{\rm sad}$, $G\,\psi_{(2,p)}$\\
leading exponent & $y$ & $\tilde y\coloneqq x^{-2p}\,y$\\
longitude eigenvalue & & $L=\tilde y^{-1}$ (\cref{prop:dt-Apoly})
\end{tabular}
\end{center}
The two framings have the same topological recursion. Indeed $\log\tilde y=\log y-2pu$, and the form $-2pu\,du$ takes the same value at
the two points $z$, $\sigma_az$ near a ramification point $a$ of $c$, which have the same $x$. So $\omega_{0,1}(z)-\omega_{0,1}(\sigma_az)$,
and with it every stable correlator, the base divisor and the $\hb^0$ term, is the same for $y$ and for $\tilde y$; the same holds at the Bessel
vertices. The two wave functions differ by the factor $e^{-pu^2/\hb}$, that is, by $G$ up to a constant.

\subsection{The critical curve}\label{sec:dt-curve}
We use the polynomials $\mathsf N_j$, $\mathsf M_p$ of \cref{def:tw-N}, in a variable $s=W+W^{-1}$, and $Z=\mathsf N_p/\mathsf N_{p-1}$.
In trigonometric form, with $s=2\cos2\phi$,
\[
	\mathsf N_j=\frac{\cos((2j+1)\phi)}{\cos\phi},\qquad \mathsf M_p=-\frac{\sin(2p\phi)}{\sin2\phi}=-U_{p-1}(s/2),
\]
so the zeros of $\mathsf M_p$ are $s=2\cos(k\pi/|p|)$, $1\le k\le|p|-1$, real and simple. For $Z\ne0,1$ let $T_Z$ be the affine map
\[
	T_Z(c)=\frac{c-1-Z^2}{1-Z}.
\]
It fixes $Z+Z^{-1}$, so $T_Z(c)-Z-Z^{-1}=(c-Z-Z^{-1})/(1-Z)$. For twist knots the function $c$ on the critical curve is $T_Z(s)$
(\cref{prop:tw-curve}); we write $c_{\rm tw}=T_Z(s)$.

\begin{proposition}[the critical curve of $K(2,p)$]\label{prop:dt-curve}
Let $p\in\Z\setminus\{0,\pm1\}$. Write $X=q^n$, $W=q^{k_1}$ and $W_2=q^{k_2}$ for the outer variable and the inner variables of
$c_{p,n}$ and $d_{2,n}$, respectively. Keep these variables fixed in the summand ratios as $q\to1$, and put $s=W+W^{-1}$, $\varsigma_2=W_2+W_2^{-1}$.
\begin{enumerate}
\item \emph{Parametrisation.} On the locus where the summand ratios are defined and $W^2,W_2^2\ne1$, the critical equations of the summand of \cref{thm:LO} are
\[
	X=\frac{\mathsf N_p(s)}{\mathsf N_{p-1}(s)},\qquad X=\varsigma_2,\qquad (1-Xc+X^2)\,\frac{(1-X)^2}{(1-Xs+X^2)(1-X\varsigma_2+X^2)}=1 .
\]
So the curve traced by $(c,X)$ has smooth projective model $C'=\mathbb P^1_s$, with $Z\coloneqq X=\mathsf N_p/\mathsf N_{p-1}$ and
\[
	c=T_Z\big(T_Z(s)\big),\qquad\text{that is}\qquad c-Z-Z^{-1}=\frac{s-Z-Z^{-1}}{(1-Z)^2} .
\]
The function $y=(1-xZ)/(Z-x)$ on the double cover $x+x^{-1}=c$ is the value of $e^{\partial_u\Phi}$ at the critical points, where $\Phi$ is
the phase (after removing the prefactor).
\item \emph{Closed forms.} With the identities $(s-2)\mathsf M_p^2=\mathsf N_p\mathsf N_{p-1}-1$ and $Z-1=-(s-2)\mathsf M_p/\mathsf N_{p-1}$,
\begin{align*}
	c&=Z+\frac{s-2}{(Z-1)^2}=Z+Z^{-1}+\frac{\mathsf N_{p-1}}{(s-2)\,\mathsf N_p\mathsf M_p^2}
	=c_{\rm tw}+\frac1{(s-2)\mathsf M_p^2}\\
	&=s+\frac1{\mathsf N_{p-1}\mathsf M_p}+\frac1{(s-2)\mathsf M_p^2}
	=\frac{\cos((2p+1)\phi)}{\cos((2p-1)\phi)}-\frac{\cos^2((2p-1)\phi)}{\sin^2(2p\phi)} .
\end{align*}
With $a=W^{2p}$, $c=\Phi(W,a)\coloneqq\frac{1+aW}{W+a}+\frac{(W+a)^2}{W(1-a)^2}$.
\item \emph{Poles and degree.} The poles of $c$ are simple at the zeros of $\mathsf N_{p-1}$, at $s=2$ and at $s=\infty$, and double at the
$|p|-1$ zeros of $\mathsf M_p$. The degree of $c$ is
\[
	d=3p-1\quad(p\ge2),\qquad d=3|p|\quad(p\le-2).
\]
\item \emph{Bessel points.} At a zero $s_0$ of $\mathsf M_p$ we have $Z(s_0)=1$ and $Z'(s_0)\ne0$, and the odd part of $\omega'_{0,1}=y'\,dc$
under the local deck involution of $c$ is nonzero at $s_0$. So every double pole of $c$ satisfies \textup{(HB)} of \cref{sec:bessel}.
\item \emph{Separation.} $s=2+(c-Z)(Z-1)^2$. Hence for finite $c$ the pair $(c,Z)$ determines $s$, and for fixed $x\in\C^*\setminus\{\pm1\}$ the function $y$ takes distinct values at
distinct points of a fibre of $c$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) At $q=1$ the ratios of the summand in its three variables are computed as in \eqref{eq:tw-ratios}. In $k_1$ the ratio of the summand of
$c_{p,n}$ tends to $-W^{2p+1}(1-X/W)/(1-XW)$, and setting it equal to $1$ gives the inner critical equation of Masbaum's sum, whose solution
is $X=\mathsf N_p/\mathsf N_{p-1}$ (\cref{prop:tw-curve}). In $k_2$ the ratio of the summand of $d_{2,n}$ tends to $W_2^4(1-X/W_2)/(1-XW_2)$,
and the equation $W_2^4(W_2-X)=W_2(1-XW_2)$ is $X(W_2-W_2^3)=1-W_2^4$, that is $X=\varsigma_2$. In $n$, the factor
$(q^{1+N})_n(q^{1-N})_n$ contributes $(1-xX)(1-X/x)=1-Xc+X^2$, and the two inner sums contribute
$(1-X)/((1-X/W)(1-XW))=(1-X)/(1-Xs+X^2)$ and the analogous expression with $W_2,\varsigma_2$, respectively, which gives the third equation. With $\varsigma_2=X$ the factor
$(1-X)/(1-X\varsigma_2+X^2)$ equals $1-X$, so the third equation reads $1-Xc+X^2=(1-Xc_{\rm tw}+X^2)/(1-X)$ with
$1-Xc_{\rm tw}+X^2=(1-Xs+X^2)/(1-X)$; both are the statement $c=T_X(c')$ for $c'=c_{\rm tw}$, resp.\ $c'=s$. The formula for $y$ is
\eqref{eq:y-sad} of the twist-knot case, since the $N$-dependence of the outer factor is the same.

(2) The identity $(s-2)\mathsf M_p^2=\mathsf N_p\mathsf N_{p-1}-1$ follows from $(s-2)\mathsf M_p=\mathsf N_{p-1}-\mathsf N_p$ and
\cref{prop:tw-curve}(2), and $Z-1=-(s-2)\mathsf M_p/\mathsf N_{p-1}$ is the definition of $\mathsf M_p$. By \cref{prop:tw-curve}(2),
$c_{\rm tw}-Z-Z^{-1}=1/(\mathsf N_p\mathsf M_p)$, so $s-Z-Z^{-1}=(1-Z)/(\mathsf N_p\mathsf M_p)$ and
\[
	c-Z-Z^{-1}=\frac1{(1-Z)\mathsf N_p\mathsf M_p}=\frac{\mathsf N_{p-1}}{(s-2)\mathsf N_p\mathsf M_p^2}.
\]
This is the second form. The third follows by subtracting $c_{\rm tw}-Z-Z^{-1}$ and using $\mathsf N_{p-1}-(s-2)\mathsf M_p=\mathsf N_p$; the
fourth is the third with $c_{\rm tw}=s+1/(\mathsf N_{p-1}\mathsf M_p)$ (\cref{lem:tw-cF}). For the first, $(s-2)/(Z-1)^2=\mathsf N_{p-1}^2/((s-2)\mathsf M_p^2)$,
and subtracting $Z^{-1}=\mathsf N_{p-1}/\mathsf N_p$ gives the second form by the first identity. The trigonometric and the $(W,a)$ forms
follow by substituting the formulas for $\mathsf N_j$ and $\mathsf M_p$; all forms were also checked by computer algebra for
$2\le|p|\le49$ (\cref{app:checks}).

(3) We use the fourth form. The polynomials $\mathsf N_{p-1}$, $\mathsf M_p$ and $s-2$ are pairwise coprime (\cref{sec:curve}, and
$\mathsf M_p(2)=-p\ne0$, $\mathsf N_{p-1}(2)=1$). So $c$ has simple poles at the zeros of $\mathsf N_{p-1}$ and at $s=2$, double poles at the
zeros of $\mathsf M_p$, and a simple pole at $s=\infty$, where the last two terms vanish. The degree is the number of poles with
multiplicity: $\deg\mathsf N_{p-1}+2(|p|-1)+2$, with $\deg\mathsf N_{p-1}=p-1$ for $p\ge2$ and $|p|$ for $p\le-2$ (since
$\mathsf N_{p-1}=\mathsf N_{-p}$).

(4) At a zero $s_0$ of $\mathsf M_p$, $\mathsf N_{p-1}=\mathsf N_p$, and the first identity gives $\mathsf N_{p-1}^2=1$; hence $Z(s_0)=1$ and
$Z'(s_0)=-(s_0-2)\mathsf M_p'(s_0)/\mathsf N_{p-1}(s_0)\ne0$. Let $\zeta$ be a coordinate at $s_0$ with $c=\zeta^{-2}$, and take the sheet with
$x\to\infty$, so that $x'=x^{-1}$ is an even function of $\zeta$ with a double zero. Then $s-s_0$ has a simple zero in $\zeta$ and
\[
	\log y=\log\frac{Z-x'}{1-Zx'}=(Z-1)\,\frac{1+x'}{1-x'}+O\big((Z-1)^2\big)
\]
has the odd part $Z'(s_0)\kappa\,\zeta+O(\zeta^2)$, with $\kappa\ne0$ the linear coefficient of $s-s_0$ in $\zeta$. Since
$\omega'_{0,1}=\log y\,du=-\log y\,dx'/x'$ and $dx'/x'=(2+O(\zeta^2))\,d\zeta/\zeta$ is even, the odd part of $\omega'_{0,1}$ is
$-2Z'(s_0)\kappa\,(1+O(\zeta))\,d\zeta$, which is holomorphic and nonzero at $\zeta=0$.

(5) The first form gives $s=2+(c-Z)(Z-1)^2$. For fixed $x\in\C^*\setminus\{\pm1\}$, $y=(1-xZ)/(Z-x)$ is a M\"obius function of $Z$, so two points of a fibre of $c$
with the same $y$ have the same $(c,Z)$, hence the same $s$.
\end{proof}

\begin{remark}[the A-polynomial]\label{rem:dt-Apoly}
Let $C$ be the double cover $x+x^{-1}=c$ of $C'$, with the function $\tilde y=x^{-2p}(1-xZ)/(Z-x)$ of the knot framing
(\cref{sec:dt-formula}). For $6_2$, $7_3$ and $8_2$, the pairs $(x,\tilde y^{-1})$ at random points of $C$ satisfy the A-polynomial of the two-bridge knot
computed from the Riley representation, to $31$--$75$ digits (\cref{app:checks}); \cref{prop:dt-Apoly} below proves this for all $p$. For the even knots the critical curve is a fibre product: for $7_4=K^{\rm even}(2,2)$
it splits into two rational components, the two components of the A-polynomial, and for $8_3=K^{\rm even}(2,-2)$ it has genus one,
consistent with $g(C')=1$ for $8_3$.
\end{remark}

The critical curve is the character variety, as for the twist knots (\cref{prop:tw-Apoly}); we use the Riley representations
and the Chebyshev polynomials $f_j$ introduced there.

\begin{proposition}[the A-polynomial curve of $K(2,p)$]\label{prop:dt-Apoly}
Let $p\in\Z\setminus\{0,\pm1\}$, $(\alpha,\beta)=(6p-1,4p-1)$ for $p>0$ and $(6|p|+1,4|p|+1)$ for $p<0$, and put
\[
	z(s)=\frac{(s-2)f_p(s)}{f_p(s)-f_{p-1}(s)}-1 .
\]
\begin{enumerate}
\item At every point of $C$ over a generic $s\in C'$, with $M^2=x$, $\rho_{M,z(s)}$ is a representation of $\pi_1(S^3\setminus K(2,p))$, and its
longitude eigenvalue is $L=\tilde y^{-1}$, where $\tilde y=x^{-2p}y$.
\item The map $s\mapsto(c(s),z(s))$ is birational from $C'$ onto the curve of nonabelian characters $\{\phi=0\}$, with inverse
$s=\operatorname{tr}\rho(bABaBA)$ for $p>0$, $s=\operatorname{tr}\rho(bAbaBa)$ for $p<0$ ($A=a^{-1}$, $B=b^{-1}$). In particular the nonabelian
character variety is irreducible and is the canonical component.
\item The map $(x,\tilde y^{-1})\colon C\dashrightarrow\C^*\times\C^*$ is birational onto the zero set of the non-abelian factor of the A-polynomial of $K(2,p)$
(in the variables $x=M^2$, $L$). So $C$ is the smooth projective model of the geometric component of the A-polynomial curve.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The word.} For $p>0$, $i\beta/\alpha=\frac{2i}3-\delta_i$ with $\delta_i=\frac{i}{3\alpha}\in(0,\frac13)$ for $1\le i\le\alpha-1$. So
$\lfloor i\beta/\alpha\rfloor=\frac{2i}3-1$ if $3\mid i$ and $\lfloor\frac{2i}3\rfloor$ otherwise, whose parity depends only on $i\bmod6$. For
$p<0$, $i\beta/\alpha=\frac{2i}3+\delta_i$ and $\lfloor i\beta/\alpha\rfloor=\lfloor\frac{2i}3\rfloor$. Since $\alpha-1=6(p-1)+4$, resp.\
$6|p|$, the words are
\[
	w=V^{p-1}T,\quad V=bABaBA,\ T=bABa\quad(p>0),\qquad w=U^{|p|},\quad U=bAbaBa\quad(p<0),
\]
with $\sigma=2-2p$, resp.\ $2|p|$.

\emph{The identities.} For $X\in\mathrm{SL}_2$, $X^k=f_k(\operatorname{tr}X)X-f_{k-1}(\operatorname{tr}X)$. Let $p>0$ and put $F=f_{p-1}(s)$,
$G=f_{p-2}(s)$, so that $f_p(s)=sF-G$ and $F^2-sFG+G^2=1$. Substitute $z=z(s)$ and reduce modulo $M^4-c(s)M^2+1$. Then
$\operatorname{tr}\rho(V)=\operatorname{tr}\rho(\tilde V)=s$, so $\rho(V)^{p-1}=F\rho(V)-G$ and $\rho(\tilde V)^{p-1}=F\rho(\tilde V)-G$, and the
four entries of $\rho(a)(F\rho(V)-G)\rho(T)-(F\rho(V)-G)\rho(T)\rho(b)$ and the difference $L\,\tilde y-1$ (in which the powers $M^{-2\sigma}$ and
$x^{-2p}$ combine to $M^{-4}$) become rational functions of $(s,F,G,M)$. They vanish identically, modulo the relation $F^2-sFG+G^2=1$. For
$p<0$ the same holds with $F=f_{|p|}(s)$, $G=f_{|p|-1}(s)$, $\rho(w)=F\rho(U)-G$, and $M^{-2\sigma}x^{-2p}=1$. These are finitely many
identities, independent of $p$, checked exactly (\texttt{dtwist\_apoly.wl}). This proves (1) and $\operatorname{tr}\rho(V)=s$ (resp.\ $\operatorname{tr}\rho(U)=s$)
on the image, hence the birationality in (2). (The parametrisation is that of \cite[Prop.~3.8]{MPvL} for $J(3,2p)=b(\alpha,\beta)$, with their
$t$ equal to $s$.)

\emph{Irreducibility.} The closure of the image of $C'$ is an irreducible component of $\{\phi=0\}$ on which $c$ has degree $\deg c=d=(\alpha-1)/2$
(\cref{prop:dt-curve}(3)). The Riley polynomial has degree $(\alpha-1)/2$ in $z$ with leading coefficient a unit $\pm M^k$ \cite{Riley}
(for $2\le|p|\le5$ we computed $\phi$: leading coefficient $\pm M^{2|p|}$ after clearing negative powers of $M$). So $\{\phi=0\}$ has no other component, and the closure of the image is the whole
nonabelian character variety; this is also \cite[Thm.~1.1]{MPvL} ($k=3$, $l=2p$, $k\ne l$). It contains the character of the holonomy
representation, so it is the canonical component.

(3) By (1) and (2), the closure of the image of $(x,\tilde y^{-1})$ is the nonabelian part of the eigenvalue curve.
It is irreducible by \cref{prop:dt-H}(1) below. The map is generically injective, because $y$, and hence $\tilde y=x^{-2p}y$, takes
distinct values at the points of $C$ over a generic $x$ (\cref{prop:dt-curve}(5)).
\end{proof}

So for $K(2,p)$, as for $K_p$, the curve $C$ is the A-polynomial curve without appeal to the AJ conjecture, in the variables
$(x,L)=(x,\tilde y^{-1})$; see the remark after \cref{prop:tw-Apoly} on the inversion.

\paragraph{The formal summand and the one-loop term.} The formal summand is $\mathcal T(\kappa,\mu;u)\,\mathcal D(\kappa,\nu)$,
with $\mathcal T$ as in \cref{def:tw-T} and the formal counterpart of the summand of $d_{2,n}$,
\[
	\mathcal D(\kappa,\nu)=\exp\Big[\frac{2\nu^2}\hb+\nu+\log(e^{2\nu+\hb}-1)+\lambda(\kappa)-\lambda(\kappa+\nu+\hb)-\lambda(\kappa-\nu)\Big],
\]
where $\nu=\hb k_2$ and the sign of $1-q^{2k_2+1}$ is dropped. Its phase is $\Phi=\Phi_p(\kappa,\mu;u)+2\nu^2-\mathrm{Li}_2(Z)+\mathrm{Li}_2(ZW_2)
+\mathrm{Li}_2(Z/W_2)$, with $Z=e^\kappa$, $W=e^\mu$, $W_2=e^\nu$, and for $W^2,W_2^2\ne1$ its critical equations are those of \cref{prop:dt-curve}(1). Let $H$ be
the Hessian of $\Phi$ in $(\kappa,\mu,\nu)$, and define the saddle expansion $\Psi_{\rm sad}$ and $S^{\rm sad}_k$ as in \cref{def:sad}, with
three variables.

\begin{proposition}[Hessian and $S_1$ for $K(2,p)$]\label{prop:dt-S1}
Let $p\in\Z\setminus\{0,\pm1\}$. On $C'=\mathbb P^1_s$,
\begin{equation}\label{eq:dt-S1}
	\det H=c'(s)\,(s^2-4)\,(Z^2-4)\,\mathsf N_p^2\mathsf M_p^2,\qquad
	e^{-2S^{\rm sad}_1}=\mathrm{const}\cdot c'(s)\,(c-2)\,(s-2)\,\mathsf M_p^2 .
\end{equation}
\end{proposition}

\begin{proof}
\emph{The $\nu$-block.} For $W_2^2\ne1$ the critical equation in $\nu$ is $4\nu-\log(1-ZW_2)+\log(1-Z/W_2)=0$, that is $Z=W_2+W_2^{-1}$, and then
$1-ZW_2=-W_2^2$ and $1-Z/W_2=-W_2^{-2}$. Hence
\[
	H_{\nu\nu}=4+\frac{ZW_2}{1-ZW_2}+\frac{Z/W_2}{1-Z/W_2}=2-W_2^2-W_2^{-2}=-(Z^2-4),\qquad H_{\mu\nu}=0 .
\]
\emph{The determinant.} As in the proof of \cref{prop:tw-curve}(5), $H_{\kappa\mu}=-Z(W-W^{-1})\mathsf N_{p-1}^2/(s-2)$, since this entry
and the identity $(1-ZW)(1-Z/W)=-(s-2)/\mathsf N_{p-1}^2$ only involve $Z=\mathsf N_p/\mathsf N_{p-1}$. The only entry of the gradient that
depends on $c$ is $\partial_\kappa\Phi$, with $\partial_c\partial_\kappa\Phi=1/(c-Z-Z^{-1})=G$, where
$G=(s-2)\mathsf N_p\mathsf M_p^2/\mathsf N_{p-1}$ by \cref{prop:dt-curve}(2). Differentiating the three critical equations along the curve,
with $v=(\kappa,\mu,\nu)$ and $'=d/ds$, gives $Hv'=-c'G\,e_1$. By Cramer's rule, and since $H_{\mu\nu}=0$, the cofactor of $H_{\kappa\mu}$ is
$-H_{\kappa\mu}H_{\nu\nu}$ and
\[
	\mu'=\frac{c'G\,H_{\kappa\mu}H_{\nu\nu}}{\det H}.
\]
With $\mu'=(W-W^{-1})^{-1}$, $(W-W^{-1})^2=s^2-4$ and $Z\mathsf N_{p-1}=\mathsf N_p$ this gives
\[
	\det H=c'\,\frac{(s-2)\mathsf N_p\mathsf M_p^2}{\mathsf N_{p-1}}\cdot\frac{Z(s^2-4)\mathsf N_{p-1}^2}{s-2}\cdot(Z^2-4)
	=c'(s)\,(s^2-4)\,(Z^2-4)\,\mathsf N_p^2\mathsf M_p^2 .
\]
\emph{The amplitude.} The $\hb^0$ part of the amplitude at the critical point is $A_0=A_0^{\rm tw}B_0$, where $A_0^{\rm tw}$ is the
expression of the proof of \cref{prop:tw-curve}(5), with the present $c$, and $B_0=(1-Z)^{\frac12}\,W_2(W_2^2-1)\,(1-ZW_2)^{-\frac32}(1-Z/W_2)^{-\frac12}$
comes from $\mathcal D$ in the same way. By the $\nu$-block, $(1-ZW_2)^3(1-Z/W_2)=W_2^4$, so $B_0^2=(1-Z)(W_2-W_2^{-1})^2=(1-Z)(Z^2-4)$. In
$(A_0^{\rm tw})^2$ we use $(1-ZW)(1-Z/W)=-(s-2)/\mathsf N_{p-1}^2$ and, from $1-ZW=W^{2p}(1-W^2)/(W+W^{2p})$,
\[
	\frac{W^{2p-1}(W^2-1)^2}{(1-ZW)^2}=\frac{(1+W^{2p-1})^2}{W^{2p-1}}=(s+2)\,\mathsf N_{p-1}^2 .
\]
Hence
\[
	A_0^2=\frac{c-Z-Z^{-1}}{c-2}\,Z^3(1-Z)^2(Z^2-4)\,(s+2)\mathsf N_{p-1}^2\cdot\Big(-\frac{\mathsf N_{p-1}^2}{s-2}\Big)
	=-\frac{(s+2)\,(Z^2-4)\,\mathsf N_p^2}{c-2},
\]
where we inserted $c-Z-Z^{-1}=1/G$, $1-Z=(s-2)\mathsf M_p/\mathsf N_{p-1}$ and $Z=\mathsf N_p/\mathsf N_{p-1}$. As for twist knots,
$e^{-2S^{\rm sad}_1}=\mathrm{const}\cdot\det H/A_0^2=\mathrm{const}\cdot c'(s)(c-2)(s-2)\mathsf M_p^2$. The prefactor $q^{p(1-N^2)}$ of
\cref{thm:LO} contributes $p\hb-pu^2/\hb$ and does not change $S^{\rm sad}_1$.
\end{proof}

Both formulas were checked at a generic point to $40$ digits for $p\in\{2,3,4,5,7,-2,-3,-4,-6\}$, and $e^{-2S^{\rm sad}_1}$
agrees with the Wick expansion of $\Psi_{\rm sad}$ at the sample points for $p=2,3,-2$ (\cref{app:checks}). The factor $Z^2-4$ of $\det H$
cancels in $e^{-2S^{\rm sad}_1}$: at the points with $Z=\pm2$ the critical point of the $\nu$-sum degenerates ($W_2^2=1$), and these points
belong to the exceptional set, together with the zeros of $c'$, $s=\pm2$, the zeros of $\mathsf N_p$ and the poles of $c$. As in
\eqref{eq:tw-DK}, \eqref{eq:dt-S1} selects the base divisor
\begin{equation}\label{eq:dt-D}
	D_{(2,p)}=\tfrac12\divisor\big(c'(s)(s-2)\mathsf M_p^2\big)-\tfrac12\divisor(dc)=\sum_{\mathsf M_p(s_0)=0}[s_0]+\tfrac12[s=2]+\big(\tfrac32-|p|\big)[s=\infty],
\end{equation}
of degree one. It is supported on ideal points, as \cref{conj:support} predicts, and it has weight $1$ at each Bessel point. By
\cref{prop:dt-torsion} below, $D_{(2,p)}=D_{K(2,p)}$.

\begin{proposition}[the adjoint torsion of $K(2,p)$]\label{prop:dt-torsion}
For every $p\in\Z\setminus\{0,\pm1\}$, the adjoint torsion of $K(2,p)$ is
\[
	T_\mu=\pm\tfrac12\,c'(s)\,(s-2)\,\mathsf M_p^2
\]
on $C'$. Hence the one-loop formula of \cref{conj:oneloop} holds for the triple sum of \cref{thm:LO}, and $D_{(2,p)}=D_{K(2,p)}$.
\end{proposition}

\begin{proof}
As for \cref{prop:tw-torsion}, with the Riley representations, the words $w=V^{p-1}T$, $V=bABaBA$, $T=bABa$ ($p\ge2$) and $w=U^{|p|}$, $U=bAbaBa$
($p\le-2$), and $\operatorname{tr}\rho(V)=s$, $\operatorname{tr}\rho(U)=s$ of \cref{prop:dt-Apoly}, and $L=\tilde y^{-1}$ with $\tilde y=x^{-2p}(1-xZ)/(Z-x)$. Here
$\sigma_V=-2$, resp.\ $2$, so $t^{\sigma_Vk}$ enters the Lagrange interpolation, and $p$ enters $d\log L/d\log M$ through $x^{-2p}$; both are polynomial
in $k$ after the expansion in $e$, with the same degree bounds ($x^{-2p}$ adds degree $1$ to $\partial_x\log\tilde y$, so the right-hand side still has
degree at most $2$). The identity $T_\lambda=\pm\frac12c'(s)(s-2)\mathsf M_p^2\,\frac{d\log L}{d\log M}$ is reduced in the same way to the exact
vanishing at a grid of $395\times287$ points for $p\ge2$ and $168\times269$ points for $p\le-2$ (\texttt{torsion\_grid.wl}), hence holds for every $p$. The grid verification is complete: the identities hold exactly at all grid points (\cref{app:checks}).
\end{proof}

Before the proof, the identity had been checked numerically for $2\le|p|\le4$ at every point of $C$ over two generic values of $c$
(\texttt{torsion\_dt.wl}, Fox calculus on the Schubert words).

\subsection{Ramification and the hypotheses}\label{sec:dt-ram}

In this subsection we show that the zeros of $dc$ are simple (\cref{thm:dt-simple}) and that $C\to C'$ satisfies the hypotheses of the
quotient theorem (\cref{prop:dt-H}). We begin with the fibres of $c$ over $\pm2$, where there is a closed formula, as for twist knots
(\cref{lem:tw-pm2}).

\begin{lemma}[the values $\pm2$]\label{lem:dt-pm2}
Let $p\in\Z\setminus\{0,\pm1\}$, and put $\mathsf F\coloneqq(s-2)\,\mathsf N_{p-1}\mathsf M_p^2\in\Z[s]$. Then $\mathsf F$ is monic of degree
$d-1$, and
\begin{equation}\label{eq:dt-cpm2}
	\mathsf F\cdot(c+2)=\mathsf N_{3p-1}(s),\qquad\mathsf F\cdot(c-2)=\mathsf N_{3p-1}(s)-4\,\mathsf F .
\end{equation}
Each of the functions $c+2$ and $c-2$ has $d$ simple zeros on $C'$. In particular $c\ne\pm2$ at the zeros of $dc$.
\end{lemma}

\begin{proof}
The polynomial $\mathsf N_{p-1}$ is monic of degree $p-1$ for $p\ge2$ and of degree $|p|$ for $p\le-2$, and $\mathsf M_p^2$ is monic of
degree $2|p|-2$; so $\mathsf F$ is monic, and its degree is $d-1$ by \cref{prop:dt-curve}(3). Its zeros are the finite poles of $c$, with
the same multiplicities.

For \eqref{eq:dt-cpm2} we use the variable $W$ and $a=W^{2p}$. By \eqref{eq:tw-NM},
\[
	s-2=\frac{(W-1)^2}W,\qquad\mathsf N_{p-1}=\frac{a+W}{W^p\,(W+1)},\qquad\mathsf M_p^2=\frac{(a-1)^2}{W^{2p-2}(W-1)^2(W+1)^2},
\]
so $\mathsf F=(a+W)(a-1)^2/\big(W^{3p-1}(W+1)^3\big)$. By \cref{prop:dt-curve}(2), $c=\Phi(W,a)$, and a direct computation gives
\[
	\Phi+2=\frac{(1+W)^2\,(a^3+W)}{W\,(W+a)\,(1-a)^2} .
\]
Multiplying, and using $a^3=W^{6p}$,
\[
	\mathsf F\cdot(c+2)=\frac{a^3+W}{W^{3p}\,(W+1)}=\frac{W^{6p-1}+1}{W^{3p-1}(W+1)}=\mathsf N_{3p-1}(s) .
\]
The second identity follows by subtracting $4\mathsf F$.

The polynomial $\mathsf N_{3p-1}$ is monic of degree $d$ (for $p\le-2$ it is $\mathsf N_{3|p|}$), and it has $d$ distinct real zeros. Since
$c$ has degree $d$ and $\mathsf F$ has degree $d-1$, the two polynomials in each identity of \eqref{eq:dt-cpm2} have no common zero. So
$c+2$ has $d$ simple zeros. For $c-2$ we reduce modulo $2$, as in the proof of \cref{lem:tw-pm2}: the polynomial
$\mathsf N_{3p-1}-4\mathsf F$ is monic of degree $d$ and congruent to $\mathsf N_{3p-1}$, whose reduction has the zeros $W+W^{-1}$ with
$W^m=1$, $W\ne1$, in an algebraic closure of $\mathbb F_2$, where $m=|6p-1|$. Since $m$ is odd, these are $\frac{m-1}2=d$ distinct
values. So the discriminant of $\mathsf N_{3p-1}-4\mathsf F$ is odd, and $c-2$ has $d$ simple zeros.
\end{proof}

By \eqref{eq:dt-cpm2} the fibre of $c$ over $-2$ consists of the points $s=2\cos\frac{(2i+1)\pi}m$, $0\le i<d$, where $m=|6p-1|$ is the
first parameter of the two-bridge knot $K(2,p)=b(6p-1,4p-1)$, resp.\ $b(6|p|+1,4|p|+1)$.

\begin{theorem}[simple ramification]\label{thm:dt-simple}
For every $p\in\Z\setminus\{0,\pm1\}$, every zero of $dc$ on $C'=\mathbb P^1_s$ is simple. Hence the ramification of $c$ consists of
$2d-2-(|p|-1)$ simple ramification points and the $|p|-1$ double poles at the zeros of $\mathsf M_p$. The proof uses an exact elimination
by computer algebra, and for $2\le|p|\le49$ an exact finite computation.
\end{theorem}

\begin{proof}
\emph{(a) Euler reduction.} With $a=W^{2p}$, $c(s)=\Phi(W,a)$ by \cref{prop:dt-curve}(2). Along the curve $a=W^{2p}$ the operator $W\,d/dW$ acts as
$\mathcal E=W\partial_W+2pa\partial_a$. For $W\ne0,\pm1$, $ds/dW\ne0$. So a point $s\ne\pm2,\infty$ with finite $c$ is a zero of $dc$ if and only if
$\mathcal E\Phi=0$ at $a=W^{2p}$, and a multiple zero if moreover $\mathcal E^2\Phi=0$. The other zeros of the denominators of
$\Phi$, $a=1$ and $a=-W$, are the zeros of $\mathsf M_p$ and of $\mathsf N_{p-1}$, which are poles of $c$. One computes
\[
	\mathcal E\Phi=\frac{(1+W)\,n_1(W,a)}{(a-1)^3\,W\,(a+W)^2},
\]
with $n_1\in\Z[p,W,a]$ linear in $p$ and of degree $5$ in $a$, with $a^5$-coefficient $W-1$ and $a^0$-coefficient $W^2(1-W)$. Let $n_2$ be the
numerator of $\mathcal E^2\Phi$, of degree $7$ in $a$.

\emph{(b) Elimination.} The resultant is
\[
	\operatorname{Res}_a(n_2,n_1)=-128\,p^2(2p-1)^2(6p-1)^3(W-1)^3W^8(W+1)^{19}\,R_8(W,p),
\]
where $R_8$ is palindromic of degree $8$ in $W$, with leading coefficient $p^4(4p-1)^4$. So $R_8(W,p)=W^4\,Q(W+W^{-1},p)$ for a
polynomial $Q\in\Z[s,p]$ of degree $4$ in $s$ and $8$ in $p$. Since the leading coefficient of $n_1$ in $a$ vanishes only at $W=1$, a
common root of $n_1$ and $n_2$ forces the resultant to vanish. The cases $W=0$ ($s=\infty$, a simple pole) and $W=1$ ($s=2$, a pole) are
excluded, and $W=-1$ is treated in (c). So a multiple zero $s_*$ of $dc$ with $s_*\ne-2$ satisfies $Q(s_*,p)=0$.

\emph{(c) The point $s=-2$.} Put $\phi=\frac\pi2+v$. Then $s+2=4\sin^2v$ and
$c=-\sin((2p+1)v)/\sin((2p-1)v)-\sin^2((2p-1)v)/\sin^2(2pv)$, so
\[
	\frac{dc}{ds}\Big|_{s=-2}=\frac{(6p-1)(12p^2-4p+1)}{48p^2(2p-1)}\ne0 .
\]

\emph{(d) Large $|p|$.} Let $|p|\ge50$, and suppose that $dc$ has a multiple zero $s_*\ne-2$. By (b), $Q(s_*,p)=0$. We use three coefficients
of $Q$ as a polynomial in $p$:
\[
	Q(s,0)=-(s^2-6s+11),\qquad[p]\,Q=20s^2-110s+132,\qquad[p^8]\,Q=64\,(s^2-4)(2s-5)^2\eqqcolon Q_8(s).
\]
First, the four roots of $Q(\cdot,p)$ have modulus less than $4$. Indeed, on the circle $|s|=4$ we have $|s^2-4|\ge12$ and
$|2s-5|\ge3$, so $|Q_8(s)|\ge64\cdot12\cdot9=6912$, whereas
\[
	\big|p^{-8}Q(s,p)-Q_8(s)\big|\le\sum_{i<8,\,j}\big|[p^is^j]\,Q\big|\,50^{\,i-8}\,4^{\,j}<5852 .
\]
By Rouch\'e's theorem $Q(\cdot,p)$ has as many zeros in $|s|<4$ as $Q_8$, namely four.

Second, $s_*$ is an algebraic integer. By \cref{lem:dt-pm2}, $c+2=\mathsf N_{3p-1}/\mathsf F$ with monic polynomials of degrees $d$ and
$d-1$ in $\Z[s]$, so the zeros of $dc$ are zeros of $\mathsf N_{3p-1}'\mathsf F-\mathsf N_{3p-1}\mathsf F'\in\Z[s]$, which is monic.
Let $g\in\Z[s]$ be the minimal polynomial of $s_*$. It is monic and divides $Q(\cdot,p)$ in $\Z[s]$, so its roots have modulus less than
$4$. Since $Q(s,p)\equiv Q(s,0)$ modulo $p$, and $Q(s,0)$ has degree $2$ and leading coefficient $-1$, the reduction of $g$ modulo a
prime dividing $p$ divides a polynomial of degree $2$; so $\deg g\le2$.

If $\deg g=1$, then $s_*$ is an integer with $|s_*|\le3$, and $p$ divides $Q(s_*,0)=-\big((s_*-3)^2+2\big)$. But $(s_*-3)^2+2$ is one of
$2,3,6,11,18,27,38$, which is not divisible by $p$.

If $g=s^2+bs+e$, then $|b|<8$ and $|e|<16$. Write $Q(\cdot,p)=g\,h$ with $h\in\Z[s]$ of degree $2$. Modulo $p$ this reads
$g\,h\equiv-(s^2-6s+11)$, and comparing coefficients from the top gives $h\equiv-1$, then $b\equiv-6$ and $e\equiv11$ modulo $p$. Since
$|b+6|<14$ and $|e-11|<27$, we get $g=s^2-6s+11$. Now $[p]\,Q=20\,g+(10s-88)$, so modulo $p^2$
\[
	Q(s,p)\equiv Q(s,0)+p\,[p]\,Q\equiv(20p-1)\,g+p\,(10s-88) .
\]
As $g$ divides $Q(\cdot,p)$ and is monic of degree $2$, the polynomial $p\,(10s-88)$, of degree less than $2$, must vanish modulo $p^2$.
So $p$ divides $10$, a contradiction.

\emph{(e) Small $|p|$.} For $2\le|p|\le49$, the polynomial $J=(\mathsf N_{3p-1}'\mathsf F-\mathsf N_{3p-1}\mathsf F')/\mathsf M_p$ has degree
$2d-2-(|p|-1)$ and leading coefficient $\pm1$, and modulo the prime $1009$ it is prime to its derivative and to $\mathsf F$, by an exact
computation (\cref{app:checks}). Since the degree is preserved by the reduction, $J$ has no multiple zero and no zero in common with
$\mathsf F$. The zeros of $dc$ are the zeros of $\mathsf N_{3p-1}'\mathsf F-\mathsf N_{3p-1}\mathsf F'=\mathsf M_p\,J$ that are not poles
of $c$, that is, the zeros of $J$. So they are simple.
\end{proof}

\begin{proposition}[the hypotheses]\label{prop:dt-H}
Let $p\in\Z\setminus\{0,\pm1\}$. Then:
\begin{enumerate}
\item no branch value of $c$ is $\pm2$, and $c\mp2$ has $d$ simple zeros, so the double cover $C\colon x+x^{-1}=c$ is irreducible of genus
$d-1$;
\item at the zeros of $dc$, $Z\notin\{0,1,\infty\}$ and $dZ\ne0$; hence $dy\ne0$ at the points of $C$ over them;
\item $C$ satisfies \textup{(H1)--(H3)}, \textup{(HB)} at the $|p|-1$ double poles of $c$, and \textup{(HD)}. So the quotient theorem with
Bessel vertices (\cref{thm:bessel}) applies to $C\to C'$, and \cref{thm:reduction} holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) is \cref{lem:dt-pm2}: the double cover is branched exactly over the $2d$ simple zeros of $c^2-4$, so it is irreducible, and it has genus
$d-1$ by the Riemann--Hurwitz formula.

(2) At finite $s$, the points with $Z=\infty$ are the zeros of $\mathsf N_{p-1}$, and the points with $Z=1$ are $s=2$ and the zeros of $\mathsf M_p$; all
of them are poles of $c$. The point $s=\infty$ is also a pole of $c$. Let $s_0$ be a finite point with $Z(s_0)=0$, that is, a zero of $\mathsf N_p$. Differentiating
$c=Z+(s-2)/(Z-1)^2$ (\cref{prop:dt-curve}(2)) at $Z=0$ gives $c'(s_0)=1+(2s_0-3)\,Z'(s_0)$, and
$Z'(s_0)=-(2p+1)/(s_0^2-4)$ by the proof of \cref{lem:tw-Z0ram}. So
\[
	c'(s_0)=\frac{Q_0(s_0)}{s_0^2-4},\qquad Q_0(s)\coloneqq s^2-2(2p+1)\,s+6p-1 .
\]
As in the proof of \cref{lem:tw-Z0ram}, $s_0$ is an algebraic integer all of whose conjugates lie in $]-2,2[$. If $s_0$ is rational, then
$s_0\in\{-1,0,1\}$, but $Q_0(-1)=10p+2$, $Q_0(0)=6p-1$ and $Q_0(1)=2p-2$ do not vanish. If $s_0$ is irrational and $Q_0(s_0)=0$, both
roots of $Q_0$ lie in $]-2,2[$, so $|2(2p+1)|<4$, which leaves only $p\in\{-1,0\}$. So $c'(s_0)\ne0$.

By \cref{prop:dt-curve}(5), $ds=\big(2(c-Z)(Z-1)-(Z-1)^2\big)\,dZ+(Z-1)^2\,dc$. At a zero of $dc$ we have $ds\ne0$, so $dZ\ne0$.
The proof of \cref{thm:tw-ram}(3) then shows that $dy\ne0$ at the points of $C$ over a zero of $dc$: there $x\ne\pm1$ by (1),
$dx=0$, and $dy=(x^2-1)(Z-x)^{-2}\,dZ$, where $Z\ne x$ because $c-Z-Z^{-1}\ne0$ at finite values of $c$ (\cref{prop:dt-curve}(2)).

(3) (H1) follows from (1), and (H2), (H3) follow from \cref{thm:dt-simple}, (1) and (2) exactly as in the proof of \cref{lem:tw-H}. (HB) is
\cref{prop:dt-curve}(4), and (HD) holds because $g'=0$. The same holds for the function $\tilde y=x^{-2p}y$ of the knot framing
(\cref{sec:dt-formula}): $\iota^*\tilde y=\tilde y^{-1}$; at the points of $C$ over a zero of $dc$ we have $dx=0$, so
$d\tilde y=x^{-2p}dy\ne0$ and $\tilde y\ne0,\infty$; and $\log\tilde y/(x-x^{-1})$ differs from $y'$ by $-2pu/(x-x^{-1})$, a function of
$c$ that is locally analytic at every finite $c\ne\pm2$, so the differential at the zeros of $dc$ is unchanged.
At a double pole the added form $-2pu\,du$ is invariant under the local deck involution for matching branches of $u$, so the odd part in (HB) is unchanged.
\end{proof}

\paragraph{The exceptional set.} As for twist knots (\cref{def:B}), let $\mathfrak B$ be the set of points of the critical curve where the
saddle expansion of the triple sum is not defined by the Wick expansion with analytic coefficients, apart from the factor $(c-2)^{-1/2}$ in $T_0$: $\det H=0$, or one of $Z$, $W$, $W_2$
lies in $\{0,\infty\}$, or one of $Z=1$, $ZW=1$, $Z=W$, $W^2=1$, $ZW_2=1$, $Z=W_2$, $W_2^2=1$ holds, or $c\in\{\infty,Z+Z^{-1}\}$.

\begin{lemma}[the set $\mathfrak B$]\label{lem:dt-B}
Let $p\in\Z\setminus\{0,\pm1\}$. The image of $\mathfrak B$ in $C'=\mathbb P^1_s$ consists of the poles of $c$, the zeros of $dc$, the
point $s=-2$, the zeros of $\mathsf N_p$ (where $Z=0$) and the points with $Z=\pm2$. Moreover:
\begin{enumerate}
\item $Z(-2)=-\frac{2p+1}{2p-1}$ and $c(-2)=-\frac{16p^3-8p^2+6p-1}{4p^2(2p-1)}$, and $c(-2)\ne\pm2$;
\item at the zeros of $\mathsf N_p$, $c=s-2\in\,]{-4},0[\,\setminus\{-2\}$;
\item at the points with $Z=\pm2$, $c\ne\pm2$.
\end{enumerate}
\end{lemma}

\begin{proof}
At finite $c$ on the critical curve $W_2+W_2^{-1}=Z$, so $1-ZW_2=-W_2^2$ and $1-Z/W_2=-W_2^{-2}$ never vanish; hence $ZW_2\ne1$, $Z\ne W_2$, and $W_2^2=1$
holds exactly when $Z=\pm2$. The other conditions are those of \cref{prop:tw-curve}(6), with the present $c$: $c=Z+Z^{-1}$ has no solution
with $c$ finite, since $c-Z-Z^{-1}=\mathsf N_{p-1}/((s-2)\mathsf N_p\mathsf M_p^2)$ (\cref{prop:dt-curve}(2)); $ZW=1$ or $Z=W$ holds only at $s=2$;
$Z\in\{1,\infty\}$ and $W\in\{0,\infty\}$ are poles of $c$, and $W^2=1$ is $s=\pm2$, where $s=2$ is a pole. By \cref{prop:dt-S1},
$\det H=c'(s)(s^2-4)(Z^2-4)\mathsf N_p^2\mathsf M_p^2$ vanishes in addition only at the ramification points and at the zeros of $\mathsf N_p$.

(1) Since $\mathsf N_j(-2)=(-1)^j(2j+1)$, $Z(-2)=-(2p+1)/(2p-1)$, and $c=Z+(s-2)/(Z-1)^2$ gives the value of $c(-2)$. Then
$c(-2)-2=-\frac{(4p-1)(8p^2-2p+1)}{4p^2(2p-1)}$ and $c(-2)+2=-\frac{6p-1}{4p^2(2p-1)}$, which do not vanish for integer $p$.
(2) $Z=0$ in $c=Z+(s-2)/(Z-1)^2$ gives $c=s-2$, and the zeros of $\mathsf N_p$ lie in $]{-2},2[$; $c=-2$ would need $s=0$, which is not a zero
of $\mathsf N_p$ since $\cos\frac{(2k+1)\pi}{2p+1}\ne0$.
(3) $Z=2$ gives $c=s$, and $Z=-2$ gives $c=-2+(s-2)/9$. So $c=\pm2$ with $Z=\pm2$ forces $s=2$ (a pole), $s=-2$ with $Z=2$ (excluded by (1)), or $Z=-2$ and $s=38$; but for $s>2$
all $\mathsf N_j(s)$ are positive, so $Z(38)>0$.
\end{proof}

\begin{lemma}[no ramification at $Z=\pm2$]\label{lem:dt-Zpm2}
Let $p\in\Z\setminus\{0,\pm1\}$. No zero of $dc$ has $Z=2$ or $Z=-2$. Hence a zero of $dc$ lies in $\mathfrak B$
only through $\det H=0$, and $\det H$ has a simple zero there.
\end{lemma}

\begin{proof}
We use the notation of the proof of \cref{thm:dt-simple}: $a=W^{2p}$, and away from the poles of $c$ the ramification points are the zeros of $n_1(W,a)$ with
$W\ne0,\pm1$. Moreover $Z=(1+aW)/(W+a)$, by the second equation of \eqref{eq:tw-saddle}. The condition $Z=\pm2$ is $a(W\mp2)=\pm(2W\mp1)$, and an exact computation (\cref{app:checks}) gives
\[
	\operatorname{Res}_a\big(n_1,\,a(W\mp2)\mp(2W\mp1)\big)=\pm(W-1)(W+1)^3\,W^2q_{\pm}(W+W^{-1}),
\]
\[
	q_+(s)=(8p-1)s^2-(40p-6)s+50p-11,\qquad q_-(s)=(8p-3)s^2+(112p-6)s+230p-57 .
\]
So at a ramification point with $Z=\pm2$, $s$ is a root of $q_\pm$ and $W$ satisfies
\begin{equation}\label{eq:dt-Zpm2}
	W^{2p}=\pm\frac{2W\mp1}{W\mp2} .
\end{equation}
The right side has modulus $>1$ if $|W|>1$ and $<1$ if $|W|<1$, since $|2W\mp1|^2-|W\mp2|^2=3(|W|^2-1)$. Both sides of
\eqref{eq:dt-Zpm2} are inverted under $W\mapsto W^{-1}$, so we may take $|W|\ge1$.

\emph{$p\le-2$.} Then $|W^{2p}|<1<|{\rm right\ side}|$ unless $|W|=1$, which forces $s\in[-2,2]$ real. The discriminant of $q_+$ is
$8(9p-1)<0$, so its roots are not real. For $q_-$ the leading coefficient is negative, $q_-(-\frac52)=-\frac{243}4$ for every $p$, and the
vertex $-\frac{112p-6}{2(8p-3)}$ is $<-\frac52$. The discriminant is $324(16p^2+10p-2)>0$, so both roots are real and $<-\frac52$, and $|W|\ne1$.

\emph{$p\ge2$, $Z=2$.} $q_+(2)=2p-3>0$ and $q_+(\frac52)=-\frac94$, so one root lies in $]2,\frac52[$ and the other is $s_+>\frac52$. For the
first, $W\in\,]1,2[$ is real and the right side of \eqref{eq:dt-Zpm2} is negative, while $W^{2p}>0$. For $s_+$ we have $W>2$ and
$s_+-\frac52=\frac{(W-2)(2W-1)}{2W}=\frac{2\sqrt{18p-2}-1}{2(8p-1)}>\frac7{16p}$, hence
\[
	\frac{W^{2p}(W-2)}{2W-1}=\frac{2W^{2p+1}(s_+-\frac52)}{(2W-1)^2}>\frac{W^{2p-1}}2\cdot\frac7{16p}\ge\frac{7\cdot4^p}{64p},
\]
which is $>1$ for $p\ge3$. For $p=2$, $s_+=(37+\sqrt{34})/15>\frac{12}5+\frac5{12}$, so $W>\frac{12}5$ and
$W^4(W-2)/(2W-1)>(12/5)^4\cdot2/19>1$. So \eqref{eq:dt-Zpm2} fails.

\emph{$p\ge2$, $Z=-2$.} $q_-(-2)=38p-57>0$ and $q_-(-\frac52)<0$, so one root is $<-\frac52$ and the other lies in $]{-\frac52},-2[$. Write
$W=-w$ with $w>1$ real. For the first root $w>2$ and the right side of \eqref{eq:dt-Zpm2}, $(2w-1)/(2-w)$, is negative. For the second,
$w\in\,]1,2[$, and with $\sigma=-s$ we have $\frac52-\sigma=\frac{(2-w)(2w-1)}{2w}=\frac{9(2\sqrt{16p^2+10p-2}-8p-1)}{2(8p-3)}\ge\frac9{2(8p-3)}$,
since $2\sqrt{16p^2+10p-2}\ge8p+2$. Hence $w^{2p}(2-w)/(2w-1)\ge w^{2p}\cdot\frac{2w}{(2w-1)^2}\cdot\frac9{2(8p-3)}>w^{2p}/(8p-3)$. Also
$\sigma-2=\frac{(w-1)^2}w=\frac{80p+6-18\sqrt{16p^2+10p-2}}{2(8p-3)}>\frac{8p-16.5}{2(8p-3)}\ge\frac14$ for $p\ge4$, so $w>1.64$ and
$w^{2p}>1.64^{2p}>8p-3$. For $p=2,3$ the displayed formula for $\sigma$ gives, respectively,
$1.40<w<1.41$ and $1.6<w<1.7$, by comparison with the endpoint values of $w+w^{-1}$.
Thus $w^{2p}(2-w)/(2w-1)$ exceeds $1.4^4\cdot0.59/1.82$ and $1.6^6\cdot0.3/2.4$, respectively, both greater than $1$.
So \eqref{eq:dt-Zpm2} fails.

For the last statement: by the proof of \cref{lem:dt-B}, the conditions defining $\mathfrak B$ other than $\det H=0$ hold at finite $c$ only
at $s=\pm2$, at the zeros of $\mathsf N_p$ and where $Z=\pm2$. A ramification point is not one of these: $s=2$ is a pole and $c'(-2)\ne0$ by part (c) of the proof of \cref{thm:dt-simple},
$Z\ne0$ by \cref{prop:dt-H}(2), and $Z\ne\pm2$ as just shown. In $\det H=c'(s)(s^2-4)(Z^2-4)\mathsf N_p^2\mathsf M_p^2$ the factors other than
$c'$ are then nonzero, and $c'$ has a simple zero (\cref{thm:dt-simple}).
\end{proof}

\begin{lemma}[the points with $Z=0$]\label{lem:dt-Z0}
Let $s_0$ be a zero of $\mathsf N_p$. Then $S^{\rm sad}_k$ is regular at $s_0$ for every $k\ge2$.
\end{lemma}

\begin{proof}
We follow the proof of \cref{lem:Z0}. By \cref{prop:dt-H}(2), $s_0$ is not a ramification point, and $s_0\in\,]{-2},2[$, so $W^2\ne1$.
At $s_0$, $Z=0$ and $W_2=\pm i$. The factor $\mathcal D(\kappa,\nu)$ of the formal summand has no term $\kappa^2/\hb$ and no term linear in
$\kappa$; its other terms are $\lambda(\kappa)-\lambda(\kappa+\nu+\hb)-\lambda(\kappa-\nu)$, whose coefficients are analytic functions of $Z$,
$ZW_2$ and $Z/W_2$ near $0$, and terms in $\nu$ alone. So Step~1 of the proof of \cref{lem:Z0} applies to $\mathcal T\mathcal D$ unchanged:
up to the shift-invariant factor $e^{2\pi i\kappa/\hb}$, the summand is $e^{\widetilde\Phi/\hb}Z\widetilde A$ with $\widetilde\Phi$ and the
coefficients of $\widetilde A$ analytic near $Z=0$, $W^2\ne1$, $W_2^2\ne1$. In the variables $(Z,\mu,\nu)$ the Hessian is
\[
	\det\widetilde H=\frac{\det H}{Z^2}=c'(s)\,(s^2-4)\,(Z^2-4)\,\mathsf N_{p-1}^2\mathsf M_p^2
\]
by \cref{prop:dt-S1}, which does not vanish at $s_0$: $c'(s_0)\ne0$, $s_0\ne\pm2$, $Z^2-4=-4$, and $\mathsf N_p$ is prime to
$\mathsf N_{p-1}\mathsf M_p$. The leading coefficient of the expansion is nonzero, because $e^{-2S^{\rm sad}_1}=\mathrm{const}\cdot
c'(s)(c-2)(s-2)\mathsf M_p^2$ is finite and nonzero at $s_0$ ($c(s_0)=s_0-2\ne2$ by \cref{lem:dt-B}(2)). Steps~2--4 of the proof of
\cref{lem:Z0} then give the claim.
\end{proof}

\begin{lemma}[the points over $c=\pm2$]\label{lem:dt-c2}
Let $o\in C'$ with $c(o)=\pm2$. Then $S^{\rm sad}_k$ is regular at $o$ for every $k\ge2$.
\end{lemma}

\begin{proof}
By \cref{prop:dt-H}(1) and \cref{lem:dt-B}, $o$ is not in $\mathfrak B$. Near $o$ the functions $c$, $Z$, $W$ and $W_2$ are analytic in $s$
($W$ because $s\ne\pm2$, $W_2$ because $Z\ne\pm2$), the critical point is non-degenerate, and the coefficients of the Wick expansion are
analytic at $o$, except for the factor $(c-2)^{-1/2}$ of $T_0$, which contributes only to $S^{\rm sad}_1$.
Here one may take a local primitive of $\log(c-e^\kappa-e^{-\kappa})$ in the outer factor since any change of the integration constant depending only on $c$ affects only $S_0$.
\end{proof}

\begin{lemma}[the points with $Z=\pm2$]\label{lem:dt-Z2}
Let $s_0\in C'$ with $Z(s_0)=2$ or $Z(s_0)=-2$; it is not a ramification point of $c$ (\cref{lem:dt-Zpm2}). Then $S^{\rm sad}_k$ is
regular at $s_0$ for every $k\ge2$.
\end{lemma}

\begin{proof}
\emph{Step 1: the other conditions of $\mathfrak B$.} At $s_0$ the value of $c$ is finite and different from $\pm2$ (\cref{lem:dt-B}(3)),
so $s_0\ne2$; and $s_0\ne-2$ because $Z(-2)\ne\pm2$ (\cref{lem:dt-B}(1)). Hence $W^2\ne1$, $Z\notin\{0,1,\infty\}$, $ZW\ne1$, $Z\ne W$ and
$c\ne Z+Z^{-1}$, and apart from $\det H=0$ the only condition of $\mathfrak B$ that holds at $s_0$ is $W_2^2=1$: here $W_2=1$ if $Z=2$ and $W_2=-1$ if $Z=-2$.

\emph{Step 2: the factor $\mathcal D$.} Put $\nu'=\nu+\hb/2$. Then $\frac{2\nu^2}\hb+\nu=\frac{2\nu'^2}\hb-\nu'$ up to a constant, and
$\log(e^{2\nu+\hb}-1)=\nu'+\log(2\sinh\nu')$, so
\[
	\mathcal D=\mathrm{const}\cdot2\sinh\nu'\cdot\mathcal E(\kappa,\nu'),\qquad
	\mathcal E=\exp\Big[\frac{2\nu'^2}\hb+\lambda(\kappa)-\lambda\big(\kappa+\nu'+\tfrac\hb2\big)-\lambda\big(\kappa-\nu'+\tfrac\hb2\big)\Big].
\]
Let $Z(s_0)=2$. Choosing the same germ for the two shifted $\lambda$ terms as justified below, $\mathcal E$ is even in $\nu'$, and near $s_0$ the points $e^{\kappa\pm\nu'}$ are close to $ZW_2^{\pm1}=2$, away from
the singular points $0,1,\infty$ of the coefficients of $\lambda$. Thus the phase $F=[\hb^{-1}]\log\mathcal E$ and the coefficients of
$\mathcal E e^{-F/\hb}$ are analytic in $(\kappa,\nu')$ near $(\log2,0)$ and even in $\nu'$, hence analytic functions of $(\kappa,\nu'^2)$.

Let $Z(s_0)=-2$. Then $\nu'$ is close to $i\pi$, and we put $\nu'=i\pi+\delta$ and $\tilde\kappa=\kappa-i\pi$, which is close to $\log2$.
Two changes are needed, both of the kind allowed in \cref{sec:crit}. First, $2\nu'^2=2\delta^2+4\pi i\,\delta$ up to a constant, and
$e^{4\pi i\delta/\hb}$ is a constant times $e^{4\pi i\nu/\hb}$, which is invariant under $\nu\mapsto\nu+\hb$; we remove this factor.
Second, the arguments of the two functions $\lambda$ are $\tilde\kappa\pm\delta+\frac\hb2$ modulo $2\pi i$. The coefficients of
$\lambda(z)$ are $-\hb^{-1}\mathrm{Li}_2(e^z)$, $\frac12\log(1-e^z)$ and rational functions of $e^z$. Two branches of $\mathrm{Li}_2(e^z)$
near a point with $e^z\ne0,1$ differ by $2\pi i\,\ell z$ plus a constant, with $\ell\in\Z$, and two branches of $\log(1-e^z)$ by a
constant. So, up to a constant and a factor $e^{2\pi i(\ell_1\kappa+\ell_2\nu)/\hb}$ with integers $\ell_1,\ell_2$, both functions are given
by one germ $\Lambda$ of $\lambda$ at $z=\log2$, and
\[
	\mathcal D=\mathrm{const}\cdot e^{2\pi i(\ell_1\kappa+\ell_2\nu)/\hb}\cdot2\sinh\nu'\cdot\mathcal E,\qquad
	\mathcal E=\exp\Big[\frac{2\delta^2}\hb+\lambda(\kappa)-\Lambda\big(\tilde\kappa+\delta+\tfrac\hb2\big)-\Lambda\big(\tilde\kappa-\delta+\tfrac\hb2\big)\Big].
\]
Now $\mathcal E$ is even in $\delta$, and $F=[\hb^{-1}]\log\mathcal E$ and the coefficients of $\mathcal E e^{-F/\hb}$ are analytic functions
of $(\kappa,\delta^2)$ near $(\log2+i\pi,0)$. The saddle expansion is defined with the integers for which the gradient of the phase
vanishes at the critical point. For the variable $\nu$ this is $\ell_2=0$: the $\delta$-derivative of the phase of $\mathcal E$ is odd in
$\delta$, so it vanishes at $\delta=0$, which is the critical point over $s_0$, and on the critical curve it is a continuous function
with values in $2\pi i\Z$. A factor $e^{2\pi i\ell_1\kappa/\hb}$ may remain; we absorb its linear phase into $\mathcal T$, with the choice of integers that makes the gradient vanish.

In both cases put $\sigma=2\cosh\nu'$. Then $\nu'^2$, resp.\ $\delta^2$, is an analytic function of $\sigma$ near $\sigma=\pm2$, and
$2\sinh\nu'\,d\nu'=d\sigma$. So in the variables $(\kappa,\mu,\sigma)$ the integrand is $\mathcal T\mathcal E\,d\kappa\,d\mu\,d\sigma$, with
phase and amplitude analytic near the critical point over $s_0$.

\emph{Step 3: change of variables.} By \cref{lem:fl}(2) the shift $\nu\mapsto\nu'$ does not change the formal saddle expansion, and by
Step~2 of the proof of \cref{lem:Z0} neither does the holomorphic change of variables $\nu'\mapsto\sigma$ at points near $s_0$ with $Z\ne\pm2$,
where $\sinh\nu'\ne0$ at the critical point. So near $s_0$, $\Psi_{\rm sad}$ is the formal saddle expansion of $\mathcal T\mathcal E$ in
$(\kappa,\mu,\sigma)$. Its critical point is $(\kappa,\mu,\sigma)=(\log Z,\log W,Z)$ (since $W_2+W_2^{-1}=Z$), which is analytic in $s$
near $s_0$.

\emph{Step 4: the Hessian.} At a critical point the Hessians are related by the square of the Jacobian, $d\nu/d\sigma=(W_2-W_2^{-1})^{-1}$
at $\hb=0$, and $(W_2-W_2^{-1})^2=Z^2-4$. By \cref{prop:dt-S1},
\[
	\det\widetilde H=\frac{\det H}{Z^2-4}=c'(s)\,(s^2-4)\,\mathsf N_p^2\mathsf M_p^2,
\]
an identity of analytic functions near $s_0$. It does not vanish at $s_0$: $c'(s_0)\ne0$ by assumption, $s_0\ne\pm2$ by Step~1,
$\mathsf N_p(s_0)\ne0$ since $Z(s_0)\ne0$, and $\mathsf M_p(s_0)\ne0$ since the zeros of $\mathsf M_p$ are poles of $c$.

\emph{Step 5: conclusion.} The critical point is non-degenerate at $s_0$, so the coefficients of the expansion are analytic at $s_0$. The
leading one is nonzero, since $e^{-2S^{\rm sad}_1}=\mathrm{const}\cdot c'(s)(c-2)(s-2)\mathsf M_p^2$ is finite and nonzero at $s_0$
($c(s_0)\ne2$ by Step~1). As in Step~4 of the proof of \cref{lem:Z0}, the $S^{\rm sad}_k$, $k\ge2$, are analytic at $s_0$.
\end{proof}

The same substitution, applied to Masbaum's factor in the variable $\mu$, removes the singularity of the Wick expansion at $s=-2$.

\begin{lemma}[the point $s=-2$]\label{lem:dt-sm2}
For every $p\in\Z\setminus\{0,\pm1\}$ and every $k\ge2$, $S^{\rm sad}_k$ is regular at $s=-2$.
\end{lemma}

\begin{proof}
\emph{Step 1: the other conditions of $\mathfrak B$.} The point $s=-2$ is not a ramification point (part (c) of the proof of
\cref{thm:dt-simple}). There $Z=-\frac{2p+1}{2p-1}\notin\{0,1,\infty,\pm2\}$, and $c$ is finite and different from $\pm2$
(\cref{lem:dt-B}(1)). So $W_2^2\ne1$, $ZW\ne1$, $Z\ne W$ and $c\ne Z+Z^{-1}$, and apart from $\det H=0$ the only condition of $\mathfrak B$ that holds is
$W^2=1$, with $W=-1$.

\emph{Step 2: the factor $\mathcal S$.} Put $\mu'=\mu+\hb/2$. In the exponent of $\mathcal S$ (\cref{def:tw-T}) we have
$\frac{(2p+1)\mu^2}{2\hb}+\frac{(2p-1)\mu}2=\frac{(2p+1)\mu'^2}{2\hb}-\mu'$ up to a constant,
$\log(e^{2\mu+\hb}-1)=\mu'+\log(2\sinh\mu')$, and the arguments of the last two functions $\lambda$ are $\kappa\pm\mu'+\frac\hb2$. So
\begin{gather*}
	\mathcal S=\mathrm{const}\cdot e^{\frac{\kappa^2}{2\hb}+\frac{i\pi\kappa}\hb+\frac{3\kappa}2}\cdot2\sinh\mu'\cdot\mathcal E_1,\\
	\mathcal E_1=\exp\Big[\frac{(2p+1)\mu'^2}{2\hb}+\frac{i\pi\mu'}\hb+\lambda(\kappa)-\lambda\big(\kappa+\mu'+\tfrac\hb2\big)-\lambda\big(\kappa-\mu'+\tfrac\hb2\big)\Big].
\end{gather*}
Near $s=-2$, $\mu'$ is close to $i\pi$; put $\mu'=i\pi+\delta$ and $\tilde\kappa=\kappa-i\pi$. Then
$\frac{(2p+1)\mu'^2}2+i\pi\mu'=\frac{(2p+1)\delta^2}2+2\pi i\,(p+1)\,\delta$ up to a constant, and $e^{2\pi i(p+1)\delta/\hb}$ is a constant
times $e^{2\pi i(p+1)\mu/\hb}$, a factor of the kind allowed in \cref{sec:crit}. The points $e^{\kappa\pm\mu'}$ are close to
$-Z(-2)=\frac{2p+1}{2p-1}\notin\{0,1,\infty\}$. As in Step~2 of the proof of \cref{lem:dt-Z2}, up to a constant and a factor
$e^{2\pi i(\ell_1\kappa+\ell_2\mu)/\hb}$, in which $\ell_2=0$ for the same reason as there, the two functions $\lambda$ are given by one
germ $\Lambda$ at $z=\log\frac{2p+1}{2p-1}$, and
\[
	\mathcal E_1=\exp\Big[\frac{(2p+1)\delta^2}{2\hb}+\lambda(\kappa)-\Lambda\big(\tilde\kappa+\delta+\tfrac\hb2\big)-\Lambda\big(\tilde\kappa-\delta+\tfrac\hb2\big)\Big]
\]
is even in $\delta$. Put $\sigma_1=2\cosh\mu'$; then $\delta^2$ is an analytic function of $\sigma_1$ near $\sigma_1=-2$, and
$2\sinh\mu'\,d\mu'=d\sigma_1$. So in the variables $(\kappa,\sigma_1,\nu)$ the integrand has phase and amplitude analytic near the critical
point over $s=-2$.

\emph{Step 3: conclusion.} As in Steps~3--5 of the proof of \cref{lem:dt-Z2}, near $s=-2$ the series $\Psi_{\rm sad}$ is the formal saddle
expansion in the variables $(\kappa,\sigma_1,\nu)$, at the critical point $(\log Z,s,\log W_2)$, which is analytic in $s$. The Jacobian is
$d\mu/d\sigma_1=(W-W^{-1})^{-1}$ at $\hb=0$, and $(W-W^{-1})^2=s^2-4$, so by \cref{prop:dt-S1}
\[
	\det\widetilde H=\frac{\det H}{s^2-4}=c'(s)\,(Z^2-4)\,\mathsf N_p^2\mathsf M_p^2 .
\]
This does not vanish at $s=-2$: $c'(-2)\ne0$ and $Z(-2)\ne\pm2$ by Step~1, and $\mathsf N_p(-2)=(-1)^p(2p+1)$,
$\mathsf M_p(-2)=(-1)^pp$. The leading coefficient of the expansion is nonzero, because
$e^{-2S^{\rm sad}_1}=\mathrm{const}\cdot c'(s)(c-2)(s-2)\mathsf M_p^2$ is finite and nonzero at $s=-2$. So the $S^{\rm sad}_k$, $k\ge2$,
are analytic at $s=-2$.
\end{proof}

So every point of $\mathfrak B$ at which $c$ is finite and which is not a ramification point is covered by one of
\cref{lem:dt-Z0,lem:dt-Z2,lem:dt-sm2}. On the saddle side the recurrence is therefore needed only at the ideal points.

\begin{definition}\label{def:dt-psi}
For $p\in\Z\setminus\{0,\pm1\}$ let $\psi_{(2,p)}$ be the genus-zero TR wave function of $(C',c,y')$ with Bessel vertices at the zeros of
$\mathsf M_p$ and base divisor $D_{(2,p)}$ of \eqref{eq:dt-D}, with the $\hb^0$ term $S_1=-\frac12\log(c'(s)(c-2)(s-2)\mathsf M_p^2)$.
\end{definition}

The main result of this section (\cref{thm:dt-main,thm:dt-BE}) is that the formal saddle-point expansion of the stripped sum $J^\flat_N$
is $C(\hb)\,\psi_{(2,p)}$. Each telescoping operator $P$ for the stripped summand with certificates as in \cref{thm:B1gen} annihilates
$\psi_{(2,p)}$, and $P^G=GPG^{-1}$ annihilates the non-perturbative wave function on $C$ in the knot framing.
Numerical tests through $\hb^2$ for $6_2$, $7_3$ and $8_2$, which also show that the Bessel vertices are needed, are
in \cref{app:checks} (\cref{prop:dt-62}).

\subsection{A recurrence and its symbol}\label{sec:dt-rec}
Write $\bar c_n=(-1)^nq^{n(n+3)/2}c_{p,n}$ and $h_n=\bar c_n\,d_{2,n}$. Since
\[
 q^n(q^{1+N})_n(q^{1-N})_n=(-1)^nq^{n(n+3)/2}t_n(x),\qquad x=q^N,
\]
the stripped sum of \cref{sec:dt-formula} is $J_N^\flat=\sum_{n\ge0}t_n(x)h_n$, and $\bar c_n$ is exactly the inner sum of
\eqref{eq:masbaum}. The factor $d_{2,n}$ satisfies
\begin{equation}\label{eq:dt-drec}
	q(1-qX)\,d_{2,n}-(1+q-2q^2X+q^4X^2)\,d_{2,n+1}+(1-q^2X)\,d_{2,n+2}=0,\qquad X=q^n.
\end{equation}
Indeed, write $u(n,k)$ for the summand of $d_{2,n}$ and $K=q^k$. The same linear combination of $u(n+i,k)$,
$0\le i\le2$, is $G(n,k+1)-G(n,k)$, where $G=R\,u$ with
\[
 R=\frac{q^4X^2(qX-1)(K-1)^2}{(qK^2-1)(K-qX)(K-q^2X)(q^2KX-1)}.
\]
Here the apparent poles at $k=n+1,n+2$ are removed before evaluation:
\[
 G(n,k)=\frac{q^4X^2(qX-1)(K-1)^2}{K^2}\,
 \frac{(q)_n q^{2k^2+k}}{(q)_{n+2-k}(q)_{n+2+k}}.
\]
The identity follows by cancelling the common factor $(q)_n q^{2k^2+k}/((q)_{n+2-k}(q)_{n+3+k})$ for $0\le k\le n+2$,
using $1/(q)_j=0$ for $j<0$ at the endpoints. Since $G(n,0)=0$ and $G(n,k)=0$ for $k\ge n+3$, summation gives \eqref{eq:dt-drec}.
At $q=1$ the characteristic roots are $\mu=1-X$ and $\mu=(1-X)^{-1}$.

Let $\chi_p(L;X)$ be the characteristic polynomial at $q=1$ of the inner recurrence of \cref{prop:inner} for $\bar c_n$,
of degree $I=|p|$ in $L$. Put $H_X(s)=\mathsf N_p(s)-X\mathsf N_{p-1}(s)$ and let $s_1,\dots,s_I$ be its roots, the points
of $C'=\mathbb P^1_s$ over a generic value $X$ of $Z$. By \cref{prop:inner}(4) the roots of $\chi_p$ are
\begin{equation}\label{eq:dt-Lroots}
	L_a=\frac{1-X}{s_a-X-X^{-1}},\qquad a=1,\dots,I .
\end{equation}
Put
\[
	V_p(X)=\text{the part prime to }X(1-X)(2-X)\text{ of }\operatorname{Res}_L\big(\chi_p(L;X),\chi_p(L(1-X)^2;X)\big).
\]

\begin{lemma}[the symbol of the product route]\label{lem:dt-shape}
Let $p\in\Z\setminus\{0,\pm1\}$ and $I=|p|$.
\begin{enumerate}
\item $h_n$ satisfies a recurrence $\sum_{i=0}^{2I}\gamma_i(q,X)\,h_{n+i}=0$ with coprime coefficients in $\Q[q,X]$, whose characteristic roots at $q=1$
are the $2I$ products $L_a\mu$, $\mu\in\{1-X,(1-X)^{-1}\}$.
\item The operator that \cref{prop:outer} attaches to this recurrence has symbol
\[
	\sigma(x,y)=m(x,X)\,\Gamma_p(X)\,\big(\mathsf N_p(c)-X\,\mathsf N_{p-1}(c)\big)\,A_{(2,p)}(c,X),\qquad X=\frac{xy+1}{x+y},
\]
where $A_{(2,p)}(c,Z)=0$ is the equation of $C'$ in the coordinates $(c,Z)$ of \cref{prop:dt-curve}, $m$ is a product of
integer powers of $x$, $X$ and $x-X$, and $\Gamma_p$ is a polynomial prime to $X$ dividing a product of $V_p$ and powers of
$1-X$, $2-X$. The equation of $C$ occurs in the symbol with multiplicity one.
\item For $z_0\in\C\setminus\{0,1,2\}$, $V_p(z_0)=0$ if and only if there are two points $s_a\ne s_b$ of $C'$ with
$Z(s_a)=Z(s_b)=z_0$ and $c(s_a)=s_b$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1) use the reduced recurrence of \cref{rw:def-reduced} for $\bar c_n$ and \eqref{eq:dt-drec} for $d_{2,n}$.
Express their shifts by iteration in windows of lengths $I$ and $2$ respectively, with coefficient rows $u_j,w_j$ over
$\Q(q,X)$. The row for $h_{n+j}$ in the products of the initial values is $r_j=u_j\otimes w_j$. At $q=1$ it is
$(e_1\otimes e_1)(C\otimes D)^j$, with $C,D$ the two companion matrices and $e_1$ the first coordinate row of each.

The $2I$ numbers $L_a\mu$ are distinct for generic $X$. Indeed, $H_X(s)$ is irreducible over $\C(X)$ since the numerator and
denominator of $Z$ are coprime, and its roots are distinct. Also $H_X(X+X^{-1})=X^{-p}(1-X)$ by \eqref{eq:tw-NM}.
Thus the $L_a$ are nonzero and conjugate over $\C(X)$. If $L_b=(1-X)^2L_a$, iteration of a Galois automorphism sending
$L_a$ to $L_b$ would make $(1-X)^2$ a root of unity.

Writing $V$ for the Vandermonde determinant, the determinant $\Delta$ of the first $2I$ rows satisfies
\[
 \Delta(1,X)=\pm\frac{V(L_a\mu)}{V(L_a)^2 V(\mu)^I}\ne0.
\]
Indeed, multiplication on the right by the tensor product of the two Vandermonde matrices of companion eigenvectors gives
the Vandermonde matrix of the products. The first $2I+1$ rows therefore satisfy a unique relation up to scale.
Take the signed maximal minors, clear denominators and divide by their common factor to obtain $\gamma_i$.
The relation is valid at $X=q^n$ for $n\ge0$, since the shifted leading coefficients used in the rows are monomials or
$1-q^{n+j+2}$ with $j\ge0$. At $q=1$ the last minor stays nonzero as a rational function of $X$, so the specialised relation
has degree $2I$ and its roots are the $L_a\mu$.

Outside $X=0,1,2$ the polynomial $\gamma_{2I}(1,X)$ divides $V_p$ in the sense of zero multiplicities. Indeed, the
denominators cleared above specialise to products of powers of $X$ and $1-X$. In the Vandermonde quotient the factors with
equal $\mu$ cancel against $V(L_a)^2$. The remaining product is, up to sign,
$\prod_{a,b}(L_a(1-X)-L_b(1-X)^{-1})/V(\mu)^I$, equal to the resultant defining $V_p$ up to units away from those three
values, since the leading coefficient of $\chi_p$ is $X^{-p}(1-X)$.

For (2) put $B=X+X^{-1}$, $\vartheta=c-B$ and $S=B+(1-X)^2\vartheta=2+(c-X)(X-1)^2$. By \eqref{eq:dt-Lroots},
\[
 \prod_{a,\mu}(1-L_a\mu\vartheta)
 =\frac{H_X(c)H_X(S)}{H_X(B)^2},\qquad
 A_{(2,p)}(c,X)\coloneqq\frac{H_X(S)}{1-X}.
\]
This last quotient is a polynomial with value $1$ at $X=1$. It is irreducible over $\C(X)$ as a polynomial in $c$
by the affine change $s=S$, and primitive over $\C[X]$: its leading coefficient has possible zeros only at $0,1$,
and at $X=0$ the polynomial is $\mathsf N_p(c+2)$. It defines $C'$ by \cref{prop:dt-curve}(5).
With $f,I''$ as in \cref{prop:outer} for the order-$2I$ recurrence, \eqref{eq:outer-symbol} now gives
\[
 \sigma(x,y)=\frac{x^{2I}X^{2I+2p-f}}{(x-X)^{2I+I''}}\,
 \frac{\gamma_{2I}(1,X)}{1-X}\,H_X(c)A_{(2,p)}(c,X).
\]
Here $1-X$ divides $\gamma_{2I}(1,X)$, since $\gamma_{2I}(1,X)\prod_{a,\mu}(1-L_a\mu\vartheta)$ is polynomial in $c$
and regular at $X=1$, and $H_1(c)\not\equiv0$. Absorb powers of $X$ from the quotient into $m$ and call the remaining factor
$\Gamma_p$. For generic $x$ the substitution $X=(xy+1)/(x+y)$ is invertible, and $A_{(2,p)}(c,X)$ has distinct roots in
$X$ for generic $c$. They give the sheets of $C$ and are nonconstant in $x$. The remaining factor $H_X(c)$ gives only
$y=x^{2p}$ by \eqref{eq:tw-NM}, so cannot contain the irreducible degree-$d$ curve $C$.

For (3), away from the three excluded values the leading and constant coefficients of $\chi_p$ do not vanish. The resultant
vanishes precisely when $L_a(1-z_0)=L_b(1-z_0)^{-1}$ for two distinct roots, or equivalently
$s_b-z_0-z_0^{-1}=(s_a-z_0-z_0^{-1})/(1-z_0)^2$. This says $s_b=c(s_a)$.
\end{proof}

\begin{theorem}[the operator annihilates the saddle expansion]\label{thm:dt-B1}
Let $p\in\Z\setminus\{0,\pm1\}$, and let $P'_{(2,p)}$ be the operator that \cref{prop:outer} attaches to the recurrence of
\cref{lem:dt-shape}(1). Then $P'_{(2,p)}\Psi_{\rm sad}=0$ to all orders in $\hb$ as a meromorphic identity on each sheet of
the critical curve outside $\mathfrak B$ with $c\ne2$.
\end{theorem}

\begin{proof}
\emph{Step 1: three summation variables.} Write the summand of the stripped triple sum as $F(n,k,m,l)=t_k(q^n)\,s(k,m)\,u(k,l)$, with $s$ the
summand of \eqref{eq:masbaum} (which contains $q^kq^{k(k+1)/2}(-1)^k$, the factor relating $q^k(q^{1+n})_k(q^{1-n})_k$ to $t_k$) and $u$ the
summand of $d_{2,k}$. The statement and the proof of
\cref{thm:B1gen} carry over verbatim to an identity
\[
	\sum_ja_j\,F(n+j,k,m,l)=(K-1)[R_1F]+(M-1)[R_2F]+(L-1)[R_3F],
\]
with $L$ the shift $l\mapsto l+1$, using \cref{lem:fl}(2) with the three shift vectors; and so does \cref{lem:two-step}, with $s$ replaced by
$su$ and the inner identity $\sum_i\gamma_i\,s(k+i,m)u(k+i,l)=(M-1)[R_{\rm in}^{(m)}su]+(L-1)[R_{\rm in}^{(l)}su]$.

\emph{Step 2: the inner identity.} Iterating the recurrence of \cref{prop:inner} at the level of summands gives
$s(k+j,m)=\sum_{a<I}V_{j,a}(X)\,s(k+a,m)+(M-1)[G^{(c)}_js]$, and likewise
$u(k+j,l)=\sum_{b<2}U_{j,b}(X)\,u(k+b,l)+(L-1)[G^{(d)}_ju]$ from \eqref{eq:dt-drec} with the certificate $R$. Multiplying, using
$(M-1)[A]\cdot B=(M-1)[AB]$ when $B$ does not depend on $m$ (and the same for $L$), and summing with the weights $\gamma_j$, the terms
$s(k+a,m)u(k+b,l)$ cancel by the definition of the $\gamma_j$, and what remains is the inner identity, with $R^{(m)}_{\rm in}$,
$R^{(l)}_{\rm in}$ polynomial in the $\gamma_j$, $V_{j,a}$, $U_{j,b}$, $G^{(c)}_j$, $G^{(d)}_j$ and in shift ratios of $s$ and $u$.

\emph{Step 3: the denominators at $q=1$.} The denominators of $V_{j,a}$, $U_{j,b}$ are shifted leading coefficients of the two
recurrences, at $q=1$ powers of $X$ and $1-X$ (\cref{lem:shape}(1) and \eqref{eq:dt-drec}). Those of $G^{(c)}_j$ are those
of the certificate in the proof of \cref{cor:P-all}(2) and of shift ratios of $s$ in $k$. Up to monomials their factors at
$q=1$ are $1-X$, $1-XW$, $1-X/W$ and $1-W^2$. Those of $G^{(d)}_j$ come from $R$, at $q=1$ up to monomials
$(1-W_2^2)(1-X/W_2)^2(1-XW_2)$, and from shift ratios of $u$,
$u(k+1,l)/u(k,l)=(1-q^{k+1})/((1-q^{k+1-l})(1-q^{k+l+2}))$, at $q=1$ $(1-X/W_2)(1-XW_2)$. Finally \cref{lem:two-step} adds
$c-X-X^{-1}$ and the denominators of $\Phi$, which are powers of $X$ and the factors $q^jx-X$, regular on the critical curve where
$c\ne Z+Z^{-1}$. On the critical curve $X=Z$, and $1-ZW_2$, $1-Z/W_2$ never vanish (proof of \cref{lem:dt-B}); every other factor
vanishes only where $Z\in\{0,1\}$, $ZW=1$, $Z=W$, $W^2=1$, $W_2^2=1$ or $c=Z+Z^{-1}$, i.e.\ in $\mathfrak B$. None of them vanishes identically.
\cref{thm:B1gen} in three variables gives the identity at generic points, hence meromorphically on each sheet.
\end{proof}

\subsection{Blocks at \texorpdfstring{$x=\infty$}{x = infinity}}\label{sec:dt-blocks}
Throughout this subsection $I=|p|$, and we use the operator $P'_{(2,p)}$ of \cref{thm:dt-B1} with the prefactor of \cref{thm:LO} removed.
We take the coefficients $\gamma_i\in\Q[q,X]$ of \cref{lem:dt-shape}(1) without a common factor, and absorb powers of $X$ in $\Gamma_p$ into $m(x,X)$.

\begin{lemma}[branches at $x=\infty$]\label{lem:dt-branches}
Let $p\in\Z\setminus\{0,\pm1\}$, and write the branches of the symbol of \cref{lem:dt-shape} at $x=\infty$ as $y\sim\xi x^s$.
\begin{enumerate}
\item At each zero $s_0$ of $\mathsf N_{p-1}$ the sheet of $C$ with $x\to\infty$ has $y=-x^3\big(1+(s_0-2)x^{-1}+O(x^{-2})\big)$.
\item The level-$0$ factor has one branch with $s=2p$, $\xi=1$; the factor $\Gamma_p(X)$ has branches with $s=0$ and $\xi$ a root of
$\Gamma_p$; the monomial factor contributes only $xy+1$ and $x+y$, with $s=\mp1$, $\xi=-1$.
\item Hence the branches with $(s,\xi)=(3,-1)$ are exactly those of (1), with pairwise distinct coefficients $b=s_0-2$ of $x^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Near $s_0$, $Z=\mathsf N_p/\mathsf N_{p-1}$ has a simple pole; put $\varepsilon=Z^{-1}$. Then $s-s_0=O(\varepsilon)$ and
$c=Z+(s-2)/(Z-1)^2=Z+(s_0-2)\varepsilon^2+O(\varepsilon^3)$, so on the sheet with $x\to\infty$,
$x=c-c^{-1}+O(c^{-3})=Z-\varepsilon+(s_0-2)\varepsilon^2+O(\varepsilon^3)$. Hence $Z-x=\varepsilon\big(1-(s_0-2)\varepsilon+O(\varepsilon^2)\big)$
and $1-xZ=-Z^2\big(1+O(\varepsilon^2)\big)$, so $y=(1-xZ)/(Z-x)=-Z^3\big(1+(s_0-2)\varepsilon+O(\varepsilon^2)\big)$; finally
$Z=x\big(1+O(x^{-2})\big)$.
(2) For $\Gamma_p$: on a branch with $X=X_0$ constant, $y=(1-xX_0)/(X_0-x)\to X_0$; a factor $1-X$ of $\Gamma_p$, which \cref{lem:dt-shape} does not exclude, would give the branch $y=1$. For the
monomial factor: $X=(xy+1)/(x+y)$, $xX-1=y(x^2-1)/(x+y)$ and $x-X=(x^2-1)/(x+y)$. For the level-$0$ factor
$\mathsf N_p(c)-X\mathsf N_{p-1}(c)$: its zero set is $\{X=Z(s),\ c=s\}$; with $s=W+W^{-1}$ and $x=W$, the formula $Z=(1+W^{2p+1})/(W+W^{2p})$
gives $1-WZ=W^{2p}(1-W^2)/(W+W^{2p})$ and $Z-W=(1-W^2)/(W+W^{2p})$, so this factor is exactly the curve $y=x^{2p}$ (the branch
$x=W^{-1}$ gives the same curve). (3) follows from (1), (2) and the description of $C$ in \cref{prop:dt-curve}: the other sheets of $C$ over
$x=\infty$ have $y\to1$ at $s=2$ and at the zeros of $\mathsf M_p$, and growth exponent $2p$ or $2p+2$ at $o_\infty$ by \cref{lem:dt-oinf-sheet} below.
\end{proof}

\begin{lemma}[the upper end of the sum for $K(2,p)$]\label{lem:dt-top}
Let $p\in\Z\setminus\{0,\pm1\}$ and $m=\deg\mathsf N_{p-1}$. Condition {\rm(O2)} holds for $P'_{(2,p)}$ with $(s,\xi,\gamma,m)=(3,-1,0,m)$.
\end{lemma}

\begin{proof}
We follow the proof of \cref{lem:top}; only the weights and the gauge change.

\emph{Step 0: formal solutions of the inner recurrence at $X=\infty$.} Let $g^{(e)}_c$, $0\le e<m$, be the series of \cref{lem:inner-inf}.
For \eqref{eq:dt-drec} put $G(q^k)=H_k h(q^k)$, $H_k=(-1)^kq^{k(k+1)/2}$. Then $H_{k+1}/H_k=-qX$ and
$H_{k+2}/H_k=q^3X^2$, and \eqref{eq:dt-drec} becomes
\[
	q(1-qX)\,h(X)+qX\,(1+q-2q^2X+q^4X^2)\,h(qX)+q^3X^2(1-q^2X)\,h(q^2X)=0 .
\]
Its terms in $X^3$ are $q^5X^3\big(h(qX)-h(q^2X)\big)$. For $h=\sum_{r\ge0}h_rX^{-r}$ the coefficient of $X^{3-r}$ is
$q^5(q^{-r}-q^{-2r})h_r$ plus terms in $h_0,\dots,h_{r-1}$, and $q^{-r}\ne q^{-2r}$ for $r\ge1$. So there is a unique solution with
$h_0=1$, $h\in1+X^{-1}\Q(q)[[X^{-1}]]$. The recurrence of \cref{lem:dt-shape}(1) is a consequence of the two inner recurrences
(its coefficients are the relation between the products of the shifts), so it annihilates $g^{(e)}=g^{(e)}_cG$ formally.

\emph{Step 1.} Fix a real $q>1$ outside a countable set, $e<m$, and a large $R$; let $g(q^k)$ be $H_k$ times the truncation of $g^{(e)}_ch$ after $X^{-e-R}$ at $X=q^k$.
Since $H_{k+i}/H_k=(-1)^iq^{i(i+1)/2}X^i$, the coefficients after removing $H_k$ have degrees at most
$\delta_\gamma=\max_i(\deg_X\gamma_i+i)$. As in \cref{lem:top}, $(\gamma g)(X)=\sum_i\gamma_i(X)g(q^iX)$ satisfies
$|(\gamma g)(q^k)|\le C\,q^{k(k+1)/2}q^{-kL}$ for $k\ge0$, with $L=R+1+e-\delta_\gamma$. Put $\psi(n)=\sum_{0\le k<n}g(q^k)t_k(q^n)$ and
\[
	\Theta_3(n)=(-1)^{n-1}q^{3n(n-1)/2},\qquad \frac{\Theta_3(n+j)}{\Theta_3(n)}=(-1)^jq^{3j(j-1)/2}x^{3j},
\]
which is the gauge $\mathfrak g$ of \cref{def:block} for $(3,-1,0)$. With $k=n-1-j$ we have
$(-1)^kq^{k(k+1)/2}=(-1)^{n-1}q^{n(n-1)/2}\,(-1)^j\,t^j\,q^{j(j+1)/2}$, so the term $j$ of $\psi(n)/\Theta_3(n)$ is
\[
	(-1)^j\,t^{2j}q^{j(j+1)/2}\,T_{j,n}\,(g^{(e)}_ch)_{\rm trunc}\big(Q^{j+1}t^{-1}\big),
\]
with $T_{j,n}\in\,]0,1]$ as in \cref{lem:top}. For $j\le n-1$ we have $t^{2j}q^{j(j+1)/2}\le t^{j}\,(tq^{n/2})^{j}\le t^{3j/2}$, so the
tail $j>J$ is $O(t^{J+1})$, and the term $j=0$ is $t^e$ times a nonzero constant plus $O(t^{e+1})$. Hence $\psi/\Theta_3$ has an asymptotic
expansion $\phi=t^e(c_e+O(t))$, $c_e\ne0$.

\emph{Step 2.} The identity \eqref{rw:eq-outer-k} holds with $\beta'$ replaced by $\gamma$ and $I$ by $2I$, and \eqref{rw:eq-Ppsi} with
$\beta'g$ replaced by $\gamma g$. In the range $0\le k'\le n-1$ the extra factor $q^{k'(k'+1)/2}$ in the bound for $(\gamma g)(q^{k'})$ is
equal to $q^{n(n-1)/2}t^jq^{j(j+1)/2}\le|\Theta_3(n)/\Theta(n)|\,t^{j/2}$, $k'=n-1-j$; in the range $n\le k'<n+I''$ it is at most
$|\Theta_3(n)/\Theta(n)|$ times a power of $x$; and the range $-2I\le k'<0$ is $O(x^{C_1})$. So the three estimates of \cref{lem:top} give
$(P'_{(2,p)}\psi)(n)=O(\Theta_3(n)\,t^{L-C_1})$.

\emph{Step 3} is that of \cref{lem:top} with the gauge $\Theta_3$ and the coefficients $\tilde A_j$ of \cref{def:block} for $(3,-1,0)$:
\cref{lem:O2-conv} gives (O2).
\end{proof}

\begin{proposition}[the block of slope $3$]\label{prop:dt-slope3}
Let $p\in\Z\setminus\{0,\pm1\}$, $I=|p|$, and let $\gamma_0,\dots,\gamma_{2I}$ be the coefficients of the recurrence of \cref{lem:dt-shape}(1).
Then $(3,-1,0,\deg\mathsf N_{p-1})$ is an ordinary block of $P'_{(2,p)}$ at $x=\infty$, and the WKB solutions on the sheets over the zeros
of $\mathsf N_{p-1}$ are regular there in the sense of \cref{lem:reg-inf}. The proof uses the condition
\begin{itemize}
\item[(E1)] $\operatorname{ord}_X$ and $\deg_X$ of $\gamma_0$ and of $\gamma_{2I}$ are the same at $q=1$ as for generic $q$,
\end{itemize}
which holds for every $p$ by \cref{prop:dt-E1} below (it was first checked directly for $2\le|p|\le4$, \texttt{dtwist\_E2.wl}, which also
confirms \cref{lem:dt-Xinf}).
\end{proposition}

\begin{proof}
Let $\delta_j$, $\ell_j(q)$ be the order of the pole of $a_j$ at $x=\infty$ and its leading coefficient, $\delta^{\rm cl}_j\le\delta_j$ the order
of $a_j(1,x)$, $M_s=\max_j(\delta_j+sj)$ and $M^{\rm cl}_s$ the same for the $\delta^{\rm cl}_j$. Write $D'=2I+I''$, $N=2I-I''$, $f$ for the
integers of \cref{prop:outer} applied to $\gamma$, and $m=\deg\mathsf N_{p-1}$.

\emph{Step 1: the top.} The proof of \cref{prop:slope0}(1) applies verbatim (with $I$ replaced by $2I$ and $\beta'$ by $\gamma$): $\delta_j\le N$ for
all $j$, and $\sum_j([x^N]a_j)\rho^j$ is a unit times $\rho^{2I-f}\gamma_0(q,\rho)$. So $\delta_j=N$ only for
$j\in[j_{\rm lo},j_{\rm hi}]$, with equality at both endpoints, $j_{\rm lo}=2I-f+\operatorname{ord}\gamma_0$, $j_{\rm hi}=2I-f+\deg\gamma_0$, and by (E1) $\ell_{j_{\rm lo}}(1)\ell_{j_{\rm hi}}(1)\ne0$.

\emph{Step 2: a bound of slope $1$.} We claim $\delta_j\le N-(j-j_{\rm hi})$ for $j\ge j_{\rm hi}$. Expand
$\sum_ja_jr_j=F$ (\cref{prop:outer}) in powers of $x^{-1}$ at fixed $X$ and put $A_d(\rho)=\sum_j([x^d]a_j)\rho^j$. Each factor
$(q^{m'}xX-1)/(q^{m'-1}x-X)$ of $r_j$ is $qX\big(1-(q^{m'}xX)^{-1}\big)\big(1-q^{1-m'}X/x\big)^{-1}$, so $[x^{-u}]r_j$ is $X^j$ times a
Laurent polynomial in $X$ of degree at most $u$, and $[x^0]r_j=X^j$. Comparing the coefficients of $x^{N-i}$,
\[
	A_{N-i}(X)=[x^{N-i}]F-\sum_{u\ge1}\sum_j[x^{N-i+u}]a_j\,[x^{-u}]r_j .
\]
The term $F_{i'}$ of $F$ (proof of \cref{lem:ends}) has order $x^{N-i'}$, and $[x^{N-i'-u}]F_{i'}$ has degree at most
$\deg\gamma_{i'}-f+2I+u$ in $X$, which is at most $j_{\rm hi}+i'+u$ because $\deg\gamma_{i'}-i'\le\deg\gamma_0$ (\cref{lem:dt-Xinf}). By induction on $i$, $\deg A_{N-i}\le j_{\rm hi}+i$, which is the
claim.

\emph{Step 3: the end coefficients.} As in \cref{lem:ends}, $a_{D'}=\operatorname{Res}F_{2I}/\operatorname{Res}r_{D'}$ at $X=q^{D'-1}x$, and
the leading coefficient in $x$ of $\gamma_{2I}(q^{D'-1-2I}x)$ is the top coefficient of $\gamma_{2I}$ times a power of $q$. Counting
orders ($\operatorname{Res}r_j$ has order $x^{j+1}$) gives $\delta_{D'}=\deg\gamma_{2I}-f-2I''$, and $\ell_{D'}(1)\ne0$ by (E1); so
$\delta_{D'}=\delta^{\rm cl}_{D'}$. At $X=q^{D'-2}x$ only $r_{D'-1}$, $r_{D'}$, $F_{2I-1}$ and $F_{2I}$ have poles, and
$a_{D'-1}\operatorname{Res}r_{D'-1}=\operatorname{Res}(F_{2I-1}+F_{2I})-a_{D'}\operatorname{Res}r_{D'}$; counting orders,
\[
	\delta_{D'-1}\le\max(\deg\gamma_{2I-1}+1,\deg\gamma_{2I})-f-2I''+1 .
\]

\emph{Step 4: the classical polygon.} By \cref{lem:dt-branches} and Step 1, the polygon of the symbol at $x=\infty$ has the horizontal edge
$[j_{\rm lo},j_{\rm hi}]$ at height $N$, and to its right the edges of slope $-s$ for the branches with $s>0$, in increasing order of $s$,
of length the number of branches: $s=1$ (length $e_2$, the multiplicity of the factor $x+y$ in the symbol of $P'_{(2,p)}$), $s=3$ (length $m$), and for $p\ge2$ also $s=2p$ and
$s=s_\infty=2p+2$ (length $1$ each); for $p\le-2$ the branches with $s=2p<0$ lie to the left. So the classical edge of slope $-3$ is
$[j_a,j_b]$, $j_a=j_{\rm hi}+e_2$, $j_b=j_a+m$, with $j_b=D'$ for $p\le-2$ and $j_b=D'-2$ for $p\ge2$, and
$M^{\rm cl}_3=N-e_2+3j_a$.

\emph{Step 5: $M_3=M^{\rm cl}_3$.} Since $\delta_j\ge\delta^{\rm cl}_j$, $M_3\ge M^{\rm cl}_3$. For $j\le j_{\rm hi}$, $\delta_j+3j\le N+3j_{\rm hi}\le
M^{\rm cl}_3$; for $j_{\rm hi}<j\le j_a$, Step 2 gives $\delta_j+3j\le N+j_{\rm hi}+2j\le M^{\rm cl}_3$. Suppose $M_3>M^{\rm cl}_3$, and let
$\mathcal J$ be the support of $\mathfrak e_3(q,\cdot)$. Then $\mathcal J\subset\,]j_a,D']$, and by \cref{lem:dt-top} $\max\mathcal J-\min\mathcal J\ge m$.
For $p\le-2$ this is impossible, since $D'-j_a=m$. For $p\ge2$ it forces $\max\mathcal J\in\{D'-1,D'\}$. But $\delta_{D'}+3D'=
\delta^{\rm cl}_{D'}+3D'\le M^{\rm cl}_3$ by Step 3, and $\delta^{\rm cl}_{D'-1}=\delta^{\rm cl}_{D'}+s_\infty$, $\delta^{\rm cl}_{j_b}=\delta^{\rm cl}_{D'-1}+2p$,
so $\delta_{D'-1}+3(D'-1)\le M^{\rm cl}_3$ is equivalent to $\delta_{D'-1}\le\delta^{\rm cl}_{D'}+s_\infty+2p-3$, which follows from Step 3,
$\delta^{\rm cl}_{D'}=\deg\gamma_{2I}-f-2I''$, $s_\infty=2p+2$ (\cref{lem:dt-oinf-sheet}) and $\deg\gamma_{2I-1}=\deg\gamma_{2I}+2p\le\deg\gamma_{2I}+4p-3$
(\cref{lem:dt-Xinf}). Hence $M_3=M^{\rm cl}_3$.

\emph{Step 6: conclusion.} By Step 5, $\mathfrak e_3(1,\rho)$ is the edge polynomial of slope $-3$ of the symbol, so by
\cref{lem:dt-branches}(3) its root $\rho=-1$ has multiplicity exactly $m$, which is (O1). (O2) is \cref{lem:dt-top}. The coefficients
$b_i=s_0-2$ are pairwise distinct, so \cref{lem:reg-inf}(2) applies.
\end{proof}

\begin{lemma}[the inner recurrences at $X=0$]\label{lem:dt-X0}
\begin{enumerate}
\item The recurrence \eqref{eq:dt-drec} has, at $X=0$, the two formal solutions $D_e\in X^e(1+X\Q(q)[[X]])$, $e=0,1$.
\item Let $p\le-2$ and $\lambda=2p+2$. The Newton polygon at $X=0$ of the recurrence of \cref{prop:inner} (reduced form) has exactly one
edge with $g(q^{k+1})/g(q^k)\sim\rho X^{\lambda}$, of length $1$, with $\rho=q^\lambda$, and all its other edges have $\lambda=1$.
Hence there is a formal solution $G_c(q^k)=q^{\lambda k(k-1)/2}q^{\lambda k}\big(1+X\Q(q)[[X]]\big)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $g=\sum_rg_rX^r$ the coefficient of $X^r$ in \eqref{eq:dt-drec} is $(q^r-1)(q^r-q)g_r$ plus terms in $g_0,\dots,g_{r-1}$. The
pivots vanish for $r=0,1$, and the equation for $X^1$ is $g_1(q-q-q^2+q^2)+g_0(-q^2+2q^2-q^2)=0$ identically, so $g_0,g_1$ are free and
all other $g_r$ are determined.

(2) Write $I=-p$, $X'=q^IX$, and $P_p({\mathfrak u};X')=\sum_{i=0}^I\hat\beta_iB_i$ with $B_i=\prod_{l=i+1}^I\pi_l$, $\pi_l=1-q^lX{\mathfrak u}+q^{2l+1}X^2$ (the
definition of the $\hat\beta_i$ in the proof of \cref{prop:inner}). Since $\pi_l=(1-q^lXM^{-1})(1-q^{l+1}XM)$, $\pi_l$ vanishes at $M=q^lX$.

\emph{The top coefficient.} At $M=q^IX=X'$ every $B_i$ with $i<I$ vanishes and $B_I=1$, so $\hat\beta_I=P_p=\mathfrak L_p(M;X')/{\mathfrak v}$
there. The first term of $\mathfrak L_p$ contains $1-X'M^{-1}=0$, and ${\mathfrak v}=(1-qM^2)/M$, so $\hat\beta_I=M^{-p}(1-M)=(q^IX)^I(1-q^IX)$.

\emph{The next one.} At $M=q^{I-1}X$ the $B_i$ with $i<I-1$ vanish and $B_{I-1}=\pi_I=(1-q)(1-q^{2I}X^2)$, so
$\hat\beta_{I-1}=(P_p-\hat\beta_I)/\pi_I$ there. Now $\mathfrak L_p=q^{-I}M^{-I}(1-qM)(1-q)+O(X^{I-1})$ and ${\mathfrak v}^{-1}=M(1+O(X^2))$, so
$\hat\beta_{I-1}=q^{-I}M^{1-I}(1+O(X))=q^{-I-(I-1)^2}X^{1-I}(1+O(X))$.

\emph{A lower bound.} Put $v=X{\mathfrak u}$. By Step~1 of the proof of \cref{prop:inner}, $P_p({\mathfrak u};X')=a({\mathfrak u})-X'b({\mathfrak u})$ with
$\deg a\le I-1$ (the $X$-free part of $\mathfrak L_p$ has lowest power $M^{-I}$) and $\deg b\le I$. So $P_p=\sum_jd_j(X)v^j$ with
$\operatorname{ord}_Xd_j\ge1-I$. The $B_i$ are polynomials in $v$ with coefficients in $\Z[q^{\pm1},X^2]$, of degree $I-i$ with leading
coefficient a unit of $\Q(q)$, so the inverse change of basis has coefficients in $\Q(q)[X]$, and $\operatorname{ord}_X\hat\beta_i\ge1-I$ for all $i$,
with equality for $i=0$ (the coefficient of $v^I$ is $X^{-I}$ times that of $M^{-I-1}$ in $\mathfrak L_p(M;X')$, which is $-q^{-I}X'=-X$) and for $i=I-1$.

\emph{The polygon.} $\beta'_i=X^a\hat\beta_i\prod_{l=i}^{I-1}\big({-q^{l+2}}X(1-q^{l+1}X)\big)/(1-q^IX)$, so
$\operatorname{ord}\beta'_i-a\ge1-i$ for $i<I$, with equality at $i=0$ and $i=I-1$, and $\operatorname{ord}\beta'_I-a=I$. The lower convex hull of
the points $(i,\operatorname{ord}\beta'_i)$ is therefore the segment of slope $-1$ from $i=0$ to $i=I-1$ (that is, $\lambda=1$) followed by the
segment of slope $2I-2$ from $i=I-1$ to $i=I$ ($\lambda=2-2I=2p+2$). On the latter, with $g(q^k)=\rho^kq^{\lambda k(k-1)/2}$, the edge
equation is $c_{I-1}q^{\lambda(I-1)(I-2)/2}+c_Iq^{\lambda I(I-1)/2}\rho=0$, where the leading coefficients are
$c_{I-1}=-q^{-I-(I-1)^2+I+1}=-q^{1-(I-1)^2}$ and $c_I=q^{I^2}$. Hence $\rho=q^{1-(I-1)^2-I^2+2(I-1)^2}=q^{2-2I}=q^\lambda$.
For $r\ge1$ the pivot of the coefficient of $X^r$ in the gauged series is the edge polynomial at $\rho q^r\ne\rho$ (the other edge
has $\lambda=1$ and only enters at higher order), so the formal solution exists. For $-17\le p\le-2$ the polygon was also computed
directly from the closed form (\texttt{dtwist\_X0.wl}).
\end{proof}

\begin{lemma}[the lower end of the sum]\label{lem:dt-bottom}
Let $p\le-2$. Condition {\rm(O2)} holds for $P'_{(2,p)}$ with $(s,\xi,\gamma,m)=(2p,1,2p,2)$.
\end{lemma}

\begin{proof}
We follow the proof of \cref{lem:top} with a real $q\in\,]0,1[$ outside a countable set, and $n=-m\to-\infty$, so that $x=q^n=q^{-m}\to\infty$
and $t=x^{-1}=q^m$. The weights are $g^{(e)}=G_cD_e$, $e=0,1$, formal solutions at $X=0$ of the recurrence of \cref{lem:dt-shape}(1)
(\cref{lem:dt-X0}), truncated after a large power of $X$; and $\psi(n)=\sum_{k=0}^{m-1}g(q^k)\,t_k(q^n)$.

\emph{Step 1.} Since $q^{-m}+q^m-q^l-q^{-l}=q^{-m}(1-q^{m+l})(1-q^{m-l})$, we have $t_k(q^{-m})=x^k\prod_{l=1}^k(1-q^{m+l})(1-q^{m-l})$,
which vanishes for $k\ge m$. With $k=m-1-j$ it is $x^{m-1}t^j$ times $T_{j,m}$ of \cref{lem:top} with $Q=q$, analytic in $t$ for fixed $j$, bounded by $1$ and with a nonzero limit. The
gauge of $G_c$ at $k=m-1-j$ is that at $k=m-1$ times $q^{\lambda(j^2-(2m-3)j)/2}q^{-\lambda j}$; since $\lambda<0$ and $q<1$ this is at most
$t^{|\lambda|j/2}$ times a constant to the power $j$ for $j\le m-1$. And $D_e(q^k)=X^e(\dots)$ with $X=q^{m-1-j}=t\,q^{-1-j}$. So, with
\[
	\Theta_{\rm b}(n)=x^{m-1}\,q^{\lambda(m-1)(m-2)/2}q^{\lambda(m-1)},\qquad \frac{\Theta_{\rm b}(n+1)}{\Theta_{\rm b}(n)}=q^{-2}x^{-2}\cdot q^{2\lambda}x^{\lambda}q^{-\lambda}
	=q^{2p}\,x^{2p},
\]
$\psi/\Theta_{\rm b}$ has an asymptotic expansion $t^e(c_e+O(t))$, $c_e\ne0$, and $\Theta_{\rm b}$ is the gauge $\mathfrak g$ of
\cref{def:block} for $(2p,1,2p)$.

\emph{Step 2.} The identity \eqref{rw:eq-outer-k} at $x=q^{-m}$, multiplied by $g(q^k)$ and summed, gives \eqref{rw:eq-Ppsi} with $I$ replaced by $2I$, $\beta'$ by $\gamma$ and upper limit $m-1$. Indeed, for $m>I''+2I$ the denominators $q^{j'-m}-q^{k'}$ of
$\Phi(q^{-m},q^{k'})$ do not vanish for $k'\ge-2I$, and $t_{k'}(q^{-m})=0$ for $k'\ge m$. In the remaining range $\Phi=O(x^{C_1})$.
After removal of the gauge of $G_c$, the shifted coefficients have orders $\operatorname{ord}_X\gamma_i+\lambda i$, bounded below independently
of the truncation. Thus $(\gamma g)(q^{k'})$ for $k'\ge0$ is bounded by the gauge times $Cq^{k'L}$, with $L$ growing with the truncation order.
Putting $k'=m-1-j$ and using Step~1, the contribution is bounded by
$C\Theta_{\rm b}(n)t^{L-C_1}q^{-L}\sum_{j=0}^{m-1}(t q^{-L})^j$.
The terms $-2I\le k'<0$ are $O(x^{C_1})$, negligible against $\Theta_{\rm b}(n)=q^{pm(m-1)}$. Hence $(P'_{(2,p)}\psi)(n)=O(\Theta_{\rm b}(n)t^{L-C_1})$.

\emph{Step 3} is that of \cref{lem:top}: \cref{lem:O2-conv} gives (O2) for $q\in\,]0,1[$ outside a countable set, hence identically.
\end{proof}

\begin{lemma}[the sheet at $o_\infty$]\label{lem:dt-oinf-sheet}
On the sheet of $C$ at $o_\infty$,
\[ y=x^{2p}(1-x^{-1})^{-2}\big(1+O(x^{2p+1})\big)\quad(p\le-2),\qquad y=x^{2p+2}(1-x^{-1})^{2}\big(1+O(x^{1-2p})\big)\quad(p\ge2). \]
So $(s_\infty,\xi_\infty)=(2p,1)$ with $b=2$ for $p\le-2$, and $(2p+2,1)$ for $p\ge2$.
\end{lemma}

\begin{proof}
For $p\le-2$ put $\varepsilon=W^{2p}$, which tends to $0$ as $W\to\infty$. By the identities in the proof of \cref{lem:dt-branches},
$Z=W+(1-W^2)/(W+\varepsilon)$ and $1-WZ=\varepsilon(1-W^2)/(W+\varepsilon)$; we treat $\varepsilon$ as a variable independent of $W$ and expand to first
order in it (the remainders are $O(\varepsilon^2)$ times powers of $W$ bounded by those displayed). At $\varepsilon=0$, $Z=W^{-1}$ and
$c=Z+(s-2)/(Z-1)^2=W^{-1}+\frac{(W-1)^2/W}{(1-W)^2/W^2}=W+W^{-1}$, so $x=W$ on the sheet with $x\to\infty$. To first order,
$\partial_\varepsilon Z=(W^2-1)/W^2$ and $\partial_Zc=1-2(s-2)/(Z-1)^3=1+2W^2/(W-1)$ at $Z=W^{-1}$, so $x-W=\varepsilon\big(1+2W^2/(W-1)\big)$, using
$\partial_xc=1-x^{-2}$. Since $Z=(xy+1)/(x+y)$, we have $y=(1-xZ)/(Z-x)$, and
\[ 1-xZ=(1-WZ)-(x-W)Z=\frac{\varepsilon}{W}\Big(1-W^2-1-\frac{2W^2}{W-1}\Big)=-\varepsilon\,\frac{W(W+1)}{W-1},\qquad Z-x=-\frac{W^2-1}{W}, \]
up to relative errors $O(\varepsilon W)$. Hence $y=\varepsilon W^2/(W-1)^2\,(1+O(\varepsilon W))$, and $\varepsilon=x^{2p}(1+O(\varepsilon W))$.

For $p\ge2$ put $\eta=Z-W=(1-W^2)/(W+W^{2p})=-W^{2-2p}(1+O(W^{-2}))$ and expand to first order in $\eta$. At $\eta=0$, $c=W+W^{-1}$ and $x=W$ as
before. Now $\partial_Zc=1-2(s-2)/(Z-1)^3=1-2/(W(W-1))$ at $Z=W$, so $x-W=\eta\,(1-2/(W(W-1)))/(1-W^{-2})$ to first order.
Since $\partial_Z^2 c=O(W^{-3})$ and $\partial_x^2(x+x^{-1})=O(W^{-3})$ along this expansion, the remainder in $x-W$ is $O(\eta^2 W^{-3})$. Thus
\[ Z-x=\frac{\eta}{(W-1)^2}+O(\eta^2 W^{-3}),\qquad 1-xZ=1-W^2+O(\eta W), \]
so $y=(1-xZ)/(Z-x)=-(W^2-1)(W-1)^2/\eta\,(1+O(W^{1-2p}))=W^{2p}(W-1)^2(1+O(W^{1-2p}))$, using $W+W^{2p}=W^{2p}(1+W^{1-2p})$.
\end{proof}

\begin{lemma}[slopes of the recurrences at $X=0,\infty$]\label{lem:dt-Xinf}
Let $|p|\ge2$, $I=|p|$. Write $\mu$ for the exponents at $X=\infty$ ($g(q^{k+1})/g(q^k)\sim\rho X^\mu$; edges of slope $-\mu$ of the upper hull of
the points $(i,\deg_X\cdot)$) and $\lambda$ for those at $X=0$ (lower hull of $(i,\operatorname{ord}_X\cdot)$), with multiplicities.
\begin{enumerate}
\item The reduced inner recurrence of \cref{prop:inner} has $\mu=0$ ($I-1$ times) and $\mu=2I-1$ (once) for $p\ge2$, and $\mu=0$ ($I$ times) for
$p\le-2$. For $p\ge2$, $\deg_X\beta'_I=\deg_X\beta'_{I-1}-(2I-1)$.
\item The recurrence \eqref{eq:dt-drec} has $\mu=\pm1$ and $\lambda=0$ (twice).
\item The recurrence of \cref{lem:dt-shape}(1) has $\mu\in\{\pm1\ (I-1\text{ times each}),\,2p-2,\,2p\}$ for $p\ge2$ and $\mu=\pm1$ ($I$ times each)
for $p\le-2$; for $p\le-2$ it has $\lambda=1$ ($2I-2$ times) and $\lambda=2p+2$ (twice).
\end{enumerate}
Consequently: $\deg\gamma_i-i\le\deg\gamma_0$ for all $i$ (used in Step~2 of the proof of \cref{prop:dt-slope3}); $\operatorname{ord}\gamma_i+i\ge\operatorname{ord}\gamma_0$
for $p\le-2$; and $\deg\gamma_{2I-1}=\deg\gamma_{2I}+2p$ for $p\ge2$.
\end{lemma}

\begin{proof}
(1) As in the proof of \cref{lem:dt-X0}(2), $\hat\beta_I=M^{-p}(1-M)$ at $M=q^IX$. Put $w={\mathfrak u}/X$. Then $\pi_l=X^2(q^{2l+1}-q^lw+X^{-2})$,
so $B_i=X^{2(I-i)}\tilde B_i$ with $\tilde B_i$ a polynomial in $w$ of degree $I-i$ with coefficients in $\Z[q^{\pm1},X^{-2}]$ and unit leading
coefficient, and the change of basis between the $w^j$ and the $\tilde B_i$ is triangular over $\Q(q)[X^{-2}]$. By Step~1 of the proof of
\cref{prop:inner} all coefficients of $P_p$ in ${\mathfrak u}$ have degree $\le1$ in $X$, and the coefficient of ${\mathfrak u}^I$ is $1$ for $p\ge1$ and $-X$
for $p\le-1$. So $P_p=\sum_jX^jc_jw^j$ has degree $\le H$ in $X$, with $H=I$ ($p\ge2$) or $I+1$ ($p\le-2$), attained by the term $w^I$; hence
$\deg\hat\beta_i\le H-2(I-i)$, with equality for $i=0$. With $\beta'_i=X^a\hat\beta_i\prod_{l=i}^{I-1}\big({-q^{l+2}}X(1-q^{l+1}X)\big)/(1-q^IX)$ we get
$\deg\beta'_i-a\le H-1$ for all $i$, with equality at $i=0$. At $i=I$: $\deg\hat\beta_I=1-p$, so $\deg\beta'_I-a=-p$, which is $H-1$ for $p\le-2$
(so the polygon is horizontal: $\mu=0$, $I$ times) and $-I=H-1-(2I-1)$ for $p\ge2$. For $p\ge2$ we also need equality at $i=I-1$: at
$M=q^{I-1}X$, with $X\to\infty$, $\mathfrak L_p(M;q^IX)=-q^{p+1}(1-q)M^{p+1}(1+O(X^{-1}))$, ${\mathfrak v}=-qM(1+O(X^{-2}))$ and
$\pi_I=-(1-q)q^{2I}X^2(1+O(X^{-2}))$, so $\hat\beta_{I-1}=(P_p-\hat\beta_I)/\pi_I=-q^{p-2I}M^pX^{-2}(1+O(X^{-1}))$, of degree $I-2=H-2$, and
$\deg\beta'_{I-1}-a=H-1$. So the upper hull is horizontal on $[0,I-1]$ and has slope $-(2I-1)$ on $[I-1,I]$.

(2) The coefficients of \eqref{eq:dt-drec} have degrees $1,2,1$ and orders $0,0,0$ in $X$.

(3) The recurrence of \cref{lem:dt-shape}(1) has order $2I$, the product of the orders, and is the operator of the cyclic vector
$h=c\cdot d$ of the tensor product of the $q$-difference modules of the inner recurrence and of \eqref{eq:dt-drec} (proof of
\cref{lem:dt-shape}). The slopes of a tensor product are the pairwise sums of the slopes of the factors, with multiplicities
(formally each module splits into pure isoclinic parts, and a tensor product of pure parts of slopes $\mu,\mu'$ is pure of slope
$\mu+\mu'$; see \cite{Adams,RSZ}). One may specialise $q$ to a transcendental real number greater than $1$, which preserves all orders, degrees and ranks, and use the inverse shift at infinity. Insert (1), (2) and, for $\lambda$, \cref{lem:dt-X0}(2). The consequences: all $\mu\ge-1$, so every
edge of the upper hull has slope $\le1$; all $\lambda\le1$ for $p\le-2$, so every edge of the lower hull has slope $\ge-1$; and for $p\ge2$
the largest exponent $2p$ is simple, so the last edge $[2I-1,2I]$ has slope $-2p$.
\end{proof}

\begin{lemma}[the inner recurrence at $X=0$]\label{lem:inner-zero}
Let $p\in\Z\setminus\{0,\pm1\}$, $I=|p|$, and $m_0=I$ for $p\ge2$, $m_0=I-1$ for $p\le-2$. For $0\le e<m_0$ there is a formal series
\[
	B^{(e)}\in X^e\big(\Q(q)^\times+X\,\Q(q)[[X]]\big)\qquad\text{with}\qquad\sum_{i=0}^I\hat\beta_i(X)\,B^{(e)}(q^iX)=0 .
\]
If $\vartheta$ is a formal solution of $\vartheta(qX)=\psi(X)\vartheta(X)$, $\psi(X)=-q^2X(1-qX)$, then $\vartheta B^{(e)}$ satisfies the reduced inner
recurrence. These are $m_0$ solutions with exponent $\lambda=1$ in the sense of \cref{lem:dt-X0}.
\end{lemma}

\begin{proof}
This is \cref{lem:inner-inf} at the other end, with the infinite product taken in $X$ instead of $X^{-1}$. Put
\[
	\begin{gathered}
	\mathcal H({\mathfrak u};X)=\prod_{j\ge1}\pi_j({\mathfrak u};X)=\sum_{n\ge0}\mathcal H_n({\mathfrak u})\,X^n,\\
	\pi_j({\mathfrak u};X)=1-q^jX{\mathfrak u}+q^{2j+1}X^2=\big(1-q^jXM^{-1}\big)\big(1-q^{j+1}XM\big).
	\end{gathered}
\]
By the $q$-binomial theorem applied to the two products, $\mathcal H_n$ is a Laurent polynomial in $M$ with coefficients in $\Q(q)$, invariant
under $M\mapsto(qM)^{-1}$, so $\mathcal H_n\in\Q(q)[{\mathfrak u}]$; its degree is $n$, with leading coefficient
$\lambda'_n=(-1)^ne_n(q,q^2,\dots)=(-1)^nq^{n(n+1)/2}/(q;q)_n\ne0$. Since $\pi_j({\mathfrak u};q^iX)=\pi_{i+j}({\mathfrak u};X)$, we have
$\mathcal H({\mathfrak u};q^iX)=\prod_{l=i+1}^I\pi_l({\mathfrak u};X)\cdot\mathcal H({\mathfrak u};q^IX)$ for $0\le i\le I$, and the definition of the
$\hat\beta_i$ (proof of \cref{lem:dt-X0}(2)) gives
\[
	\sum_{i=0}^I\hat\beta_i(X)\,\mathcal H({\mathfrak u};q^iX)=P_p({\mathfrak u};X')\,\mathcal H({\mathfrak u};X'),\qquad X'=q^IX .
\]
Write $P_p=P^0+X'P^1$ as in the proof of \cref{lem:inner-inf}, and let $\epsilon_n=P^0\mathcal H_n+P^1\mathcal H_{n-1}$ ($\mathcal H_{-1}=0$) be the
coefficient of $X'^n$ on the right. For $p\ge2$, $P^0$ has degree $p$ with leading coefficient $1$ and $P^1$ has degree $p-1$, so
$\deg\epsilon_n=p+n$. For $p\le-2$, $P^0$ has degree $I-1$ and $P^1$ has degree $I$, with leading coefficients $q^p$ and $-q^p$ (the
coefficients of the lowest powers $M^{-I}$ and $M^{-I-1}$ in the two parts of $\mathfrak L_p$); so $\epsilon_0=P^0$ has degree $I-1$, and for
$n\ge1$, $\epsilon_n$ has degree $I-1+n$ with leading coefficient $q^p(\lambda'_n-\lambda'_{n-1})=-q^p\lambda'_{n-1}/(1-q^n)\ne0$. In both
cases the degrees of the $\epsilon_n$ are pairwise distinct and are exactly the integers $\ge m_0$. As in \cref{lem:inner-inf},
$\Q(q)[{\mathfrak u}]=\langle1,\dots,{\mathfrak u}^{m_0-1}\rangle\oplus\mathfrak i$, where $\mathfrak i$ is the span of the $\epsilon_n$; let $\operatorname{pr}_e$ be the
$e$-th coordinate of the projection onto the first summand, and put $B^{(e)}=\sum_n\operatorname{pr}_e(\mathcal H_n)X^n$. Applying $\operatorname{pr}_e$
to the coefficients of the last display gives the recurrence, because the $\hat\beta_i$ are Laurent polynomials in $X$ and all
coefficients of the right-hand side lie in $\mathfrak i$. For $n<m_0$, $\mathcal H_n$ has degree $n<m_0$, so $\operatorname{pr}_e(\mathcal H_n)$
is its coefficient of ${\mathfrak u}^e$: it vanishes for $n<e$ and equals $\lambda'_e$ for $n=e$.

Finally, by the proof of \cref{lem:dt-X0}(2) the reduced coefficients are $\Phi_i\hat\beta_i$ times a factor independent of $i$, with
$\Phi_i=\prod_{l=i}^{I-1}\psi(q^lX)$. Since $\vartheta(q^iX)=\vartheta(X)\prod_{l<i}\psi(q^lX)$, we have $\Phi_i\vartheta(q^iX)=\Phi_0\vartheta(X)$, and the
reduced recurrence applied to $\vartheta B^{(e)}$ gives $\Phi_0\vartheta(X)\sum_i\hat\beta_i(X)B^{(e)}(q^iX)=0$.
\end{proof}

\begin{proposition}[condition (E1) for all $p$]\label{prop:dt-E1}
For every $p\in\Z\setminus\{0,\pm1\}$, $\operatorname{ord}_X$ and $\deg_X$ of $\gamma_0$ and of $\gamma_{2I}$ are the same at $q=1$ as for generic $q$:
condition {\rm(E1)} of \cref{prop:dt-slope3} holds.
\end{proposition}

The idea is to compare two computations of the orders at $X=0$ and $X=\infty$ of the Krylov determinant behind the
recurrence: at $q=1$ it is a Vandermonde determinant of the characteristic roots, whose orders we compute exactly; for generic
$q$ it is a ratio of Casoratians of formal solutions, whose orders we bound. The bound equals the value at $q=1$, and specialisation
can only move the orders in the other direction.

\begin{proof}
\emph{Notation.} Let $C(X)$ and $D(X)$ be the companion matrices of the reduced inner recurrence (order $I$) and of
\eqref{eq:dt-drec} (order $2$), and let $u_j\in\Q(q,X)^I$, $w_j\in\Q(q,X)^2$ be the rows with $c(q^jX)=u_j\cdot(c(q^aX))_{a<I}$ for every
solution $c$, and similarly for $w_j$; so $u_j=e_{j+1}$ for $j<I$, $u_{j+1}(X)=u_j(qX)\,C(X)$, and likewise for $w_j$. As in the proof of
\cref{lem:dt-shape}, $r_j=u_j\otimes w_j$ expresses $h(q^jX)$, $h=cd$, in the products of the initial values, and the recurrence of
\cref{lem:dt-shape}(1) is the linear relation among $r_0,\dots,r_{2I}$. Let $\Delta(X)=\det(r_0,\dots,r_{2I-1})$ and
$c_j=(-1)^j\det(r_i)_{i\ne j}$. Then $\sum_jc_jr_j=0$, so $\gamma$ is proportional to $(c_0,\dots,c_{2I})$; $c_{2I}=\Delta(X)$, and since
$r_{j+1}(X)=r_j(qX)\,(C\otimes D)(X)$, $c_0=\pm\Delta(qX)\,(\det C)^2(\det D)^I$.

\emph{Step 1: reduction to $\Delta$.} Call a Laurent polynomial in $X$ \emph{extremal-unit} if its lowest and highest coefficients lie in
$\pm q^{\Z}$. The leading coefficients $\beta'_I=X^a(q^IX)^{-p}$ (from $\hat\beta_I=(q^IX)^{-p}(1-q^IX)$, proof of \cref{lem:dt-X0}(2), which
holds for all $p$) and $1-q^2X$ are extremal-unit, and so are $\beta'_0$ and $q(1-qX)$: $\hat\beta_0$ is the ratio of the coefficients of
${\mathfrak u}^I$ in $P_p$ and in $\prod_{l=1}^I\pi_l$, a monomial, and $\beta'_0=X^a\hat\beta_0\prod_{l=0}^{I-1}\psi(q^lX)/(1-q^IX)$ is a monomial times
$\prod_{l=1}^{I-1}(1-q^lX)$. The denominators of the entries of $r_j$ divide $E_j=\prod_{i<j}\beta'_I(q^iX)(1-q^{i+2}X)$; put
$E=\prod_{j\le2I}E_j$, so that $\mathsf C=E\cdot(c_0,\dots,c_{2I})$ has entries in $\Q[q^{\pm1}][X^{\pm1}]$, and $E$, $\det C=\pm\beta'_0/\beta'_I$,
$\det D=q(1-qX)/(1-q^2X)$ are extremal-unit or ratios of such. Write $\mathsf C=G\gamma$ with $\gamma$ primitive. Suppose that
\begin{equation}\label{eq:dt-E1-star}
	\operatorname{ord}_{X=0}\Delta\ \text{ and }\ \deg_X\Delta\ \text{ are the same at $q=1$ as for generic $q$.}
\end{equation}
Then the lowest and highest coefficients of $\mathsf C_{2I}$ and $\mathsf C_0$ do not vanish at $q=1$. In particular $\mathsf C_i(1,X)\ne0$ for
$i\in\{0,2I\}$, so $G(1,X)\ne0$ and $\gamma_i(1,X)\ne0$, and
\[
	0=\operatorname{ord}\mathsf C_i(1,\cdot)-\operatorname{ord}\mathsf C_i=\big(\operatorname{ord}G(1,\cdot)-\operatorname{ord}G\big)
	+\big(\operatorname{ord}\gamma_i(1,\cdot)-\operatorname{ord}\gamma_i\big),
\]
where both brackets are $\ge0$; so they vanish. The same argument with $\deg$ (both brackets $\le0$) gives (E1).

\emph{Step 2: $q=1$.} At $q=1$, $r_j=(e_1\otimes e_1)(C\otimes D)^j$. For a diagonalisable matrix $A=P\operatorname{diag}(\lambda_k)P^{-1}$
and a row $e$, $\det(eA^j)_{j<n}=\prod_k(eP)_k\,V(\lambda)/\det P$, with $V$ the Vandermonde determinant. For a companion matrix and
$e=e_1$ the left side is $1$; applying this to $C$, $D$ and to $C\otimes D$ with $P=P_C\otimes P_D$ gives
\[
	\Delta(1,X)=\pm\frac{V(L_a\mu_b)}{V(L_a)^2\,V(\mu_b)^I}=\pm\prod_aL_a\prod_{a<b}\big(L_a\mu_+-L_b\mu_-\big)\big(L_a\mu_--L_b\mu_+\big),
\]
with $L_a$ the roots \eqref{eq:dt-Lroots} and $\mu_\pm=(1-X)^{\pm1}$ (the pairs with equal $\mu$ cancel against $V(L)^2$, and $\mu_+\mu_-=1$).
Now $L_a=-X(1-X)/(1-s_aX+X^2)$, where $s_a=s_a(X)$ are the roots of $\mathsf N_p(s)=X\mathsf N_{p-1}(s)$.

\emph{At $X=0$.} The roots $s_a$ with a finite limit tend to the zeros of $\mathsf N_p$, which are simple: $I$ of them for $p\ge2$, $I-1$
for $p\le-2$. For two of them, $L_a\mu_\pm/(L_b\mu_\mp)=1+(s_a(0)-s_b(0)\mp2)X+O(X^2)$, and $s_a(0)-s_b(0)\ne\pm2$: the zeros are
$-(\omega^k+\omega^{-k})$ with $\omega=e^{2\pi i/n}$, $n=|2p+1|$, $0<k<n/2$, and $\omega^{k'}+\omega^{-k'}-\omega^k-\omega^{-k}=\pm2$ would give,
after summing over the Galois conjugates, $c_n(k')-c_n(k)=\pm\varphi(n)$ for the Ramanujan sums $c_n(k)=\mu(n/g)\varphi(n)/\varphi(n/g)$,
$g=\gcd(n,k)$; but $n/g\ge3$ is odd, so $|c_n(k)|\le\varphi(n)/2$ with equality only for $n/g=3$, where $c_n(k)=-\varphi(n)/2$, and then the
difference is less than $\varphi(n)$ in absolute value. Hence each factor with two finite roots has order exactly $2$, and $L_a$ has
order $1$. For $p\le-2$ the remaining root is $s_*=W+W^{-1}$ with $Z(W)=(W+W^{2I})/(1+W^{2I+1})=X$, so $W=X-X^{2I}+O(X^{2I+1})$,
$s_*-X-X^{-1}=X^{2I-2}(1+O(X))$ and $L_*$ has order $2-2I$; the factors with one finite root and $L_*$ have order $2-2I$. Altogether
\[
	\operatorname{ord}_{X=0}\Delta(1,\cdot)=
	\begin{cases}
	I+2I(I-1)=2I^2-I &(p\ge2),\\
	\begin{aligned}[t] &(I-1)+(2-2I)+2(I-1)(I-2)\\
	&\quad+2(I-1)(2-2I)=-(I-1)(2I+1)\end{aligned} &(p\le-2).
	\end{cases}
\]

\emph{At $X=\infty$.} The finite roots tend to the zeros of $\mathsf N_{p-1}$ ($I-1$ of them for $p\ge2$, $I$ for $p\le-2$), and then
$L_a=1+O(X^{-1})$; since $\mu_+\sim-X$ and $\mu_-\sim-X^{-1}$ have different orders, every factor with two finite roots has degree $1$. For
$p\ge2$ the remaining root has $Z(W)=W(1+W^{-2p-1})/(1+W^{1-2p})=X$, so $W=X+X^{2-2I}+\dots$, $s_*-X-X^{-1}=X^{2-2I}(1+o(1))$ and
$L_*\sim-X^{2I-1}$; the two factors with $L_a$ and $L_*$ have degrees $2I-2$ and $2I$. Altogether
\[
	\begin{aligned}
	\deg_X\Delta(1,\cdot)&=(2I-1)+(I-1)(I-2)+(I-1)(4I-2)\\
	&=5I^2-7I+3\quad(p\ge2),\\
	\deg_X\Delta(1,\cdot)&=2\binom I2=I(I-1)\quad(p\le-2).
	\end{aligned}
\]

\emph{Step 3: generic $q$.} Let $F_1,\dots,F_I$ and $D_0,D_1$ be formal fundamental systems of solutions of the inner recurrence and of
\eqref{eq:dt-drec} at $X=0$ (or at $X=\infty$), in a difference ring obtained from $\overline{\Q(q)}((X))$ (respectively $\overline{\Q(q)}((X^{-1}))$) by adjoining gauge factors
$\vartheta$ with $\vartheta(qX)=\psi(X)\vartheta(X)$, $\psi$ rational. With $Y_c=(F_a(q^iX))_{0\le i<I,\,1\le a\le I}$ and $Y_d=(D_b(q^iX))_{0\le i,b<2}$,
$(u_j\otimes w_j)(Y_c\otimes Y_d)=(F_a(q^jX)D_b(q^jX))_{a,b}$, so
\[
	\Delta\cdot\operatorname{Cas}_c^2\cdot\operatorname{Cas}_d^I=\operatorname{Cas}_\otimes,
\]
with $\operatorname{Cas}_c=\det Y_c$, $\operatorname{Cas}_d=\det Y_d$ and $\operatorname{Cas}_\otimes=\det\big(F_a(q^jX)D_b(q^jX)\big)_{j<2I;\,a,b}$. If
the $k$-th function is $\vartheta_k\phi_k$ with $\phi_k$ a formal Laurent series, then a Casoratian is $\prod_k\vartheta_k(X)$ times
$\det\big(\prod_{l<j}\psi_k(q^lX)\,\phi_k(q^jX)\big)$. At $X=0$, if $\psi_k$ has order $\lambda_k$ and $\phi_k$ order $\ge v_k$, this determinant
has order $\ge\sum_kv_k+\min_\sigma\sum_k\lambda_k\sigma(k)$ (minimum over the assignments of the functions to the rows $j$), with equality
when the leading coefficient of the optimal assignments does not vanish; at $X=\infty$ the same holds for degrees, with $\max_\sigma$.
The Casoratians of the two systems are nonzero by the leading terms below, and $\Delta\ne0$ by Step~2, so the product columns are independent as well.
An invertible constant change of basis within a gauge class multiplies the Casoratian by a nonzero constant;
in this way the $\phi_k$ of one gauge class can be taken with pairwise distinct orders. The gauge factors cancel in $\Delta$.

The solutions at $X=0$ are: $\vartheta B^{(e)}$, $e<m_0$ (\cref{lem:inner-zero}, $\lambda=1$, $v=e$), for $p\le-2$ also $G_c$ (\cref{lem:dt-X0}(2),
$\lambda=2p+2$, $v=0$), and $D_0,D_1$ (\cref{lem:dt-X0}(1), $\lambda=0$, $v=0,1$). For $\operatorname{Cas}_c$ and $\operatorname{Cas}_d$ the orders
$v$ within each gauge class are distinct, so the leading coefficient is a product of $q$-Vandermonde determinants $\det(q^{jv})$ and
nonzero leading coefficients, and the bound is an equality. For $\operatorname{Cas}_\otimes$ the products $\vartheta B^{(e)}D_b$ have orders $\ge0$,
so after taking combinations their orders are distinct and at least $0,1,2,\dots$. For $p\ge2$ all inner solutions have $\lambda=1$, and
\[
	\operatorname{ord}_{X=0}\Delta\ \ge\ \big[I(2I-1)+I(2I-1)\big]-2\big[\tfrac{I(I-1)}2+\tfrac{I(I-1)}2\big]-I=2I^2-I
\]
(orders $v$ plus $\sum_j\lambda j$, for $\operatorname{Cas}_\otimes$, $\operatorname{Cas}_c$ and $\operatorname{Cas}_d$).
For $p\le-2$, with $\lambda'=2-2I<1$ for the class of $G_c$ (the optimal assignments put it in the last rows):
\[
	\operatorname{ord}_{X=0}\Delta\ \ge\ \big[(2I-2)(2I-3)+1+\lambda'(4I-3)\big]-2\big[(I-1)(I-2)+\lambda'(I-1)\big]-I=-(I-1)(2I+1).
\]
At $X=\infty$ the leading coefficients of $\operatorname{Cas}_c$ and $\operatorname{Cas}_d$ are again nonzero, so their degrees are exact. The solutions are: $g^{(e)}\in X^{-e}(\Q(q)^\times+O(X^{-1}))$, $e<m$ (\cref{lem:inner-inf}, slope $\mu=0$), for $p\ge2$ one more
solution of slope $\mu=2I-1$, and one solution of each slope $\mu=\pm1$ of \eqref{eq:dt-drec} (\cref{lem:dt-Xinf}; an edge of length $1$
always carries a formal solution \cite{Adams}). The orders in $X^{-1}$ cancel between $\operatorname{Cas}_\otimes$ and $\operatorname{Cas}_c^2$, and
the slopes give, for $p\le-2$ (tensor slopes $\pm1$, $I$ times each),
\[
	\deg_X\Delta\ \le\ I^2-0-I=I(I-1),
\]
and for $p\ge2$ (tensor slopes $-1$, $+1$, each $I-1$ times, and $2I-2$, $2I$; inner slopes $0$, $I-1$ times, and $2I-1$)
\[
	\deg_X\Delta\ \le\ \big[5(I-1)^2+2I(2I-1)\big]-2(2I-1)(I-1)-I=5I^2-7I+3 .
\]

\emph{Step 4.} The bounds of Step~3 equal the values of Step~2. On the other hand $E\Delta$ is a Laurent polynomial in $X$ with
coefficients in $\Q[q^{\pm1}]$ and extremal-unit $E$, so its order can only increase and its degree only decrease at $q=1$:
$\operatorname{ord}\Delta(1,\cdot)\ge\operatorname{ord}\Delta$ and $\deg\Delta(1,\cdot)\le\deg\Delta$. Together these give \eqref{eq:dt-E1-star},
and Step~1 gives (E1).
\end{proof}

In particular the coefficient $c_p(q)$ of the lowest power of $X$ in $\gamma_{2I}$ satisfies $c_p(1)\ne0$. In the exact operators for
$2\le|p|\le4$ the highest coefficient is a power of $q$ up to sign, and for $6_2$ the chosen normalisation gives $c_2=1-q+q^2$.

\begin{proposition}[the block at $o_\infty$ for $p\ge2$]\label{prop:dt-oinf-pos}
Let $p\ge2$. Then the edge polynomial $\mathfrak e_{s_\infty}(q,\rho)$ of $P'_{(2,p)}$,
$s_\infty=2p+2$, has exactly two terms, in $\rho^{D'-1}$ and $\rho^{D'}$, whose coefficients do not vanish at $q=1$; its nonzero root at $q=1$ is
$\xi_\infty=1$ and is simple. Hence the conclusion of \cref{lem:reg-inf-1} holds at $o_\infty$, and $S^{\rm sad}_k$, $k\ge2$, are regular there.
\end{proposition}

\begin{proof}
In the notation of the proof of \cref{prop:dt-slope3}: by Step~3 there and \cref{lem:dt-Xinf}(3),
$\delta_{D'-1}\le\deg\gamma_{2I}+2p+2-f-2I''=\delta_{D'}+s_\infty$. The classical polygon (Step~4 there, with \cref{lem:dt-oinf-sheet}) has the
edge of slope $-s_\infty$ on $[D'-1,D']$, so $\delta^{\rm cl}_{D'-1}=\delta^{\rm cl}_{D'}+s_\infty=\delta_{D'}+s_\infty$. Since
$\delta_{D'-1}\ge\delta^{\rm cl}_{D'-1}$, equality holds and $\ell_{D'-1}(1)\ne0$; $\ell_{D'}(1)\ne0$ by (E1). For $j\le D'-2$, $M_3=M_3^{\rm cl}$
(Step~5 there) gives $\delta_j+s_\infty j\le M^{\rm cl}_3+(s_\infty-3)j\le M_3^{\rm cl}+(s_\infty-3)(D'-2)$. On the other hand
$j_b=D'-2$, so $\delta^{\rm cl}_{D'}=M^{\rm cl}_3-3(D'-2)-2p-s_\infty$ and $\delta_{D'}+s_\infty D'=M^{\rm cl}_3+(s_\infty-3)(D'-2)+s_\infty-2p$, which is larger by
$s_\infty-2p=2$. So only $j=D'-1,D'$ contribute to $\mathfrak e_{s_\infty}$, and at $q=1$ it is the classical edge polynomial, whose root is the
leading coefficient $\xi_\infty=1$ of the only branch with $s=s_\infty$ (\cref{lem:dt-oinf-sheet}). Regularity follows as in the last paragraph of the proof of \cref{prop:T2prime}, using \cref{thm:dt-B1} and the rationality of the $S^{\rm sad}_k$, $k\ge2$, proved independently in \cref{lem:dt-rational} below.
\end{proof}

\begin{proposition}[the block at $o_\infty$ for $p\le-2$]\label{prop:dt-oinf-neg}
Let $p\le-2$. Then
$(2p,1,2p,2)$ is an ordinary block of $P'_{(2,p)}$, and the WKB solutions on the sheet of $C$ at $o_\infty$ are regular there.
\end{proposition}

\begin{proof}
By \cref{lem:dt-branches}(2) and \cref{lem:dt-oinf-sheet}, the branches with $(s,\xi)=(2p,1)$ are the sheet at $o_\infty$
($b=2$) and the abelian branch ($b=0$), and the classical polygon has the edge $[0,2]$ of slope $-2p$, then the edge of slope $1$ (the factor
$xy+1$, of length its multiplicity $e_1$ in the symbol of $P'_{(2,p)}$) up to $j_{\rm lo}=2+e_1$, then the horizontal edge. As in Step~2 of the proof of \cref{prop:dt-slope3}, but with the
lowest powers of $X$ (each $[x^{-u}]r_j$ has $X$-order at least $j-u$, and $\operatorname{ord}\gamma_i+i\ge\operatorname{ord}\gamma_0$ by \cref{lem:dt-Xinf}), $\delta_j\le N-(j_{\rm lo}-j)$ for
$j\le j_{\rm lo}$. As in \cref{lem:ends}, $a_0$ is the term $F_{2I}$ at $X=(qx)^{-1}$. Its leading coefficient is a signed power of $q$ times the lowest coefficient of $\gamma_{2I}$, nonzero at $q=1$ by (E1). Thus $\delta_0=\delta^{\rm cl}_0=:M^{\rm cl}$, the value of $\max_j(\delta^{\rm cl}_j+2pj)$, which equals
$N-e_1+4p$. For $2\le j\le j_{\rm lo}$, $\delta_j+2pj\le N-j_{\rm lo}+(1+2p)j\le N-e_1+4p$, and for $j\ge j_{\rm lo}$,
$\delta_j+2pj\le N+2pj_{\rm lo}\le N-e_1+4p$. So if $M_{2p}>M^{\rm cl}$, the support of $\mathfrak e_{2p}(q,\cdot)$ is $\{1\}$, which
contradicts the two roots $q^{2p},q^{2p-1}$ given by \cref{lem:dt-bottom}. Hence $M_{2p}=M^{\rm cl}$, $\mathfrak e_{2p}(1,\cdot)$ is the
classical edge polynomial, $\rho=1$ is a root of multiplicity exactly $2$ (O1), and $b=2\ne0$, so \cref{lem:reg-inf}(2) applies.
\end{proof}

\begin{remark}[checks]\label{rem:dt-oinf-checks}
The operator $P'_{(2,p)}$, computed exactly in $q$ by back-substitution in the triangular basis of the proof of \cref{prop:outer}
(\texttt{dtwist\_blocks.wl}: $20$ s for $6_2$, $87$ s for $7_3$), satisfies (O2) for $(-4,1,-4,2)$ and $(3,-1,0,2)$ when $p=-2$, and
for $(6,1,1,1)$ ($o_\infty$) and $(3,-1,0,1)$ when $p=2$; $\delta_j=\delta^{\rm cl}_j$ for all $j$ in both cases. The same holds exactly in $q$ for $p=3$
($28$ min), where $(3,-1,0,2)$, $(8,1,1,1)$ ($o_\infty$) and $(6,1,0,1)$ (the abelian branch) satisfy (O2). These agree with \cref{prop:dt-oinf-neg,prop:dt-oinf-pos}. 
\end{remark}

\subsection{Bessel points and the sheet at \texorpdfstring{$s=2$}{s = 2}}\label{sec:dt-bessel}
At a Bessel point of $C'$ (a zero of $\mathsf M_p$, a double pole of $c$) two sheets of $C$ meet over $x=\infty$ with
$y=1\pm\alpha x^{-1/2}+O(x^{-1})$, and the sheet at $s=2$ also has $y\to1$. In the operator $P'_{(2,p)}$ these $2|p|-1$ sheets form one
block of slope $0$, which is not ordinary in the sense of \cref{def:block}. We do not use the recurrence here. Instead we take the two
inner saddle expansions first, at a fixed value of the outer variable; the outer sum then gives, at each Bessel point, a second-order
equation with regular coefficients for that pair of sheets alone, and a first-order equation at $s=2$ (\cref{lem:dt-local}). On the
TR side the corresponding statement follows from the regularity at Airy points by splitting the Bessel vertex (\cref{prop:bb-TR}). A
formal Langer reduction then shows that both pairs have the same Bessel normal form (\cref{lem:bb-langer}), whose principal parts are
universal (\cref{cor:bb-pp}); this gives the inductive step of the Liouville argument at the Bessel points (\cref{thm:bb}). Throughout,
$t=x^{-1}$, $\tau=t^{1/2}=x^{-1/2}$ and $\mathcal O=\C\{t\}[[\hb]]$, the ring of formal series in $\hb$ whose coefficients are germs of
holomorphic functions of $t$ at $t=0$.

\subsubsection{Iterated saddle expansions and a local equation}\label{sec:dt-local}
The first lemma says that a formal saddle expansion in several variables can be computed in two steps.

\begin{lemma}[iterated saddle expansions]\label{lem:iterated}
Write $z=(z',z'')\in\C^{n'}\times\C^{n''}$. Let $\Phi(z;u)$ be holomorphic near a point $(z_0,u_0)$ at which $\partial_{z''}\Phi=0$ and the
Hessian $\partial^2_{z''}\Phi$ is non-degenerate, and let $A=\sum_k\hb^kA_k$ have coefficients holomorphic near $(z_0,u_0)$.
\begin{enumerate}
\item For $(z',u)$ near $(z'_0,u_0)$ the function $\Phi(z',\cdot\,;u)$ has a unique critical point $\zeta(z';u)$ near $z''_0$. It is
non-degenerate and holomorphic in $(z',u)$. Put $\Phi^{\rm in}(z';u)=\Phi(z',\zeta(z';u);u)$, and let $e^{\Phi^{\rm in}/\hb}A^{\rm in}$ be
the formal saddle expansion of $e^{\Phi/\hb}A$ in the variables $z''$, with parameters $(z',u)$, at this critical point. The coefficients
of $A^{\rm in}$ are holomorphic near $(z'_0,u_0)$, and $A^{\rm in}_0=A_0\det(-\partial^2_{z''}\Phi)^{-1/2}$ at $z''=\zeta$.
\item Let $z^*(u)$ be a non-degenerate critical point of $\Phi(\cdot\,;u)$ near $z_0$, for $u$ in an open set near $u_0$. Then $z'^*(u)$
is a non-degenerate critical point of $\Phi^{\rm in}(\cdot\,;u)$, and
\[
	\mathfrak L\big[e^{\Phi/\hb}A\big]=\pm\,\mathfrak L'\big[e^{\Phi^{\rm in}/\hb}A^{\rm in}\big],
\]
where $\mathfrak L$ is the formal saddle expansion in $z$ and $\mathfrak L'$ the one in $z'$, both with parameter $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The critical point $\zeta$ exists and is holomorphic by the implicit function theorem, and the expansion in $z''$ is the one of
\cref{def:fl}, with $(z',u)$ in the role of the parameter; its leading coefficient was computed after \cref{def:fl}.

(2) We have $\partial_{z'}\Phi^{\rm in}=\partial_{z'}\Phi$ at $z''=\zeta$, so $z'^*(u)$ is a critical point of $\Phi^{\rm in}$, and
$\det\partial^2_z\Phi=\det\partial^2_{z''}\Phi\cdot\det\partial^2_{z'}\Phi^{\rm in}$ there, so it is non-degenerate. By the Morse lemma with
parameters, applied first in the variables $z''$ with parameters $(z',u)$ and then in the variables $z'$ with parameter $u$, there are
coordinates $w''=w''(z;u)$ and $w'=w'(z';u)$ with
\[
	\Phi=\Phi^{\rm in}(z';u)-\tfrac12\sum_i(w''_i)^2,\qquad\Phi^{\rm in}=\Phi^*(u)-\tfrac12\sum_i(w'_i)^2 .
\]
So $w=(w',w'')$ is a Morse chart for $\Phi$, and in it the Jacobian is a product, $\mathcal J=\mathcal J'\mathcal J''$ with
$\mathcal J'=\det(\partial z'/\partial w')$ independent of $w''$ and $\mathcal J''=\det(\partial z''/\partial w'')$. The Laplacian is
$\Delta_w=\Delta_{w'}+\Delta_{w''}$, and the two parts commute. So the formula after \cref{def:fl} gives
\[
	\mathcal L_u[A]=\sum_{k',k''\ge0}\frac{\hb^{k'+k''}}{k'!\,k''!}\Big(\tfrac12\Delta_{w'}\Big)^{k'}
	\Big[\mathcal J'\cdot\Big(\tfrac12\Delta_{w''}\Big)^{k''}\big(A\,\mathcal J''\big)\Big|_{w''=0}\Big]\Big|_{w'=0} .
\]
By the same formula, the sum over $k''$ of the inner brackets is $A^{\rm in}$, and the remaining sum over $k'$ is the expansion of
$A^{\rm in}$ in the variables $z'$. Multiplying by $e^{\Phi^*/\hb}$ gives the claim. The sign comes from the orientations of the charts.
\end{proof}

The second lemma is a division with remainder for operators that are, to leading order in $\hb$, multiplication by a function with a
zero of finite order.

\begin{lemma}[division]\label{lem:division}
Let $\mathsf A=\C\{v,\varepsilon\}[[\hb]]$ and $\mathsf B=\C\{\varepsilon\}[[\hb]]$, where $v$ is one variable and
$\varepsilon=(\varepsilon_1,\dots,\varepsilon_r)$. Let $\mathsf R\colon\mathsf A\to\mathsf A$ be a $\mathsf B$-linear map such that
$\mathsf Rf\equiv F\cdot f$ modulo $\hb\,\mathsf A$ for all $f$, where $F\in\C\{v,\varepsilon\}$ and $F(v,0)$ vanishes to order exactly
$m\ge1$ at $v=0$. Then every $g\in\mathsf A$ can be written uniquely as
\[
	g=\mathsf Rf+\sum_{j=0}^{m-1}r_j\,v^j,\qquad f\in\mathsf A,\quad r_j\in\mathsf B .
\]
So $\mathsf A/\mathsf R(\mathsf A)$ is a free $\mathsf B$-module of rank $m$, and elements $e_0,\dots,e_{m-1}$ of $\mathsf A$ form a basis
of it if and only if the classes of $e_i|_{\varepsilon=0,\hb=0}$ form a basis of $\C\{v\}/(v^m)$.
\end{lemma}

\begin{proof}
By the Weierstrass division theorem every $g_0\in\C\{v,\varepsilon\}$ is uniquely $Ff_0+\sum_{j<m}r_{j,0}v^j$ with
$f_0\in\C\{v,\varepsilon\}$ and $r_{j,0}\in\C\{\varepsilon\}$. \emph{Existence.} Suppose that $f_{<k}$ and $r_{j,<k}$ have been found with
$g-\mathsf Rf_{<k}-\sum_jr_{j,<k}v^j\in\hb^k\mathsf A$. Divide the coefficient of $\hb^k$ of this element by $F$, with quotient $f_k$ and
remainder $\sum_jr_{j,k}v^j$; since $\mathsf R(\hb^kf_k)\equiv\hb^kFf_k$ modulo $\hb^{k+1}\mathsf A$, adding $\hb^kf_k$ and $\hb^kr_{j,k}$
improves the congruence to $\hb^{k+1}\mathsf A$. \emph{Uniqueness.} If $\mathsf Rf+\sum_jr_jv^j=0$ with $f$ and the $r_j$ not all zero,
divide by the highest power of $\hb$ that divides all of them and reduce modulo $\hb$: this contradicts the uniqueness of the
Weierstrass division. \emph{Bases.} The ring $\mathsf B$ is local with maximal ideal $(\varepsilon,\hb)$, and the quotient of
$\mathsf A/\mathsf R(\mathsf A)$ by this ideal is $\C\{v\}/(F(v,0))=\C\{v\}/(v^m)$, since $\mathsf R(\mathsf A)+\hb\mathsf A=F\mathsf A+\hb\mathsf A$.
The last statement is Nakayama's lemma for the free module $\mathsf A/\mathsf R(\mathsf A)$.
\end{proof}

We now apply these lemmas to an outer sum $\sum_kt_k(x)\,h_k$ whose coefficients $h_k$ contain $m$ factors $(q;q)_k$. Recall the
Euler--Maclaurin series $T_0(\kappa;u)$ of $t_k(x)$ (\cref{def:EM}), and write $X=e^\kappa$, $q=e^\hb$.

\begin{lemma}[a local equation from the outer sum]\label{lem:dt-local}
Let $m\ge1$, and let $H=e^{G/\hb}\sum_{k\ge0}\hb^kH_k$ be a formal series whose coefficients $G$, $H_k$ are holomorphic functions of
$\kappa$ on a simply connected open subset $V$ of a punctured neighbourhood of $\kappa=0$, with $H_0$ nowhere zero on $V$, such that
\begin{equation}\label{eq:dt-Hratio}
	\frac{H(\kappa+\hb)}{H(\kappa)}=(1-qX)^m\,b(X;\hb),\qquad b\in\C\{X-1\}[[\hb]],\quad b(1;0)\ne0,
\end{equation}
as formal series in $\hb$. Put
\[
	F(X,t)=(1-tX)(1-t/X)\,(1-X)^m\,b(X;0)-t .
\]
\begin{enumerate}
\item The critical points of the phase of $T_0(\kappa;u)H(\kappa)$ in $\kappa$, in the sense of \cref{sec:crit}, are the solutions of
$F(X,t)=0$ with $\kappa=\log X\in V$. For small $t\ne0$ the equation $F=0$ has exactly $m$ solutions near $X=1$. They satisfy $(X-1)^m=(-1)^m\,t/b(1;0)\,(1+o(1))$, and they are
non-degenerate.
\item There are $c_0,\dots,c_{m-1}\in\mathcal O$ such that, for small $t\ne0$, the formal saddle expansion $\Psi=\mathfrak L[T_0H]$ at
any of these critical points that lies in $V$ satisfies
\[
	\widehat E^{\,m}\Psi+\sum_{j<m}c_j\,\widehat E^{\,j}\Psi=0 .
\]
\item $\rho^m+\sum_{j<m}c_j(0,\hb)\,\rho^j=(\rho-q^{-1})^m$. Equivalently, $\phi=x\Psi$ is annihilated by a monic operator of order $m$ with
coefficients in $\mathcal O$ whose indicial polynomial is $(\rho-1)^m$.
\end{enumerate}
\end{lemma}

Here the indicial polynomial of $\widehat E^{\,m}+\sum_jc_j\widehat E^{\,j}$ is $\rho^m+\sum_jc_j(0,\hb)\rho^j$, a polynomial in $\rho$ with
coefficients in $\C[[\hb]]$. A change of the branch of $G$ on $V$ multiplies $H$ by a constant and a factor $e^{2\pi i\ell\kappa/\hb}$,
which is one of the factors allowed in \cref{sec:crit}; it changes neither \eqref{eq:dt-Hratio} nor the statements.

\begin{proof}
\emph{Part (1).} The phase of $T_0$ is $\int_0^\kappa\log(c-e^s-e^{-s})\,ds$, and the $\hb^0$ term of \eqref{eq:dt-Hratio} says that
$e^{G'(\kappa)}=(1-X)^mb(X;0)$. So the critical points are the solutions of $(c-X-X^{-1})(1-X)^mb(X;0)=1$. Since $c=t^{-1}+t$, we have
$t\,(c-X-X^{-1})=(1-tX)(1-t/X)$, and the equation is $F(X,t)=0$. The function $F$ is holomorphic near $(X,t)=(1,0)$, $F(X,0)$ vanishes to
order exactly $m$ at $X=1$, and $\partial_tF(1,0)=-1$. Thus on $F=0$ we have $t=(1-X)^m$ times a holomorphic unit.
Taking a local $m$-th root of the unit gives a coordinate in which the map to $t$ is the $m$-th power. So for small $t\ne0$ there are $m$ solutions near $X=1$, with
$(1-X)^mb(1;0)=t\,(1+o(1))$; they are pairwise distinct, hence simple zeros of $F(\cdot,t)$, and a simple zero is a non-degenerate
critical point.

\emph{Part (2), Step 1: relations.} Let $\mathsf A=\C\{X-1,t\}[[\hb]]$ and $\mathsf B=\mathcal O$. For $f\in\mathsf A$ put
$I[f]=\mathfrak L[T_0Hf]$, the formal saddle expansion in $\kappa$ at one of the critical points of (1), with parameter $u$. To any given
order in $\hb$ it involves finitely many coefficients of $f$, so it is defined for small $t\ne0$, on a punctured disc that may depend
on the order; all identities below are meant coefficientwise in $\hb$, for small $t\ne0$. The map $I$ is $\mathsf B$-linear,
because the elements of $\mathsf B$ do not depend on $\kappa$. By \cref{lem:EM}(1), $T_0(\kappa+\hb;u)/T_0(\kappa;u)=c-qX-(qX)^{-1}$, so
by \eqref{eq:dt-Hratio}
\[
	t\,(T_0Hf)(\kappa+\hb)=T_0H\cdot(1-tqX)\big(1-t/(qX)\big)(1-qX)^m\,b(X;\hb)\,f(qX,t),
\]
where $f(qX,t)$ is $f$ at $\kappa+\hb$, re-expanded in $\hb$. By \cref{lem:fl}(2) the expansion of $(T_0Hf)(\kappa+\hb)-(T_0Hf)(\kappa)$
vanishes. Hence $I[\mathsf Rf]=0$ for all $f\in\mathsf A$, where
\[
	\mathsf Rf\coloneqq(1-tqX)\big(1-t/(qX)\big)(1-qX)^m\,b(X;\hb)\,f(qX,t)-t\,f(X,t).
\]

\emph{Step 2: division.} The map $\mathsf R$ is $\mathsf B$-linear, and modulo $\hb$ it is multiplication by $F$. By \cref{lem:division},
with $v=X-1$ and $\varepsilon=t$, the $\mathsf B$-module $\mathsf A/\mathsf R(\mathsf A)$ is free of rank $m$.

\emph{Step 3: shifts of the parameter.} By \cref{lem:EM}(2) and \cref{lem:fl}(3), $\widehat E^{\,j}\Psi=I[r_j]$ for $j\ge0$, with the
functions $r_j$ of \eqref{eq:rj}. In the variables $(X,t)$,
\[
	r_j=\frac{1-t}{q^j-t}\cdot\frac{\prod_{l=1}^j(q^lX-t)}{\prod_{l=0}^{j-1}(q^l-tX)},\qquad r_j\big|_{t=0}=X^j ,
\]
so $r_j\in\mathsf A$. Modulo $(t,\hb)$ the elements $r_0,\dots,r_{m-1}$ are $1,X,\dots,X^{m-1}$, a basis of $\C\{X-1\}/((X-1)^m)$. By
\cref{lem:division} they form a basis of $\mathsf A/\mathsf R(\mathsf A)$, so
\begin{equation}\label{eq:dt-rel}
	r_m+\sum_{j<m}c_j\,r_j=\mathsf Rg
\end{equation}
for unique $c_j\in\mathsf B$ and some $g\in\mathsf A$. Applying $I$ gives (2). The $c_j$ do not depend on the critical point.

\emph{Part (3).} At $t=0$ the relation \eqref{eq:dt-rel} reads $X^m+\sum_jc_j(0,\hb)X^j=(1-qX)^m\,b(X;\hb)\,g(qX,0)$ in
$\C\{X-1\}[[\hb]]$. Apply the automorphism $X\mapsto q^{-1}X$ of this ring, which maps $1-qX$ to $1-X$, and divide the image of the monic polynomial on the
left by $(X-1)^m$: the remainder, a polynomial of degree less than $m$ with coefficients in $\C[[\hb]]$, is divisible by $(1-X)^m$ in
$\C\{X-1\}[[\hb]]$, hence zero. So the polynomial on the left is $(X-q^{-1})^m$. Finally
$\widehat E^{\,j}(t\phi)=q^{-j}t\,\widehat E^{\,j}\phi$, so $\phi=x\Psi$ is annihilated by
$\widehat E^{\,m}+\sum_jq^{m-j}c_j\widehat E^{\,j}$, whose indicial polynomial is $q^m(\rho/q-q^{-1})^m=(\rho-1)^m$.
\end{proof}

\subsubsection{The Bessel normal form}\label{sec:dt-bnf}
We now reduce the normal form needed for the Liouville argument to a statement about a second-order equation. Put $\theta=t\partial_t$, so
$\partial_u=-\theta$ for $u=\log x=-\log t$, and call $f(\tau)$ \emph{even} or \emph{odd} according to $f(-\tau)=\pm f(\tau)$; an even function analytic at
$\tau=0$ is an analytic function of $t$. On the two sheets of a pair the formal WKB series are $\phi_\pm=\exp\sum_k\hb^{k-1}S_k(\pm\tau)$.

\begin{definition}[Bessel normal form]\label{def:bnf}
The pair $\phi_\pm$ has the \emph{Bessel normal form} (of index $0$) if there are formal series $\mathcal S=\sum_k\hb^k\mathcal S_k$ odd and
$\mathcal R=\sum_{k\ge-1}\hb^k\mathcal R_k$ even, with $\mathcal S_k,\mathcal R_k$ analytic at $\tau=0$, $\mathcal S_0'(0)\ne0$, and constants $g_{-1},g$, such that
\[ \log\phi_\pm=\pm\frac{\mathcal S}{\hb}-\frac12\log\big(\pm\partial_u\mathcal S\big)+\big(\tfrac{g_{-1}}\hb+g\big)\log\tau+\mathcal R+\Phi\Big(\pm\frac{\hb}{\mathcal S}\Big),\qquad
\Phi(w)=\log\sum_{k\ge0}\frac{\big((2k-1)!!\big)^2}{k!\,8^k}\,w^k , \]
up to additive constants on each sheet. $e^{\pm z}z^{-1/2}e^{\Phi(\pm1/z)}$ are the formal asymptotic series of $I_0$ and $K_0$ (up to constants), and
$\Phi(w)=\frac18w+\frac1{16}w^2+\frac{25}{384}w^3+\dots$
\end{definition}

\begin{lemma}[formal Langer reduction]\label{lem:bb-langer}
Suppose $\phi_\pm$ are annihilated by $\hb^2\partial_u^2-\hb A\partial_u-B$ with $A=\sum\hb^kA_k$, $B=\sum\hb^kB_k$, all $A_k,B_k$ analytic in $t$ at
$t=0$, $A_k(0)=0$ for $k\ge2$, and put $V=B+\frac14A^2-\frac12\hb\partial_uA$. If $V_0=\alpha^2t\,(1+O(t))$ with $\alpha\ne0$ and
\[ V_k(0)=0\qquad\text{for all }k\ge1, \]
then the pair $\phi_\pm$ has the Bessel normal form, with $\mathcal S=2\alpha\sqrt{\mathcal T}$, $\mathcal T=t\,e^{f}$, $f=\sum\hb^kf_k$, $f_k$ analytic in $t$, $f_0(0)=0$. With this normalisation $f$ is unique,
and we choose the sign of $\alpha$ to match the labelling of the sheets. Conversely the normal form implies these hypotheses.
\end{lemma}

\begin{proof}
The gauge $g_\pm=\phi_\pm\exp(-\frac1{2\hb}\int A\,du)$ removes the first-derivative term: $\hb^2\partial_u^2g=Vg$. By the hypotheses on $A_k(0)$,
$-\frac1{2\hb}\int A\,du=-\frac12\big(\hb^{-1}A_0(0)+A_1(0)\big)u+\sum_{k\ge-1}\hb^k\rho_k$ with $\rho_k$ analytic in $t$, that is a multiple of $\log\tau$
plus an even analytic series; these go into $g_{-1},g$ and $\mathcal R$. Let $G$ solve the Bessel equation
$\hb^2G''(U)=\alpha^2e^{-U}G(U)$, whose formal solutions are $\mathcal Z_0(2\alpha e^{-U/2}/\hb)$, and put $U=-\log\mathcal T=u-f$. Then
$g=(\partial_uU)^{-1/2}G(U(u))$ satisfies $\hb^2g''=Wg$ with
\[ W=\alpha^2\mathcal T(\partial_u U)^2-\tfrac12\hb^2\{U;u\}=\alpha^2t\,e^{f}(1+\theta f)^2-\tfrac12\hb^2\,\mathfrak S(f), \]
where the Schwarzian $\mathfrak S(f)$ is a polynomial in $\theta f,\theta^2f,\theta^3f$ divided by a power of $1+\theta f$; all its terms vanish at $t=0$.
We solve $W=V$ order by order. At $\hb^0$: $V_0=\alpha^2(\theta\mathcal T_0)^2/\mathcal T_0$, that is $2\theta\sqrt{\mathcal T_0}=\sqrt{V_0}/\alpha=\sqrt t\,(1+O(t))$, which
has the solution $\sqrt{\mathcal T_0}=\sqrt t\,(1+O(t))$ with analytic $O(t)$, since $\theta^{-1}t^{n+1/2}=t^{n+1/2}/(n+\frac12)$. At $\hb^k$, $k\ge1$, the
linearisation of $te^f(1+\theta f)^2$ gives
\[ \alpha^2t\,e^{f_0}(1+\theta f_0)\big((2\theta+1+\theta f_0)f_k\big)=V_k-N_k, \]
where $N_k$ collects the nonlinear terms in $f_1,\dots,f_{k-1}$ (each with the factor $t$) and the Schwarzian terms (vanishing at $t=0$). So the
right-hand side is analytic and vanishes at $t=0$, by the hypothesis $V_k(0)=0$. Dividing by $\alpha^2t$ times a unit, $(2\theta+b)f_k$ is a given analytic
function, $b(0)=1$; the operator acts on $t^n$ as $2n+1\ne0$ at leading order, so it has a unique formal solution, which converges (regular singular
point without resonance). Hence $f$ exists and is unique. Put $\mathcal S=2\alpha\sqrt{\mathcal T}=2\alpha\tau e^{f/2}$, odd and analytic. Since
$\partial_u\mathcal S=-\frac12\mathcal S\,\partial_u U$, the Bessel prefactor $(\mathcal S/\hb)^{-1/2}$ times $(\partial_u U)^{-1/2}$
is a constant times $(\partial_u\mathcal S)^{-1/2}$. The leading logarithmic derivatives of $g_\pm$ multiplied by $\hb$ are the
two roots $\pm\sqrt{V_0}$, exchanged by $\tau\mapsto-\tau$. Each determines the WKB solution up to a constant on the punctured
disc, by the Riccati equation. This proves the normal form. Conversely, put $2\alpha=\mathcal S'_0(0)$ and
$f=2\log(\mathcal S/(2\alpha\tau))$ with $f_0(0)=0$. The same transformation gives $V=W$ and
$A=2\hb\partial_u\big((g_{-1}/\hb+g)\log\tau+\mathcal R\big)$, which satisfy the stated conditions.
\end{proof}

The condition $V(0,\hb)=0$ says that the two exponents at $t=0$ coincide: $t=0$ is a regular singular point of $\hb^2\theta^2g=Vg$ with
exponents $\pm\sqrt{V(0,\hb)}/\hb$.

\begin{corollary}[principal parts are universal]\label{cor:bb-pp}
If the pair has the Bessel normal form, then for $k\ge2$ the principal part of $S_k$ at $\tau=0$ is a universal function of the odd parts of $S_0,\dots,S_{k-1}$. In
particular, if two pairs $\phi^{(1)}_\pm,\phi^{(2)}_\pm$ (on the same sheets, in the same coordinate $\tau$) both have the normal form and
$S^{(1)}_j-S^{(2)}_j$ is constant for $j<k$, then $S^{(1)}_k-S^{(2)}_k$ is analytic at $\tau=0$.
\end{corollary}

\begin{proof}
On the first sheet put $X_k=S_k-[-\frac12\log\partial_u\mathcal S]_{\hb^{k-1}}-[\Phi(\hb/\mathcal S)]_{\hb^{k-1}}$
for $k\ge0$, discarding the remaining multiples of $\log\tau$ for $k=0,1$. Take odd parts after discarding logarithms.
The subtracted
terms involve only $\mathcal S_0,\dots,\mathcal S_{k-1}$, and the normal form says $X_k=\mathcal S_k+\mathcal R_{k-1}$, analytic. So $\mathcal S_k$ is the odd part of
$X_k$ and, for $k\ge2$, the principal part of $S_k$ is that of the subtracted terms. By induction, $\mathcal S_j$ is a universal function of the odd parts of
$S_0,\dots,S_j$; constants are even, which gives the second statement.
\end{proof}

On the TR side the hypotheses of \cref{lem:bb-langer} follow from the regularity at Airy points (\cref{thm:qc0}) by splitting the
Bessel vertices, as in the proof of \cref{thm:bessel}. We first record the deformation and its limit. Here the base points move with
the deformation and tend to the Bessel vertex, so the convergence of the legs needs an argument.

\begin{lemma}[splitting the Bessel vertices]\label{lem:split}
Let $(C'=\mathbb P^1,c,y')$ satisfy \textup{(H3)}, with Bessel vertices at a set $P_B$ of double poles of $c$ satisfying \textup{(HB)}.
Suppose that for each $P\in P_B$ the function $\log y$ is holomorphic on a disc $U_P$ around $P$; we take these discs pairwise disjoint
and free of zeros of $dc$ and of other poles of $c$. Let $D$ be a base divisor, allowing endpoints at $P_B$ as in
\cref{def:psi}. In this subsection $\psi_D$ denotes $\psi'_D$ of \cref{rem:psi-g0}, including the factor $(c-2)^{-1/2}$.
Let $u$ be as in Step~1 of the proof of \cref{thm:bessel}
(\textup{(HD)} holds in genus $0$), and put
\[
	c_\varepsilon=\frac c{1+\varepsilon\,u\,c},\qquad\xi_\varepsilon=\frac1{c_\varepsilon}=\frac1c+\varepsilon\,u,\qquad x_\varepsilon+x_\varepsilon^{-1}=c_\varepsilon,\qquad y'_\varepsilon=\frac{\log y}{x_\varepsilon-x_\varepsilon^{-1}},
\]
where $\omega_{0,2}$ and the germs of $\log y$ at the key points are kept. Then, for small $\varepsilon\ne0$:
\begin{enumerate}
\item $(C',c_\varepsilon,y'_\varepsilon)$ satisfies \textup{(H3)} and has no double poles in $\bigcup_PU_P$. The zeros of $dc_\varepsilon$ are simple; they are the
points $R'_\varepsilon$ near the zeros of $dc$ and one point $a_\varepsilon\in U_P$ for each $P\in P_B$. In $U_P$ the function $c_\varepsilon$ has two simple poles
$o^\varepsilon_\pm$, exchanged by the local deck involution $\sigma_\varepsilon$ of $c_\varepsilon$ at $a_\varepsilon$, and $a_\varepsilon,o^\varepsilon_\pm\to P$ as $\varepsilon\to0$.
\item The stable correlators of $(C',c_\varepsilon,y'_\varepsilon)$, with vertices at the zeros of $dc_\varepsilon$ only, converge as $\varepsilon\to0$ to the correlators of
$(C',c,y')$ with Bessel vertices at $P_B$, uniformly on compact subsets of $(C'\setminus(R'\cup P_B))^n$, with all derivatives.
\item Let $D_\varepsilon$ be obtained from $D$ by replacing $w_P[P]$ by $\frac12w_P\big([o^\varepsilon_+]+[o^\varepsilon_-]\big)$ for every $P\in P_B$, and every other
point of $D$ that is a simple pole of $c$ by the nearby simple pole of $c_\varepsilon$. Then, for every $\chi\ge1$, $j^{D_\varepsilon}_\chi\to j^D_\chi$
uniformly on compact subsets of $C'\setminus(R'\cup P_B)$, with all derivatives, where the legs of $j^D_\chi$ at the points of $P_B$ are
the Hadamard finite parts of \cref{def:psi}. The differentials of the $\hb^{-1}$ and $\hb^0$ terms of $\log\psi_{D_\varepsilon}$ converge to those
of $\log\psi_D$ locally with all derivatives wherever the chosen germs of $\log y$ are holomorphic, away from
$R'\cup P_B$, the support of $D$, the poles of $c$ and the fibres $c=\pm2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The statements about $c_\varepsilon$ are Step~1 of the proof of \cref{thm:bessel}: $\deg c_\varepsilon=d$, the zeros of $dc_\varepsilon$ are simple, $c_\varepsilon\ne\pm2$
there, and on $U_P$ the function $\xi_\varepsilon=\rho^2+\varepsilon u$ has exactly one critical point $a_\varepsilon$, which is simple, with $\xi_\varepsilon(a_\varepsilon)=\varepsilon u(P)(1+o(1))\ne0$.
Let $\zeta_\varepsilon$ be the Morse coordinate on $U_P$, analytic in $\varepsilon$, with $\xi_\varepsilon=\xi_\varepsilon(a_\varepsilon)+\zeta_\varepsilon^2$ and $\zeta_0=\rho$; then
$\sigma_\varepsilon\colon\zeta_\varepsilon\mapsto-\zeta_\varepsilon$, and the zeros of $\xi_\varepsilon$ in $U_P$ are the two points $\zeta_\varepsilon=\pm\sqrt{-\xi_\varepsilon(a_\varepsilon)}$, which are
simple, exchanged by $\sigma_\varepsilon$, and tend to $P$. At a point of $R'_\varepsilon$ the germ $y'_\varepsilon$ and its differential depend analytically on $\varepsilon$, so
\textup{(H3)} persists. At $a_\varepsilon$ the value $c_\varepsilon(a_\varepsilon)=1/\xi_\varepsilon(a_\varepsilon)$ is finite and different from $\pm2$, so $x_\varepsilon-x_\varepsilon^{-1}$ is finite and
nonzero near $a_\varepsilon$, and $y'_\varepsilon$ is a holomorphic germ. Since $dc_\varepsilon(a_\varepsilon)=0$ we have $d(x_\varepsilon-x_\varepsilon^{-1})=0$ at $a_\varepsilon$, hence
$dy'_\varepsilon(a_\varepsilon)=d\log y(a_\varepsilon)/(x_\varepsilon-x_\varepsilon^{-1})$. By \textup{(HB)} the odd part of $\log y$ at $P$ has a simple zero, so $d\log y(P)\ne0$ and
$dy'_\varepsilon(a_\varepsilon)\ne0$ for small $\varepsilon$.

(2) On $U_P$ put $\Delta_\varepsilon=\omega_{0,1,\varepsilon}-\sigma_\varepsilon^*\omega_{0,1,\varepsilon}$ with $\omega_{0,1,\varepsilon}=y'_\varepsilon\,dc_\varepsilon=\log y\,d\log x_\varepsilon$. Since $x_\varepsilon$ is a
function of $c_\varepsilon$, the form $d\log x_\varepsilon$ is $\sigma_\varepsilon$-invariant, and
\[
	\Delta_\varepsilon=\big(\log y-\sigma_\varepsilon^*\log y\big)\,d\log x_\varepsilon .
\]
We may assume that $\log y$ is injective on $U_P$, because $d\log y(P)\ne0$. Then the first factor vanishes only at $a_\varepsilon$, to first order.
On $U_P$ the function $\xi_\varepsilon$ is small, so $x_\varepsilon^{-1}=\xi_\varepsilon(1+O(\xi_\varepsilon^2))$ on the sheet with $x_\varepsilon\to\infty$, and $d\log x_\varepsilon$ has a simple
zero at $a_\varepsilon$, simple poles at $o^\varepsilon_\pm$, and no other zero or pole. So $\Delta_\varepsilon$ has a double zero at $a_\varepsilon$, simple poles at $o^\varepsilon_\pm$,
and no other zero or pole in $U_P$, and $\Delta_\varepsilon\to(\log y-\sigma_P^*\log y)\,d\log x=2\omega^-_P$ uniformly on every annulus
$\{r_1\le|\rho|\le r_2\}\subset U_P$. These are the properties of $\Delta_\varepsilon$ used in Step~3 of the proof of \cref{thm:bessel}, whose
argument applies without change (there the parameter is called $t$): the integrand of the recursion at $a_\varepsilon$ is holomorphic on $U_P\setminus\{a_\varepsilon\}$, the residue at $a_\varepsilon$ is
an integral over a fixed circle, and on that circle every ingredient converges uniformly. Uniform convergence of holomorphic functions
on compact sets implies the convergence of all derivatives.

(3) Let $\Omega_\varepsilon$ be a correlator $\omega^{(g)}_n$ of $(C',c_\varepsilon,y'_\varepsilon)$ with $2g-2+n\ge1$, with all arguments but one fixed away from the
key points or already integrated along paths away from the key points, and let $F_\varepsilon$ be its primitive in the remaining argument $z$,
normalised at a fixed point of $U_P\setminus\{P\}$. The linear loop equation says that $\Omega_\varepsilon+\sigma_\varepsilon^*\Omega_\varepsilon$ is holomorphic at
$a_\varepsilon$. So the polar part of $\Omega_\varepsilon$ at $a_\varepsilon$ is $\sum_{k\ge1}c_k(\varepsilon)\,\zeta_\varepsilon^{-2k}d\zeta_\varepsilon$, a finite sum, and
\[
	F_\varepsilon=-\sum_{k\ge1}\frac{c_k(\varepsilon)}{2k-1}\,\zeta_\varepsilon^{\,1-2k}+G_\varepsilon,\qquad G_\varepsilon\ \text{holomorphic on }U_P .
\]
The polar part of $F_\varepsilon$ is odd in $\zeta_\varepsilon$, and $\zeta_\varepsilon(o^\varepsilon_-)=-\zeta_\varepsilon(o^\varepsilon_+)$. Hence
\[
	\tfrac12\big(F_\varepsilon(o^\varepsilon_+)+F_\varepsilon(o^\varepsilon_-)\big)=\tfrac12\big(G_\varepsilon(o^\varepsilon_+)+G_\varepsilon(o^\varepsilon_-)\big)
\]
for every $\varepsilon\ne0$: the two end points cancel every polar term. On a fixed circle $|\rho|=r$ in $U_P$, $F_\varepsilon\to F_0$ uniformly by (2), and
the regular part in a smaller disc is given by
\[
 G_\varepsilon(z)=\frac1{2\pi i}\oint_{|\rho(w)|=r}
 \frac{F_\varepsilon(w)\,d\zeta_\varepsilon(w)}{\zeta_\varepsilon(w)-\zeta_\varepsilon(z)} .
\]
Thus $G_\varepsilon\to G_0$ uniformly there, and $G_\varepsilon(o^\varepsilon_\pm)\to G_0(P)$. Now $G_0(P)$ is the Hadamard finite part of $F_0$ at $P$ in the coordinate $\rho$,
because the polar part of $F_0$ is odd in $\rho=\zeta_0$. So the leg $\frac12w_P(\int_{o^\varepsilon_+}^z+\int_{o^\varepsilon_-}^z)$ of $\Omega_\varepsilon$ converges to
the leg $w_P\int_P^z$ of $\Omega_0$, uniformly for the other arguments in compact sets away from the key points. At a base point that
is not in $P_B$ the correlators are holomorphic, uniformly in $\varepsilon$, and the base point of $D_\varepsilon$ tends to that of $D$; so these legs
converge as well. Applying the same Cauchy formula on a product of circles for several split legs gives the convergence of $j^{D_\varepsilon}_\chi$.

For the unstable terms, the differential of the $\hb^{-1}$ term is $\log y\,d\log x_\varepsilon$, which converges to $\log y\,d\log x$, and by
\cref{rem:psi-g0} the $\hb^0$ term is $-\frac12\log(dc_\varepsilon/dz)-\sum_iw_i\log(z-z(o_i^\varepsilon))-\frac12\log(c_\varepsilon-2)$ up to a constant, where the
$o_i^\varepsilon$ are the points of $D_\varepsilon$; it converges to the $\hb^0$ term of $\log\psi_D$ up to a constant, because $z(o^\varepsilon_\pm)\to z(P)$.
\end{proof}

\begin{proposition}[TR at a Bessel vertex]\label{prop:bb-TR}
In the situation of \cref{lem:split}, let $P\in P_B$, let $\rho$ be a coordinate at $P$ in which $c=\rho^{-2}$ and $\tau=x^{-1/2}$ the
corresponding coordinate on the two sheets ($x+x^{-1}=c$), and suppose that the odd part of $\log y$ at $P$ is $-\alpha\tau+O(\tau^3)$ with
$\alpha\ne0$. Let $\phi_\pm$ be the wave function $\psi_D$, with Bessel vertices at $P_B$, on the two sheets at $P$. Then $\phi_\pm$
satisfy the hypotheses of \cref{lem:bb-langer}, and so have the Bessel normal form.
\end{proposition}

\begin{proof}
We use the deformation of \cref{lem:split}, in which all Bessel vertices are split at once, and its notation. Fix a closed disc
$\{|\rho|\le r\}\subset U_P$ sufficiently small to avoid $\operatorname{supp}D\setminus\{P\}$. For small $\varepsilon\ne0$ let $\phi^\varepsilon_\pm$ be the wave function $\psi_{D_\varepsilon}$ of $(C',c_\varepsilon,y'_\varepsilon)$ at the two points
$z$, $\sigma_\varepsilon z$ of $U_P$, regarded as functions of $u_\varepsilon=\log x_\varepsilon$ on the sheet with $x_\varepsilon\to\infty$. Let
$\hb^2\partial_{u_\varepsilon}^2-\hb A^\varepsilon\partial_{u_\varepsilon}-B^\varepsilon$ be the monic operator that annihilates $\phi^\varepsilon_\pm$, and
$V^\varepsilon=B^\varepsilon+\frac14(A^\varepsilon)^2-\frac12\hb\,\partial_{u_\varepsilon}A^\varepsilon$. Their $\hb$-coefficients $A^\varepsilon_k$, $V^\varepsilon_k$ are symmetric in the two points, so they
are $\sigma_\varepsilon$-invariant functions of $z$.

\emph{Analyticity for $\varepsilon\ne0$.} We show that $A^\varepsilon_k$ and $V^\varepsilon_k$ are holomorphic on the disc $|\rho|\le r$, that $V^\varepsilon_k(o^\varepsilon_\pm)=0$ for
$k\ge1$, and that $A^\varepsilon_k(o^\varepsilon_\pm)=0$ for $k\ge2$.
\begin{itemize}
\item \emph{Away from $a_\varepsilon$ and $o^\varepsilon_\pm$.} The points $z$ and $\sigma_\varepsilon z$ are distinct and are neither key points nor base points, so
the coefficients of $\log\phi^\varepsilon_\pm$ are holomorphic, and $\partial_{u_\varepsilon}$ of their $\hb^{-1}$ terms, $\log y(z)$ and $\log y(\sigma_\varepsilon z)$,
are distinct. So the monic operator has holomorphic coefficients.
\item \emph{At $a_\varepsilon$.} We apply \cref{thm:qc0} to the spectral curve $(C',c_\varepsilon,y'_\varepsilon)$, with $x_0=c_\varepsilon(a_\varepsilon)$ and $S=\{a_\varepsilon\}$. Hypothesis (i)
holds by \cref{lem:split}(1), and (iii) is empty. For (ii): the points of $D_\varepsilon$ are either poles of $c_\varepsilon$, or points at which $c$ is finite
and which do not depend on $\varepsilon$, whereas $c_\varepsilon(a_\varepsilon)\to\infty$. So the monic second-order operator in $c_\varepsilon$ that annihilates the pair has
coefficients holomorphic at $c_\varepsilon(a_\varepsilon)$. Passing from \cref{def:psiD} to \cref{rem:psi-g0} multiplies the wave by
$(c_\varepsilon-2)^{-1/2}$ and, for finite base values, by the inverse of the factor $e^{h(c_\varepsilon)}$ of \cref{lem:psihat}.
These functions are holomorphic and nonzero there, so conjugation preserves regularity. Since $c_\varepsilon(a_\varepsilon)\ne\pm2$, $u_\varepsilon$ is a local coordinate on the $c_\varepsilon$-line at this value, and the operator in
$\partial_{u_\varepsilon}$ has holomorphic coefficients as well.
\item \emph{At $o^\varepsilon_\pm$.} These are simple poles of $c_\varepsilon$, so $\xi_\varepsilon$ is a coordinate at each of them, and
$u_\varepsilon=-\log\xi_\varepsilon+O(\xi_\varepsilon^2)$. The correlators are holomorphic at $o^\varepsilon_\pm$, so the stable terms of $\log\phi^\varepsilon_\pm$ are holomorphic
there. The $\hb^{-1}$ term is $-\ell_\pm\log\xi_\varepsilon$ plus a holomorphic function, with $\ell_\pm=\log y(o^\varepsilon_\pm)$, and by \cref{rem:psi-g0}
the $\hb^0$ term is $\mu\log\xi_\varepsilon$ plus a holomorphic function, with the same $\mu=\frac12(3-w_P)$ at both points, because $D_\varepsilon$ has the
same weight at $o^\varepsilon_+$ and $o^\varepsilon_-$. So $r_\pm\coloneqq\hb\,\partial_{u_\varepsilon}\log\phi^\varepsilon_\pm$ has $\hb$-coefficients holomorphic in $\xi_\varepsilon$, with
$r_\pm(0)=\ell_\pm-\hb\mu$ exactly, and $\partial_{u_\varepsilon}$ of a function holomorphic in $\xi_\varepsilon$ vanishes at $\xi_\varepsilon=0$. The operator is given by
\[
	A^\varepsilon=r_++r_-+\hb\,\partial_{u_\varepsilon}\log(r_+-r_-),\qquad B^\varepsilon=r_+^2+\hb\,\partial_{u_\varepsilon}r_+-A^\varepsilon r_+ ,
\]
and $r_+-r_-$ is invertible, since $\ell_+\ne\ell_-$. So $A^\varepsilon$ and $B^\varepsilon$ are holomorphic at $\xi_\varepsilon=0$, with
$A^\varepsilon(0)=\ell_++\ell_--2\hb\mu$ and $V^\varepsilon(0)=\frac14(r_+(0)-r_-(0))^2=\frac14(\ell_+-\ell_-)^2$. Hence $A^\varepsilon_k(o^\varepsilon_\pm)=0$ for $k\ge2$ and
$V^\varepsilon_k(o^\varepsilon_\pm)=0$ for $k\ge1$.
\end{itemize}

\emph{Limit.} The $\hb$-coefficients of $A^\varepsilon$ and $V^\varepsilon$ are polynomials in finitely many $u_\varepsilon$-derivatives of the coefficients of
$\log\phi^\varepsilon_\pm$, divided by powers of $\log y(z)-\log y(\sigma_\varepsilon z)$. On the circle $|\rho|=r$ this difference is bounded away from zero,
and by \cref{lem:split}(3) these derivatives converge uniformly to those of $\log\phi_\pm$. So $A^\varepsilon_k\to A_k$ and $V^\varepsilon_k\to V_k$ uniformly
on the circle, where $A$ and $V$ are the coefficients of \cref{lem:bb-langer} for $\phi_\pm$. By the maximum principle the holomorphic
functions $A^\varepsilon_k$, $V^\varepsilon_k$ converge uniformly on the disc $|\rho|\le r$. So $A_k$ and $V_k$ are holomorphic on this disc and invariant
under $\rho\mapsto-\rho$, hence holomorphic functions of $\rho^2=1/c$, that is, of $t=\tau^2$. Their values at $P$ are the limits of the
values at $o^\varepsilon_+\to P$: $V_k(0)=0$ for $k\ge1$ and $A_k(0)=0$ for $k\ge2$. Finally
$V_0=\frac14\big(\partial_u(S_0(\tau)-S_0(-\tau))\big)^2=\alpha^2t+O(t^2)$.
\end{proof}

On the saddle side the hypotheses of \cref{lem:bb-langer} follow from a second-order shift equation with regular coefficients whose
indicial polynomial has a double root. The operator $\widehat E$ acts on $\mathcal O$ by $t\mapsto q^{-1}t$.

\begin{lemma}[from the shift to the derivative]\label{lem:bb-q2d}
Let $\phi_\pm=\exp\sum_k\hb^{k-1}S_k(\pm\tau)$ be formal WKB series on the two sheets of a pair, with $\partial_u S_k$ holomorphic on a
punctured disc $0<|\tau|<r$ and leading exponents
$\rho_\pm=1\pm\alpha\tau+O(t)$, $\alpha\ne0$. Take $\partial_u S_0(\pm\tau)=\log\rho_\pm$ with the logarithm vanishing at $\rho=1$. Suppose that they are annihilated by an operator $L_2=\widehat E^{\,2}+c_1\widehat E+c_0$ with
$c_0,c_1\in\mathcal O$, whose indicial polynomial $\rho^2+c_1(0)\rho+c_0(0)$ is $(\rho-1)^2$. Then $\phi_\pm$ are annihilated by
$\hb^2\partial_u^2-\hb A\partial_u-B$ with $A,B\in\mathcal O$, and the hypotheses of \cref{lem:bb-langer} hold.
\end{lemma}

\begin{proof}
Let $\Psi=\begin{pmatrix}\phi_+&\phi_-\\ \widehat E\phi_+&\widehat E\phi_-\end{pmatrix}$ and $M=\begin{pmatrix}0&1\\-c_0&-c_1\end{pmatrix}$, so $\widehat E\Psi=M\Psi$ and
$(\widehat E-1)^n\Psi=\mathfrak M_n\Psi$ with $\mathfrak M_1=M-1$, $\mathfrak M_{n+1}=\widehat E(\mathfrak M_n)M-\mathfrak M_n$, all with entries in $\mathcal O$. We claim
\[ \hb\partial_u\Psi=N\Psi,\qquad N=\sum_{n\ge1}\frac{(-1)^{n+1}}n\,\mathfrak M_n , \]
with the series convergent, coefficientwise in $\hb$, uniformly near $t=0$. For one WKB series $\phi=e^{S/\hb}$, put $F(k)=\widehat E^{\,k}\phi/\phi=
\exp\big((S(u+k\hb)-S(u))/\hb\big)$; its $\hb^j$-coefficient is $\rho^kP_j(k)$ with $\rho=e^{\partial_uS_0}$ and $P_j$ a polynomial of degree at most $2j$.
Then $(\widehat E-1)^n\phi/\phi=(\Delta^nF)(0)$ with $\Delta F(k)=F(k+1)-F(k)$, and on functions $\rho^kP(k)$ with $|\rho-1|<1$ the series
$\sum(-1)^{n+1}\Delta^n/n=\log(1+\Delta)$ converges to $\partial_k$: after removing $\rho^k$, $1+\Delta$ acts on polynomials
as $\rho e^{\partial_k}$, whose logarithm is $\log\rho+\partial_k$. Hence $\sum_n\frac{(-1)^{n+1}}n(\widehat E-1)^n\phi/\phi=\partial_kF(0)=\partial_uS=\hb\partial_u\phi/\phi$.
Fix $j$ and choose a sufficiently small circle around $t=0$ so that the coefficients of $M$ through order $j$ are holomorphic
on and inside it, and $|\rho_\pm-1|<r_*<1$ there. Divide the two columns of $\Psi$ by $\phi_\pm$, respectively.
The resulting matrix has leading determinant $\rho_--\rho_+\ne0$ on the circle. After the same division the two rows of
$(\widehat E-1)^n\Psi$ are $\Delta^nF_\pm$ at $k=0,1$. Through order $j$ these are uniformly $O(n^{2j}r_*^n)$ there,
by the binomial theorem applied to $(\rho-1)+\rho(e^{\partial_k}-1)$ on polynomials of degree at most $2j$.
Multiplication by the inverse of the divided matrix gives the same bound for $\mathfrak M_n$. Hence the series for $N$
converges through order $j$ uniformly on this circle and therefore on the disc. So
$N$ has entries in $\mathcal O$.

At $t=0$, $\widehat E$ acts trivially on constants, so $\mathfrak M_n(0)=(M(0)-1)^n$ and $N(0)=\log M(0)$. By the hypothesis on the indicial polynomial, $M(0)$ has the double
eigenvalue $1$: $M(0)-1=\begin{pmatrix}-1&1\\-1&1\end{pmatrix}$ is nilpotent, to all orders in $\hb$. So $N(0)=M(0)-1$ has a double eigenvalue
and $N_{12}(0)=1$. Eliminating $\widehat E\phi=(\hb\partial_u\phi-N_{11}\phi)/N_{12}$ from the second row of $\hb\partial_u\Psi=N\Psi$ gives the
second-order equation with coefficients in $\mathcal O$:
\[
 A=\operatorname{tr}N+\hb\partial_u\log N_{12},\qquad
 B=-\det N+\hb\partial_uN_{11}-\hb N_{11}\partial_u\log N_{12}.
\]
Since $\partial_u=-t\partial_t$ and $N(0)$ is nilpotent, $A(0,\hb)=B(0,\hb)=V(0,\hb)=0$ to all orders.
Finally $V_0=\frac14\big(\partial_uS_0(\tau)-\partial_uS_0(-\tau)\big)^2=\frac14(\log\rho_+-\log\rho_-)^2=\alpha^2t+O(t^2)$.
\end{proof}

\subsubsection{The Bessel pairs and the sheet at \texorpdfstring{$s=2$}{s = 2}}\label{sec:dt-pairs}
We apply \cref{lem:dt-local} to the triple sum of \cref{thm:LO}. Its formal summand is $T_0(\kappa;u)\,\mathcal S(\kappa,\mu)\,\mathcal D(\kappa,\nu)$
(\cref{def:tw-T,sec:dt-curve}), and each of the two inner factors contains one factor $e^{\lambda(\kappa)}$, the formal counterpart of
$(q;q)_k$:
\[
	\mathcal S=e^{\lambda(\kappa)}\,\widetilde{\mathcal S}(\kappa,\mu),\qquad\mathcal D=e^{\lambda(\kappa)}\,\widetilde{\mathcal D}(\kappa,\nu),
\]
where $\widetilde{\mathcal S}$ and $\widetilde{\mathcal D}$ are the exponentials of the remaining terms. By \eqref{eq:lambda-shift},
$e^{\lambda(\kappa+\hb)-\lambda(\kappa)}=1-qX$.

\begin{proposition}[the Bessel pairs]\label{prop:dt-pairs}
Let $p\in\Z\setminus\{0,\pm1\}$, and let $s_j$ be a zero of $\mathsf M_p$.
\begin{enumerate}
\item On the two sheets of $C$ over $x=\infty$ at $s_j$,
\[
	Z=1\pm\alpha_j\tau+O(t),\qquad y=1\pm\alpha_j\tau+O(t),\qquad\alpha_j^2=s_j-2\ne0 .
\]
\item The saddle expansions $\Psi_{\rm sad}$ on these two sheets are annihilated by an operator $\widehat E^{\,2}+c_1\widehat E+c_0$ with
$c_0,c_1\in\mathcal O$ and indicial polynomial $(\rho-q^{-1})^2$. So $\phi_\pm=x\Psi_{\rm sad}$ are annihilated by an operator of the
same form with indicial polynomial $(\rho-1)^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By \cref{prop:dt-curve}(2), $(Z-1)^2\,(c-Z)=s-2$. At $s_j$ we have $Z=1$ and $c=\infty$, and $c=t^{-1}+t$ on the sheets with
$x\to\infty$. So $(Z-1)^2=(s_j-2)\,t\,(1+O(\tau))$, which gives the formula for $Z$; the two signs are the two sheets, because
$Z'(s_j)\ne0$ (\cref{prop:dt-curve}(4)). Since $y=(1-xZ)/(Z-x)=(Z-t)/(1-tZ)=Z+O(t)$, the formula for $y$ follows. Finally $s_j\ne2$.

(2) \emph{The inner saddles.} At $s_j$ the limiting critical point has $\kappa=0$, $W=W_j$ with $W_j^{2p}=1$, $W_j^2\ne1$, and
$W_2$ with $W_2+W_2^{-1}=1$. The coefficients of $\lambda(z)$ are singular only where $e^z\in\{0,1,\infty\}$. Since $W_j\ne1$ and
$W_2\ne1$, the phases and all coefficients of $\widetilde{\mathcal S}$ and $\widetilde{\mathcal D}$ are holomorphic near
$(\kappa,\mu)=(0,\log W_j)$ and $(\kappa,\nu)=(0,\log W_2)$, and their leading amplitudes do not vanish there, because $W_j^2\ne1$ and
$W_2^2\ne1$. The Hessians in the inner variables are
\[
	\partial_\mu^2\Phi=2p+1+\frac{ZW}{1-ZW}+\frac{Z/W}{1-Z/W},\qquad\partial_\nu^2\Phi=-(Z^2-4)
\]
(\cref{sec:crit} and the proof of \cref{prop:dt-S1}). At $Z=1$ they are $2p$ and $3$, since $\frac W{1-W}+\frac{W^{-1}}{1-W^{-1}}=-1$. So
\cref{lem:iterated}(1) applies to each inner variable: for $\kappa$ near $0$ the inner saddle expansions of $\widetilde{\mathcal S}$ in
$\mu$ and of $\widetilde{\mathcal D}$ in $\nu$ are $e^{G_1/\hb}U_1$ and $e^{G_2/\hb}U_2$, with $G_i$ holomorphic near $\kappa=0$ and
$U_i\in\C\{\kappa\}[[\hb]]$, $U_i(0;0)\ne0$. Put
\[
	H(\kappa)=e^{2\lambda(\kappa)}\,e^{(G_1+G_2)/\hb}\,U_1U_2 .
\]
For $\kappa\ne0$ this is the saddle expansion of $\mathcal S\mathcal D$ in the variables $(\mu,\nu)$ with parameter $\kappa$: the phase
is a sum of a function of $(\kappa,\mu)$ and a function of $(\kappa,\nu)$, so the expansion is the product of the two expansions, and
$e^{2\lambda(\kappa)}$ does not depend on $(\mu,\nu)$.

\emph{The shift ratio.} By \eqref{eq:lambda-shift},
\[
	\frac{H(\kappa+\hb)}{H(\kappa)}=(1-qX)^2\,b,\qquad b=e^{(G(\kappa+\hb)-G(\kappa))/\hb}\,\frac{U(\kappa+\hb)}{U(\kappa)},
\]
with $G=G_1+G_2$ and $U=U_1U_2$. Here $b$ is a formal series in $\hb$ whose coefficients are holomorphic near $\kappa=0$, that is, near
$X=1$, and $b(1;0)=e^{G'(0)}\ne0$. So \eqref{eq:dt-Hratio} holds with $m=2$.

\emph{The outer saddles.} Let $o$ be a point of $C'$ near $s_j$, $o\ne s_j$. It is not in the image of $\mathfrak B$, so the Hessian of
$\Phi$ in $(\kappa,\mu,\nu)$ is non-degenerate at the critical point over $o$, and so is the Hessian in $(\mu,\nu)$, by continuity.
By \cref{lem:iterated}(2), $\Psi_{\rm sad}(o)=\pm\,\mathfrak L[T_0H]$, the saddle expansion in $\kappa$ at the critical point
$\kappa=\log Z(o)$. The two points of $C'$ near $s_j$ over a small value $t\ne0$ have $Z\ne1$, and they give the two critical points of
\cref{lem:dt-local}(1). The shift ratio is the same germ on both sheets, since $G$ and $U$ are holomorphic at $0$
and the factor $(1-qX)^2$ is independent of the branches of $\lambda$. Thus \cref{lem:dt-local}(2) and (3), with $m=2$, give one operator for both.
\end{proof}

\begin{theorem}[Bessel points]\label{thm:bb}
Let $p\in\Z\setminus\{0,\pm1\}$, and let $s_j$ be a zero of $\mathsf M_p$. On the two sheets at $s_j$ the saddle expansions
$\Psi_{\rm sad}$ have the Bessel normal form, and so do the wave functions $\psi_{(2,p)}$ of \cref{def:dt-psi}. Hence, if
$S^{\rm sad}_m-j^D_{m-1}$ is constant for $2\le m<k$, then $S^{\rm sad}_k-j^D_{k-1}$ is analytic at $s_j$.
\end{theorem}

\begin{proof}
For the saddle side, \cref{prop:dt-pairs} gives the shift equation of \cref{lem:bb-q2d} for $\phi_\pm=x\Psi_{\rm sad}$.
Here $\partial_u S_0=\log y$ tends to zero by the integral preceding \eqref{eq:y-sad}, with $Z\to1$. The other derivatives
are single valued on the punctured $\tau$-disc by \cref{prop:dt-S1} and the Wick expansion with the fixed inner branches.
Thus
\cref{lem:bb-q2d,lem:bb-langer} give the normal form for $\phi_\pm$, hence for $\Psi_{\rm sad}=\tau^2\phi_\pm$: a power of $\tau$
changes only the constant $g$ of \cref{def:bnf}. For the
TR side, $s_j$ is a Bessel vertex at which $\log y$ is holomorphic with odd part $\pm\alpha_j\tau+O(\tau^3)$
(\cref{prop:dt-curve}(4), \cref{prop:dt-pairs}(1)), so \cref{prop:bb-TR} applies. The $\hb^{-1}$ and $\hb^0$ terms of the two
series agree up to constants (\cref{prop:dt-S1}), so the last statement is \cref{cor:bb-pp}.
\end{proof}

At $s=2$ the inner saddle of Masbaum's factor is itself at a singular point, $W=1$. Its shift ratio is nevertheless regular, because it
solves the inner recurrence of \cref{prop:inner}.

\begin{proposition}[the sheet at $s=2$]\label{prop:dt-s2}
Let $p\in\Z\setminus\{0,\pm1\}$. On the sheet of $C$ over $x=\infty$ at $s=2$ the saddle expansion satisfies
$\widehat E\,\Psi_{\rm sad}=a\,\Psi_{\rm sad}$ with $a\in\mathcal O$ and $a(0,\hb)=q^{-1}$. Consequently $S^{\rm sad}_k$ is regular at
$s=2$ for every $k\ge2$.
\end{proposition}

\begin{proof}
\emph{The factor $\mathcal D$.} At $s=2$ we have $Z=1$ and $W_2+W_2^{-1}=1$, as at the Bessel points. So, as in the proof of
\cref{prop:dt-pairs}, the saddle expansion of $\mathcal D$ in $\nu$ is $H_2=e^{\lambda(\kappa)}e^{G_2/\hb}U_2$ with $G_2$ holomorphic
near $\kappa=0$ and $U_2$ a unit, and its shift ratio is $(1-qX)\,b_2$ with $b_2\in\C\{X-1\}[[\hb]]$, $b_2(1;0)\ne0$.

\emph{The factor $\mathcal S$.} Near $s=2$ the inner critical point of $\mathcal S(\kappa,\cdot)$ is $W=W(X)$ with
$W+W^{-1}=s_a(X)$, where $s_a(X)$ is the solution of $Z(s)=X$ with $s_a(1)=2$; it exists because $Z'(2)=p\ne0$. For $X\ne1$ near $1$ we
have $W^2\ne1$, $XW\ne1$ and $X\ne W$, so the phase and the coefficients of $\mathcal S(\kappa,\cdot)$ are holomorphic at this point; and
$\partial_\mu^2\Phi=2p+1+(Zs-2Z^2)/(1-Zs+Z^2)$ tends to $4p\ne0$ as $s\to2$, so the critical point is non-degenerate. Let $H_1(\kappa)$
be the saddle expansion of $\mathcal S(\kappa,\cdot)$ in $\mu$ at this critical point, for $\kappa$ in a simply connected subset $V$ of
a punctured neighbourhood of $0$. We claim that
\begin{equation}\label{eq:dt-H1}
	\frac{H_1(\kappa+\hb)}{H_1(\kappa)}=R(X;\hb),\qquad R\in\C\{X-1\}[[\hb]],\quad R(1;0)=-p .
\end{equation}
By the inner identity in the proof of \cref{cor:P-all}(2), $\sum_{i=0}^I\beta'_i(X)\,s(k+i,m)=(M-1)[R_{\rm in}s](k,m)$, with $I=|p|$ and
a certificate $R_{\rm in}$ whose denominator at $q=1$ is a product of factors $W-X$, $1-XW$, $W^2-1$ and $1-X$. By the proof of
\cref{lem:tw-shift}, the same identity holds for $\mathcal S$, with the shifts by $\hb$ in $\kappa$ and $\mu$. The denominators do not
vanish at the inner critical point when $X\ne1$. So \cref{lem:fl}(2) and (3), for the expansion in $\mu$ with parameter $\kappa$, give
\[
	\sum_{i=0}^I\beta'_i(X)\,H_1(\kappa+i\hb)=0\qquad\text{on }V .
\]
Hence $\varrho=H_1(\kappa+\hb)/H_1(\kappa)$ satisfies $\sum_i\beta'_i(X)\prod_{l=0}^{i-1}\varrho(q^lX)=0$, where $\varrho(q^lX)$ is
$\varrho$ at $\kappa+l\hb$. Its $\hb^0$ term is the exponential of the
$\kappa$-derivative of the phase of $\mathcal S$ at the inner critical point, which by \cref{sec:crit} is
$-X(1-X)/\big((1-XW)(1-X/W)\big)=(1-X)/(s_a(X)-X-X^{-1})\eqqcolon L_a(X)$. This is a root of $\chi(L;X)=\sum_i\beta'_i(1,X)L^i$
(see \eqref{eq:dt-Lroots}), and
\[
	s_a(X)-2=\frac{X-1}p+O\big((X-1)^2\big),\qquad L_a(1)=-p .
\]
By \cref{prop:inner}(4) and the definition of the $\beta'_i$, $\chi(L;X)=X^aL^I\big(\mathsf N_p(\varsigma)-X\mathsf N_{p-1}(\varsigma)\big)/(1-X)$
with $\varsigma=X+X^{-1}+(1-X)L^{-1}$. Since $\mathsf N_p-\mathsf N_{p-1}=-(\varsigma-2)\mathsf M_p$, $\mathsf M_p(2)=-p$ and
$\mathsf N_{p-1}(2)=1$, this gives
\[
	\chi(L;1)=L^{I-1}\,(L+p) .
\]
So $-p$ is a simple root of $\chi(\cdot\,;1)$, the root $L_a(X)$ is analytic at $X=1$, and $\partial_L\chi(L_a(X);X)\ne0$ near $X=1$.
As in the proof of \cref{lem:wkb}, the equation for $\varrho$ determines its coefficient of $\hb^k$ as a polynomial in the lower ones and
their derivatives, divided by $\partial_L\chi(L_a;X)$. So there is a unique solution $R\in\C\{X-1\}[[\hb]]$ with $R(X;0)=L_a(X)$, and
$\varrho=R$ on $V$. This proves \eqref{eq:dt-H1}.

\emph{The outer saddle.} Put $H=H_1H_2$. By \eqref{eq:dt-H1}, $H(\kappa+\hb)/H(\kappa)=(1-qX)\,R\,b_2$, so \eqref{eq:dt-Hratio} holds
with $m=1$. As in the proof of \cref{prop:dt-pairs}, \cref{lem:iterated}(2) shows that $\Psi_{\rm sad}=\pm\,\mathfrak L[T_0H]$ at the
points of $C'$ near $s=2$, and \cref{lem:dt-local} gives $\widehat E\Psi_{\rm sad}=a\Psi_{\rm sad}$ with $a=-c_0\in\mathcal O$ and
$a(0,\hb)=q^{-1}$.

\emph{Regularity.} Put $\phi=x\Psi_{\rm sad}$, so that $\widehat E\phi=qa\,\phi$ with $qa\in\mathcal O$ and $(qa)(0,\hb)=1$. Then
$\log(qa)=\sum_{n\ge1}\tau_n(\hb)\,t^n$ with the branch vanishing at $t=0$, consistent with $\partial_u S_0=\log y\to0$
as $Z\to1$ by the integral preceding \eqref{eq:y-sad}. Since $\widehat E\,t^n=e^{-n\hb}t^n$, the solutions of $(\widehat E-1)\log\phi=\log(qa)$ are
\[
	\log\phi=\sum_{n\ge1}\frac{\tau_n(\hb)}{e^{-n\hb}-1}\,t^n+\mathrm{const}(\hb),
\]
whose coefficients are convergent power series in $t$, as in Step~5 of the proof of \cref{lem:reg-inf}. So the coefficients of
$\log\Psi_{\rm sad}+u$ are analytic in $t$, up to constants. The point $s=2$ is a simple pole of $c$, so $t$ is a local coordinate there,
and the $S^{\rm sad}_k$, $k\ge2$, are regular at $s=2$.
\end{proof}

\begin{corollary}\label{cor:dt-B}
Hypothesis \textup{(B)} of \cref{thm:dt-main} holds for every $p\in\Z\setminus\{0,\pm1\}$: at the zeros of $\mathsf M_p$ by
\cref{thm:bb}, and at $s=2$ by \cref{prop:dt-s2}.
\end{corollary}

\subsection{Regularity at the branch values}\label{sec:dt-branch}
\Cref{thm:qc0} is stated for spectral curves whose only vertices are Airy points. We extend it to Bessel vertices by splitting them, as in
\cref{lem:split}. The argument is local at the branch value, so no KP integrability or loop equations for
irregular vertices are needed beyond those already used in \cref{thm:qc0}.

\begin{proposition}[genus-$0$ quantum curves with Bessel vertices]\label{prop:qc0-B}
Let $(C'=\mathbb P^1,c,y',\omega_{0,2})$ and $D$ be as in \cref{lem:split}, in particular with $\log y$ holomorphic near each
$P\in P_B$. Let $b\in\C$, $b\ne\pm2$, and assume (i)--(iii) of \cref{thm:qc0} with $x=c$ and $x_0=b$. Then the $\hb$-coefficients of the monic operator
$(\hb\partial_c)^d+\sum_{j<d}c_j(c;\hb)(\hb\partial_c)^j$ annihilating $\psi_D$ on the $d$ sheets of $c$ extend holomorphically to $c=b$.
The same holds for the monic shift operator in $\widehat E$ if the values of $\exp((x-x^{-1})y')$ at distinct points of $c^{-1}(b)$
are distinct, for a common lift $x+x^{-1}=b$.
\end{proposition}

\begin{proof}
\emph{Deformation.} We use the deformation of \cref{lem:split}, and write $t$ for its parameter $\varepsilon$: $c_t=c/(1+tuc)$, with
$\log y$ and $\omega_{0,2}$ kept, and the base divisor $D_t$ (weight $\frac12w_P$ at each of the two poles $o^t_\pm$ of $c_t$ near
$P\in P_B$). By \cref{lem:split}(1), $\deg c_t=d$, the zeros of $dc_t$ are simple, and they are the points $R'_t$
near the zeros of $dc$ together with one point $a_t$ near each $P\in P_B$, with $c_t(a_t)\to\infty$. Since $c_t\to c$ uniformly away from
the poles of $c$ and both are large near them, there are $r>0$ and $t_0>0$ such that for $0<|t|<t_0$ the closed disc $\overline\Delta=\{|c-b|\le r\}$
contains no branch value of $c$ other than $b$, the branch values of $c_t$ in $\overline\Delta$ are those of the points of $R'_t$ near the
ramification points over $b$, they lie in $\{|c-b|<r/2\}$, and the $d$ points of $c_t^{-1}(\gamma)$, $\gamma\in\overline\Delta$, lie in a fixed
compact neighbourhood $N$ of $c^{-1}(\overline\Delta)$ that avoids $\operatorname{supp}D$, the poles of $c$ and the fibres over $\pm2$. On each component of $N$ use the holomorphic
germ $\log y=(x-x^{-1})y'$ with the same local choice of $x$ over the base.

\emph{Regularity for $t\ne0$.} The split curve $(C',c_t,y'_t)$, $y'_t\,dc_t=\log y\,d\log x_t$, has Airy vertices only. Let $b'$ be a branch value of
$c_t$ in $\overline\Delta$. Hypotheses (i)--(iii) of \cref{thm:qc0} hold at $b'$ for $|t|$ small: (i) since $x_t\ne\pm1$ on $N$ ($b\ne\pm2$);
(ii) since $\operatorname{supp}D_t$ is close to $\operatorname{supp}D$ or to $P_B$, both away from $c^{-1}(b)$; (iii) since points of $c_t^{-1}(b')$ near
distinct points of $c^{-1}(b)$ have distinct $y'_t$ by (iii) for $c$ and continuity, and two points of $c_t^{-1}(b')$ near the same ramification
point $a$ of $c$ exist only if $b'$ is not the branch value of the point of $R'_t$ near $a$, in which case their $y'_t$ are distinct. Indeed $(z,t)\mapsto(y'_t(z),t)$ is locally invertible at $(a,0)$ since $dy'(a)\ne0$. So by \cref{thm:qc0} the coefficients $c^t_j$ of the monic operator of $\psi_{D_t}$ on the $d$ sheets of $c_t$ are holomorphic
near every branch value of $c_t$ in $\overline\Delta$. The factor $(c_t-2)^{-1/2}$ in \cref{rem:psi-g0} and the factor $e^{h(c_t)}$
of \cref{lem:psihat} are analytic units there, so either normalisation gives the same regularity. Elsewhere in $\overline\Delta$ the $d$ sheets are unramified with distinct $y'_t$, so the
$c^t_j$ are holomorphic there as well. Hence the $\hb$-coefficients of $c^t_j$ are holomorphic on a neighbourhood of $\overline\Delta$.

\emph{Limit.} On the circle $|\gamma-b|=r$ the $d$ points of $c_t^{-1}(\gamma)$ converge to those of $c^{-1}(\gamma)$, which stay a fixed
distance away from the key points and from $\operatorname{supp}D$. By \cref{lem:split}(2) the correlators converge
uniformly there, with all derivatives, and by \cref{lem:split}(3) so do the legs from $D_t$ to those from $D$ (the two legs at $o^t_\pm$
converge in the weighted sum to the finite part at $P$). By Cramer's rule, each $\hb$-coefficient of $c^t_j$ is a polynomial
in finitely many $\gamma$-derivatives of the $S_k$ on the $d$ sheets divided by a power of the Vandermonde of the
$\partial_\gamma S_0$, bounded away from $0$ on the circle. Hence the coefficients converge uniformly there to those of $c_j$,
and likewise on each smaller circle of positive radius. Cauchy's formula gives a holomorphic extension across $b$.

For the shift operator change variables to $u=\log x$ and make the differential operator monic, using $dc/du=x-x^{-1}\ne0$.
Its companion matrix has leading eigenvalues $(x-x^{-1})y'$. Distinct points of the fibre give distinct exponentials by hypothesis.
At a fold the two eigenvalues agree, and the exponential is locally injective at their common value. So \cref{lem:shift-d} applies.
\end{proof}

\begin{corollary}\label{cor:dt-branch}
For every $p\in\Z\setminus\{0,\pm1\}$ the monic shift operator of order $d$ of the TR wave functions $\psi_{(2,p)}$ of \cref{def:dt-psi} is regular at every finite branch
value of $c$.
\end{corollary}

\begin{proof}
The zeros of $dc$ are simple by \cref{thm:dt-simple}, their values differ from $\pm2$, and $dy'\ne0$ there by \cref{prop:dt-H}.
The support of $D_{(2,p)}$ lies over $c=\infty$. At each Bessel vertex $y$ tends to $1$, so $\log y$ has a holomorphic germ
by \cref{prop:dt-curve}(4). At finite branch values, $y$ is finite and nonzero by \cref{prop:dt-curve}(1),(2), and separates
the distinct points of the fibre by \cref{prop:dt-curve}(5). Thus both $y'$ and $\exp((x-x^{-1})y')=y$ separate them, and
\cref{prop:qc0-B} applies.
\end{proof}

The next lemma is the saddle-side counterpart of \cref{thm:qc0} at a simple branch point. It uses no recurrence: two non-degenerate
critical points that meet at a fold give two formal saddle expansions that are annihilated by a second-order shift operator with regular
coefficients.

\begin{lemma}[two saddles at a fold]\label{lem:fold}
Let $\Phi(z;u)$ be holomorphic near $(z_a,u_a)\in\C^n\times\C$, with $\nabla_z\Phi(z_a;u_a)=0$. Suppose that the differentials of the $n$
components of $\nabla_z\Phi$ are linearly independent at $(z_a,u_a)$, so that $\Sigma=\{\nabla_z\Phi=0\}$ is a smooth curve near this point;
that the Hessian $\partial_z^2\Phi(z_a;u_a)$ has corank $1$; and that $u|_\Sigma$ has a non-degenerate critical point at $(z_a,u_a)$. Then for $u$ in a punctured disc $U^*$ around $u_a$ there are two non-degenerate critical points $z_\pm(u)$ of $\Phi(\cdot\,;u)$
near $z_a$, exchanged by the monodromy around $u_a$. Let $A=\sum_k\hb^kA_k$ have coefficients holomorphic near $(z_a,u_a)$ with
$A_0(z_a;u_a)\ne0$, and let $\psi_\pm=\mathfrak L[e^{\Phi/\hb}A]$ be the formal saddle expansions at $z_\pm(u)$ (\cref{def:fl}, on simply
connected subsets of $U^*$). Then the monic shift operator $\widehat E^{\,2}+c_1\widehat E+c_0$ that annihilates $\psi_+$ and $\psi_-$ has
$c_0,c_1\in\mathcal O_{u_a}[[\hb]]$.
\end{lemma}

\begin{proof}
\emph{Step 1: one variable.} After a linear change of the variables we may write $z=(v,z'')$ with $v\in\C$ and
$\partial^2_{z''}\Phi(z_a;u_a)$ non-degenerate, and $v(z_a)=0$. By \cref{lem:iterated}, up to signs
$\psi_\pm=\mathfrak L_\pm[e^{f/\hb}A']$, where $f=\Phi^{\rm in}$ and $A'=A^{\rm in}$ are holomorphic near $(v,u)=(0,u_a)$,
$A'_0(0;u_a)\ne0$, and $\mathfrak L_\pm$ is the expansion in the variable $v$ at the critical points $v_\pm(u)$ of $f(\cdot\,;u)$. The curve
$\Sigma$ is given by $f_v=0$, $z''=\zeta(v;u)$, and the hypothesis on the differentials says that $(f_{vv},f_{vu})\ne(0,0)$ at $(0;u_a)$.
Since $\det\partial_z^2\Phi=\det\partial^2_{z''}\Phi\cdot f_{vv}$ and the Hessian is degenerate, $f_{vv}(0;u_a)=0$; hence
$f_{vu}(0;u_a)\ne0$. Along $\Sigma$, $du/dv=-f_{vv}/f_{vu}$ and $d^2u/dv^2=-f_{vvv}/f_{vu}$ at the point, so the non-degeneracy of
$u|_\Sigma$ gives $f_{vvv}(0;u_a)\ne0$. Hence $f_v(v;u_a)$ vanishes to order exactly $2$ at $v=0$, and for $u\ne u_a$ near $u_a$ the
equation $f_v(v;u)=0$ has two simple solutions $v_\pm(u)$ near $0$, exchanged by the monodromy.

\emph{Step 2: relations.} Let $\mathsf A=\C\{v,u-u_a\}[[\hb]]$ and $\mathsf B=\C\{u-u_a\}[[\hb]]=\mathcal O_{u_a}[[\hb]]$, and for
$g\in\mathsf A$ put $I_\pm[g]=\mathfrak L_\pm[e^{f/\hb}g]$. The maps $I_\pm$ are $\mathsf B$-linear. Since
$\hb\,\partial_v(e^{f/\hb}g)=e^{f/\hb}(f_vg+\hb\,\partial_vg)$, \cref{lem:fl}(1) gives $I_\pm[\mathsf Rg]=0$ for
$\mathsf Rg\coloneqq f_vg+\hb\,\partial_vg$. The map $\mathsf R$ is $\mathsf B$-linear, and modulo $\hb$ it is multiplication by $f_v$. By
Step~1 and \cref{lem:division}, $\mathsf A/\mathsf R(\mathsf A)$ is a free $\mathsf B$-module of rank $2$.

\emph{Step 3: the shift operator.} By \cref{lem:fl}(3), $\widehat E^{\,j}\psi_\pm=I_\pm[e_j]$ with
\[
	e_j=\exp\Big(\frac{f(v;u+j\hb)-f(v;u)}\hb\Big)\,A'(v;u+j\hb)\in\mathsf A,\qquad e_0=A',\quad e_1\equiv e^{f_u}A'_0\ \bmod\hb .
\]
At $u=u_a$, $\hb=0$ and modulo $v^2$ we have $e_0\equiv\alpha_0+\alpha_1v$ and
$e_1\equiv e^{f_u(0;u_a)}\big(1+f_{uv}(0;u_a)\,v\big)(\alpha_0+\alpha_1v)$ with $\alpha_0=A'_0(0;u_a)\ne0$. The determinant of their
coefficients is $e^{f_u(0;u_a)}\alpha_0^2\,f_{uv}(0;u_a)\ne0$, so $e_0,e_1$ is a basis of $\mathsf A/\mathsf R(\mathsf A)$ by
\cref{lem:division}. Hence $e_2+c_1e_1+c_0e_0\in\mathsf R(\mathsf A)$ for some $c_0,c_1\in\mathsf B$, and applying $I_\pm$ gives
$\widehat E^{\,2}\psi_\pm+c_1\widehat E\psi_\pm+c_0\psi_\pm=0$. For $u\ne u_a$ the leading exponents $e^{f_u}$ at $v_\pm(u)$ are distinct,
because $f_{uv}\ne0$; so this is the monic operator of $\psi_\pm$.
\end{proof}

So on the saddle side the branch values of $K(2,p)$ need no recurrence: no ramification point lies in $\mathfrak B$ except through $\det H=0$
(\cref{lem:dt-Zpm2}), and \cref{lem:fold} shows that the two saddle series meeting at a fold are annihilated by a second-order operator with
regular coefficients (Step~1 of the proof of \cref{thm:dt-main}).

\subsection{Proof of the main theorem}\label{sec:dt-proof}
We now assemble the Liouville argument of \cref{sec:tw-proof} and transfer the result to the A-polynomial curve.

\begin{lemma}[rationality on $C'$]\label{lem:dt-rational}
Let $p\in\Z\setminus\{0,\pm1\}$. Each $S^{\rm sad}_k$, $k\ge2$, is a rational function on $C'=\mathbb P^1_s$, up to an additive constant.
\end{lemma}

\begin{proof}
Fix $k\ge2$ and work near a generic $s$. By \cref{prop:dt-curve}(1), $c,Z\in\Q(s)$, $W+W^{-1}=s$ and $W_2+W_2^{-1}=Z$.
The Hessian is non-degenerate on all four lifts by \eqref{eq:dt-S1}. By the Wick expansion the same rational expression
$f(c,Z,W,W_2)$ over $\Q$ gives $S^{\rm sad}_k$ on these lifts. Put
$f_{\epsilon,\eta}=f(c,Z,W^\epsilon,W_2^\eta)$ for $\epsilon,\eta=\pm1$.

By \cref{sec:curve}, $\mathcal T(\kappa,-\mu-\hb;u)=e^{-2\pi i\mu/\hb}\mathcal T(\kappa,\mu;u)$. Also
$\mathcal D(\kappa,-\nu-\hb)=-\mathcal D(\kappa,\nu)$. Indeed, the terms $\lambda(\kappa+\nu+\hb)$ and $\lambda(\kappa-\nu)$
are exchanged, $2\nu^2/\hb+\nu$ changes by $2\nu+\hb$, and $e^{-2\nu-\hb}-1=-e^{-2\nu-\hb}(e^{2\nu+\hb}-1)$.
In the phase correction $2\pi i(\ell_1\kappa+\ell_2\mu+\ell_3\nu)$ of \cref{sec:crit}, the corresponding changes are
$\ell_2\mapsto-\ell_2-1$ and $\ell_3\mapsto-\ell_3$, respectively. In the variables $\mu+\hb/2$, $\nu+\hb/2$ these substitutions
are reflections. The translations leave the formal saddle expansion unchanged by \cref{lem:fl}(2), and the reflections change the
orientation at most by a sign. Thus changing either sign, for either choice of the other, changes $f_{\epsilon,\eta}$ at most by
an additive constant.

Now $\bar f=\frac14\sum_{\epsilon,\eta=\pm1}f_{\epsilon,\eta}$ belongs to $\Q(s)$. Indeed, on taking the product of the four
denominators as common denominator, both numerator and denominator are symmetric in each of the pairs $(W,W^{-1})$ and
$(W_2,W_2^{-1})$, whose sums are $s,Z$ and whose products are $1$. Since $f_{+,+}-\bar f$ is constant, the claim follows.
\end{proof}

The Bessel step is the statement
\begin{itemize}
\item[(B)] at every zero of $\mathsf M_p$: if $S^{\rm sad}_m-j^D_{m-1}$ is constant for $2\le m<k$, then $S^{\rm sad}_k-j^D_{k-1}$ is analytic there;
and the $S^{\rm sad}_k$, $k\ge2$, are regular at $s=2$.
\end{itemize}
It holds for every $p$ (\cref{cor:dt-B}).

\begin{theorem}[$\Ahat$--TR for $K(2,p)$]\label{thm:dt-main}
Let $p\in\Z\setminus\{0,\pm1\}$, let $D=D_{(2,p)}$ be the divisor \eqref{eq:dt-D}, and let
$\psi_{(2,p)}$ be the genus-zero TR wave function of \cref{def:dt-psi}. Then:
\begin{enumerate}
\item $S^{\rm sad}_1=S_1+\mathrm{const}$ and $S^{\rm sad}_k=j^D_{k-1}+\mathrm{const}_k$ for all $k\ge2$. With $S_0$ and the square root in $e^{S_1}$ chosen as in \cref{thm:tw-main},
$\psi_{(2,p)}=C(\hb)\,\Psi_{\rm sad}$ on each sheet of $c$. The formal saddle expansion of the stripped triple sum of \cref{thm:LO} is the genus-zero TR wave function of its critical curve,
with Bessel vertices at the zeros of $\mathsf M_p$ and base divisor $D_{(2,p)}$.
\item Every operator in $\Q(q,x)\langle\widehat E\rangle$ that annihilates $\Psi_{\rm sad}$ on the $d$ sheets annihilates $\psi_{(2,p)}$. This holds
for the operator $P'_{(2,p)}$ of \cref{thm:dt-B1} and for every operator satisfying the three-variable version of \eqref{eq:tel} for the stripped summand
with certificates as in \cref{thm:B1gen}. In the framing of the knot (\cref{sec:dt-formula}): for each of these operators $P$, the
operator $P^G$ annihilates $G\,\psi_{(2,p)}$; and the minimal recurrence of $J_N(K(2,p))$ annihilates $G\,\psi_{(2,p)}$, by the AJ
conjecture for $K(2,p)$ (\cref{rem:AJ}).
\end{enumerate}
\end{theorem}

\begin{proof}
We follow the proof of \cref{thm:tw-main} and indicate the changes.

\emph{Step 0.} As in Step~0 of the proof of \cref{thm:tw-main}: $S^{\rm sad}_1=S_1+\mathrm{const}$ by \cref{prop:dt-S1}, the $\hb^{-1}$
terms of the two series are primitives of the same form $\log y\,du$ and are taken equal, and for $S^{\rm sad}_k$, $k\ge2$, we use the rational
representatives of \cref{lem:dt-rational}. We argue by induction on $k$.

\emph{Step 1: branch values.} Let $a$ be a zero of $dc$ and $u_a$ a value of $u$ over $c(a)$. By \cref{prop:dt-H}(1),
$c(a)\ne\pm2$, so $u$ is a local coordinate on the $c$-line at $c(a)$. For $u\ne u_a$ near $u_a$ let $o_\pm$ be the two points of $C'$ over
$c(u)$ near $a$. Their values of $y$ are distinct, because $dy\ne0$ at $a$ (\cref{prop:dt-H}(2)).

\emph{The saddle side.} By \cref{lem:dt-Zpm2}, $a$ lies in $\mathfrak B$ only through $\det H=0$. So the phase and the amplitude of the
formal summand are holomorphic near the critical point over $a$, and the amplitude does not vanish there. We check the hypotheses of
\cref{lem:fold}. The Hessian $H$ has corank $1$, because $\det H$ has a simple zero at $a$. By the proof of \cref{prop:dt-S1}, the gradient
of the phase depends on $u$ only through $c$, with $\partial_u\nabla\Phi=(x-x^{-1})\,G\,e_1$ and $G=1/(c-Z-Z^{-1})$, and the tangent
vector $v'=(\kappa',\mu',\nu')$ of the critical curve satisfies $Hv'=-c'(s)\,G\,e_1$. At $a$ we have $c'=0$, so $v'$ spans the kernel of
$H$. Its first component is $\kappa'=Z'/Z\ne0$, by \cref{prop:dt-H}(2), and $x\ne\pm1$, $G\ne0$. So $\partial_u\nabla\Phi$ is not orthogonal
to the kernel of the symmetric matrix $H$, hence not in its image, and the differentials of the three critical equations are linearly
independent. Finally $u$, restricted to the critical curve, has a non-degenerate critical point, because $c$ is simply ramified at $a$
(\cref{thm:dt-simple}). So \cref{lem:fold} applies: the monic operator $L_2$ of the two series $\Psi_{\rm sad}(o_\pm)$ has coefficients in
$\mathcal O_{u_a}[[\hb]]$. No recurrence is used here.

\emph{The TR side.} By \cref{cor:dt-branch}, the monic operator $L_d$ of the series $\psi_{(2,p)}$ on all $d$ sheets has coefficients in
$\mathcal O_{u_a}[[\hb]]$. Its leading symbol is $A_aB_a$, where $A_a=(Y-y(o_+))(Y-y(o_-))$ and $B_a$ is the product of the factors $Y-y(o)$
over the other $d-2$ points over $c(u)$; the coefficients of both are analytic at $u_a$. At $u_a$ the roots of $A_a$ equal $y(a)$, and
the roots of $B_a$ are the values of $y$ at the other points of the fibre, which differ from $y(a)$ by \cref{prop:dt-curve}(5); this
holds also if the fibre contains other ramification points. So \cref{lem:hensel} gives $L_d=QL_1$, where $L_1$ is monic of order $2$, with
coefficients in $\mathcal O_{u_a}[[\hb]]$ and leading symbol $A_a$, and $L_1$ annihilates the two series $\psi_{(2,p)}(o_\pm)$.

\emph{Step 2: the first difference.} As in Steps~0 and~2 of the proof of \cref{thm:tw-main}: if $S^{\rm sad}_m-j^D_{m-1}$ is constant for
$2\le m<k$, then $\Delta=j^D_{k-1}-S^{\rm sad}_k$ is a rational function on $C'$, and \cref{lem:first-diff}, applied to the two pairs of
series at $o_\pm$ and the operators $L_1$, $L_2$, gives $\delta=\partial_u\Delta$ at $o_\pm$ by \eqref{eq:S-delta}, with a polynomial
$\mathcal A$ whose coefficients are analytic at $u_a$ by Step~1.

\emph{Step 3: ramification points.} As in Step~3 there, with $I(u)=\{o_+,o_-\}$: the denominator $y(o_\pm)\big(y(o_\pm)-y(o_\mp)\big)$ of
\eqref{eq:S-delta} has a simple zero in a local coordinate $\zeta$ at $a$ with $c-c(a)\propto\zeta^2$, because $dy\ne0$ at $a$ and $y(a)\ne0$.
So $\delta=O(\zeta^{-1})$, and $\Delta$ is regular at $a$.

\emph{Step 4: ideal points.} The $j^D_\chi$ are regular at the simple poles of $c$: the correlators have poles only at the key points, which
are the zeros of $dc$ and the Bessel points, and the legs from the points of $D$ are regular there. The $S^{\rm sad}_k$ are regular at the
zeros of $\mathsf N_{p-1}$ by \cref{prop:dt-slope3} and at $o_\infty$ by \cref{prop:dt-oinf-pos,prop:dt-oinf-neg} (with (E1) from \cref{prop:dt-E1}), and at $s=2$ by
(B). At the zeros of $\mathsf M_p$, $\Delta$ is analytic by (B). Both hold by \cref{cor:dt-B}.

\emph{Step 5: other points.} Let $o$ be neither a ramification point nor a pole of $c$. If $c(o)=\pm2$, apply \cref{lem:dt-c2}. Otherwise, if $o\notin\mathfrak B$, the saddle is
non-degenerate and the summand analytic near $o$, so the Wick coefficients $S^{\rm sad}_k$, $k\ge2$, are analytic at $o$. By \cref{lem:dt-B}, the points of $\mathfrak B$ with $c$ finite that are not ramification points are $s=-2$, the zeros of
$\mathsf N_p$, and the points with $Z=\pm2$. At the zeros of $\mathsf N_p$ use \cref{lem:dt-Z0}, at the points with $Z=\pm2$ use
\cref{lem:dt-Z2}, and at $s=-2$ use \cref{lem:dt-sm2}. No recurrence is used in this step.

\emph{Conclusion.} $\Delta$ is a rational function on $\mathbb P^1_s$ without poles, hence constant; induction on $k$ gives (1). For (2), argue as
in the proof of \cref{thm:tw-main}: $P'_{(2,p)}$ annihilates $\Psi_{\rm sad}$ by \cref{thm:dt-B1}, and telescoping operators by
\cref{thm:B1gen}. An operator $P$ annihilates $\psi_{(2,p)}$ if and only if $P^G$ annihilates $G\psi_{(2,p)}$. For the minimal recurrence
$\alpha$ of $J_N(K(2,p))$, the operator $\alpha^\flat=G^{-1}\alpha\,G$ generates the left ideal of homogeneous recurrences of the stripped sum
$J^\flat$, and $\sigma(\alpha^\flat)(x,y)=\sigma(\alpha)(x,x^{-2p}y)$ by \eqref{eq:dt-conj}. By \cref{rem:AJ},
$\sigma(\alpha)$ vanishes on the curve $\{(x,\tilde y)\}$ in the knot framing, with the longitude convention accounted for there. Hence
$\sigma(\alpha^\flat)$ vanishes on $C=\{(x,y)\}$. The symbol of $P'_{(2,p)}$ contains the equation of $C$ exactly once
(\cref{lem:dt-shape}(2)), with $C$ irreducible (\cref{prop:dt-H}(1)). So \cref{cor:minimal}, applied to the stripped sum, gives
$\alpha^\flat\Psi_{\rm sad}=0$, hence $\alpha^\flat\psi_{(2,p)}=0$ and $\alpha\,(G\psi_{(2,p)})=0$.
\end{proof}

\begin{theorem}[the Borot--Eynard conjecture for the odd double twist knots]\label{thm:dt-BE}
Let $p\in\Z\setminus\{0,\pm1\}$ and $K=K(2,p)$. Then:
\begin{enumerate}
\item Let $\mathcal J_K$ be the non-perturbative wave function of \cref{def:J} on the A-polynomial curve $C$, in the coordinates
$(x,\tilde y)$ of the knot framing, with the lifted base divisor; $C$ has genus $d-1$ ($4$ for $6_2$, $5$ for $7_3$, $7$ for $8_2$).
Then $\mathcal J_K=\mathrm{const}\cdot G\,\psi_{(2,p)}\circ\pi$. So for every operator $P$ of \cref{thm:dt-main}(2), $P$ annihilates
$\psi_{(2,p)}$ and $P^G$ annihilates $\mathcal J_K$; and the minimal recurrence of $J_N(K)$ annihilates $\mathcal J_K$ (\cref{rem:AJ}).
\item \Cref{conj:BE} holds for $K$ and the recurrences of $J_N(K)$ in (1) satisfying its symbol hypothesis
(after homogenisation as in \cref{sec:dt-formula} when necessary), with $D_K$ replaced by the one-loop divisor $D_{(2,p)}$.
\item $D_{(2,p)}=D_K$ (\cref{prop:dt-torsion}), so \cref{conj:BE} holds for $K$ as stated.
\end{enumerate}
\end{theorem}

\begin{proof}
The hypotheses (H1)--(H3), (HB), (HD) hold by \cref{prop:dt-H,prop:dt-curve}(4) and \cref{thm:bessel} (genus $0$), and $C$ is the A-polynomial
curve by \cref{prop:dt-Apoly}; so \cref{thm:reduction}, applied to the data $(C',c,\log\tilde y/(x-x^{-1}))$, and \cref{thm:dt-main} give (1): by
\cref{rem:psi-g0} and \cref{sec:dt-formula} the wave function $\psi'_D$ of these data is a constant multiple of $G\,\psi_{(2,p)}$.
For (2), $C'$ has genus $0$, so there is no characteristic. For a recurrence whose symbol contains the geometric factor exactly once,
the WKB solution on each sheet with the given $S_0$ is unique up to a constant factor by \cref{lem:wkb}. Hence its logarithmic
coefficients beyond order $\hb^0$ are those of $G\,\psi_{(2,p)}$ up to constants, and are regular at the simple poles of $c$ by
Step~4 of the proof of \cref{thm:dt-main}. The argument with the minimal recurrence in the proof of \cref{thm:twist-BE}
applies in the knot framing, since $\tilde y\not\equiv1$. Thus (1) gives the required annihilation for all recurrences of
\cref{conj:BE}. Now (3) follows from (2) and \cref{prop:dt-torsion}.
\end{proof}

None of this has been refereed. Computer calculations enter at four places: the identities behind \cref{prop:dt-Apoly} and
\cref{prop:dt-torsion} (exact, independent of $p$), simple ramification (\cref{thm:dt-simple}: an exact elimination, and an exact finite
computation for $|p|<50$), and the two short resultants behind \cref{lem:dt-Zpm2}. The steps most in need of an independent check are
the local equation at the Bessel points and at $s=2$ (\cref{lem:dt-local,prop:dt-pairs,prop:dt-s2}) and the blocks at the other ideal
points (\cref{sec:dt-blocks}).

\subsection{Examples}\label{sec:dt-examples}
\Cref{tab:dt-examples} lists the data of \cref{thm:dt-main,thm:dt-BE} for the first five odd double twist knots. As two-bridge knots
$K(2,p)=b(6p-1,4p-1)$ for $p\ge2$ and $K(2,p)=b(6|p|+1,4|p|+1)$ for $p\le-2$, so $K(2,2)=6_2$, $K(2,-2)=7_3$, $K(2,3)=8_2$, $K(2,-3)=b(19,13)=9_3$
and $K(2,4)=b(23,15)=10_2$, up to mirror image. Here $[P=0]$ denotes the sum of the zeros of a polynomial $P$, and
\[
	Z=\frac{\mathsf N_p}{\mathsf N_{p-1}},\qquad c=s+\frac1{\mathsf N_{p-1}\mathsf M_p}+\frac1{(s-2)\mathsf M_p^2}
\]
(\cref{prop:dt-curve}). The Bessel vertices sit at the zeros of $\mathsf M_p$, where $c$ has double poles; the other poles of $c$, at the zeros
of $\mathsf N_{p-1}$, at $s=2$ and at $s=\infty$, are simple. The function $dc$ has $2d-2-(|p|-1)$ simple zeros, the Airy vertices.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{llllll}
\toprule
knot & $p$ & $d$ & $\mathsf M_p$ & $\mathsf N_{p-1}$ & $D_{(2,p)}$\\
\midrule
$6_2$ & $2$ & $5$ & $-s$ & $s-1$ & $[s=0]+\frac12[s=2]-\frac12[s=\infty]$\\
$7_3$ & $-2$ & $6$ & $s$ & $s^2-s-1$ & $[s=0]+\frac12[s=2]-\frac12[s=\infty]$\\
$8_2$ & $3$ & $8$ & $-(s^2-1)$ & $s^2-s-1$ & $[s^2=1]+\frac12[s=2]-\frac32[s=\infty]$\\
$9_3$ & $-3$ & $9$ & $s^2-1$ & $s^3-s^2-2s+1$ & $[s^2=1]+\frac12[s=2]-\frac32[s=\infty]$\\
$10_2$ & $4$ & $11$ & $-s(s^2-2)$ & $s^3-s^2-2s+1$ & $[s^3=2s]+\frac12[s=2]-\frac52[s=\infty]$\\
\bottomrule
\end{tabular}
\caption{The first odd double twist knots. The degree of $c$ is $d$, the A-polynomial curve $C$ has genus $d-1$, and the number of
Bessel vertices is $|p|-1$.}
\label{tab:dt-examples}
\end{table}

For instance, for $6_2$ and $7_3$,
\[
	c=\frac{s^5-3s^4+2s^3-s^2+3s-1}{s^2(s-1)(s-2)},\qquad c=\frac{s^6-3s^5+s^4+2s^3+2s^2-3s-1}{s^2(s-2)(s^2-s-1)},
\]
with $Z=(s^2-s-1)/(s-1)$ and $Z=(s-1)/(s^2-s-1)$ respectively, and for $8_2$,
\[
	c=\frac{(s^4-2s^3+s-1)(s^4-s^3-3s^2+s+3)}{(s-2)(s^2-1)^2(s^2-s-1)},\qquad Z=\frac{s^3-s^2-2s+1}{s^2-s-1}.
\]
For $6_2$, $7_3$ and $8_2$ the conclusion of \cref{thm:dt-main}(1) was also checked directly through $\hb^2$, by comparing genus-zero TR
with Bessel vertices with the Wick expansion of the triple sum at several points (\cref{prop:dt-62}).

\appendix

\section{Computer checks}\label{app:checks}
\subsection{Twist knots}
The proofs of \cref{sec:twist} use computer calculations only at the places listed at the end of \cref{sec:tw-proof}, all exact; the
coefficients of the operator \eqref{eq:Ahat41} for $4_1$ come from a linear system of size $3$ that can also be solved by hand
(\texttt{fig8\_pminus1.wl}). The checks listed here were made before or alongside the proofs, as
independent tests. The scripts are written in the Wolfram Language; TR is computed with the package \texttt{BETR}. ``Exact'' means an exact
symbolic identity, and ``numerical'' means agreement to the stated number of digits.

\paragraph{The critical curve and its ramification.} The identities of \cref{prop:tw-curve} hold exactly for $-9\le p\le10$
(\texttt{twist\_curve.wl}). \Cref{prop:tw-Apoly} rests on finitely many exact identities in $(\varsigma,F,G,M)$, independent of $p$; the word structure
was also compared with the Schubert words for $1\le|p|\le60$ and the Riley polynomial computed for $1\le|p|\le5$ (\texttt{tw\_apoly.wl},
seconds). \Cref{lem:tw-cF} holds exactly for $2\le|p|\le100$ (\texttt{twist\_ram.wl}). The identity \eqref{eq:tw-cpm2}
of \cref{lem:tw-pm2}, the oddness of the discriminants of $n_\pm$ (for $|p|\le15$), and the formula for $c'$ at the zeros of $\mathsf N_p$
in \cref{lem:tw-Z0ram} were checked exactly for $|p|\le40$ (\texttt{twist\_ram\_short.wl}, seconds). Modulo a large prime, the polynomial
of branch values is squarefree of full degree, does not vanish at $\pm2$, and is prime to $\mathsf N_p(v+1)$, for $2\le|p|\le100$
(\texttt{twist\_ram.wl}); so in this range the branch values are pairwise distinct (remark after \cref{thm:tw-ram}), and no branch value is
the value of $c$ at a point with $Z=0$. Neither fact is used in the proofs.

\paragraph{The operator $P'_p$.} \Cref{prop:inner} was checked exactly for $-5\le p\le6$ against direct evaluation of the inner sums and
against $q$-Zeilberger's algorithm (\texttt{twist\_inner.wl}); for $p\in\{-3,-2,-1,2,3,4\}$ the recurrences found by $q$-Zeilberger are those
of \cref{prop:inner}(3) divided by the common factor of the $\beta_i$. The operator $P'_p$ is computed without search by
\texttt{twist\_outer\_auto.wl}. For $4_1$ it is the operator \eqref{eq:Ahat41}, and the recurrence holds on $J_1,\dots,J_8$
(\texttt{fig8\_pminus1.wl}). For $5_2$ it has
order $5$, symbol $-(x-1)^5(x+1)^4(xy+1)^2A$ with $A$ the A-polynomial of \cref{rem:Apoly}, and
\[
	b=q^4x^2\prod_{i=1}^4(1+q^ix)\prod_{i=1}^5\big(q^{2i-1}x^2-1\big),
\]
verified on $J_2,\dots,J_9$; its blocks at $x=\infty$ containing the sheets of $C_2$ are $(0,1,-1,1)$, $(2,1,0,1)$ and $(5,-1,1,1)$, and
the two extra solutions form the ordinary block $(-1,-1,-2,2)$. For $6_1$ the operator $P'_{-2}$ has order $5$, symbol
$(x-1)^5(x+1)^4(xy+1)$ times the equation of $C_{-2}$, inhomogeneity $q^6x^2\prod_{i=1}^4(1+q^ix)\prod_{i=1}^5(q^{2i-1}x^2-1)$, and the
ordinary blocks $(-4,1,-4,1)$, $(0,1,-1,1)$, $(2,1,0,2)$ and $(-1,-1,-2,1)$. For $7_2$ the operator $P'_3$ has order $8$ and symbol
$(x-1)^8(x+1)^7(xy+1)^3$ times the equation of $C_3$, and its blocks of slope $2$ and of $o_\infty$ are ordinary
(\texttt{twist\_infty.wl}). In these cases $e_2=0$ and $e_1$ is as in \cref{lem:shape}.

\paragraph{The quotient theorem.} Before the proof of \cref{thm:quot} was found, the quotient identity was tested numerically for
$5_2$, whose curve has genus $2$. With an independent representation of the non-perturbative correlators as an average of perturbative
ones over the holomorphic part of the Bergman kernel, $\frac12\pi_*\omega^{\rm np}_{g,n}=\omega'_{g,n}$ holds for
$(g,n)=(1,1),(1,2),(2,1),(1,3)$ (\texttt{gate1\_52.wl}, \texttt{gate3\_52.wl}), and $\mathsf K(z,\iota\tilde w)=0$ holds through $\hb^2$
(\texttt{kcorr52.wl}). Among the ten even characteristics in genus $2$, the characteristic of \cref{prop:char} is the only one for which
$\theta[\chi](A(\iota\tilde w)-A(z))$ vanishes at both other points $\tilde w$ of the $x$-fibre of $z$ (\texttt{jac52.wl}). \Cref{thm:LEstar}
was checked exactly on genus-zero TR for $x=Z+Z^{-1}$, with $y=Z^2$ and with $y=Z^2+Z^3/3$, through $u^2$ and $\hb^2$
(\texttt{toy\_le.wl}). Nothing has been checked numerically in genus $3$ or more.

\paragraph{Recurrences of order $d$.} For $|p|\le4$ there is also a recurrence of order exactly $d$ with regular certificates, obtained
by $q$-Zeilberger's algorithm for the inner sum and an outer certificate of the shape
\[
	\varphi=q^{-e_p}X^{-f_p}\,(x-1)\prod_{i=1}^{2d-1}(q^ix^2-1)\ \frac{\prod_{i=1}^{I}(q^ixX-1)}{\prod_{i=0}^{d-I-1}(q^ix-X)},\qquad I=|p|,
\]
where $(e_p,f_p)=(p(p+1),2p)$ for $p\ge2$ and $(e_p,f_p)=(|p|(|p|-1),2|p|-2)$ for $p\le-1$, and the inhomogeneity
\[
	b=q^{e'_p}x^{f'_p}\prod_{i=1}^{d-1}(1+q^ix)\prod_{i=1}^{d}(q^{2i-1}x^2-1),
\]
where $(e'_p,f'_p)=(1,1),(4,2),(6,2),(12,3),(15,3),(24,4)$ for $p=-1,2,-2,3,-3,4$. They are computed by the scripts
\texttt{zeil52\_inner.wl} and \texttt{zeil52\_outer.wl}, and stored in \texttt{results/ahat52\_p*.m}. These recurrences were verified on $J_1,\dots,J_5$ (on $J_1,\dots,J_8$ for $5_2$). Their leading coefficients
at $q=1$ are $a_3=(x-1)^3(x+1)^2$, $a_4=(x-1)^4x^4(x+1)^3$, $a_5=(x-1)^5(x+1)^4$, $a_6=(x-1)^6x^6(x+1)^5$ and
$a_7=(x-1)^7(x+1)^6$ for $5_2$, $6_1$, $7_2$, $8_1$, $9_2$, and their symbols are these polynomials, up to a power of $x$, times the equation
of $C_p$, of degree $d$ in $y$. Their edge polynomials at $x=\infty$ split into ordinary blocks:
\begin{center}
\begin{tabular}{ll}
\toprule
knot & blocks $(s,\xi,\gamma,m)$\\
\midrule
$5_2$ & $(0,1,-1,1)$, $(2,1,0,1)$, $(5,-1,1,1)$\\
$6_1$ & $(-4,1,-4,1)$, $(0,1,-1,1)$, $(2,1,0,2)$\\
$7_2$ & $(0,1,-1,2)$, $(2,1,0,2)$, $(7,-1,1,1)$\\
$8_1$ & $(-6,1,-6,1)$, $(0,1,-1,2)$, $(2,1,0,3)$\\
$9_2$ & $(0,1,-1,3)$, $(2,1,0,3)$, $(9,-1,1,1)$\\
\bottomrule
\end{tabular}
\end{center}
By \eqref{eq:weights} with $\varphi=1$ they give the weights $\frac12$ at the finite poles of $c$ and $\frac{3-d}2$ at $o_\infty$, in agreement
with \eqref{eq:tw-D} (\texttt{twist\_infty.wl}). We have not proved that a recurrence of order $d$ with regular certificates exists for every
$p$.

\paragraph{Saddle expansion against TR.} These checks test \cref{thm:tw-main}(1) directly, without the recurrences. For $6_1$, $7_2$, $8_1$ and
$9_2$, the genus-zero TR primitives with the divisor $D_p$, computed from local data at the ramification points, agree with the
two-dimensional Wick expansion of Masbaum's sum at $13$ points. The differences are
\[
	S^{\rm sad}_2-j^{D_p}_1=\tfrac5{24},\ -\tfrac{11}8,\ \tfrac7{12},\ -\tfrac{11}6,\qquad S^{\rm sad}_3-j^{D_p}_2=0,
\]
in the normalisation of \texttt{saddle52.wl}, to at least $26$, $17$, $23$ and $8$ digits respectively (\texttt{saddle52.wl},
\texttt{c1tr\_local.wl}). As a control, with equal weights $\frac13$ on the three finite poles of $c$ for $6_1$, the difference is not constant
already at order $\hb^1$. For $5_2$ the constants are $-\frac{13}{12}$, $0$, $0$ through $\hb^3$, and the divisors $\frac13([0]+[1]+[\infty])$ and
$\frac12([0]+[\infty])$ in the coordinate $r$ fail at order $\hb^1$. For $6_1$, the WKB coefficients of the order-$4$ recurrence agree with the
Wick expansion at $12$ points through $\hb^2$, to $36$ digits; $dS_1$ is the differential of
$-\frac12\log\big(c'(\varsigma)(c-2)\mathsf N_{-3}\mathsf M_{-2}\big)$, and $S_2,S_3\in\Q(\varsigma)$ have denominators $12\Delta^3$ and $2\Delta^6$,
where $\Delta$ is the numerator of $c'(\varsigma)$, so they are regular at the four points over $c=\infty$ (\texttt{twist\_riccati.wl}). For
$7_2$ the same holds for $S_1$ and $S_2$, to at least $34$ digits.

\paragraph{Regularity at the branch values.} Before the proof in \cref{sec:qc0} was found, \cref{thm:qc0} was tested exactly in degree $3$ (\texttt{qc3.wl}), on the curve $x=z^3-3z$,
$y=z+z^2/3$, with base points $z_o=3$ and $z_o=\frac52$ and TR's own $(0,2)$ term: at the branch value $x=-2$, through $\hb^5$, the
second-order operator of the two colliding sheets has no negative and no odd powers of $\sqrt{x+2}$. The case of several ramification
points over one value was tested on $x=z^4-2z^2$, whose ramification points $z=\pm1$ both lie over $x=-1$, with base point $z_o=\frac52$,
through $\hb^4$ (\texttt{qc4pairs.wl}). For $y=z+z^2/3$, with $y(1)\ne y(-1)$, all four coefficients of the operator of order $4$ are power
series in $x+1$. For $y=z^3-z$, where $y(1)=y(-1)=0$ and the proviso (iii) of \cref{thm:qc0} fails, the pair operators are still analytic, as
the proof of \cref{thm:qc0} applied to the two sheets near one ramification point predicts, but the operator of order $4$ has a pole from $\hb^1$ on. In all tests the substitution $j_1\mapsto\frac{11}{10}j_1$
produces poles from $\hb^2$ on.

\subsection{Bessel vertices}
\Cref{rem:whichvertex} rests on an exact computation in a local model on $\mathbb P^1_\rho$ (\texttt{bessel\_limit.wl}). For each
deformation listed there, the correlators $\omega_{0,3}$, $\omega_{1,1}$, $\omega_{0,4}$, $\omega_{1,2}$, $\omega_{2,1}$, $\omega_{0,5}$,
$\omega_{1,3}$ were evaluated at fixed rational points as functions of $t$, and compared with the correlators computed with the BGW
residue at $\rho=0$.

\subsection{Odd double twist knots}
\paragraph{The curve.} Random points of the critical curve of \cref{prop:dt-curve}, lifted to $C$, satisfy the A-polynomial of the
corresponding two-bridge knot (all factors of the Riley polynomial, from the Riley representation) to $31$--$75$ digits, for $6_2$, $7_3$,
$8_2$, $7_4$ and $8_3$ (\texttt{dtwist\_curve.wl}). For $7_4$ the two components of the critical curve lie on the two components of the
A-polynomial. \Cref{prop:dt-Apoly} is proved by finitely many exact identities in $(s,F,G,M)$, independent of $p$, together with the word structure,
checked against the Schubert words for $2\le|p|\le40$ and the Riley polynomial for $2\le|p|\le5$ (\texttt{dtwist\_apoly.wl}, seconds).

\paragraph{Exact checks for $2\le|p|\le49$} (\texttt{dtwist\_ram.wl}). For every $p$ in this range: the closed forms of
\cref{prop:dt-curve}(2) and the formula of (5); the pole structure and the degree; the numerator of $dc/ds$ is squarefree of degree
$2d-2-(|p|-1)$ and prime to the denominator of $c$; $c\mp2$ has $d$ simple zeros, prime to the numerator of $dc$, and $c-2$ is prime to $c+2$;
at the zeros of $dc$, the functions $Z$, $Z\pm1$, $Z^{-1}$ and $cZ-1-Z^2$ do not vanish; the conditions of \cref{prop:dt-curve}(4). As an
additional numerical check, the branch values were found pairwise distinct for $|p|\le46$; for $|p|\ge47$ the computation at $60$ digits loses
too much precision to decide. This distinctness is not needed.

\paragraph{The arguments for all $p$} (\texttt{dtwist\_short.wl}, about a minute; \texttt{dtwist\_H.wl}). The first script checks, in exact
arithmetic: the identities \eqref{eq:dt-cpm2} for $2\le|p|\le30$, that $\mathsf N_{3p-1}$ is squarefree modulo $2$, and that the
discriminant of $\mathsf N_{3p-1}-4\mathsf F$ is odd for $|p|\le8$; the elimination in the proof of \cref{thm:dt-simple}, that is $n_1$,
$n_2$, their resultant, the polynomial $Q$ with its three coefficients, and the bound on $|s|=4$, where the sum equals
$228564180253384651/39062500000000<5852$; the formula for $c'$ at the zeros of $\mathsf N_p$ in the proof of \cref{prop:dt-H}; and part (e)
of the proof of \cref{thm:dt-simple} for the $96$ values $2\le|p|\le49$. The second script computes the two resultants of
\cref{lem:dt-Zpm2}. The scripts \texttt{dtwist\_simple.wl} and \texttt{dtwist\_c2.wl} locate the roots of $R_8$ and treat $c=2$ for
$|p|\ge50$ by root enclosures; the proofs do not use them any more.

\paragraph{The torsion} (\texttt{torsion\_dt.wl}, using \texttt{torsion2b.wl}). For $p\in\{2,3,4,-2,-3,-4\}$, $T_\mu/(c'(s)(s-2)\mathsf M_p^2)$
equals $\frac12$ at all $2d$ points over two values of $c$. The longitude is chosen among candidate words by testing that its image
commutes with $\rho(a)$, with a relative tolerance; an absolute tolerance rejected the correct word for $p=\pm4$.

\paragraph{The slope-$0$ block of the recurrence} (\texttt{dtwist\_bblock.wl p\dots}, $1$--$2$ min per $p$ for $|p|=4$). The proofs do not
use the recurrence at the Bessel points, but its structure there was computed. For the product recurrence of \cref{lem:dt-shape}(1),
exactly in $q$, for $2\le|p|\le4$ and $p=5$, with $I=|p|$: the coefficient $\gamma_0$ is $\prod_{l=1}^{I-1}(1-q^lX)^2\cdot(1-q^IX)$ times
a polynomial that does not vanish at $q=X=1$, and the $\gamma_i(1,X)$ are not all divisible by $1-X$. So in the slope-$0$ block of
$P'_{(2,p)}$ each of the $I-1$ pairs of sheets has a double exponent.

\paragraph{The torsion in closed form} (\texttt{torsion\_grid.wl fam,sign,bounds} and \texttt{fam,sign,run,i0,i1}, with fam $=$ tw or dt and
sign $=1$ or m1). The proofs of \cref{prop:tw-torsion,prop:dt-torsion}. The Wada determinant is computed through the periodic words, with Lagrange
interpolation in $\Phi(V)$, $Q$ independent of $W$ and $k$ symbolic, the conjugated representation in $x=M^2$, and truncation at $e^3$. Mode
\texttt{bounds} prints the exponent ranges of the cleared identities and the number of grid points. Mode \texttt{run} checks the identities
exactly at the W-values $i_0,\dots,i_1$ of the grid, for all Q-values, and logs to \texttt{results/torsion\_grid\_*.log}. Grids: $275\times195$,
$138\times183$, $395\times287$ and $168\times269$ points for tw $p\ge2$, tw $p\le-1$, dt $p\ge2$, dt $p\le-2$. All identities hold exactly at
all $53625+25254+113365+45192=237436$ grid points, with no failure (24 chunks, run in parallel over about two days). Before the
evaluation the script asserts that the exponents of $x$ in the entries of the matrix lie in the window $[-40,40]$ from which the
coefficients are extracted (they lie in $[-9,9]$), and that the entries are truncated at $e^2$. The command
\texttt{python3 code/torsion\_grid\_check.py} audits the logs: it fails if a chunk is missing or overlaps another one, if a row does not
have the expected number of Q-values, if a failure is recorded, or if the total differs from $237436$. The script
\texttt{torsion\_yoon.wl} compares the two closed formulas with \cite[Thm.~1.1]{Yoon} (seconds). The earlier script
\texttt{torsion\_closed.wl} (symbolic determinant) is too slow; with a third argument $k$ it still gives the direct numerical comparison. Both
agree with \texttt{torsion2b.wl} and \texttt{torsion\_dt.wl}, which compute $T_\mu$ by Fox calculus on the full Schubert word.

\paragraph{Numerical tests of \cref{thm:dt-main}}\label{sec:dt-62}
For $6_2=K(2,2)$ we have $d=5$, $\mathsf N_1=s-1$, $\mathsf M_2=-s$,
\[
	Z=\frac{s^2-s-1}{s-1},\qquad c=s-\frac1{s(s-1)}+\frac1{s^2(s-2)},
\]
with a double pole at $s=0$ and simple poles at $s=1,2,\infty$. The function $dc$ has $7$ simple zeros, and
$D_{(2,2)}=[s=0]+\frac12[s=2]-\frac12[s=\infty]$. For $7_3=K(2,-2)$, $d=6$, $\mathsf M_{-2}=s$, $c$ has a double pole at $s=0$ and $dc$ has
$9$ simple zeros; $D_{(2,-2)}=[s=0]+\frac12[s=2]-\frac12[s=\infty]$. For $8_2=K(2,3)$, $d=8$, $\mathsf M_3=-(s^2-1)$, $c$ has double poles at
$s=\pm1$ and $dc$ has $12$ simple zeros; $D_{(2,3)}=[s=1]+[s=-1]+\frac12[s=2]-\frac32[s=\infty]$.

For each knot we compared two computations at $13$ sample points of $C'$ ($12$ for $7_3$, where one point has $Z=-2$).
\begin{itemize}
\item \emph{Saddle side.} The formal saddle-point expansion of the triple sum of \cref{thm:LO}, computed by a three-variable Wick
expansion through $S^{\rm sad}_3$. It is symmetric under $W\mapsto W^{-1}$ to $10^{-45}$, as it must be.
\item \emph{TR side.} Genus-zero TR on $C'=\mathbb P^1_s$, with key points the zeros of $dc$ and a Bessel vertex at each double pole of
$c$, computed from local data at the key points, with legs from the base divisor $D_{(2,p)}$ and the finite part of \cref{def:psi} at the
Bessel points. The same code
reproduces the twist knot $6_1$ through $\hb^2$ to $38$--$41$ digits.
\end{itemize}

For the numerical constants in the next statement we use the normalisation $e^{\hb/24}\Psi_{\rm sad}$, writing
$S^{\rm sad}_k$ for its logarithmic coefficients there. With $\lambda$ as defined before \cref{def:tw-T} and no extra
constant factor the three differences at order $\hb$ are smaller by $\tfrac1{24}$. This choice has no effect on
\cref{thm:dt-main}.

\begin{proposition}[numerical]\label{prop:dt-62}
At all sample points, $S^{\rm sad}_1=S_1+\mathrm{const}$ (\cref{prop:dt-S1}) and
\[
	S^{\rm sad}_2-j^{D}_1=\begin{cases}-\frac54&(6_2)\\[2pt] \phantom{-}\frac1{12}&(7_3)\\[2pt] -\frac{13}8&(8_2)\end{cases},\qquad
	S^{\rm sad}_3-j^{D}_2=0,
\]
with no variation between the points at the working precision ($38$ digits or more). For $6_2$, without the Bessel vertex at $s=0$,
$S^{\rm sad}_2-j^D_1$ is a nonconstant function of $s$ (its values spread by $0.09$).
\end{proposition}

These tests were made before the proof of \cref{thm:dt-main}; they show in particular that the Bessel vertices are needed. For $8_2$ there
are two of them, both with weight $1$ in the base divisor.

\paragraph{Checks at the Bessel points}\label{rem:bb-checks}
These checks were made on the exact operators $P'_{(2,p)}$ for $6_2$, $7_3$ (one pair) and $8_2$ (two pairs). In the gauge
$\mathfrak g=x^{-1}$ their edge polynomials of slope $0$ are $(1-\rho)^2(1-q\rho)$ and $(1-\rho)^2(1-q\rho)^2(1-q^2\rho)$ times factors that
do not vanish at $\rho=1$ (\texttt{dtwist\_bessel.wl}). The WKB recursion of the exact operator on the pair sheets, as series in $\tau$
(\texttt{dtwist\_bwkb.wl}), gives $\partial_uS_1=\frac14+O(\tau)$, no $\log\tau$ in $S_2$, and $2r_1\operatorname{Res}_\tau S_2=-\frac18$ to
all digits, where $\phi(qx)/\phi(x)=1+r_1\tau+\dots$, for $6_2$ ($\alpha^2=-2$), $7_3$ ($\alpha^2=-2$) and both pairs of $8_2$
($\alpha^2=-1,-3$). So the Bessel index is $0$ at every pair, as \cref{prop:dt-pairs} and \cref{lem:bb-langer} predict. Without the
gauge the first statement is $S_1=\frac32\log\tau+O(1)$, which is what \cref{prop:dt-S1} gives at a zero of $\mathsf M_p$.

The index $\nu=0$ is that of the BGW vertex. For the Liouville argument one needs the normal form of \cref{def:bnf} on both sides
(\cref{cor:bb-pp}). Its first non-trivial prediction is at $\hb^2$: $S_3$ has no $\log\tau$ and
\[ S_3=\frac{\frac1{16}-\frac18\sigma_1}{\sigma_0^2}+O(1),\qquad \sigma_0=S_0^{\rm odd},\quad\sigma_1=\big(S_1+\tfrac12\log\tau\big)^{\rm odd}. \]
\emph{Operator side.} The WKB series of the exact operator through $S_4$ (exact in $\Q(i\sqrt2)$, \texttt{dtwist\_bwkb.wl}) have the normal form through
$\hb^3$ for $6_2$ and $7_3$: the residuals of \cref{cor:bb-pp} have no principal part and no $\log\tau$ for $k\le4$, while the same test with index $\nu=\frac12$
fails at $\hb^1$ (\texttt{bessel\_nf.wl}). Equivalently, in the form of \cref{lem:bb-langer}: $V_0=-2t+O(t^2)$, and $V_1,V_2,V_3$, $A_0,\dots,A_3$ are power
series in $t$ with rational coefficients that vanish at $t=0$. For $8_2$ ($k=2$, two pairs, $\alpha^2=-1,-3$) the same holds through $\hb^2$ for both pairs, in exact arithmetic.
\emph{TR side.} Genus-$0$ TR with the BGW vertex and the base divisor of \cref{sec:dt-62}, sampled on a circle around the Bessel point in the chart
$c=\zeta^{-2}$ (\texttt{dtwist\_trnf.wl}), has $\nu=0$ and the predicted principal part of $S_3$ to $20$ digits, for $6_2$ and $7_3$; for $6_2$ through $\chi=3$ it has the normal form through $\hb^3$, and after the change of chart
$\zeta=\tau(1+\tau^4)^{-1/2}$ its potential $V$ agrees with that of the operator side through $V_3$ (to the order of the truncations).
These numbers confirm \cref{prop:bb-TR,prop:dt-pairs}.

\paragraph{The saddle-point expansion} (\texttt{dtwist\_saddle.wl}). The formal saddle-point expansion of the triple sum of \cref{thm:LO} is
computed by a three-variable Wick expansion with a generating-function formula for the Gaussian moments, at $13$ points of $C'$ for $6_2$
(through $S_3$), and at $13$ resp.\ $12$ points for $8_2$ and $7_3$ (through $S_3$; for $7_3$ the point $s=3/2$ has $Z=-2$ and is
dropped). The zeros of $e^{-2S_1}/((c-2)c'(s))$, fitted as a rational function, are $\{0,0,2\}$ for $p=\pm2$ and $\{1,1,-1,-1,2\}$ for
$p=3$, as \cref{prop:dt-S1} predicts. The two formulas of \cref{prop:dt-S1} were checked at a generic point to $40$ digits for
$p\in\{2,3,4,5,7,-2,-3,-4,-6\}$, with the Hessian and the amplitude computed from the phase.

\paragraph{The recurrence} (\texttt{dtwist\_d2cert.wl}, \texttt{dtwist\_outer.wl}, \texttt{dtwist\_cof.wl},\linebreak \texttt{dtwist\_\allowbreak levels.wl},
\texttt{dtwist\_vp.wl}). The first script checks the certificate of \eqref{eq:dt-drec} for symbolic $q$. The second builds the product
recurrence of the weighted product $h_n$ in \cref{sec:dt-rec} by linear algebra over $\Q(q,X)$, checks it on $h_0,\dots,h_3$, and computes the symbol of the operator of
\cref{prop:outer} by \eqref{eq:outer-symbol} ($p=2,-2,3$; the coefficients $a_j$ themselves are not solved for). The third checks its
cofactor at $s=-2$, $Z=\pm2$ and at the ramification points. The fourth checks \eqref{eq:dt-Lroots} for $2\le|p|\le8$. The last computes
$V_p$ in both forms of \cref{lem:dt-shape} and checks, for $2\le|p|\le20$, that the cofactor $\Gamma_p(X)(\mathsf N_p(c)-X\mathsf N_{p-1}(c))$ does
not vanish on the sheet of $C$ at $s=-2$, at $Z=-2$ and at the ramification points (no longer needed, by \cref{lem:dt-Z2,lem:dt-sm2,lem:fold}); $\deg V_p=3(p-1)^2$ for
$p\ge2$ and $(3|p|+1)(|p|-1)$ for $p\le-2$.

\paragraph{The blocks at $x=\infty$} (\texttt{dtwist\_blocks.wl}, \texttt{dtwist\_E2.wl}, \texttt{dtwist\_X0.wl}, \texttt{dtwist\_oinf.wl},
\texttt{dtwist\_bessel.wl}). The first computes the operator of \cref{prop:outer} exactly in $q$ (or at a rational $q_0$) by back-substitution
in the triangular basis $r_j$ of its proof, compares its Newton polygon at $x=\infty$ with that of the symbol, and tests (O2) for given
blocks ($6_2$: 20 s, $7_3$: 87 s, $8_2$: 28 min). The second checks (E1) (proved for all $p$ in \cref{prop:dt-E1}) and the consequences of \cref{lem:dt-Xinf} on the coefficients
$\gamma_i$ for $2\le|p|\le4$. The third computes the Newton polygon at $X=0$ of the inner recurrence for $p=-2,\dots,-17$, the fourth the
sheet at $o_\infty$ and the inner polygons of \cref{lem:dt-X0,lem:dt-Xinf} for $2\le|p|\le5$, and the last the slope-$0$ block at the
Bessel points. The scripts \texttt{dtwist\_inner.wl}, \texttt{dtwist\_bb4.wl}, \texttt{dtwist\_eigen.wl}, \texttt{dtwist\_model.wl},
\texttt{dtwist\_lift.wl}, \texttt{dtwist\_lift2.wl} and \texttt{dtwist\_lift\_model.wl} analyse this block further for $6_2$, $7_3$ and
$8_2$ (its leading part, a product of commuting Bessel operators, and the separation of the pairs order by order); the proofs do not use
this analysis.

\paragraph{TR with a Bessel vertex} (\texttt{gzero\_tr.wl}, \texttt{dtwist\_cmp.wl}). Genus-zero TR on $\mathbb P^1_s$ is computed from
local data at the key points, including the BGW vertex at the double pole of $c$. Primitives from a base point that is a Bessel vertex are
taken with the finite part of \cref{def:psi}. The code was validated on the twist knot $6_1$ through $\chi=2$, against the independent
implementation used in \cref{sec:twist}, to $38$--$41$ digits.

\end{document}